\documentclass{amsart}
\usepackage{microtype}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,tikz,graphicx,needspace}
\definecolor{figureBlue}{HTML}{2A78D6}
\definecolor{figureGreen}{HTML}{149A6B}
\definecolor{figureInk}{HTML}{6F6E68}
\definecolor{figureOrange}{HTML}{DE8A2A}
\definecolor{figureViolet}{HTML}{8A5BC6}
\definecolor{figureRose}{HTML}{C94F6D}
\definecolor{figurePale}{HTML}{8794A8}
\definecolor{figureRim}{HTML}{5B6B84}
\definecolor{pathBlue}{HTML}{14307A}
\pgfdeclareradialshading{glassSphere}{\pgfqpoint{-2.5bp}{3.5bp}}{color(0bp)=(white); color(12bp)=(white); color(18bp)=(figurePale!8); color(22bp)=(figurePale!20); color(24.3bp)=(figureRim!30); color(26bp)=(figureRim!40); color(50bp)=(figureRim!40)}
\colorlet{beadcolor}{figureBlue}
\pgfdeclareradialshading[beadcolor]{bead}{\pgfqpoint{-7bp}{8bp}}{color(0bp)=(beadcolor!25!white); color(8bp)=(beadcolor!80!white); color(17bp)=(beadcolor); color(25bp)=(beadcolor!72!black); color(50bp)=(beadcolor!72!black)}
\tikzset{bead/.style={shading=bead,/utils/exec={\colorlet{beadcolor}{#1}}}}
\usepackage[hidelinks]{hyperref}
\DeclareUrlCommand\path{\urlstyle{tt}\color{pathBlue}}
\mathtoolsset{showonlyrefs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\Sthree}{\mathbb S^3}
\newcommand{\Sd}{\mathbb S^d}
\newcommand{\cC}{\mathcal C}
\newcommand{\cU}{\mathcal U}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist[enumerate]{label=\textnormal{(\roman*)},leftmargin=2em}
\makeatletter\@secpenalty=0\makeatother
\hypersetup{pdftitle={Optimal point configurations on S2 and S3},pdfauthor={Henry Cohn, Javier G\'omez-Serrano, Liudmyla Kryvonos, Lukas Liehr, Mitchell A. Taylor}}

\title[Optimal point configurations on $\mathbb{S}^2$ and $\mathbb{S}^3$]{Optimal point configurations on $\mathbb{S}^2$ and $\mathbb{S}^3$}

\author[Cohn]{Henry Cohn}
\address{Department of Mathematics, Massachusetts Institute of Technology, Cambridge, MA 02139 USA}
\email{cohn@mit.edu}

\author[G\'omez-Serrano]{Javier G\'omez-Serrano}
\address{Department of Mathematics, Brown University, Providence, RI 02912, USA}
\email{javier\_gomez\_serrano@brown.edu}

\author[Kryvonos]{Liudmyla Kryvonos}
\address{Department of Mathematics \& Statistics, University of North Florida, Jacksonville, FL 32224, USA}
\email{liudmyla.kryvonos@unf.edu}

\author[Liehr]{Lukas Liehr}
\address{Department of Mathematics, Bar-Ilan University, Ramat-Gan 5290002, Israel}
\email{lukas.liehr@biu.ac.il}

\author[Taylor]{Mitchell A.\ Taylor}
\address{Mathematical Institute, University of Oxford, Oxford, OX2 6GG, United Kingdom}
\email{mitchell.taylor@maths.ox.ac.uk}

\date{}
\begin{document}
\raggedbottom
\displaywidowpenalty=10000

\begin{abstract}
We determine the minimizers of the harmonic energy for $N\in\{11,13,14,15,16\}$ points on $\Sph$ and for $N\in\{6,7,9,10\}$ points on $\Sthree$. The minimizers are unique up to congruence in every case except for six and ten points on $\Sthree$, where there are exactly two. For ten points on $\Sthree$, we also determine the minimizers of the Riesz $s$-energy for all $s>-2$. For the range $-2<s<2$, the unique minimizer up to congruence is the orthogonal pentagon code, and for $s>2$ it is the Petersen code. At the harmonic exponent $s=2$, both configurations are optimal. The proofs are computer-assisted and fully verified in Lean.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

This document is a progress report from our joint project on Lean verification and computer-assisted proofs in geometry. The corresponding project website is available at \href{https://lean-geometry.com}{\textcolor{pathBlue}{\nolinkurl{lean-geometry.com}}}. We plan to describe our complete methodology in a future paper.

Here, we record progress on the Thomson problem and on its analogue on $\Sthree$. Sections~\ref{sec:introduction} to~\ref{sec:ten} were written by the authors and outline the main ideas and methods used to resolve these problems for $N=11,13,14,15$ and $16$ points on $\Sph$ and for $N=6,7,9$ and $10$ points on $\Sthree$. Moreover, we determine the minimizers of the Riesz $s$-energy of ten points on $\Sthree$ for all $s>-2$.

Complete proofs are given in Appendices~\ref{app:prelim} to~\ref{app:riesz}, and the certificates and the Lean verifications can be found in the repositories \cite{Cert6,Cert7,Cert9,Cert10,CertR10,Cert11,Cert13,Cert14,Cert15,Cert16}. The appendices and the material in the repositories were largely written by Claude Opus 5.5 and Claude Fable 5.2. The only parts of the repositories meant to be reviewed by the reader are the showcase files containing the Lean statements, which have been carefully curated by the authors.

\section{Introduction}\label{sec:introduction}

For $N$ points $X=(x_1,\ldots,x_N)$ on the unit sphere $\Sd=\{x\in\R^{d+1}:\norm{x}=1\}$, the \emph{harmonic energy} $E(X)$ is defined by
$$
 E(X)=\sum_{1\le i<j\le N}\frac1{\norm{x_i-x_j}^{d-1}},
$$
where $\norm{\cdot}$ denotes the Euclidean norm and where $E(X)=+\infty$ if two of the points coincide. Recall that, up to a constant factor, the function $x\mapsto\norm x^{1-d}$ is the fundamental solution of the Laplace equation on $\R^{d+1}$, so that $E(X)$ is the electrostatic energy of $N$ unit charges at the points of $X$. For $d=2$, this is the Coulomb energy, and the problem of determining its minimum on $(\Sph)^N$ and of classifying all configurations at which the minimum is attained is the \emph{$N$-point Thomson problem}. This problem is motivated by the Thomson model of the atom \cite{Tho04}, in which $N$ electrons confined to the sphere repel each other according to Coulomb's law.

So far, the Thomson problem has been solved only for a few values of $N$. The cases $N=2,3,4,6,12$ are classical \cite{And96,CohK07,Yud93}, and the five-point problem was solved by Schwartz \cite{Sch13,Sch16}. More recently, the problem has been resolved for seven points \cite{Shen26,Tran26,ZarcoSeven26}, eight points \cite{KLT26,TSZ26}, nine points \cite{Huang26,N9Lean26,Xie26}, ten points \cite{Graham26,Xie26}, and thirty-two points \cite{Kim32}. On $\Sthree$, the regular simplices with $N\leq5$ points, the cross-polytope with $N=8$ points and the $600$-cell with $N=120$ points are known to be universally optimal \cite{CohK07}, and therefore minimize the harmonic energy.

In this note, we treat the cases $N=11,13,14,15$ and $16$ on $\Sph$ and the cases $N=6,7,9$ and $10$ on $\Sthree$. In all nine cases, candidate configurations based on strong numerical evidence have been known \cite{BBCGKS09,ErbHoc91,Lei25,WU06}, but a rigorous proof of their optimality has remained open. For nine and for ten points on $\Sthree$, the minimizers of the harmonic energy were conjectured in \cite[Sections~3.3 and~3.4]{BBCGKS09}, and our results settle these conjectures. For six, seven and ten points on $\Sthree$, Leijenhorst \cite[Section~8.5]{Lei25} gave numerical evidence that the second level of the Lasserre hierarchy for the harmonic energy is sharp. Here, the Lasserre hierarchy is a sequence of optimization problems whose optimal values are lower bounds for the minimal energy \cite{deLaat20}.

For ten points on $\Sthree$, we also determine the minimizers of the Riesz $s$-energy for all $s>-2$. Here, the \emph{Riesz $s$-energy} $E_s(X)$ of $N$ points $X=(x_1,\ldots,x_N)$ on $\Sd$ is defined for $s\neq0$ and for $s=0$, respectively, by
\begin{equation}\label{eq:riesz}
 E_s(X)=\frac1s\sum_{1\le i<j\le N}\norm{x_i-x_j}^{-s},\quad E_0(X)=-\sum_{1\le i<j\le N}\log\norm{x_i-x_j}.
\end{equation}
We will show that for ten points on $\Sthree$, the minimizer of $E_s$ depends on the exponent $s$, and it changes at the harmonic exponent $s=2$, at which two configurations that are not congruent have the same energy \cite[Section~3.4]{BBCGKS09}.

\subsection{The configurations on \texorpdfstring{$\Sph$}{S2}}\label{sec:configS2}

We begin by describing the optimal configurations.

\subsubsection{Eleven points}\label{sec:config11}

Let $\mathcal Q_{11}\subset\R^5$ denote the set
$$
 \mathcal Q_{11}=\big\{q=(z_0,z_1,z_2,z_3,x_3)\in\R^5:\abs{z_0},\abs{z_1},\abs{z_2}<1,\ z_3^2+x_3^2<1\big\}.
$$
For $q\in \mathcal Q_{11}$ we let $r_i=\sqrt{1-z_i^2}$ for $i\in\{0,1,2\}$ and $y_3=\sqrt{1-x_3^2-z_3^2}$ and consider the point configuration $X_{11}(q)$ defined by
\begin{equation}\label{eq:family11}
 X_{11}(q)=\{(0,0,1),\ (0,\pm r_0,z_0),\ (0,\pm r_1,z_1),\ (\pm r_2,0,z_2),\ (\pm x_3,\pm y_3,z_3)\},
\end{equation}
where the signs in $(\pm x_3,\pm y_3,z_3)$ are independent. Note that every $X_{11}(q)$ is invariant under the reflections in the coordinate planes $x=0$ and $y=0$, and the points of $X_{11}(q)$ form orbits of sizes $1,2,2,2,4$ under the group generated by these two reflections. Let $q_{11}^*\in\mathcal Q_{11}$ be a minimizer of the function $q\mapsto E(X_{11}(q))$ on $\mathcal Q_{11}$. Such a minimizer exists, because the set $\mathcal Q_{11}$ is bounded and the function $q\mapsto E(X_{11}(q))$ is lower semicontinuous on $\mathcal Q_{11}$ and tends to infinity as $q$ approaches the boundary of $\mathcal Q_{11}$. Numerically, one choice is given by
$$
 q_{11}^*\approx(0.51530,-0.55268,-0.80595,0.16835,0.85592).
$$
We define the configuration $X_{11}^*$ by $X_{11}^*=X_{11}(q_{11}^*)$, and we will show in Theorem~\ref{thm:main} that $X_{11}^*$ is, up to congruence, the unique solution of the eleven-point Thomson problem. The symmetry group of $X_{11}^*$ is the Klein four-group generated by the reflections in the planes $x=0$ and $y=0$, and the convex hull of $X_{11}^*$ is shown in Figure~\ref{fig:eleven}.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\path[use as bounding box] (-6.5,-2.10) rectangle (6.5,2.32);
\node at (-3.75,2.07) {\textnormal{(a)} The configuration $X_{11}^*$};
\node at (3.3,2.07) {\textnormal{(b)} The five orbits of $X_{11}^*$};
\shade[inner color=black!22,outer color=white] (-3.75000,-1.89750) ellipse[x radius=1.19625cm,y radius=0.17490cm];
\shade[shading=glassSphere] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureRim!70,line width=0.4pt] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-3.75000,1.56011) (-3.70946,1.58279) (-3.66903,1.60114) (-3.62882,1.61510) (-3.58895,1.62463) (-3.54951,1.62971) (-3.51063,1.63032) (-3.47240,1.62646)};
\draw[figureInk!50,line width=0.45pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-3.47240,1.62646) (-3.43493,1.61815) (-3.39833,1.60540) (-3.36269,1.58825) (-3.32811,1.56674) (-3.29469,1.54094) (-3.26251,1.51092) (-3.23167,1.47676) (-3.20226,1.43855) (-3.17434,1.39639) (-3.14800,1.35041) (-3.12331,1.30073) (-3.10034,1.24748) (-3.07915,1.19082) (-3.05980,1.13088) (-3.04234,1.06785) (-3.02682,1.00190) (-3.01328,0.93319) (-3.00177,0.86193) (-2.99230,0.78831) (-2.98491,0.71252) (-2.97962,0.63479) (-2.97643,0.55531) (-2.97537,0.47431) (-2.97643,0.39201) (-2.97962,0.30863) (-2.98491,0.22441) (-2.99230,0.13958) (-3.00177,0.05436) (-3.01328,-0.03101) (-3.02682,-0.11629) (-3.04234,-0.20125) (-3.05980,-0.28566) (-3.07915,-0.36929) (-3.10034,-0.45191) (-3.12331,-0.53328) (-3.14800,-0.61320) (-3.17434,-0.69143) (-3.20226,-0.76777) (-3.23167,-0.84201) (-3.26251,-0.91394) (-3.29469,-0.98336) (-3.32811,-1.05009) (-3.36269,-1.11394) (-3.39833,-1.17473) (-3.43493,-1.23231) (-3.47240,-1.28651) (-3.51063,-1.33718) (-3.54951,-1.38419) (-3.58895,-1.42740) (-3.62882,-1.46670) (-3.66903,-1.50198) (-3.70946,-1.53314) (-3.75000,-1.56011) (-3.79054,-1.58279) (-3.83097,-1.60114) (-3.87118,-1.61510) (-3.91105,-1.62463) (-3.95049,-1.62971) (-3.98937,-1.63032) (-4.02760,-1.62646)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-4.02760,-1.62646) (-4.06507,-1.61815) (-4.10167,-1.60540) (-4.13731,-1.58825) (-4.17189,-1.56674) (-4.20531,-1.54094) (-4.23749,-1.51092) (-4.26833,-1.47676) (-4.29774,-1.43855) (-4.32566,-1.39639) (-4.35200,-1.35041) (-4.37669,-1.30073) (-4.39966,-1.24748) (-4.42085,-1.19082) (-4.44020,-1.13088) (-4.45766,-1.06785) (-4.47318,-1.00190) (-4.48672,-0.93319) (-4.49823,-0.86193) (-4.50770,-0.78831) (-4.51509,-0.71252) (-4.52038,-0.63479) (-4.52357,-0.55531) (-4.52463,-0.47431) (-4.52357,-0.39201) (-4.52038,-0.30863) (-4.51509,-0.22441) (-4.50770,-0.13958) (-4.49823,-0.05436) (-4.48672,0.03101) (-4.47318,0.11629) (-4.45766,0.20125) (-4.44020,0.28566) (-4.42085,0.36929) (-4.39966,0.45191) (-4.37669,0.53328) (-4.35200,0.61320) (-4.32566,0.69143) (-4.29774,0.76777) (-4.26833,0.84201) (-4.23749,0.91394) (-4.20531,0.98336) (-4.17189,1.05009) (-4.13731,1.11394) (-4.10167,1.17473) (-4.06507,1.23231) (-4.02760,1.28651) (-3.98937,1.33718) (-3.95049,1.38419) (-3.91105,1.42740) (-3.87118,1.46670) (-3.83097,1.50198) (-3.79054,1.53314) (-3.75000,1.56011)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-3.75000,1.56011) (-3.67375,1.54477) (-3.59772,1.52520) (-3.52210,1.50145) (-3.44710,1.47358) (-3.37294,1.44167) (-3.29980,1.40582) (-3.22791,1.36611) (-3.15744,1.32265) (-3.08860,1.27557) (-3.02157,1.22499) (-2.95654,1.17106) (-2.89368,1.11392) (-2.83317,1.05372) (-2.77517,0.99063) (-2.71984,0.92483) (-2.66734,0.85650) (-2.61780,0.78581) (-2.57137,0.71298) (-2.52817,0.63819) (-2.48832,0.56165) (-2.45193,0.48357) (-2.41909,0.40416) (-2.38990,0.32365) (-2.36444,0.24225) (-2.34278,0.16018) (-2.32497,0.07768) (-2.31107,-0.00504) (-2.30112,-0.08774) (-2.29513,-0.17020) (-2.29314,-0.25219) (-2.29513,-0.33350) (-2.30112,-0.41389) (-2.31107,-0.49314) (-2.32497,-0.57105) (-2.34278,-0.64739) (-2.36444,-0.72195) (-2.38990,-0.79454) (-2.41909,-0.86494) (-2.45193,-0.93298) (-2.48832,-0.99846) (-2.52817,-1.06120) (-2.57137,-1.12104) (-2.61780,-1.17780) (-2.66734,-1.23133) (-2.71984,-1.28149) (-2.77517,-1.32814) (-2.83317,-1.37114)};
\draw[figureInk!50,line width=0.45pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-2.83317,-1.37114) (-2.89368,-1.41039) (-2.95654,-1.44577) (-3.02157,-1.47719) (-3.08860,-1.50456) (-3.15744,-1.52780) (-3.22791,-1.54686) (-3.29980,-1.56168) (-3.37294,-1.57222) (-3.44710,-1.57845) (-3.52210,-1.58035) (-3.59772,-1.57792) (-3.67375,-1.57117) (-3.75000,-1.56011) (-3.82625,-1.54477) (-3.90228,-1.52520) (-3.97790,-1.50145) (-4.05290,-1.47358) (-4.12706,-1.44167) (-4.20020,-1.40582) (-4.27209,-1.36611) (-4.34256,-1.32265) (-4.41140,-1.27557) (-4.47843,-1.22499) (-4.54346,-1.17106) (-4.60632,-1.11392) (-4.66683,-1.05372) (-4.72483,-0.99063) (-4.78016,-0.92483) (-4.83266,-0.85650) (-4.88220,-0.78581) (-4.92863,-0.71298) (-4.97183,-0.63819) (-5.01168,-0.56165) (-5.04807,-0.48357) (-5.08091,-0.40416) (-5.11010,-0.32365) (-5.13556,-0.24225) (-5.15722,-0.16018) (-5.17503,-0.07768) (-5.18893,0.00504) (-5.19888,0.08774) (-5.20487,0.17020) (-5.20686,0.25219) (-5.20487,0.33350) (-5.19888,0.41389) (-5.18893,0.49314) (-5.17503,0.57105) (-5.15722,0.64739) (-5.13556,0.72195) (-5.11010,0.79454) (-5.08091,0.86494) (-5.04807,0.93298) (-5.01168,0.99846) (-4.97183,1.06120) (-4.92863,1.12104) (-4.88220,1.17780) (-4.83266,1.23133) (-4.78016,1.28149) (-4.72483,1.32814) (-4.66683,1.37114)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-4.66683,1.37114) (-4.60632,1.41039) (-4.54346,1.44577) (-4.47843,1.47719) (-4.41140,1.50456) (-4.34256,1.52780) (-4.27209,1.54686) (-4.20020,1.56168) (-4.12706,1.57222) (-4.05290,1.57845) (-3.97790,1.58035) (-3.90228,1.57792) (-3.82625,1.57117) (-3.75000,1.56011)};
\draw[white,line width=1.70pt] (-3.16945,-0.41639) -- (-4.55322,0.65985);
\draw[figureInk!42,line width=0.95pt] (-3.16945,-0.41639) -- (-4.55322,0.65985);
\draw[white,line width=1.70pt] (-3.08704,1.12806) -- (-3.10353,-0.38459);
\draw[figureInk!42,line width=0.95pt] (-3.08704,1.12806) -- (-3.10353,-0.38459);
\draw[white,line width=1.70pt] (-3.18023,-0.49918) -- (-4.53663,-1.07585);
\draw[figureInk!42,line width=0.95pt] (-3.18023,-0.49918) -- (-4.53663,-1.07585);
\draw[white,line width=1.70pt] (-3.16444,1.18486) -- (-4.53993,0.73597);
\draw[figureInk!42,line width=0.95pt] (-3.16444,1.18486) -- (-4.53993,0.73597);
\draw[white,line width=1.70pt] (-4.61269,-1.02571) -- (-4.61797,0.62805);
\draw[figureInk!42,line width=0.95pt] (-4.61269,-1.02571) -- (-4.61797,0.62805);
\draw[white,line width=1.70pt] (-3.08591,-0.54721) -- (-2.90609,-1.32641);
\draw[figureInk!42,line width=0.95pt] (-3.08591,-0.54721) -- (-2.90609,-1.32641);
\draw[white,line width=1.70pt] (-3.03888,-0.41708) -- (-2.18985,0.22883);
\draw[figureInk!42,line width=0.95pt] (-3.03888,-0.41708) -- (-2.18985,0.22883);
\draw[white,line width=1.85pt] (-4.68848,0.66741) -- (-5.30546,0.28963);
\draw[figureBlue!42,line width=1.10pt] (-4.68848,0.66741) -- (-5.30546,0.28963);
\draw[white,line width=1.85pt] (-2.96873,-1.39262) -- (-4.53127,-1.12213);
\draw[figureViolet!42,line width=1.10pt] (-2.96873,-1.39262) -- (-4.53127,-1.12213);
\draw[white,line width=1.70pt] (-3.80887,1.50249) -- (-4.55937,0.76803);
\draw[figureInk!42,line width=0.95pt] (-3.80887,1.50249) -- (-4.55937,0.76803);
\fill[white] (-3.10443,-0.46696) circle[radius=3.1pt];
\shade[bead=figureOrange!65] (-3.10443,-0.46696) circle[radius=2.6pt];
\fill[white] (-4.61823,0.71042) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-4.61823,0.71042) circle[radius=2.6pt];
\fill[white] (-3.08614,1.21042) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-3.08614,1.21042) circle[radius=2.6pt];
\fill[white] (-4.61243,-1.10808) circle[radius=3.1pt];
\shade[bead=figureViolet!65] (-4.61243,-1.10808) circle[radius=2.6pt];
\draw[white,line width=1.70pt] (-3.02698,1.15311) -- (-2.18346,0.33601);
\draw[figureInk!90,line width=0.95pt] (-3.02698,1.15311) -- (-2.18346,0.33601);
\draw[white,line width=1.70pt] (-4.65286,-1.03632) -- (-5.33527,0.17486);
\draw[figureInk!90,line width=0.95pt] (-4.65286,-1.03632) -- (-5.33527,0.17486);
\draw[white,line width=1.70pt] (-3.67712,1.52172) -- (-3.15902,1.24881);
\draw[figureInk!90,line width=0.95pt] (-3.67712,1.52172) -- (-3.15902,1.24881);
\draw[white,line width=1.70pt] (-4.46339,-1.21079) -- (-4.54461,-1.15482);
\draw[figureInk!90,line width=0.95pt] (-4.46339,-1.21079) -- (-4.54461,-1.15482);
\draw[white,line width=1.70pt] (-2.85359,-1.33164) -- (-2.15828,0.20367);
\draw[figureInk!90,line width=0.95pt] (-2.85359,-1.33164) -- (-2.15828,0.20367);
\draw[white,line width=1.70pt] (-3.68531,1.50912) -- (-2.18899,0.32969);
\draw[figureInk!90,line width=0.95pt] (-3.68531,1.50912) -- (-2.18899,0.32969);
\draw[white,line width=1.70pt] (-3.81407,1.50834) -- (-5.31163,0.29838);
\draw[figureInk!90,line width=0.95pt] (-3.81407,1.50834) -- (-5.31163,0.29838);
\draw[white,line width=1.70pt] (-4.31360,-1.26563) -- (-2.96954,-1.39856);
\draw[figureInk!90,line width=0.95pt] (-4.31360,-1.26563) -- (-2.96954,-1.39856);
\draw[white,line width=1.70pt] (-4.44054,-1.18852) -- (-5.33073,0.17761);
\draw[figureInk!90,line width=0.95pt] (-4.44054,-1.18852) -- (-5.33073,0.17761);
\draw[white,line width=1.70pt] (-2.88718,-1.32430) -- (-2.88216,-0.26747);
\draw[figureInk!90,line width=0.95pt] (-2.88718,-1.32430) -- (-2.88216,-0.26747);
\draw[white,line width=1.85pt] (-2.19454,0.23569) -- (-2.81152,-0.14209);
\draw[figureBlue!90,line width=1.10pt] (-2.19454,0.23569) -- (-2.81152,-0.14209);
\draw[white,line width=1.70pt] (-4.49523,0.38469) -- (-5.29433,0.25938);
\draw[figureInk!90,line width=0.95pt] (-4.49523,0.38469) -- (-5.29433,0.25938);
\draw[white,line width=1.70pt] (-3.71331,1.48636) -- (-2.91845,-0.11135);
\draw[figureInk!90,line width=0.95pt] (-3.71331,1.48636) -- (-2.91845,-0.11135);
\draw[white,line width=1.70pt] (-3.79084,1.48858) -- (-4.37302,0.46898);
\draw[figureInk!90,line width=0.95pt] (-3.79084,1.48858) -- (-4.37302,0.46898);
\draw[white,line width=1.70pt] (-4.32836,-1.20991) -- (-2.94898,-0.23272);
\draw[figureInk!90,line width=0.95pt] (-4.32836,-1.20991) -- (-2.94898,-0.23272);
\draw[white,line width=1.70pt] (-4.41295,0.31509) -- (-4.39648,-1.17516);
\draw[figureInk!90,line width=0.95pt] (-4.41295,0.31509) -- (-4.39648,-1.17516);
\draw[white,line width=1.70pt] (-4.33687,0.36817) -- (-2.95876,-0.15583);
\draw[figureInk!90,line width=0.95pt] (-4.33687,0.36817) -- (-2.95876,-0.15583);
\fill[white] (-2.88757,-1.40667) circle[radius=3.1pt];
\shade[bead=figureViolet!100] (-2.88757,-1.40667) circle[radius=2.6pt];
\fill[white] (-2.12430,0.27870) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-2.12430,0.27870) circle[radius=2.6pt];
\fill[white] (-5.37570,0.24662) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-5.37570,0.24662) circle[radius=2.6pt];
\fill[white] (-3.75000,1.56011) circle[radius=3.1pt];
\shade[bead=figureInk!100] (-3.75000,1.56011) circle[radius=2.6pt];
\fill[white] (-4.39557,-1.25753) circle[radius=3.1pt];
\shade[bead=figureOrange!100] (-4.39557,-1.25753) circle[radius=2.6pt];
\fill[white] (-2.88177,-0.18510) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-2.88177,-0.18510) circle[radius=2.6pt];
\fill[white] (-4.41386,0.39745) circle[radius=3.1pt];
\shade[bead=figureGreen!100] (-4.41386,0.39745) circle[radius=2.6pt];
\node[anchor=west,font=\footnotesize] at (0.35000000000000003,1.38) {Orbit};
\node[anchor=west,font=\footnotesize] at (2.55,1.38) {Points};
\draw[figureInk!45,line width=0.4pt] (0.30000000000000004,1.13)--(5.4,1.13);
\fill[white] (0.55000,0.77000) circle[radius=3.4pt];
\shade[bead=figureInk] (0.55000,0.77000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,0.77) {$(0,0,1)$};
\fill[white] (0.55000,0.30000) circle[radius=3.4pt];
\shade[bead=figureGreen] (0.55000,0.30000) circle[radius=2.9pt];
\fill[white] (0.93000,0.30000) circle[radius=3.4pt];
\shade[bead=figureGreen] (0.93000,0.30000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,0.30) {$(0,\pm r_0,z_0)$};
\fill[white] (0.55000,-0.17000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.55000,-0.17000) circle[radius=2.9pt];
\fill[white] (0.93000,-0.17000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.93000,-0.17000) circle[radius=2.9pt];
\fill[white] (1.31000,-0.17000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.31000,-0.17000) circle[radius=2.9pt];
\fill[white] (1.69000,-0.17000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.69000,-0.17000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.17) {$(\pm x_3,\pm y_3,z_3)$};
\fill[white] (0.55000,-0.64000) circle[radius=3.4pt];
\shade[bead=figureOrange] (0.55000,-0.64000) circle[radius=2.9pt];
\fill[white] (0.93000,-0.64000) circle[radius=3.4pt];
\shade[bead=figureOrange] (0.93000,-0.64000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.64) {$(0,\pm r_1,z_1)$};
\fill[white] (0.55000,-1.11000) circle[radius=3.4pt];
\shade[bead=figureViolet] (0.55000,-1.11000) circle[radius=2.9pt];
\fill[white] (0.93000,-1.11000) circle[radius=3.4pt];
\shade[bead=figureViolet] (0.93000,-1.11000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-1.11) {$(\pm r_2,0,z_2)$};
\draw[figureInk!45,line width=0.4pt] (0.30000000000000004,-1.41)--(5.4,-1.41);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (0.35000000000000003,-1.73)--(1.15,-1.73);
\node[anchor=west] at (1.3,-1.73) {planes $x=0$ and $y=0$};
\end{tikzpicture}}
\caption{The configuration $X_{11}^*$. The figure in \textnormal{(a)} shows the $27$ edges of its convex hull and the two great circles in which the planes $x=0$ and $y=0$ intersect the sphere. The points of $X_{11}^*$ form five orbits under the group generated by the reflections in these two planes. Each orbit has its own color and \textnormal{(b)} lists the orbits in the notation of \eqref{eq:family11}.}
\label{fig:eleven}
\end{figure}

\subsubsection{Thirteen points}\label{sec:config13}

The configuration for thirteen points has the same symmetry group as the configuration $X_{11}^*$. To define it formally, let $\mathcal Q_{13}\subset\R^6$ denote the set
$$
 \mathcal Q_{13}=\big\{q=(z_0,z_1,z_2,z_3,x_4,z_4)\in\R^6:\abs{z_0},\abs{z_1},\abs{z_2},\abs{z_3}<1,\ x_4^2+z_4^2<1\big\}.
$$
For $q\in\mathcal Q_{13}$ we let $r_i=\sqrt{1-z_i^2}$ for $i\in\{0,1,2,3\}$ and $y_4=\sqrt{1-x_4^2-z_4^2}$ and consider the point configuration $X_{13}(q)$ defined by
\begin{equation}\label{eq:family13}
\begin{split}
 X_{13}(q)=\{&(0,0,1),\ (0,\pm r_0,z_0),\ (0,\pm r_1,z_1),\\
 &(\pm r_2,0,z_2),\ (\pm r_3,0,z_3),\ (\pm x_4,\pm y_4,z_4)\}.
\end{split}
\end{equation}
As in the case of eleven points, the signs in $(\pm x_4,\pm y_4,z_4)$ are independent. Every $X_{13}(q)$ is invariant under the reflections in the coordinate planes $x=0$ and $y=0$, and the points of $X_{13}(q)$ form orbits of sizes $1,2,2,2,2,4$ under the group generated by these two reflections. Let $q_{13}^*\in\mathcal Q_{13}$ be a minimizer of the function $q\mapsto E(X_{13}(q))$ on $\mathcal Q_{13}$, which exists by the same argument as for eleven points. Numerically, one choice is given by
$$
 q_{13}^*\approx(0.61129,-0.86298,-0.54463,0.50061,0.58014,-0.10435).
$$
We define the configuration $X_{13}^*$ by $X_{13}^*=X_{13}(q_{13}^*)$, and we will show in Theorem~\ref{thm:main} that $X_{13}^*$ is, up to congruence, the unique solution of the thirteen-point Thomson problem. The symmetry group of $X_{13}^*$ is the Klein four-group generated by the reflections in the planes $x=0$ and $y=0$, and the convex hull of $X_{13}^*$ is shown in Figure~\ref{fig:thirteen}.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\path[use as bounding box] (-6.5,-2.10) rectangle (6.5,2.32);
\node at (-3.75,2.07) {\textnormal{(a)} The configuration $X_{13}^*$};
\node at (3.3,2.07) {\textnormal{(b)} The six orbits of $X_{13}^*$};
\shade[inner color=black!22,outer color=white] (-3.75000,-1.89750) ellipse[x radius=1.19625cm,y radius=0.17490cm];
\shade[shading=glassSphere] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureRim!70,line width=0.4pt] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureInk!50,line width=0.45pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-4.42973,1.50348) (-4.47433,1.48066) (-4.51695,1.45379) (-4.55746,1.42292) (-4.59576,1.38816) (-4.63175,1.34960) (-4.66531,1.30733) (-4.69637,1.26148) (-4.72483,1.21218) (-4.75062,1.15955) (-4.77367,1.10374) (-4.79391,1.04491) (-4.81130,0.98321) (-4.82577,0.91882) (-4.83729,0.85191) (-4.84584,0.78267) (-4.85138,0.71128) (-4.85390,0.63794) (-4.85339,0.56285) (-4.84986,0.48622) (-4.84332,0.40826) (-4.83378,0.32918) (-4.82127,0.24919) (-4.80582,0.16852) (-4.78748,0.08739) (-4.76630,0.00602) (-4.74233,-0.07536) (-4.71564,-0.15654) (-4.68630,-0.23729) (-4.65440,-0.31739) (-4.62002,-0.39662) (-4.58325,-0.47476) (-4.54420,-0.55160) (-4.50297,-0.62693) (-4.45968,-0.70054) (-4.41444,-0.77223) (-4.36739,-0.84181) (-4.31864,-0.90908) (-4.26833,-0.97385) (-4.21660,-1.03596) (-4.16359,-1.09522) (-4.10945,-1.15149) (-4.05432,-1.20460) (-3.99836,-1.25440) (-3.94172,-1.30077) (-3.88455,-1.34357) (-3.82702,-1.38269) (-3.76927,-1.41802) (-3.71147,-1.44947) (-3.65377,-1.47694) (-3.59634,-1.50036) (-3.53933,-1.51967) (-3.48290,-1.53482) (-3.42720,-1.54576) (-3.37239,-1.55246) (-3.31861,-1.55490) (-3.26601,-1.55309) (-3.21474,-1.54701) (-3.16493,-1.53670) (-3.11673,-1.52218) (-3.07027,-1.50348)};
\draw[figureInk!50,line width=0.45pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-2.94555,1.44060) (-2.89822,1.41137) (-2.85322,1.37827) (-2.81068,1.34139) (-2.77072,1.30083) (-2.73344,1.25671) (-2.69895,1.20914) (-2.66734,1.15826) (-2.63870,1.10421) (-2.61310,1.04713) (-2.59062,0.98718) (-2.57131,0.92452) (-2.55524,0.85933) (-2.54244,0.79178) (-2.53295,0.72206) (-2.52680,0.65037) (-2.52400,0.57689) (-2.52456,0.50183) (-2.52848,0.42539) (-2.53574,0.34779) (-2.54634,0.26924) (-2.56023,0.18994) (-2.57739,0.11013) (-2.59776,0.03001) (-2.62129,-0.05018) (-2.64791,-0.13024) (-2.67755,-0.20995) (-2.71013,-0.28907) (-2.74556,-0.36741) (-2.78375,-0.44474) (-2.82458,-0.52085) (-2.86795,-0.59553) (-2.91374,-0.66858) (-2.96182,-0.73979) (-3.01206,-0.80898) (-3.06432,-0.87595) (-3.11847,-0.94052) (-3.17434,-1.00252) (-3.23179,-1.06176) (-3.29066,-1.11810) (-3.35079,-1.17137) (-3.41202,-1.22143) (-3.47417,-1.26814) (-3.53707,-1.31137) (-3.60057,-1.35101) (-3.66447,-1.38695) (-3.72860,-1.41909) (-3.79279,-1.44734) (-3.85687,-1.47162) (-3.92065,-1.49186) (-3.98397,-1.50802) (-4.04664,-1.52005) (-4.10850,-1.52790) (-4.16938,-1.53157) (-4.22911,-1.53104) (-4.28753,-1.52632) (-4.34447,-1.51741) (-4.39978,-1.50434) (-4.45331,-1.48715) (-4.50492,-1.46589) (-4.55445,-1.44060)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-2.64593,-0.61309) (-2.64745,-0.53747) (-2.65198,-0.46037) (-2.65953,-0.38201) (-2.67006,-0.30260) (-2.68355,-0.22237) (-2.69997,-0.14152) (-2.71927,-0.06029) (-2.74139,0.02111) (-2.76627,0.10245) (-2.79385,0.18352) (-2.82405,0.26407) (-2.85679,0.34391) (-2.89198,0.42280) (-2.92952,0.50053) (-2.96931,0.57689) (-3.01124,0.65167) (-3.05519,0.72466) (-3.10105,0.79567) (-3.14868,0.86450) (-3.19797,0.93095) (-3.24876,0.99486) (-3.30094,1.05604) (-3.35434,1.11432) (-3.40882,1.16955) (-3.46425,1.22157) (-3.52045,1.27025) (-3.57729,1.31544) (-3.63459,1.35703) (-3.69222,1.39490) (-3.75000,1.42894) (-3.80778,1.45907) (-3.86541,1.48520) (-3.92271,1.50726) (-3.97955,1.52519) (-4.03575,1.53893) (-4.09118,1.54846) (-4.14566,1.55375) (-4.19906,1.55477) (-4.25124,1.55154) (-4.30203,1.54405) (-4.35132,1.53233) (-4.39895,1.51641) (-4.42973,1.50348)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-3.07027,-1.50348) (-3.02567,-1.48066) (-2.98305,-1.45379) (-2.94254,-1.42292) (-2.90424,-1.38816) (-2.86825,-1.34960) (-2.83469,-1.30733) (-2.80363,-1.26148) (-2.77517,-1.21218) (-2.74938,-1.15955) (-2.72633,-1.10374) (-2.70609,-1.04491) (-2.68870,-0.98321) (-2.67423,-0.91882) (-2.66271,-0.85191) (-2.65416,-0.78267) (-2.64862,-0.71128) (-2.64610,-0.63794) (-2.64593,-0.61309)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-4.97619,-0.55203) (-4.97451,-0.47649) (-4.96947,-0.39964) (-4.96109,-0.32170) (-4.94939,-0.24288) (-4.93441,-0.16339) (-4.91618,-0.08345) (-4.89475,-0.00328) (-4.87018,0.07690) (-4.84254,0.15686) (-4.81191,0.23640) (-4.77837,0.31528) (-4.74201,0.39331) (-4.70293,0.47025) (-4.66124,0.54591) (-4.61705,0.62007) (-4.57048,0.69253) (-4.52167,0.76309) (-4.47074,0.83156) (-4.41783,0.89775) (-4.36309,0.96148) (-4.30668,1.02258) (-4.24874,1.08087) (-4.18943,1.13620) (-4.12891,1.18842) (-4.06736,1.23738) (-4.00494,1.28294) (-3.94182,1.32499) (-3.87817,1.36341) (-3.81417,1.39809) (-3.75000,1.42894) (-3.68583,1.45587) (-3.62183,1.47882) (-3.55818,1.49771) (-3.49506,1.51249) (-3.43264,1.52313) (-3.37109,1.52959) (-3.31057,1.53186) (-3.25126,1.52994) (-3.19332,1.52381) (-3.13691,1.51352) (-3.08217,1.49907) (-3.02926,1.48052) (-2.97833,1.45790) (-2.94555,1.44060)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-4.55445,-1.44060) (-4.60178,-1.41137) (-4.64678,-1.37827) (-4.68932,-1.34139) (-4.72928,-1.30083) (-4.76656,-1.25671) (-4.80105,-1.20914) (-4.83266,-1.15826) (-4.86130,-1.10421) (-4.88690,-1.04713) (-4.90938,-0.98718) (-4.92869,-0.92452) (-4.94476,-0.85933) (-4.95756,-0.79178) (-4.96705,-0.72206) (-4.97320,-0.65037) (-4.97600,-0.57689) (-4.97619,-0.55203)};
\draw[white,line width=1.70pt] (-4.53409,1.35104) -- (-2.77819,1.20089);
\draw[figureInk!42,line width=0.95pt] (-4.53409,1.35104) -- (-2.77819,1.20089);
\draw[white,line width=1.70pt] (-4.56008,1.29511) -- (-3.99419,0.73000);
\draw[figureInk!42,line width=0.95pt] (-4.56008,1.29511) -- (-3.99419,0.73000);
\draw[white,line width=1.85pt] (-4.22914,-0.96707) -- (-3.27086,-1.49921);
\draw[figureOrange!42,line width=1.10pt] (-4.22914,-0.96707) -- (-3.27086,-1.49921);
\draw[white,line width=1.70pt] (-4.22379,-0.89116) -- (-2.80566,-0.34749);
\draw[figureInk!42,line width=0.95pt] (-4.22379,-0.89116) -- (-2.80566,-0.34749);
\draw[white,line width=1.70pt] (-4.38240,-0.97376) -- (-4.70379,-1.19085);
\draw[figureInk!42,line width=0.95pt] (-4.38240,-0.97376) -- (-4.70379,-1.19085);
\draw[white,line width=1.70pt] (-4.28704,-0.83581) -- (-3.95129,0.57884);
\draw[figureInk!42,line width=0.95pt] (-4.28704,-0.83581) -- (-3.95129,0.57884);
\draw[white,line width=1.70pt] (-4.37445,-0.86288) -- (-5.28660,-0.03461);
\draw[figureInk!42,line width=0.95pt] (-4.37445,-0.86288) -- (-5.28660,-0.03461);
\draw[white,line width=1.70pt] (-3.15997,-1.45887) -- (-2.75384,-0.39931);
\draw[figureInk!42,line width=0.95pt] (-3.15997,-1.45887) -- (-2.75384,-0.39931);
\draw[white,line width=1.70pt] (-2.71965,-0.22529) -- (-2.69049,1.10324);
\draw[figureInk!42,line width=0.95pt] (-2.71965,-0.22529) -- (-2.69049,1.10324);
\draw[white,line width=1.70pt] (-2.79149,-0.25853) -- (-3.86064,0.60967);
\draw[figureInk!42,line width=0.95pt] (-2.79149,-0.25853) -- (-3.86064,0.60967);
\draw[white,line width=1.70pt] (-2.63164,-0.31665) -- (-2.23676,-0.32273);
\draw[figureInk!42,line width=0.95pt] (-2.63164,-0.31665) -- (-2.23676,-0.32273);
\draw[white,line width=1.70pt] (-2.77137,1.15807) -- (-3.84765,0.70155);
\draw[figureInk!42,line width=0.95pt] (-2.77137,1.15807) -- (-3.84765,0.70155);
\draw[white,line width=1.85pt] (-4.01257,0.62946) -- (-5.27117,0.06284);
\draw[figureBlue!42,line width=1.10pt] (-4.01257,0.62946) -- (-5.27117,0.06284);
\fill[white] (-3.93050,0.66641) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-3.93050,0.66641) circle[radius=2.6pt];
\fill[white] (-2.72163,-0.31527) circle[radius=3.1pt];
\shade[bead=figureViolet!65] (-2.72163,-0.31527) circle[radius=2.6pt];
\fill[white] (-4.30782,-0.92338) circle[radius=3.1pt];
\shade[bead=figureOrange!65] (-4.30782,-0.92338) circle[radius=2.6pt];
\fill[white] (-2.68852,1.19322) circle[radius=3.1pt];
\shade[bead=figureRose!65] (-2.68852,1.19322) circle[radius=2.6pt];
\fill[white] (-5.35323,0.02589) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-5.35323,0.02589) circle[radius=2.6pt];
\fill[white] (-4.62376,1.35871) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-4.62376,1.35871) circle[radius=2.6pt];
\fill[white] (-3.19218,-1.54291) circle[radius=3.1pt];
\shade[bead=figureOrange!65] (-3.19218,-1.54291) circle[radius=2.6pt];
\draw[white,line width=1.70pt] (-3.83971,1.42173) -- (-4.53405,1.36592);
\draw[figureInk!90,line width=0.95pt] (-3.83971,1.42173) -- (-4.53405,1.36592);
\draw[white,line width=1.70pt] (-3.69213,1.36002) -- (-2.93411,0.45722);
\draw[figureInk!90,line width=0.95pt] (-3.69213,1.36002) -- (-2.93411,0.45722);
\draw[white,line width=1.70pt] (-3.66214,1.40943) -- (-2.77638,1.21273);
\draw[figureInk!90,line width=0.95pt] (-3.66214,1.40943) -- (-2.77638,1.21273);
\draw[white,line width=1.70pt] (-3.80987,1.36174) -- (-4.75161,0.30465);
\draw[figureInk!90,line width=0.95pt] (-3.80987,1.36174) -- (-4.75161,0.30465);
\draw[white,line width=1.70pt] (-4.63862,1.26994) -- (-4.79662,0.32622);
\draw[figureInk!90,line width=0.95pt] (-4.63862,1.26994) -- (-4.79662,0.32622);
\draw[white,line width=1.70pt] (-4.66697,1.27976) -- (-5.31002,0.10484);
\draw[figureInk!90,line width=0.95pt] (-4.66697,1.27976) -- (-5.31002,0.10484);
\draw[white,line width=1.70pt] (-2.85580,0.47595) -- (-2.70896,1.10557);
\draw[figureInk!90,line width=0.95pt] (-2.85580,0.47595) -- (-2.70896,1.10557);
\draw[white,line width=1.70pt] (-2.96597,0.38130) -- (-4.72175,0.24445);
\draw[figureInk!90,line width=0.95pt] (-2.96597,0.38130) -- (-4.72175,0.24445);
\draw[white,line width=1.70pt] (-2.81185,0.32541) -- (-2.21116,-0.26123);
\draw[figureInk!90,line width=0.95pt] (-2.81185,0.32541) -- (-2.21116,-0.26123);
\draw[white,line width=1.70pt] (-2.91728,0.30820) -- (-3.52845,-0.88453);
\draw[figureInk!90,line width=0.95pt] (-2.91728,0.30820) -- (-3.52845,-0.88453);
\draw[white,line width=1.70pt] (-3.28059,-1.52609) -- (-4.68996,-1.25804);
\draw[figureInk!90,line width=0.95pt] (-3.28059,-1.52609) -- (-4.68996,-1.25804);
\draw[white,line width=1.70pt] (-3.13358,-1.47459) -- (-2.20536,-0.39243);
\draw[figureInk!90,line width=0.95pt] (-3.13358,-1.47459) -- (-2.20536,-0.39243);
\draw[white,line width=1.70pt] (-3.24136,-1.46753) -- (-3.52032,-1.04000);
\draw[figureInk!90,line width=0.95pt] (-3.24136,-1.46753) -- (-3.52032,-1.04000);
\draw[white,line width=1.70pt] (-4.78039,-1.15125) -- (-4.80947,0.14748);
\draw[figureInk!90,line width=0.95pt] (-4.78039,-1.15125) -- (-4.80947,0.14748);
\draw[white,line width=1.70pt] (-4.81556,-1.15926) -- (-5.31605,-0.05607);
\draw[figureInk!90,line width=0.95pt] (-4.81556,-1.15926) -- (-5.31605,-0.05607);
\draw[white,line width=1.70pt] (-4.69064,-1.22115) -- (-3.65723,-0.98470);
\draw[figureInk!90,line width=0.95pt] (-4.69064,-1.22115) -- (-3.65723,-0.98470);
\draw[white,line width=1.70pt] (-2.65826,1.10846) -- (-2.17703,-0.23935);
\draw[figureInk!90,line width=0.95pt] (-2.65826,1.10846) -- (-2.17703,-0.23935);
\draw[white,line width=1.70pt] (-4.89532,0.20472) -- (-5.26940,0.05863);
\draw[figureInk!90,line width=0.95pt] (-4.89532,0.20472) -- (-5.26940,0.05863);
\draw[white,line width=1.70pt] (-4.74681,0.17486) -- (-3.63417,-0.90204);
\draw[figureInk!90,line width=0.95pt] (-4.74681,0.17486) -- (-3.63417,-0.90204);
\draw[white,line width=1.85pt] (-2.22883,-0.36106) -- (-3.48743,-0.92768);
\draw[figureBlue!90,line width=1.10pt] (-2.22883,-0.36106) -- (-3.48743,-0.92768);
\fill[white] (-2.14677,-0.32411) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-2.14677,-0.32411) circle[radius=2.6pt];
\fill[white] (-4.77837,-1.24122) circle[radius=3.1pt];
\shade[bead=figureViolet!100] (-4.77837,-1.24122) circle[radius=2.6pt];
\fill[white] (-3.75000,1.42894) circle[radius=3.1pt];
\shade[bead=figureInk!100] (-3.75000,1.42894) circle[radius=2.6pt];
\fill[white] (-4.81148,0.23745) circle[radius=3.1pt];
\shade[bead=figureRose!100] (-4.81148,0.23745) circle[radius=2.6pt];
\fill[white] (-3.56950,-0.96463) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-3.56950,-0.96463) circle[radius=2.6pt];
\fill[white] (-2.87624,0.38830) circle[radius=3.1pt];
\shade[bead=figureGreen!100] (-2.87624,0.38830) circle[radius=2.6pt];
\node[anchor=west,font=\footnotesize] at (0.35,1.38) {Orbit};
\node[anchor=west,font=\footnotesize] at (2.55,1.38) {Points};
\draw[figureInk!45,line width=0.4pt] (0.30,1.13)--(5.4,1.13);
\fill[white] (0.55000,0.80000) circle[radius=3.4pt];
\shade[bead=figureInk] (0.55000,0.80000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,0.80) {$(0,0,1)$};
\fill[white] (0.55000,0.38000) circle[radius=3.4pt];
\shade[bead=figureGreen] (0.55000,0.38000) circle[radius=2.9pt];
\fill[white] (0.93000,0.38000) circle[radius=3.4pt];
\shade[bead=figureGreen] (0.93000,0.38000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,0.38) {$(0,\pm r_0,z_0)$};
\fill[white] (0.55000,-0.04000) circle[radius=3.4pt];
\shade[bead=figureOrange] (0.55000,-0.04000) circle[radius=2.9pt];
\fill[white] (0.93000,-0.04000) circle[radius=3.4pt];
\shade[bead=figureOrange] (0.93000,-0.04000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.04) {$(0,\pm r_1,z_1)$};
\fill[white] (0.55000,-0.46000) circle[radius=3.4pt];
\shade[bead=figureViolet] (0.55000,-0.46000) circle[radius=2.9pt];
\fill[white] (0.93000,-0.46000) circle[radius=3.4pt];
\shade[bead=figureViolet] (0.93000,-0.46000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.46) {$(\pm r_2,0,z_2)$};
\fill[white] (0.55000,-0.88000) circle[radius=3.4pt];
\shade[bead=figureRose] (0.55000,-0.88000) circle[radius=2.9pt];
\fill[white] (0.93000,-0.88000) circle[radius=3.4pt];
\shade[bead=figureRose] (0.93000,-0.88000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.88) {$(\pm r_3,0,z_3)$};
\fill[white] (0.55000,-1.30000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.55000,-1.30000) circle[radius=2.9pt];
\fill[white] (0.93000,-1.30000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.93000,-1.30000) circle[radius=2.9pt];
\fill[white] (1.31000,-1.30000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.31000,-1.30000) circle[radius=2.9pt];
\fill[white] (1.69000,-1.30000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.69000,-1.30000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-1.30) {$(\pm x_4,\pm y_4,z_4)$};
\draw[figureInk!45,line width=0.4pt] (0.30,-1.52)--(5.4,-1.52);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (0.35,-1.83)--(1.15,-1.83);
\node[anchor=west] at (1.3,-1.83) {planes $x=0$ and $y=0$};
\end{tikzpicture}}
\caption{The configuration $X_{13}^*$. The figure in \textnormal{(a)} shows the $33$ edges of its convex hull and the two great circles in which the planes $x=0$ and $y=0$ intersect the sphere. The points of $X_{13}^*$ form six orbits under the group generated by the reflections in these two planes. Each orbit has its own color and \textnormal{(b)} lists the orbits in the notation of \eqref{eq:family13}.}
\label{fig:thirteen}
\end{figure}

\subsubsection{Fourteen points}\label{sec:config14}

The configuration for fourteen points is a bicapped hexagonal antiprism (see Figure~\ref{fig:fourteen}). It consists of the vertices of two regular hexagons, which lie in planes parallel to the plane $z=0$ and are rotated by $\pi/6$ relative to one another, together with the two points $(0,0,1)$ and $(0,0,-1)$, which we call the \emph{poles}. Specifically, for $0<q<1$, we put $r=\sqrt{1-q^2}$ and define the point configuration $X_{14}(q)$ by
$$
\begin{aligned}
 X_{14}(q)={}&\{(0,0,1),(0,0,-1)\}\cup\left\{\left(r\cos\frac{j\pi}{3},r\sin\frac{j\pi}{3},q\right):0\le j\le5\right\}\\
 &\cup\left\{\left(r\cos\left(\frac{j\pi}{3}+\frac{\pi}{6}\right),r\sin\left(\frac{j\pi}{3}+\frac{\pi}{6}\right),-q\right):0\le j\le5\right\}.
\end{aligned}
$$
The derivative of the map $q\mapsto E(X_{14}(q))$ has exactly one zero $q_{14}^*$ in a small interval around $0.45537$ (see Section~\ref{sec:candidate}), and we set $X_{14}^*=X_{14}(q_{14}^*)$. The symmetry group of $X_{14}^*$ is the group $D_{6d}$ of order $24$. It is generated by the reflection in the plane $y=0$ and by the rotation about the $z$-axis by the angle $\pi/6$ followed by the reflection in the plane $z=0$.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\path[use as bounding box] (-6.5,-2.10) rectangle (6.5,2.32);
\node at (-3.75,2.07) {\textnormal{(a)} The configuration $X_{14}^*$};
\node at (3.75,2.07) {\textnormal{(b)} View from above};
\shade[inner color=black!22,outer color=white] (-3.75000,-1.89750) ellipse[x radius=1.19625cm,y radius=0.17490cm];
\shade[shading=glassSphere] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureRim!70,line width=0.4pt] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureInk!60,line width=0.5pt,dash pattern=on 2.4pt off 2pt] (-3.75000,0.00000) ellipse[x radius=1.65000cm,y radius=0.53719cm];
\draw[figureGreen!65,line width=0.5pt] (-3.75000,-0.71042) ellipse[x radius=1.46900cm,y radius=0.47826cm];
\draw[figureBlue!65,line width=0.5pt] (-3.75000,0.71042) ellipse[x radius=1.46900cm,y radius=0.47826cm];
\fill[figureGreen!7] (-2.78625,-1.07137) -- (-2.30799,-0.61917) -- (-3.27174,-0.25822) -- (-4.71375,-0.34947) -- (-5.19201,-0.80168) -- (-4.22826,-1.16263) -- cycle;
\fill[figureBlue!7] (-3.46970,0.24095) -- (-2.36103,0.55472) -- (-2.64133,1.02419) -- (-4.03030,1.17989) -- (-5.13897,0.86613) -- (-4.85867,0.39666) -- cycle;
\draw[white,line width=1.85pt] (-3.35394,-0.26342) -- (-4.63155,-0.34427);
\draw[figureGreen!42,line width=1.10pt] (-3.35394,-0.26342) -- (-4.63155,-0.34427);
\draw[white,line width=1.70pt] (-3.99187,1.10704) -- (-3.31017,-0.18536);
\draw[figureInk!42,line width=0.95pt] (-3.99187,1.10704) -- (-3.31017,-0.18536);
\draw[white,line width=1.70pt] (-4.06390,1.10469) -- (-4.68015,-0.27427);
\draw[figureInk!42,line width=0.95pt] (-4.06390,1.10469) -- (-4.68015,-0.27427);
\draw[white,line width=1.70pt] (-2.67767,0.95027) -- (-3.23540,-0.18430);
\draw[figureInk!42,line width=0.95pt] (-2.67767,0.95027) -- (-3.23540,-0.18430);
\draw[white,line width=1.70pt] (-3.72160,-1.48279) -- (-3.30014,-0.33553);
\draw[figureInk!42,line width=0.95pt] (-3.72160,-1.48279) -- (-3.30014,-0.33553);
\draw[white,line width=1.85pt] (-2.38512,-0.59028) -- (-3.19460,-0.28711);
\draw[figureGreen!42,line width=1.10pt] (-2.38512,-0.59028) -- (-3.19460,-0.28711);
\draw[white,line width=1.70pt] (-3.80130,-1.49566) -- (-4.66245,-0.41392);
\draw[figureInk!42,line width=0.95pt] (-3.80130,-1.49566) -- (-4.66245,-0.41392);
\draw[white,line width=1.85pt] (-2.72319,1.03336) -- (-3.94844,1.17072);
\draw[figureBlue!42,line width=1.10pt] (-2.72319,1.03336) -- (-3.94844,1.17072);
\draw[white,line width=1.70pt] (-5.11177,0.78838) -- (-4.74095,-0.27173);
\draw[figureInk!42,line width=0.95pt] (-5.11177,0.78838) -- (-4.74095,-0.27173);
\draw[white,line width=1.85pt] (-4.10955,1.15746) -- (-5.05971,0.88856);
\draw[figureBlue!42,line width=1.10pt] (-4.10955,1.15746) -- (-5.05971,0.88856);
\draw[white,line width=1.85pt] (-4.77360,-0.40606) -- (-5.13216,-0.74509);
\draw[figureGreen!42,line width=1.10pt] (-4.77360,-0.40606) -- (-5.13216,-0.74509);
\draw[white,line width=1.70pt] (-2.62496,0.94346) -- (-2.32436,-0.53844);
\draw[figureInk!42,line width=0.95pt] (-2.62496,0.94346) -- (-2.32436,-0.53844);
\draw[white,line width=1.70pt] (-3.68102,-1.51509) -- (-2.37697,-0.66418);
\draw[figureInk!42,line width=0.95pt] (-3.68102,-1.51509) -- (-2.37697,-0.66418);
\draw[white,line width=1.70pt] (-3.79888,1.49381) -- (-3.98142,1.24619);
\draw[figureInk!42,line width=0.95pt] (-3.79888,1.49381) -- (-3.98142,1.24619);
\fill[white] (-3.27174,-0.25822) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-3.27174,-0.25822) circle[radius=2.6pt];
\fill[white] (-4.71375,-0.34947) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-4.71375,-0.34947) circle[radius=2.6pt];
\fill[white] (-4.03030,1.17989) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-4.03030,1.17989) circle[radius=2.6pt];
\fill[white] (-2.64133,1.02419) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-2.64133,1.02419) circle[radius=2.6pt];
\fill[white] (-3.75000,-1.56011) circle[radius=3.1pt];
\shade[bead=figureInk!65] (-3.75000,-1.56011) circle[radius=2.6pt];
\fill[white] (-2.30799,-0.61917) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-2.30799,-0.61917) circle[radius=2.6pt];
\fill[white] (-5.13897,0.86613) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-5.13897,0.86613) circle[radius=2.6pt];
\draw[white,line width=1.70pt] (-3.82290,-1.52176) -- (-5.11911,-0.84002);
\draw[figureInk!90,line width=0.95pt] (-3.82290,-1.52176) -- (-5.11911,-0.84002);
\draw[white,line width=1.70pt] (-5.14159,0.78380) -- (-5.18939,-0.71935);
\draw[figureInk!90,line width=0.95pt] (-5.14159,0.78380) -- (-5.18939,-0.71935);
\draw[white,line width=1.70pt] (-3.67584,1.52426) -- (-2.71549,1.06004);
\draw[figureInk!90,line width=0.95pt] (-3.67584,1.52426) -- (-2.71549,1.06004);
\draw[white,line width=1.85pt] (-2.40326,0.62544) -- (-2.59911,0.95347);
\draw[figureBlue!90,line width=1.10pt] (-2.40326,0.62544) -- (-2.59911,0.95347);
\draw[white,line width=1.70pt] (-2.35731,0.47243) -- (-2.31171,-0.53688);
\draw[figureInk!90,line width=0.95pt] (-2.35731,0.47243) -- (-2.31171,-0.53688);
\draw[white,line width=1.70pt] (-3.67654,-1.52285) -- (-2.85971,-1.10862);
\draw[figureInk!90,line width=0.95pt] (-3.67654,-1.52285) -- (-2.85971,-1.10862);
\draw[white,line width=1.85pt] (-2.72640,-1.01478) -- (-2.36784,-0.67576);
\draw[figureGreen!90,line width=1.10pt] (-2.72640,-1.01478) -- (-2.36784,-0.67576);
\draw[white,line width=1.70pt] (-3.82368,1.52329) -- (-5.06528,0.90294);
\draw[figureInk!90,line width=0.95pt] (-3.82368,1.52329) -- (-5.06528,0.90294);
\draw[white,line width=1.70pt] (-3.81335,-1.50746) -- (-4.16491,-1.21527);
\draw[figureInk!90,line width=0.95pt] (-3.81335,-1.50746) -- (-4.16491,-1.21527);
\draw[white,line width=1.85pt] (-5.09674,0.79541) -- (-4.90089,0.46738);
\draw[figureBlue!90,line width=1.10pt] (-5.09674,0.79541) -- (-4.90089,0.46738);
\draw[white,line width=1.85pt] (-5.11488,-0.83057) -- (-4.30540,-1.13374);
\draw[figureGreen!90,line width=1.10pt] (-5.11488,-0.83057) -- (-4.30540,-1.13374);
\draw[white,line width=1.70pt] (-4.88074,0.31730) -- (-5.16994,-0.72232);
\draw[figureInk!90,line width=0.95pt] (-4.88074,0.31730) -- (-5.16994,-0.72232);
\draw[white,line width=1.70pt] (-3.68328,1.51181) -- (-2.42776,0.60301);
\draw[figureInk!90,line width=0.95pt] (-3.68328,1.51181) -- (-2.42776,0.60301);
\draw[white,line width=1.70pt] (-2.38187,0.47503) -- (-2.76541,-0.99168);
\draw[figureInk!90,line width=0.95pt] (-2.38187,0.47503) -- (-2.76541,-0.99168);
\draw[white,line width=1.70pt] (-3.80682,1.50048) -- (-4.80185,0.45629);
\draw[figureInk!90,line width=0.95pt] (-3.80682,1.50048) -- (-4.80185,0.45629);
\draw[white,line width=1.85pt] (-2.86845,-1.07657) -- (-4.14606,-1.15742);
\draw[figureGreen!90,line width=1.10pt] (-2.86845,-1.07657) -- (-4.14606,-1.15742);
\draw[white,line width=1.70pt] (-3.73288,1.47954) -- (-3.48682,0.32152);
\draw[figureInk!90,line width=0.95pt] (-3.73288,1.47954) -- (-3.48682,0.32152);
\draw[white,line width=1.70pt] (-4.82780,0.32029) -- (-4.25913,-1.08626);
\draw[figureInk!90,line width=0.95pt] (-4.82780,0.32029) -- (-4.25913,-1.08626);
\draw[white,line width=1.85pt] (-3.39045,0.26338) -- (-2.44029,0.53229);
\draw[figureBlue!90,line width=1.10pt] (-3.39045,0.26338) -- (-2.44029,0.53229);
\draw[white,line width=1.70pt] (-3.43165,0.16789) -- (-2.82430,-0.99831);
\draw[figureInk!90,line width=0.95pt] (-3.43165,0.16789) -- (-2.82430,-0.99831);
\draw[white,line width=1.70pt] (-3.50886,0.16849) -- (-4.18910,-1.09016);
\draw[figureInk!90,line width=0.95pt] (-3.50886,0.16849) -- (-4.18910,-1.09016);
\draw[white,line width=1.85pt] (-3.55156,0.25013) -- (-4.77681,0.38748);
\draw[figureBlue!90,line width=1.10pt] (-3.55156,0.25013) -- (-4.77681,0.38748);
\fill[white] (-5.19201,-0.80168) circle[radius=3.1pt];
\shade[bead=figureGreen!100] (-5.19201,-0.80168) circle[radius=2.6pt];
\fill[white] (-3.75000,1.56011) circle[radius=3.1pt];
\shade[bead=figureInk!100] (-3.75000,1.56011) circle[radius=2.6pt];
\fill[white] (-2.36103,0.55472) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-2.36103,0.55472) circle[radius=2.6pt];
\fill[white] (-2.78625,-1.07137) circle[radius=3.1pt];
\shade[bead=figureGreen!100] (-2.78625,-1.07137) circle[radius=2.6pt];
\fill[white] (-4.22826,-1.16263) circle[radius=3.1pt];
\shade[bead=figureGreen!100] (-4.22826,-1.16263) circle[radius=2.6pt];
\fill[white] (-4.85867,0.39666) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-4.85867,0.39666) circle[radius=2.6pt];
\fill[white] (-3.46970,0.24095) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-3.46970,0.24095) circle[radius=2.6pt];
\shade[shading=glassSphere] (3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureRim!70,line width=0.4pt] (3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureInk!60,line width=0.5pt,dash pattern=on 2.4pt off 2pt] (3.75000,0.00000) circle[radius=1.46900cm];
\path[fill=figureGreen!5] (5.02219,0.73450) -- (3.75000,1.46900) -- (2.47781,0.73450) -- (2.47781,-0.73450) -- (3.75000,-1.46900) -- (5.02219,-0.73450) -- cycle;
\path[fill=figureBlue!5] (5.21900,0.00000) -- (4.48450,1.27219) -- (3.01550,1.27219) -- (2.28100,0.00000) -- (3.01550,-1.27219) -- (4.48450,-1.27219) -- cycle;
\draw[figureGreen,line width=1.1pt] (5.02219,0.73450) -- (3.75000,1.46900) -- (2.47781,0.73450) -- (2.47781,-0.73450) -- (3.75000,-1.46900) -- (5.02219,-0.73450) -- cycle;
\draw[figureBlue,line width=1.1pt] (5.21900,0.00000) -- (4.48450,1.27219) -- (3.01550,1.27219) -- (2.28100,0.00000) -- (3.01550,-1.27219) -- (4.48450,-1.27219) -- cycle;
\draw[figureInk!58,line width=0.45pt] (3.75000,0.00000) -- (5.21900,0.00000);
\draw[figureInk!58,line width=0.45pt] (3.75000,0.00000) -- (5.02219,0.73450);
\draw[figureInk!90,line width=0.65pt,->,>=stealth] (4.24500,0.00000) arc[start angle=0,end angle=30,radius=0.49500cm];
\node[inner sep=1pt,font=\footnotesize] at (4.55655,0.21611) {$\pi/6$};
\fill[white] (5.02219,0.73450) circle[radius=3.1pt];
\shade[bead=figureGreen] (5.02219,0.73450) circle[radius=2.6pt];
\fill[white] (3.75000,1.46900) circle[radius=3.1pt];
\shade[bead=figureGreen] (3.75000,1.46900) circle[radius=2.6pt];
\fill[white] (2.47781,0.73450) circle[radius=3.1pt];
\shade[bead=figureGreen] (2.47781,0.73450) circle[radius=2.6pt];
\fill[white] (2.47781,-0.73450) circle[radius=3.1pt];
\shade[bead=figureGreen] (2.47781,-0.73450) circle[radius=2.6pt];
\fill[white] (3.75000,-1.46900) circle[radius=3.1pt];
\shade[bead=figureGreen] (3.75000,-1.46900) circle[radius=2.6pt];
\fill[white] (5.02219,-0.73450) circle[radius=3.1pt];
\shade[bead=figureGreen] (5.02219,-0.73450) circle[radius=2.6pt];
\fill[white] (5.21900,0.00000) circle[radius=3.1pt];
\shade[bead=figureBlue] (5.21900,0.00000) circle[radius=2.6pt];
\fill[white] (4.48450,1.27219) circle[radius=3.1pt];
\shade[bead=figureBlue] (4.48450,1.27219) circle[radius=2.6pt];
\fill[white] (3.01550,1.27219) circle[radius=3.1pt];
\shade[bead=figureBlue] (3.01550,1.27219) circle[radius=2.6pt];
\fill[white] (2.28100,0.00000) circle[radius=3.1pt];
\shade[bead=figureBlue] (2.28100,0.00000) circle[radius=2.6pt];
\fill[white] (3.01550,-1.27219) circle[radius=3.1pt];
\shade[bead=figureBlue] (3.01550,-1.27219) circle[radius=2.6pt];
\fill[white] (4.48450,-1.27219) circle[radius=3.1pt];
\shade[bead=figureBlue] (4.48450,-1.27219) circle[radius=2.6pt];
\fill[white] (3.75000,0.00000) circle[radius=3.1pt];
\shade[bead=figureInk] (3.75000,0.00000) circle[radius=2.6pt];
\fill[white] (-0.95000,0.45000) circle[radius=3.4pt];
\shade[bead=figureInk] (-0.95000,0.45000) circle[radius=2.9pt];
\node[anchor=west] at (-0.75,0.45) {poles};
\fill[white] (-0.95000,0.00000) circle[radius=3.4pt];
\shade[bead=figureBlue] (-0.95000,0.00000) circle[radius=2.9pt];
\node[anchor=west] at (-0.75,0.00) {height $q_{14}^*$};
\fill[white] (-0.95000,-0.45000) circle[radius=3.4pt];
\shade[bead=figureGreen] (-0.95000,-0.45000) circle[radius=2.9pt];
\node[anchor=west] at (-0.75,-0.45) {height $-q_{14}^*$};
\end{tikzpicture}}
\caption{The configuration $X_{14}^*$. The plot in \textnormal{(a)} shows the $36$ edges of its convex hull, and the plot in \textnormal{(b)} shows the relative angle $\pi/6$ of the two hexagons.}
\label{fig:fourteen}
\end{figure}

\subsubsection{Fifteen points}\label{sec:config15}

The configuration for fifteen points is a union of three orbits of a finite group of rotations. Let $D_3$ be the dihedral group of order six, which is generated by the rotations about the $z$-axis by the angle $2\pi/3$ and about the $x$-axis by the angle $\pi$. For $u,v\in\Sph$, let $X_{15}(u,v)$ denote the point configuration that consists of the three points $(\cos\frac{2\pi j}3,\sin\frac{2\pi j}3,0)$, $j\in\{0,1,2\}$, and of the twelve points $gu$ and $gv$ with $g\in D_3$. Let $(u^*,v^*)$ be a minimizer of the function $(u,v)\mapsto E(X_{15}(u,v))$ on $\Sph\times\Sph$. Such a minimizer exists, because this function is lower semicontinuous. Numerically, one choice is given by
$$
 u^*\approx(0.37707,0.83209,0.40675),\quad v^*\approx(0.55773,0.06812,0.82722).
$$
Given such a minimizer, we define the configuration $X_{15}^*$ by $X_{15}^*=X_{15}(u^*,v^*)$, whose symmetry group is $D_3$. In particular, $X_{15}^*$ is not invariant under any reflection, in contrast to the configurations for eleven, thirteen and fourteen points. The convex hull of $X_{15}^*$ is shown in Figure~\ref{fig:fifteen}.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\path[use as bounding box] (-6.5,-2.10) rectangle (6.5,2.32);
\node at (-3.75,2.07) {\textnormal{(a)} The configuration $X_{15}^*$};
\node at (3.3,2.07) {\textnormal{(b)} The three orbits of $X_{15}^*$};
\shade[inner color=black!22,outer color=white] (-3.75000,-1.89750) ellipse[x radius=1.19625cm,y radius=0.17490cm];
\shade[shading=glassSphere] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureRim!70,line width=0.4pt] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureInk!50,line width=0.45pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-3.32295,0.46598) (-3.39287,0.47098) (-3.46348,0.47508) (-3.53463,0.47829) (-3.60619,0.48058) (-3.67803,0.48195) (-3.75000,0.48241) (-3.82197,0.48195) (-3.89381,0.48058) (-3.96537,0.47829) (-4.03652,0.47508) (-4.10713,0.47098) (-4.17705,0.46598) (-4.24616,0.46009) (-4.31433,0.45332) (-4.38143,0.44569) (-4.44732,0.43721) (-4.51189,0.42791) (-4.57500,0.41778) (-4.63654,0.40686) (-4.69640,0.39517) (-4.75446,0.38272) (-4.81060,0.36955) (-4.86472,0.35567) (-4.91673,0.34112) (-4.96651,0.32591) (-5.01397,0.31009) (-5.05903,0.29367) (-5.10160,0.27670) (-5.14160,0.25920) (-5.17894,0.24121) (-5.21357,0.22275) (-5.24541,0.20388) (-5.27440,0.18461) (-5.30049,0.16500) (-5.32363,0.14506) (-5.34378,0.12486) (-5.36089,0.10441) (-5.37493,0.08377) (-5.38588,0.06297) (-5.39372,0.04205) (-5.39843,0.02104) (-5.40000,0.00000)};
\draw[figureInk!50,line width=0.45pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-2.10157,0.02104) (-2.10628,0.04205) (-2.11412,0.06297) (-2.12507,0.08377) (-2.13911,0.10441) (-2.15622,0.12486) (-2.17637,0.14506) (-2.19951,0.16500) (-2.22560,0.18461) (-2.25459,0.20388) (-2.28643,0.22275) (-2.32106,0.24121) (-2.35840,0.25920) (-2.39840,0.27670) (-2.44097,0.29367) (-2.48603,0.31009) (-2.53349,0.32591) (-2.58327,0.34112) (-2.63528,0.35567) (-2.68940,0.36955) (-2.74554,0.38272) (-2.80360,0.39517) (-2.86346,0.40686) (-2.92500,0.41778) (-2.98811,0.42791) (-3.05268,0.43721) (-3.11857,0.44569) (-3.18567,0.45332) (-3.25384,0.46009) (-3.32295,0.46598)};
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] plot[smooth] coordinates {(-5.40000,0.00000) (-5.39843,-0.02104) (-5.39372,-0.04205) (-5.38588,-0.06297) (-5.37493,-0.08377) (-5.36089,-0.10441) (-5.34378,-0.12486) (-5.32363,-0.14506) (-5.30049,-0.16500) (-5.27440,-0.18461) (-5.24541,-0.20388) (-5.21357,-0.22275) (-5.17894,-0.24121) (-5.14160,-0.25920) (-5.10160,-0.27670) (-5.05903,-0.29367) (-5.01397,-0.31009) (-4.96651,-0.32591) (-4.91673,-0.34112) (-4.86472,-0.35567) (-4.81060,-0.36955) (-4.75446,-0.38272) (-4.69640,-0.39517) (-4.63654,-0.40686) (-4.57500,-0.41778) (-4.51189,-0.42791) (-4.44732,-0.43721) (-4.38143,-0.44569) (-4.31433,-0.45332) (-4.24616,-0.46009) (-4.17705,-0.46598) (-4.10713,-0.47098) (-4.03652,-0.47508) (-3.96537,-0.47829) (-3.89381,-0.48058) (-3.82197,-0.48195) (-3.75000,-0.48241) (-3.67803,-0.48195) (-3.60619,-0.48058) (-3.53463,-0.47829) (-3.46348,-0.47508) (-3.39287,-0.47098) (-3.32295,-0.46598) (-3.25384,-0.46009) (-3.18567,-0.45332) (-3.11857,-0.44569) (-3.05268,-0.43721) (-2.98811,-0.42791) (-2.92500,-0.41778) (-2.86346,-0.40686) (-2.80360,-0.39517) (-2.74554,-0.38272) (-2.68940,-0.36955) (-2.63528,-0.35567) (-2.58327,-0.34112) (-2.53349,-0.32591) (-2.48603,-0.31009) (-2.44097,-0.29367) (-2.39840,-0.27670) (-2.35840,-0.25920) (-2.32106,-0.24121) (-2.28643,-0.22275) (-2.25459,-0.20388) (-2.22560,-0.18461) (-2.19951,-0.16500) (-2.17637,-0.14506) (-2.15622,-0.12486) (-2.13911,-0.10441) (-2.12507,-0.08377) (-2.11412,-0.06297) (-2.10628,-0.04205) (-2.10157,-0.02104) (-2.10000,-0.00000) (-2.10157,0.02104)};
\draw[white,line width=1.70pt] (-3.40166,0.42233) -- (-4.62760,-0.25751);
\draw[figureInk!42,line width=0.95pt] (-3.40166,0.42233) -- (-4.62760,-0.25751);
\draw[white,line width=1.70pt] (-3.32770,0.37610) -- (-3.39850,-0.96402);
\draw[figureInk!42,line width=0.95pt] (-3.32770,0.37610) -- (-3.39850,-0.96402);
\draw[white,line width=1.70pt] (-4.62837,-0.34617) -- (-3.48118,-1.00887);
\draw[figureInk!42,line width=0.95pt] (-4.62837,-0.34617) -- (-3.48118,-1.00887);
\draw[white,line width=1.70pt] (-3.40948,0.49073) -- (-4.82861,0.89666);
\draw[figureInk!42,line width=0.95pt] (-3.40948,0.49073) -- (-4.82861,0.89666);
\draw[white,line width=1.85pt] (-4.89999,0.83269) -- (-4.72146,-0.21244);
\draw[figureGreen!42,line width=1.10pt] (-4.89999,0.83269) -- (-4.72146,-0.21244);
\draw[white,line width=1.70pt] (-3.34629,0.55290) -- (-3.59705,1.48675);
\draw[figureInk!42,line width=0.95pt] (-3.34629,0.55290) -- (-3.59705,1.48675);
\draw[white,line width=1.70pt] (-3.25858,0.40307) -- (-2.32717,-0.50710);
\draw[figureInk!42,line width=0.95pt] (-3.25858,0.40307) -- (-2.32717,-0.50710);
\draw[white,line width=1.70pt] (-3.23765,0.49468) -- (-2.42454,0.76832);
\draw[figureInk!42,line width=0.95pt] (-3.23765,0.49468) -- (-2.42454,0.76832);
\draw[white,line width=1.70pt] (-2.34565,-0.60515) -- (-3.32040,-1.01874);
\draw[figureInk!42,line width=0.95pt] (-2.34565,-0.60515) -- (-3.32040,-1.01874);
\draw[white,line width=1.70pt] (-4.70300,-0.39109) -- (-4.67130,-1.25323);
\draw[figureInk!42,line width=0.95pt] (-4.70300,-0.39109) -- (-4.67130,-1.25323);
\draw[white,line width=1.85pt] (-3.49098,-1.07396) -- (-4.58026,-1.32310);
\draw[figureBlue!42,line width=1.10pt] (-3.49098,-1.07396) -- (-4.58026,-1.32310);
\draw[white,line width=1.70pt] (-4.83477,0.96190) -- (-3.70077,1.53318);
\draw[figureInk!42,line width=0.95pt] (-4.83477,0.96190) -- (-3.70077,1.53318);
\draw[white,line width=1.85pt] (-3.36411,-1.13494) -- (-3.21790,-1.43772);
\draw[figureBlue!42,line width=1.10pt] (-3.36411,-1.13494) -- (-3.21790,-1.43772);
\draw[white,line width=1.70pt] (-5.25703,-0.14885) -- (-4.79305,-0.27717);
\draw[figureInk!42,line width=0.95pt] (-5.25703,-0.14885) -- (-4.79305,-0.27717);
\draw[white,line width=1.70pt] (-2.41621,0.84368) -- (-3.54343,1.52701);
\draw[figureInk!42,line width=0.95pt] (-2.41621,0.84368) -- (-3.54343,1.52701);
\draw[white,line width=1.85pt] (-2.26783,-0.48014) -- (-2.33422,0.70717);
\draw[figureGreen!42,line width=1.10pt] (-2.26783,-0.48014) -- (-2.33422,0.70717);
\draw[white,line width=1.70pt] (-5.30966,-0.04158) -- (-4.94926,0.83812);
\draw[figureInk!42,line width=0.95pt] (-5.30966,-0.04158) -- (-4.94926,0.83812);
\draw[white,line width=1.70pt] (-2.32531,-0.63475) -- (-3.11625,-1.45401);
\draw[figureInk!42,line width=0.95pt] (-2.32531,-0.63475) -- (-3.11625,-1.45401);
\fill[white] (-3.32295,0.46598) circle[radius=3.1pt];
\shade[bead=figureInk!65] (-3.32295,0.46598) circle[radius=2.6pt];
\fill[white] (-4.70631,-0.30115) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-4.70631,-0.30115) circle[radius=2.6pt];
\fill[white] (-3.40325,-1.05389) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-3.40325,-1.05389) circle[radius=2.6pt];
\fill[white] (-4.91514,0.92141) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-4.91514,0.92141) circle[radius=2.6pt];
\fill[white] (-3.62039,1.57367) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-3.62039,1.57367) circle[radius=2.6pt];
\fill[white] (-2.26280,-0.57000) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-2.26280,-0.57000) circle[radius=2.6pt];
\fill[white] (-2.33924,0.79703) circle[radius=3.1pt];
\shade[bead=figureGreen!65] (-2.33924,0.79703) circle[radius=2.6pt];
\fill[white] (-4.66799,-1.34317) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-4.66799,-1.34317) circle[radius=2.6pt];
\draw[white,line width=1.70pt] (-4.84908,0.98253) -- (-4.67587,1.14277);
\draw[figureInk!90,line width=0.95pt] (-4.84908,0.98253) -- (-4.67587,1.14277);
\draw[white,line width=1.85pt] (-4.57861,-1.35371) -- (-3.26814,-1.50822);
\draw[figureBlue!90,line width=1.10pt] (-4.57861,-1.35371) -- (-3.26814,-1.50822);
\draw[white,line width=1.70pt] (-5.30012,-0.20356) -- (-4.71165,-1.26447);
\draw[figureInk!90,line width=0.95pt] (-5.30012,-0.20356) -- (-4.71165,-1.26447);
\draw[white,line width=1.85pt] (-3.70469,1.54216) -- (-4.52550,1.23540);
\draw[figureBlue!90,line width=1.10pt] (-3.70469,1.54216) -- (-4.52550,1.23540);
\draw[white,line width=1.85pt] (-3.54752,1.52084) -- (-3.09267,1.19109);
\draw[figureBlue!90,line width=1.10pt] (-3.54752,1.52084) -- (-3.09267,1.19109);
\draw[white,line width=1.70pt] (-2.41970,0.83737) -- (-2.93935,1.09792);
\draw[figureInk!90,line width=0.95pt] (-2.41970,0.83737) -- (-2.93935,1.09792);
\draw[white,line width=1.70pt] (-2.51004,-0.39343) -- (-2.33604,-0.51769);
\draw[figureInk!90,line width=0.95pt] (-2.51004,-0.39343) -- (-2.33604,-0.51769);
\draw[white,line width=1.70pt] (-2.56441,-0.25312) -- (-2.35811,0.70903);
\draw[figureInk!90,line width=0.95pt] (-2.56441,-0.25312) -- (-2.35811,0.70903);
\draw[white,line width=1.70pt] (-4.35302,-1.10810) -- (-4.59586,-1.28934);
\draw[figureInk!90,line width=0.95pt] (-4.35302,-1.10810) -- (-4.59586,-1.28934);
\draw[white,line width=1.70pt] (-5.30026,-0.04608) -- (-4.65333,1.12511);
\draw[figureInk!90,line width=0.95pt] (-5.30026,-0.04608) -- (-4.65333,1.12511);
\draw[white,line width=1.70pt] (-2.62389,-0.42143) -- (-3.13815,-1.43845);
\draw[figureInk!90,line width=0.95pt] (-2.62389,-0.42143) -- (-3.13815,-1.43845);
\draw[white,line width=1.70pt] (-4.19796,-1.08923) -- (-3.26169,-1.48381);
\draw[figureInk!90,line width=0.95pt] (-4.19796,-1.08923) -- (-3.26169,-1.48381);
\draw[white,line width=1.70pt] (-5.27603,-0.18410) -- (-4.34864,-0.99503);
\draw[figureInk!90,line width=0.95pt] (-5.27603,-0.18410) -- (-4.34864,-0.99503);
\draw[white,line width=1.85pt] (-4.51989,1.20018) -- (-3.10972,1.14197);
\draw[figureBlue!90,line width=1.10pt] (-4.51989,1.20018) -- (-3.10972,1.14197);
\draw[white,line width=1.70pt] (-5.25639,-0.10335) -- (-4.08300,0.18548);
\draw[figureInk!90,line width=0.95pt] (-5.25639,-0.10335) -- (-4.08300,0.18548);
\draw[white,line width=1.70pt] (-2.60874,-0.25480) -- (-2.99433,1.05194);
\draw[figureInk!90,line width=0.95pt] (-2.60874,-0.25480) -- (-2.99433,1.05194);
\draw[white,line width=1.70pt] (-2.66625,-0.37598) -- (-4.19791,-1.01942);
\draw[figureInk!90,line width=0.95pt] (-2.66625,-0.37598) -- (-4.19791,-1.01942);
\draw[white,line width=1.70pt] (-4.04282,0.28362) -- (-4.56260,1.12727);
\draw[figureInk!90,line width=0.95pt] (-4.04282,0.28362) -- (-4.56260,1.12727);
\draw[white,line width=1.70pt] (-3.93050,0.26913) -- (-3.08491,1.07612);
\draw[figureInk!90,line width=0.95pt] (-3.93050,0.26913) -- (-3.08491,1.07612);
\draw[white,line width=1.70pt] (-2.66718,-0.30856) -- (-3.91171,0.17443);
\draw[figureInk!90,line width=0.95pt] (-2.66718,-0.30856) -- (-3.91171,0.17443);
\draw[white,line width=1.85pt] (-4.01547,0.11921) -- (-4.26104,-0.96649);
\draw[figureGreen!90,line width=1.10pt] (-4.01547,0.11921) -- (-4.26104,-0.96649);
\fill[white] (-3.17876,-1.51876) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-3.17876,-1.51876) circle[radius=2.6pt];
\fill[white] (-5.34378,-0.12486) circle[radius=3.1pt];
\shade[bead=figureInk!100] (-5.34378,-0.12486) circle[radius=2.6pt];
\fill[white] (-4.60981,1.20389) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-4.60981,1.20389) circle[radius=2.6pt];
\fill[white] (-3.01980,1.13826) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-3.01980,1.13826) circle[radius=2.6pt];
\fill[white] (-2.58327,-0.34112) circle[radius=3.1pt];
\shade[bead=figureInk!100] (-2.58327,-0.34112) circle[radius=2.6pt];
\fill[white] (-4.28089,-1.05427) circle[radius=3.1pt];
\shade[bead=figureGreen!100] (-4.28089,-1.05427) circle[radius=2.6pt];
\fill[white] (-3.99561,0.20700) circle[radius=3.1pt];
\shade[bead=figureGreen!100] (-3.99561,0.20700) circle[radius=2.6pt];
\node[anchor=west,font=\footnotesize] at (0.35,1.38) {Orbit};
\node[anchor=west,font=\footnotesize] at (2.55,1.38) {Points};
\draw[figureInk!45,line width=0.4pt] (0.30,1.13)--(5.4,1.13);
\fill[white] (0.55000,0.62000) circle[radius=3.4pt];
\shade[bead=figureInk] (0.55000,0.62000) circle[radius=2.9pt];
\fill[white] (0.88000,0.62000) circle[radius=3.4pt];
\shade[bead=figureInk] (0.88000,0.62000) circle[radius=2.9pt];
\fill[white] (1.21000,0.62000) circle[radius=3.4pt];
\shade[bead=figureInk] (1.21000,0.62000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,0.62) {$(\cos\frac{2\pi j}3,\sin\frac{2\pi j}3,0)$};
\fill[white] (0.55000,-0.14000) circle[radius=3.4pt];
\shade[bead=figureGreen] (0.55000,-0.14000) circle[radius=2.9pt];
\fill[white] (0.88000,-0.14000) circle[radius=3.4pt];
\shade[bead=figureGreen] (0.88000,-0.14000) circle[radius=2.9pt];
\fill[white] (1.21000,-0.14000) circle[radius=3.4pt];
\shade[bead=figureGreen] (1.21000,-0.14000) circle[radius=2.9pt];
\fill[white] (1.54000,-0.14000) circle[radius=3.4pt];
\shade[bead=figureGreen] (1.54000,-0.14000) circle[radius=2.9pt];
\fill[white] (1.87000,-0.14000) circle[radius=3.4pt];
\shade[bead=figureGreen] (1.87000,-0.14000) circle[radius=2.9pt];
\fill[white] (2.20000,-0.14000) circle[radius=3.4pt];
\shade[bead=figureGreen] (2.20000,-0.14000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.14) {$gu^*$, $g\in D_3$};
\fill[white] (0.55000,-0.90000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.55000,-0.90000) circle[radius=2.9pt];
\fill[white] (0.88000,-0.90000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.88000,-0.90000) circle[radius=2.9pt];
\fill[white] (1.21000,-0.90000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.21000,-0.90000) circle[radius=2.9pt];
\fill[white] (1.54000,-0.90000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.54000,-0.90000) circle[radius=2.9pt];
\fill[white] (1.87000,-0.90000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.87000,-0.90000) circle[radius=2.9pt];
\fill[white] (2.20000,-0.90000) circle[radius=3.4pt];
\shade[bead=figureBlue] (2.20000,-0.90000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.90) {$gv^*$, $g\in D_3$};
\draw[figureInk!45,line width=0.4pt] (0.30,-1.41)--(5.4,-1.41);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (0.35,-1.73)--(1.15,-1.73);
\node[anchor=west] at (1.3,-1.73) {plane $z=0$};
\end{tikzpicture}}
\caption{The configuration $X_{15}^*$. The figure in \textnormal{(a)} shows the $39$ edges of its convex hull and the great circle in which the plane $z=0$ intersects the sphere. The points of $X_{15}^*$ form three orbits under the group $D_3$. Each orbit has its own color and \textnormal{(b)} lists the orbits.}
\label{fig:fifteen}
\end{figure}

\subsubsection{Sixteen points}\label{sec:config16}

The configuration for sixteen points consists of the vertices of a regular tetrahedron and of one further orbit of the group of its rotations. Specifically, let $\mathcal G_{16}$ denote the group of the twelve rotations that map the regular tetrahedron with the vertices
\begin{equation}\label{eq:tetrahedron}
 \tfrac1{\sqrt3}(1,1,1),\quad\tfrac1{\sqrt3}(1,-1,-1),\quad\tfrac1{\sqrt3}(-1,1,-1),\quad\tfrac1{\sqrt3}(-1,-1,1)
\end{equation}
to itself. For $w\in\Sph$, let $X_{16}(w)$ denote the point configuration that consists of these four vertices and of the twelve points $gw$ with $g\in\mathcal G_{16}$. Let $w^*$ be a minimizer of the function $w\mapsto E(X_{16}(w))$ on $\Sph$, which exists by the same argument as for fifteen points. Numerically, one choice is given by
$$
 w^*\approx(0.91019,0.33512,-0.24340).
$$
Given such a minimizer, we define the configuration $X_{16}^*$ by $X_{16}^*=X_{16}(w^*)$, whose symmetry group is $\mathcal G_{16}$. Hence, $X_{16}^*$ is not invariant under any reflection either. The convex hull of $X_{16}^*$ is shown in Figure~\ref{fig:sixteen}.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\path[use as bounding box] (-6.5,-2.10) rectangle (6.5,2.32);
\node at (-3.75,2.07) {\textnormal{(a)} The configuration $X_{16}^*$};
\node at (3.3,2.07) {\textnormal{(b)} The two orbits of $X_{16}^*$};
\shade[inner color=black!22,outer color=white] (-3.75000,-1.89750) ellipse[x radius=1.19625cm,y radius=0.17490cm];
\shade[shading=glassSphere] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[figureRim!70,line width=0.4pt] (-3.75000,0.00000) circle[radius=1.65000cm];
\draw[white,line width=1.85pt] (-3.90304,0.38837) -- (-3.98061,-0.78235);
\draw[figureBlue!42,line width=1.10pt] (-3.90304,0.38837) -- (-3.98061,-0.78235);
\draw[white,line width=1.70pt] (-2.62540,0.00535) -- (-3.81273,0.44681);
\draw[figureInk!42,line width=0.95pt] (-2.62540,0.00535) -- (-3.81273,0.44681);
\draw[white,line width=1.70pt] (-2.61872,-0.07148) -- (-3.90889,-0.82669);
\draw[figureInk!42,line width=0.95pt] (-2.61872,-0.07148) -- (-3.90889,-0.82669);
\draw[white,line width=1.70pt] (-5.12305,-0.18126) -- (-3.97635,0.43554);
\draw[figureInk!42,line width=0.95pt] (-5.12305,-0.18126) -- (-3.97635,0.43554);
\draw[white,line width=1.85pt] (-3.31925,1.35781) -- (-3.84768,0.55340);
\draw[figureBlue!42,line width=1.10pt] (-3.31925,1.35781) -- (-3.84768,0.55340);
\draw[white,line width=1.85pt] (-3.96437,0.53796) -- (-4.64329,1.14119);
\draw[figureBlue!42,line width=1.10pt] (-3.96437,0.53796) -- (-4.64329,1.14119);
\draw[white,line width=1.70pt] (-5.12289,-0.26624) -- (-4.06597,-0.82981);
\draw[figureInk!42,line width=0.95pt] (-5.12289,-0.26624) -- (-4.06597,-0.82981);
\draw[white,line width=1.85pt] (-3.01279,-1.30918) -- (-3.90445,-0.90901);
\draw[figureBlue!42,line width=1.10pt] (-3.01279,-1.30918) -- (-3.90445,-0.90901);
\draw[white,line width=1.70pt] (-2.58126,0.05450) -- (-3.22962,1.35251);
\draw[figureInk!42,line width=0.95pt] (-2.58126,0.05450) -- (-3.22962,1.35251);
\draw[white,line width=1.70pt] (-2.56652,-0.11233) -- (-2.90520,-1.25971);
\draw[figureInk!42,line width=0.95pt] (-2.56652,-0.11233) -- (-2.90520,-1.25971);
\draw[white,line width=1.85pt] (-4.29126,-1.45852) -- (-4.02806,-0.95202);
\draw[figureBlue!42,line width=1.10pt] (-4.29126,-1.45852) -- (-4.02806,-0.95202);
\draw[white,line width=1.70pt] (-5.17295,-0.13882) -- (-4.73993,1.11589);
\draw[figureInk!42,line width=0.95pt] (-5.17295,-0.13882) -- (-4.73993,1.11589);
\draw[white,line width=1.85pt] (-3.35869,1.41872) -- (-4.62172,1.21528);
\draw[figureBlue!42,line width=1.10pt] (-3.35869,1.41872) -- (-4.62172,1.21528);
\draw[white,line width=1.70pt] (-2.51877,0.06119) -- (-2.34652,0.73551);
\draw[figureInk!42,line width=0.95pt] (-2.51877,0.06119) -- (-2.34652,0.73551);
\draw[white,line width=1.70pt] (-5.15266,-0.29896) -- (-4.38241,-1.46332);
\draw[figureInk!42,line width=0.95pt] (-5.15266,-0.29896) -- (-4.38241,-1.46332);
\draw[white,line width=1.70pt] (-2.50363,-0.10787) -- (-2.31716,-0.51589);
\draw[figureInk!42,line width=0.95pt] (-2.50363,-0.10787) -- (-2.31716,-0.51589);
\draw[white,line width=1.85pt] (-4.24359,-1.52615) -- (-3.01985,-1.35826);
\draw[figureBlue!42,line width=1.10pt] (-4.24359,-1.52615) -- (-3.01985,-1.35826);
\draw[white,line width=1.85pt] (-3.19422,1.38422) -- (-2.39987,0.87151);
\draw[figureBlue!42,line width=1.10pt] (-3.19422,1.38422) -- (-2.39987,0.87151);
\draw[white,line width=1.70pt] (-5.19092,-0.13462) -- (-5.09038,0.65353);
\draw[figureInk!42,line width=0.95pt] (-5.19092,-0.13462) -- (-5.09038,0.65353);
\draw[white,line width=1.70pt] (-5.17952,-0.31096) -- (-5.09595,-0.63029);
\draw[figureInk!42,line width=0.95pt] (-5.17952,-0.31096) -- (-5.09595,-0.63029);
\draw[white,line width=1.85pt] (-2.33882,-0.66565) -- (-2.87161,-1.27812);
\draw[figureBlue!42,line width=1.10pt] (-2.33882,-0.66565) -- (-2.87161,-1.27812);
\fill[white] (-3.89709,0.47818) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-3.89709,0.47818) circle[radius=2.6pt];
\fill[white] (-3.98656,-0.87216) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-3.98656,-0.87216) circle[radius=2.6pt];
\fill[white] (-2.54104,-0.02601) circle[radius=3.1pt];
\shade[bead=figureInk!65] (-2.54104,-0.02601) circle[radius=2.6pt];
\fill[white] (-5.20231,-0.22390) circle[radius=3.1pt];
\shade[bead=figureInk!65] (-5.20231,-0.22390) circle[radius=2.6pt];
\fill[white] (-3.26983,1.43303) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-3.26983,1.43303) circle[radius=2.6pt];
\fill[white] (-4.71057,1.20097) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-4.71057,1.20097) circle[radius=2.6pt];
\fill[white] (-2.93068,-1.34603) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-2.93068,-1.34603) circle[radius=2.6pt];
\fill[white] (-4.33276,-1.53838) circle[radius=3.1pt];
\shade[bead=figureBlue!65] (-4.33276,-1.53838) circle[radius=2.6pt];
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (-3.74181,1.36724) -- (-3.51483,-1.11733);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (-3.69313,1.38711) -- (-2.59791,0.04374);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (-3.80884,1.38876) -- (-5.14347,-0.15580);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (-3.44968,-1.13728) -- (-2.59801,-0.09569);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (-3.58451,-1.16182) -- (-5.12445,-0.26904);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (-2.63080,-0.03269) -- (-5.11256,-0.21722);
\draw[white,line width=1.85pt] (-5.02259,0.81294) -- (-4.76697,1.13083);
\draw[figureBlue!90,line width=1.10pt] (-5.02259,0.81294) -- (-4.76697,1.13083);
\draw[white,line width=1.70pt] (-3.66011,1.45240) -- (-3.35972,1.43749);
\draw[figureInk!90,line width=0.95pt] (-3.66011,1.45240) -- (-3.35972,1.43749);
\draw[white,line width=1.70pt] (-3.83697,1.43370) -- (-4.62361,1.22414);
\draw[figureInk!90,line width=0.95pt] (-3.83697,1.43370) -- (-4.62361,1.22414);
\draw[white,line width=1.85pt] (-4.39303,-1.47155) -- (-5.01288,-0.78419);
\draw[figureBlue!90,line width=1.10pt] (-4.39303,-1.47155) -- (-5.01288,-0.78419);
\draw[white,line width=1.85pt] (-2.28257,-0.50779) -- (-2.32143,0.73275);
\draw[figureBlue!90,line width=1.10pt] (-2.28257,-0.50779) -- (-2.32143,0.73275);
\draw[white,line width=1.70pt] (-3.41916,-1.22808) -- (-3.01817,-1.32490);
\draw[figureInk!90,line width=0.95pt] (-3.41916,-1.22808) -- (-3.01817,-1.32490);
\draw[white,line width=1.70pt] (-3.66777,1.42029) -- (-2.40648,0.85928);
\draw[figureInk!90,line width=0.95pt] (-3.66777,1.42029) -- (-2.40648,0.85928);
\draw[white,line width=1.70pt] (-3.59017,-1.24047) -- (-4.24923,-1.50487);
\draw[figureInk!90,line width=0.95pt] (-3.59017,-1.24047) -- (-4.24923,-1.50487);
\draw[white,line width=1.85pt] (-5.07863,0.65281) -- (-5.07352,-0.62735);
\draw[figureBlue!90,line width=1.10pt] (-5.07863,0.65281) -- (-5.07352,-0.62735);
\draw[white,line width=1.70pt] (-3.82928,1.41427) -- (-4.99971,0.78540);
\draw[figureInk!90,line width=0.95pt] (-3.82928,1.41427) -- (-4.99971,0.78540);
\draw[white,line width=1.85pt] (-2.83142,0.40923) -- (-2.39400,0.76584);
\draw[figureBlue!90,line width=1.10pt] (-2.83142,0.40923) -- (-2.39400,0.76584);
\draw[white,line width=1.70pt] (-3.42604,-1.16693) -- (-2.36036,-0.63777);
\draw[figureInk!90,line width=0.95pt] (-3.42604,-1.16693) -- (-2.36036,-0.63777);
\draw[white,line width=1.70pt] (-3.59255,-1.18011) -- (-4.98726,-0.74420);
\draw[figureInk!90,line width=0.95pt] (-3.59255,-1.18011) -- (-4.98726,-0.74420);
\draw[white,line width=1.85pt] (-2.85191,0.27704) -- (-2.32902,-0.52243);
\draw[figureBlue!90,line width=1.10pt] (-2.85191,0.27704) -- (-2.32902,-0.52243);
\draw[white,line width=1.70pt] (-3.69516,1.38550) -- (-2.95602,0.42372);
\draw[figureInk!90,line width=0.95pt] (-3.69516,1.38550) -- (-2.95602,0.42372);
\draw[white,line width=1.85pt] (-5.00912,0.68608) -- (-4.28505,0.09834);
\draw[figureBlue!90,line width=1.10pt] (-5.00912,0.68608) -- (-4.28505,0.09834);
\draw[white,line width=1.85pt] (-4.28259,-0.01801) -- (-5.00575,-0.65772);
\draw[figureBlue!90,line width=1.10pt] (-4.28259,-0.01801) -- (-5.00575,-0.65772);
\draw[white,line width=1.70pt] (-3.77810,1.37136) -- (-4.18707,0.12712);
\draw[figureInk!90,line width=0.95pt] (-3.77810,1.37136) -- (-4.18707,0.12712);
\draw[white,line width=1.70pt] (-3.47407,-1.12306) -- (-2.93375,0.26846);
\draw[figureInk!90,line width=0.95pt] (-3.47407,-1.12306) -- (-2.93375,0.26846);
\draw[white,line width=1.70pt] (-3.55106,-1.12868) -- (-4.17076,-0.03666);
\draw[figureInk!90,line width=0.95pt] (-3.55106,-1.12868) -- (-4.17076,-0.03666);
\draw[white,line width=1.85pt] (-2.98876,0.33165) -- (-4.12759,0.06233);
\draw[figureBlue!90,line width=1.10pt] (-2.98876,0.33165) -- (-4.12759,0.06233);
\fill[white] (-2.32425,0.82271) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-2.32425,0.82271) circle[radius=2.6pt];
\fill[white] (-2.27975,-0.59775) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-2.27975,-0.59775) circle[radius=2.6pt];
\fill[white] (-5.07899,0.74281) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-5.07899,0.74281) circle[radius=2.6pt];
\fill[white] (-5.07316,-0.71735) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-5.07316,-0.71735) circle[radius=2.6pt];
\fill[white] (-3.75000,1.45686) circle[radius=3.1pt];
\shade[bead=figureInk!100] (-3.75000,1.45686) circle[radius=2.6pt];
\fill[white] (-3.50665,-1.20696) circle[radius=3.1pt];
\shade[bead=figureInk!100] (-3.50665,-1.20696) circle[radius=2.6pt];
\fill[white] (-2.90117,0.35236) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-2.90117,0.35236) circle[radius=2.6pt];
\fill[white] (-4.21518,0.04162) circle[radius=3.1pt];
\shade[bead=figureBlue!100] (-4.21518,0.04162) circle[radius=2.6pt];
\node[anchor=west,font=\footnotesize] at (0.35,1.38) {Orbit};
\node[anchor=west,font=\footnotesize] at (2.55,1.38) {Points};
\draw[figureInk!45,line width=0.4pt] (0.30,1.13)--(5.4,1.13);
\fill[white] (0.55000,0.50000) circle[radius=3.4pt];
\shade[bead=figureInk] (0.55000,0.50000) circle[radius=2.9pt];
\fill[white] (0.88000,0.50000) circle[radius=3.4pt];
\shade[bead=figureInk] (0.88000,0.50000) circle[radius=2.9pt];
\fill[white] (1.21000,0.50000) circle[radius=3.4pt];
\shade[bead=figureInk] (1.21000,0.50000) circle[radius=2.9pt];
\fill[white] (1.54000,0.50000) circle[radius=3.4pt];
\shade[bead=figureInk] (1.54000,0.50000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,0.50) {the points \eqref{eq:tetrahedron}};
\fill[white] (0.55000,-0.40000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.55000,-0.40000) circle[radius=2.9pt];
\fill[white] (0.88000,-0.40000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.88000,-0.40000) circle[radius=2.9pt];
\fill[white] (1.21000,-0.40000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.21000,-0.40000) circle[radius=2.9pt];
\fill[white] (1.54000,-0.40000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.54000,-0.40000) circle[radius=2.9pt];
\fill[white] (1.87000,-0.40000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.87000,-0.40000) circle[radius=2.9pt];
\fill[white] (2.20000,-0.40000) circle[radius=3.4pt];
\shade[bead=figureBlue] (2.20000,-0.40000) circle[radius=2.9pt];
\fill[white] (0.55000,-0.74000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.55000,-0.74000) circle[radius=2.9pt];
\fill[white] (0.88000,-0.74000) circle[radius=3.4pt];
\shade[bead=figureBlue] (0.88000,-0.74000) circle[radius=2.9pt];
\fill[white] (1.21000,-0.74000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.21000,-0.74000) circle[radius=2.9pt];
\fill[white] (1.54000,-0.74000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.54000,-0.74000) circle[radius=2.9pt];
\fill[white] (1.87000,-0.74000) circle[radius=3.4pt];
\shade[bead=figureBlue] (1.87000,-0.74000) circle[radius=2.9pt];
\fill[white] (2.20000,-0.74000) circle[radius=3.4pt];
\shade[bead=figureBlue] (2.20000,-0.74000) circle[radius=2.9pt];
\node[anchor=west] at (2.55,-0.57) {$gw^*$, $g\in\mathcal G_{16}$};
\draw[figureInk!45,line width=0.4pt] (0.30,-1.41)--(5.4,-1.41);
\draw[figureInk!95,line width=0.55pt,dash pattern=on 2.6pt off 1.8pt] (0.35,-1.73)--(1.15,-1.73);
\node[anchor=west] at (1.3,-1.73) {edges of the tetrahedron};
\end{tikzpicture}}
\caption{The configuration $X_{16}^*$. The figure in \textnormal{(a)} shows the $42$ edges of its convex hull and the six edges of the regular tetrahedron with the vertices \eqref{eq:tetrahedron}. The points of $X_{16}^*$ form two orbits under the group $\mathcal G_{16}$. Each orbit has its own color and \textnormal{(b)} lists the orbits.}
\label{fig:sixteen}
\end{figure}

\subsection{The configurations on \texorpdfstring{$\Sthree$}{S3}}\label{sec:configS3}

Four of the six minimizers on $\Sthree$ that we will obtain consist of two regular polygons on great circles in orthogonal planes. For integers $k,l\geq3$, let $Z_{k,l}$ denote the configuration that consists of the vertices of a regular $k$-gon on the unit circle of the plane $\{x_3=x_4=0\}$ and of the vertices of a regular $l$-gon on the unit circle of the plane $\{x_1=x_2=0\}$. The configurations $Z_{3,3}$, $Z_{4,3}$, $Z_{5,4}$ and $Z_{5,5}$, which turn out to be optimal for $N=6,7,9$ and $10$ points on $\Sthree$, are shown in Figure~\ref{fig:polygons}.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[line cap=round,line join=round]
\shade[shading=glassSphere] (-6.5800,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (-6.5800,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (-6.5800,0) circle[radius=0.5700cm];
\path[fill=figureBlue!6] (-6.5800,0.5700) -- (-7.0736,-0.2850) -- (-6.0864,-0.2850) -- cycle;
\draw[figureBlue,line width=0.9pt] (-6.5800,0.5700) -- (-7.0736,-0.2850) -- (-6.0864,-0.2850) -- cycle;
\fill[white] (-6.5800,0.5700) circle[radius=2.5pt];
\shade[bead=figureBlue] (-6.5800,0.5700) circle[radius=2.0pt];
\fill[white] (-7.0736,-0.2850) circle[radius=2.5pt];
\shade[bead=figureBlue] (-7.0736,-0.2850) circle[radius=2.0pt];
\fill[white] (-6.0864,-0.2850) circle[radius=2.5pt];
\shade[bead=figureBlue] (-6.0864,-0.2850) circle[radius=2.0pt];
\shade[shading=glassSphere] (-4.8800,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (-4.8800,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (-4.8800,0) circle[radius=0.5700cm];
\path[fill=figureGreen!6] (-4.8800,0.5700) -- (-5.3736,-0.2850) -- (-4.3864,-0.2850) -- cycle;
\draw[figureGreen,line width=0.9pt] (-4.8800,0.5700) -- (-5.3736,-0.2850) -- (-4.3864,-0.2850) -- cycle;
\fill[white] (-4.8800,0.5700) circle[radius=2.5pt];
\shade[bead=figureGreen] (-4.8800,0.5700) circle[radius=2.0pt];
\fill[white] (-5.3736,-0.2850) circle[radius=2.5pt];
\shade[bead=figureGreen] (-5.3736,-0.2850) circle[radius=2.0pt];
\fill[white] (-4.3864,-0.2850) circle[radius=2.5pt];
\shade[bead=figureGreen] (-4.3864,-0.2850) circle[radius=2.0pt];
\node[font=\small] at (-5.7300,0) {$\perp$};
\node[font=\normalsize,anchor=base] at (-5.7300,-1.20) {$X_6^Q=Z_{3,3}$};
\shade[shading=glassSphere] (-2.7600,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (-2.7600,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (-2.7600,0) circle[radius=0.5700cm];
\path[fill=figureBlue!6] (-2.7600,0.5700) -- (-3.3300,0.0000) -- (-2.7600,-0.5700) -- (-2.1900,-0.0000) -- cycle;
\draw[figureBlue,line width=0.9pt] (-2.7600,0.5700) -- (-3.3300,0.0000) -- (-2.7600,-0.5700) -- (-2.1900,-0.0000) -- cycle;
\fill[white] (-2.7600,0.5700) circle[radius=2.5pt];
\shade[bead=figureBlue] (-2.7600,0.5700) circle[radius=2.0pt];
\fill[white] (-3.3300,0.0000) circle[radius=2.5pt];
\shade[bead=figureBlue] (-3.3300,0.0000) circle[radius=2.0pt];
\fill[white] (-2.7600,-0.5700) circle[radius=2.5pt];
\shade[bead=figureBlue] (-2.7600,-0.5700) circle[radius=2.0pt];
\fill[white] (-2.1900,-0.0000) circle[radius=2.5pt];
\shade[bead=figureBlue] (-2.1900,-0.0000) circle[radius=2.0pt];
\shade[shading=glassSphere] (-1.0600,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (-1.0600,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (-1.0600,0) circle[radius=0.5700cm];
\path[fill=figureGreen!6] (-1.0600,0.5700) -- (-1.5536,-0.2850) -- (-0.5664,-0.2850) -- cycle;
\draw[figureGreen,line width=0.9pt] (-1.0600,0.5700) -- (-1.5536,-0.2850) -- (-0.5664,-0.2850) -- cycle;
\fill[white] (-1.0600,0.5700) circle[radius=2.5pt];
\shade[bead=figureGreen] (-1.0600,0.5700) circle[radius=2.0pt];
\fill[white] (-1.5536,-0.2850) circle[radius=2.5pt];
\shade[bead=figureGreen] (-1.5536,-0.2850) circle[radius=2.0pt];
\fill[white] (-0.5664,-0.2850) circle[radius=2.5pt];
\shade[bead=figureGreen] (-0.5664,-0.2850) circle[radius=2.0pt];
\node[font=\small] at (-1.9100,0) {$\perp$};
\node[font=\normalsize,anchor=base] at (-1.9100,-1.20) {$X_7^*=Z_{4,3}$};
\shade[shading=glassSphere] (1.0600,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (1.0600,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (1.0600,0) circle[radius=0.5700cm];
\path[fill=figureBlue!6] (1.0600,0.5700) -- (0.5179,0.1761) -- (0.7250,-0.4611) -- (1.3950,-0.4611) -- (1.6021,0.1761) -- cycle;
\draw[figureBlue,line width=0.9pt] (1.0600,0.5700) -- (0.5179,0.1761) -- (0.7250,-0.4611) -- (1.3950,-0.4611) -- (1.6021,0.1761) -- cycle;
\fill[white] (1.0600,0.5700) circle[radius=2.5pt];
\shade[bead=figureBlue] (1.0600,0.5700) circle[radius=2.0pt];
\fill[white] (0.5179,0.1761) circle[radius=2.5pt];
\shade[bead=figureBlue] (0.5179,0.1761) circle[radius=2.0pt];
\fill[white] (0.7250,-0.4611) circle[radius=2.5pt];
\shade[bead=figureBlue] (0.7250,-0.4611) circle[radius=2.0pt];
\fill[white] (1.3950,-0.4611) circle[radius=2.5pt];
\shade[bead=figureBlue] (1.3950,-0.4611) circle[radius=2.0pt];
\fill[white] (1.6021,0.1761) circle[radius=2.5pt];
\shade[bead=figureBlue] (1.6021,0.1761) circle[radius=2.0pt];
\shade[shading=glassSphere] (2.7600,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (2.7600,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (2.7600,0) circle[radius=0.5700cm];
\path[fill=figureGreen!6] (2.7600,0.5700) -- (2.1900,0.0000) -- (2.7600,-0.5700) -- (3.3300,-0.0000) -- cycle;
\draw[figureGreen,line width=0.9pt] (2.7600,0.5700) -- (2.1900,0.0000) -- (2.7600,-0.5700) -- (3.3300,-0.0000) -- cycle;
\fill[white] (2.7600,0.5700) circle[radius=2.5pt];
\shade[bead=figureGreen] (2.7600,0.5700) circle[radius=2.0pt];
\fill[white] (2.1900,0.0000) circle[radius=2.5pt];
\shade[bead=figureGreen] (2.1900,0.0000) circle[radius=2.0pt];
\fill[white] (2.7600,-0.5700) circle[radius=2.5pt];
\shade[bead=figureGreen] (2.7600,-0.5700) circle[radius=2.0pt];
\fill[white] (3.3300,-0.0000) circle[radius=2.5pt];
\shade[bead=figureGreen] (3.3300,-0.0000) circle[radius=2.0pt];
\node[font=\small] at (1.9100,0) {$\perp$};
\node[font=\normalsize,anchor=base] at (1.9100,-1.20) {$X_9^*=Z_{5,4}$};
\shade[shading=glassSphere] (4.8800,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (4.8800,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (4.8800,0) circle[radius=0.5700cm];
\path[fill=figureBlue!6] (4.8800,0.5700) -- (4.3379,0.1761) -- (4.5450,-0.4611) -- (5.2150,-0.4611) -- (5.4221,0.1761) -- cycle;
\draw[figureBlue,line width=0.9pt] (4.8800,0.5700) -- (4.3379,0.1761) -- (4.5450,-0.4611) -- (5.2150,-0.4611) -- (5.4221,0.1761) -- cycle;
\fill[white] (4.8800,0.5700) circle[radius=2.5pt];
\shade[bead=figureBlue] (4.8800,0.5700) circle[radius=2.0pt];
\fill[white] (4.3379,0.1761) circle[radius=2.5pt];
\shade[bead=figureBlue] (4.3379,0.1761) circle[radius=2.0pt];
\fill[white] (4.5450,-0.4611) circle[radius=2.5pt];
\shade[bead=figureBlue] (4.5450,-0.4611) circle[radius=2.0pt];
\fill[white] (5.2150,-0.4611) circle[radius=2.5pt];
\shade[bead=figureBlue] (5.2150,-0.4611) circle[radius=2.0pt];
\fill[white] (5.4221,0.1761) circle[radius=2.5pt];
\shade[bead=figureBlue] (5.4221,0.1761) circle[radius=2.0pt];
\shade[shading=glassSphere] (6.5800,0) circle[radius=0.6600cm];
\draw[figureRim!70,line width=0.4pt] (6.5800,0) circle[radius=0.6600cm];
\draw[figureInk!60,line width=0.4pt,dash pattern=on 2pt off 1.6pt] (6.5800,0) circle[radius=0.5700cm];
\path[fill=figureGreen!6] (6.5800,0.5700) -- (6.0379,0.1761) -- (6.2450,-0.4611) -- (6.9150,-0.4611) -- (7.1221,0.1761) -- cycle;
\draw[figureGreen,line width=0.9pt] (6.5800,0.5700) -- (6.0379,0.1761) -- (6.2450,-0.4611) -- (6.9150,-0.4611) -- (7.1221,0.1761) -- cycle;
\fill[white] (6.5800,0.5700) circle[radius=2.5pt];
\shade[bead=figureGreen] (6.5800,0.5700) circle[radius=2.0pt];
\fill[white] (6.0379,0.1761) circle[radius=2.5pt];
\shade[bead=figureGreen] (6.0379,0.1761) circle[radius=2.0pt];
\fill[white] (6.2450,-0.4611) circle[radius=2.5pt];
\shade[bead=figureGreen] (6.2450,-0.4611) circle[radius=2.0pt];
\fill[white] (6.9150,-0.4611) circle[radius=2.5pt];
\shade[bead=figureGreen] (6.9150,-0.4611) circle[radius=2.0pt];
\fill[white] (7.1221,0.1761) circle[radius=2.5pt];
\shade[bead=figureGreen] (7.1221,0.1761) circle[radius=2.0pt];
\node[font=\small] at (5.7300,0) {$\perp$};
\node[font=\normalsize,anchor=base] at (5.7300,-1.20) {$X_{10}^Q=Z_{5,5}$};
\end{tikzpicture}}
\caption{The four minimizers on $\Sthree$ of the form $Z_{k,l}$. For each configuration, the left disc shows the plane $\{x_3=x_4=0\}$ with the regular $k$-gon and the right disc shows the plane $\{x_1=x_2=0\}$ with the regular $l$-gon. The dashed circles are the unit circles of these planes, and the symbol $\perp$ indicates that the two planes are orthogonal.}
\label{fig:polygons}
\end{figure}

\subsubsection{Six, seven and nine points}\label{sec:config679}

For seven and for nine points, the minimizers are $X_7^*=Z_{4,3}$ and $X_9^*=Z_{5,4}$. For six points, there are two minimizers, namely $X_6^Q=Z_{3,3}$ and the configuration $X_6^P$ that consists of the two points $(0,0,0,\pm1)$ and of the vertices of a regular tetrahedron on the unit sphere of the hyperplane $\{x_4=0\}$.

\subsubsection{Ten points}\label{sec:config10}

For ten points, there are again two minimizers. The first minimizer is $X_{10}^Q=Z_{5,5}$, which is called the \emph{orthogonal pentagon code} \cite{CW}. The second minimizer is the \emph{Petersen code} $X_{10}^P$, which consists of the ten points $(v_a+v_b)/\norm{v_a+v_b}$, $0\leq a<b\leq4$, where $v_0,\ldots,v_4$ are the vertices of a regular simplex in $\R^4$ with center $0$. Two of these points have the inner product $-2/3$ if the corresponding edges of the simplex are disjoint and $1/6$ otherwise. The pairs with the inner product $-2/3$ form the so-called \emph{Petersen graph}. The orthogonal pentagon code is shown in Figure~\ref{fig:polygons}.

\subsection{Main results}
We say that two configurations $X=(x_1,\ldots,x_N)$ and $Y=(y_1,\ldots,y_N)$ in $(\Sd)^N$ are \emph{congruent} if there exists an orthogonal matrix $U\in\R^{(d+1)\times(d+1)}$ and a permutation $\sigma$ of $\{1,\ldots,N\}$ such that $x_i=Uy_{\sigma(i)}$ for every $i\in\{1,\ldots,N\}$. Our first main result solves the Thomson problem on $\Sph$ for eleven points and for thirteen to sixteen points.

\needspace{8\baselineskip}
\begin{theorem}\label{thm:main}
Let $N\in\{11,13,14,15,16\}$. Then for every $X\in(\Sph)^N$ the configuration $X_N^*$ satisfies $E(X)\geq E(X_N^*)$, with equality if and only if $X$ is congruent to $X_N^*$.
\end{theorem}

The minimal energies are $E(X_{11}^*)\approx40.59645$, $E(X_{13}^*)\approx58.85323$, $E(X_{14}^*)\approx69.30636$, $E(X_{15}^*)\approx80.67024$ and $E(X_{16}^*)\approx92.91166$. On $\Sthree$, the minimizer of the harmonic energy is unique for seven and for nine points, whereas the minimum is attained at two configurations that are not congruent for six and for ten points.

\needspace{9\baselineskip}
\begin{theorem}\label{thm:sthree}
Let $N\in\{6,7,9,10\}$. Then for every $X\in(\Sthree)^N$ the following holds.
\begin{enumerate}
\item If $N\in\{7,9\}$, then the configuration $X_N^*$ satisfies $E(X)\geq E(X_N^*)$, with equality if and only if $X$ is congruent to $X_N^*$.
\item If $N\in\{6,10\}$, then the configurations $X_N^P$ and $X_N^Q$ are not congruent and satisfy $E(X)\geq E(X_N^P)=E(X_N^Q)$, with equality if and only if $X$ is congruent to $X_N^P$ or to $X_N^Q$.
\end{enumerate}
\end{theorem}

The minimal energies on $\Sthree$ are $\frac{13}2$, $\frac{19}2$, $\frac{35}2$ and $\frac{45}2$ for $N=6,7,9$ and $10$ points, respectively. For ten points on $\Sthree$, the minimizer of the Riesz $s$-energy $E_s$ from \eqref{eq:riesz} is unique up to congruence for every $s>-2$ except the harmonic exponent $s=2$, at which the minimizer changes from $X_{10}^Q$ to $X_{10}^P$. This is the content of the following statement.

\needspace{6\baselineskip}
\begin{theorem}\label{thm:riesz}
For every $X\in(\Sthree)^{10}$, the following holds.
\begin{enumerate}
\item If $-2<s<2$, then $E_s(X)\geq E_s(X_{10}^Q)$, with equality if and only if $X$ is congruent to $X_{10}^Q$.
\item If $s>2$, then $E_s(X)\geq E_s(X_{10}^P)$, with equality if and only if $X$ is congruent to $X_{10}^P$.
\end{enumerate}
\end{theorem}

The first author and Woo conjectured that for every completely monotonic potential of the squared distance, the Petersen code or the orthogonal pentagon code minimizes the energy among all configurations of ten points on $\Sthree$ \cite[Conjecture~13]{CW}. This conjecture does not hold in this generality, see \cite[Theorem~1.4]{KLT26}. However, Theorem~\ref{thm:riesz} shows that it holds for all Riesz potentials.

\section{Proof strategy}\label{sec:strategy}

In this section, we describe the key steps that are common to the proofs of Theorems~\ref{thm:main} and~\ref{thm:sthree}. Throughout, we let $d\in\{2,3\}$, denote by $\ip xy$ the Euclidean inner product of $x,y\in\R^{d+1}$ and define $\varphi:[-1,1)\to\R$ by $\varphi(t)=(2-2t)^{-(d-1)/2}$. In what follows, we call an element $X$ of $(\Sd)^N$ that consists of pairwise distinct elements a \emph{configuration}. Since $\norm{x-y}^2=2-2\ip xy$, the harmonic energy of a configuration $X=(x_1,\ldots,x_N)$ can be written as
$$
 E(X)=\sum_{i<j}\varphi(\ip{x_i}{x_j}).
$$

The proofs of all nine cases have a global part and a local part, as in the solution of the Thomson problem for five points by Schwartz \cite{Sch13}. There, the minimizers are confined to a small neighborhood of the triangular bipyramid by a divide-and-conquer algorithm on the space of all configurations of five points on the sphere, and this neighborhood is treated by a local convexity argument \cite[Section~1.3]{Sch13}. In our cases, a configuration of $N$ points on $\Sd$ is described, up to rotations, by $dN-d(d+1)/2$ real parameters, and we do not subdivide the set of all configurations directly. Instead, the global part of the proof divides the configurations into finitely many classes, which are defined by inequalities. On each class, we bound the energy $E$ from below by a three-point bound that is adapted to the class. The bounds of this global part are described in detail in Section~\ref{sec:bounds}. The local part of the proof is a second-order expansion of $E$ near the configuration $X_N^*$.

\subsection{Proof strategy in five steps}\label{sec:steps}

We now describe the global and local part in detail. To do so, let $X=(x_1,\ldots,x_N)$ be a minimizer of $E$ and let $X_N^*$ be the configuration described in Section~\ref{sec:introduction}. We show in five steps that $X$ is congruent to $X_N^*$, which for $N\in\{6,10\}$ means that $X$ is congruent to $X_N^P$ or to $X_N^Q$. Steps 1 to 3 are the same on both spheres $\Sph$ and $\Sthree$. Steps 4 and 5 are described for $N\in\{11,13,14,15,16\}$ points on $\Sph$. For the points on $\Sthree$, these two steps are replaced by the argument of Section~\ref{sec:localS3}. Each step involves explicit constants $c_1,\ldots,c_5$ that depend on $N$. Steps 1 to 3 and parts of Step 5 are computer-assisted, whereas Step 4 and all other arguments are analytic.

\subsubsection{Step 1: Separation}\label{sec:step1}

The first step shows that there exists a constant $c_1<1$ such that the points of the minimizer $X=(x_1,\ldots,x_N)$ satisfy $\ip{x_i}{x_j}<c_1$ for all $i\neq j$. This separation of the points is needed because the function $\varphi$ and its derivatives are unbounded near $t=1$. With the constant $c_1$ in hand, all later steps only involve inner products in the interval $[-1,c_1]$, on which $\varphi$ and its derivatives are bounded.

\subsubsection{Step 2: Exclusion}\label{sec:step2}

By Step 1, the minimizer $X$ belongs to the set of all configurations $Y=(y_1,\ldots,y_N)$ with $\ip{y_i}{y_j}<c_1$ for all $i\neq j$. In the second step, this set is covered by finitely many classes, each of which is defined by inequalities for the inner products $\ip{y_i}{y_j}$. One of these classes, which we denote by $\cC_*$, contains $X_N^*$. For $N\in\{6,10\}$, there are two such classes, one for each of the configurations $X_N^P$ and $X_N^Q$. For every other class $\cC$, we show that $E(Y)>E(Z)$ for all $Y\in\cC$, where $Z\in\cC_*$ is an explicit configuration that does not depend on $\cC$. Since $X$ is a minimizer, it does not belong to such a class $\cC$, and hence $X\in\cC_*$. For $N\in\{15,16\}$, we show the inequality $E(Y)>E(Z)$ only for those $Y\in\cC$ that are critical points of $E$. This suffices, because every minimizer of $E$ is a critical point of $E$ (see Section~\ref{sec:critical}).

\subsubsection{Step 3: Localization}\label{sec:step3}

A lower bound for $E$ on the class $\cC_*$ cannot exceed the minimal energy, since $\cC_*$ contains the minimizer $X$. The third step therefore uses a bound of the form
\begin{equation}\label{eq:slackbound}
 E(Y)\geq e+\lambda(Y),\quad Y\in\cC_*,
\end{equation}
where the number $e$ is slightly smaller than the minimal energy and where $\lambda(Y)\geq0$ is called the \emph{slack} of the bound at the configuration $Y$. For the minimizer $X$, this bound gives $\lambda(X)\leq E(X)-e$, i.e., the slack at $X$ is small. On the other hand, the slack at a configuration $Y\in\cC_*$ is bounded from below by a \emph{penalty}. Specifically, the points of $Y$ can be labeled as $y_1,\ldots,y_N$ so that
\begin{equation}\label{eq:penaltybound}
 \lambda(Y)\geq\sum_{i<j}\omega_{ij}\big(\ip{y_i}{y_j}\big),
\end{equation}
where every $\omega_{ij}$ is a polynomial that is nonnegative on $[-1,1]$ and whose zeros in $[-1,1]$ form a finite set $V_{ij}$. The set $V_{ij}$ consists of inner products of $X_N^*$ or, for $N\in\{11,13,15,16\}$, of approximations of these inner products. Together, these two facts show that the points of $X$ can be labeled such that
$$
 \operatorname{dist}(\ip{x_i}{x_j},V_{ij})\leq c_2,\quad i\neq j,
$$
with a small constant $c_2$. For $N=14$, a different lower bound for the slack leads to the same conclusion.

\subsubsection{Step 4: Rigidity}\label{sec:step4}

With the fourth step, we pass from the global part of the proof to its local part. The first three steps concern the inner products of the minimizer $X$, which determine $X$ only up to an orthogonal transformation. For $N\in\{11,13,14,15,16\}$ points on $\Sph$, the local part is a Taylor expansion of the energy, and it requires that the configurations near $X_N^*$ are described by finitely many real parameters. For this purpose, we fix a reference configuration $X^\circ$, namely $X^\circ=X_{14}^*$ for $N=14$ and a numerical approximation of the minimizer for $N\in\{11,13,15,16\}$. Further, we fix a Euclidean vector space $W$ of dimension $2N-3$ and a smooth map $w\mapsto Y(w)$ from a neighborhood of $0$ in $W$ to $(\Sph)^N$ with $Y(0)=X^\circ$. The fourth step shows that the localization of Step 3 has the following consequence:
\begin{equation}\label{eq:step4}
 \text{the minimizer $X$ is congruent to $Y(w)$ for some $w\in W$ with $\norm w\leq c_3$.}
\end{equation}
This is a rigidity statement, i.e., a quantitative form of the fact that the inner products of a configuration determine the configuration up to an orthogonal transformation. More precisely, if the inner products of $X$ are close to those of $X^\circ$, then $X$ is close to $X^\circ$ after a suitable orthogonal transformation. The arguments that lead to \eqref{eq:step4} are different for $N\in\{11,13,15,16\}$ and $N=14$ and are given in Sections~\ref{sec:eleven} and~\ref{sec:fourteen}. By \eqref{eq:step4}, it suffices to study the function $w\mapsto E(Y(w))$ on the ball $\{w\in W:\norm w\leq c_3\}$, which is the content of Step 5.

\subsubsection{Step 5: Uniqueness}\label{sec:step5}

In the last step, we establish the inequality
\begin{equation}\label{eq:step5}
 E(Y(w))-E(X^\circ)\geq c_4\norm w^2-c_5\norm w,\quad w\in W,\quad\norm w\leq c_3,
\end{equation}
with constants $c_4>0$ and $c_5\geq0$. This inequality results from a lower bound for the Hessian of the function $w\mapsto E(Y(w))$ at $w=0$ and from bounds for the terms of order three and four of its Taylor expansion. This requires that the constants $c_2$ and $c_3$ of Steps 3 and 4 are so small that the Hessian dominates the terms of higher order.

\subsection{Completion of the proof on \texorpdfstring{$\Sph$}{S2}}\label{sec:completion}

We now show how Steps 4 and 5 complete the proof for $N\in\{11,13,14,15,16\}$. The argument depends on whether the reference configuration $X^\circ$ is a critical point of $E$.

For $N=14$, the reference configuration $X^\circ=X_{14}^*$ is a critical point of $E$, and we have $c_5=0$. By Step 4, the minimizer $X$ is congruent to $Y(w)$ for some $w\in W$ with $\norm w\leq c_3$. Since $X$ is a minimizer, we have $E(Y(w))=E(X)\leq E(X^\circ)$, and the inequality \eqref{eq:step5} gives $c_4\norm w^2\leq0$. Hence, we have $w=0$, i.e., $X$ is congruent to $Y(0)=X_{14}^*$.

For $N\in\{11,13,15,16\}$, the reference configuration $X^\circ$ is a critical point of $E$ only up to small errors, which leads to a small constant $c_5>0$. In this case, Step 4 and the inequality $E(Y(w))=E(X)\leq E(X^\circ)$ give $c_4\norm w^2-c_5\norm w\leq0$, i.e., $\norm w\leq c_5/c_4$. Moreover, the lower bound for the Hessian shows that the function $w\mapsto E(Y(w))$ is strictly convex on a ball around $w=0$ that contains all $w\in W$ with $\norm w\leq c_5/c_4$. Hence, this function has at most one minimizer on this ball, which implies that the minimizer $X$ is unique up to congruence.

\subsection{The local part on \texorpdfstring{$\Sthree$}{S3}}\label{sec:localS3}

For $N\in\{6,7,10\}$ points on $\Sthree$, Steps 1 to 3 are carried out as on $\Sph$, and only the local part of the proof of Theorem~\ref{thm:sthree} is different, which we describe now.

We call $G(X)=(\ip{x_i}{x_j})_{i,j=1}^N$ the \emph{Gram matrix} of a configuration $X=(x_1,\ldots,x_N)$. On $\Sthree$, the Gram matrices of the configurations $X_N^*$ are known exactly, and the local part is carried out in terms of Gram matrices, without a reference configuration and without coordinates. By Step 3, after a suitable labeling of its points, the Gram matrix $G(X)$ of the minimizer $X$ lies in a small neighborhood $\cU$ of $G(X_N^*)$, where $X_N^*$ stands for one of the configurations $X_N^P$ and $X_N^Q$ if $N\in\{6,10\}$. In place of Step 5, we establish for $N\in\{6,7,10\}$ the inequality
\begin{equation}\label{eq:step5S3}
 E(Y)-E(X_N^*)\geq c_4\norm{G(Y)-G(X_N^*)}_F^2\quad\text{for all $Y$ with }G(Y)\in\cU,
\end{equation}
with a constant $c_4>0$, where $\norm{\cdot}_F$ denotes the Frobenius norm. Since $E(X)\leq E(X_N^*)$, the inequality \eqref{eq:step5S3} gives $G(X)=G(X_N^*)$. In place of Step 4, rigidity is then needed only in its exact form, i.e., two configurations with the same Gram matrix are congruent. This follows from the fact that two real matrices $A$ and $B$ of the same size with $A^{\mathsf T}A=B^{\mathsf T}B$ satisfy $A=UB$ for an orthogonal matrix $U$ \cite[Section~7.3]{HJ13}. Hence, the minimizer $X$ is congruent to $X_N^*$.

For $N=9$, no inequality of the form \eqref{eq:step5S3} holds, and Steps 3 to 5 are replaced by a single bound of the form \eqref{eq:slackbound} with $e=E(X_9^*)$ (see Section~\ref{sec:others}).

\section{Energy bounds}\label{sec:bounds}

In this section, we describe the two bounds on which the computer-assisted parts of the proofs rely.

\subsection{Linear programming bounds}\label{sec:lp}

The bound in Step 1 is a linear programming bound. Such bounds were introduced by Delsarte \cite{Del73} in coding theory and extended to spherical codes by Delsarte, Goethals and Seidel \cite{DGS77}. Yudin \cite{Yud93} showed how to use them to bound potential energy from below, and they are an important tool in the proof of universal optimality by the first author and Kumar \cite{CohK07}.

For $k\geq0$, let $L_k$ denote the Legendre polynomial of degree $k$ if $d=2$, and the Chebyshev polynomial of the second kind of degree $k$ if $d=3$. By a theorem of Schoenberg \cite{Schoe42}, these polynomials are positive definite on $\Sd$, i.e., we have $\sum_{i,j=1}^NL_k(\ip{x_i}{x_j})\geq0$ for all points $x_1,\ldots,x_N\in\Sd$ and every $k\geq0$. Hence, for every polynomial $f=\sum_{k=0}^\nu f_kL_k$ with coefficients $f_1,\ldots,f_\nu\geq0$, it holds that every configuration $X=(x_1,\ldots,x_N)$ of points of $\Sd$ satisfies
\begin{equation}\label{eq:lp}
 E(X)\geq e+\sum_{i<j}(\varphi-f)\big(\ip{x_i}{x_j}\big),\quad e=\frac{N^2f_0-Nf(1)}{2}.
\end{equation}
Step 1 uses the bound \eqref{eq:lp} with a polynomial $f$ and a constant $c_1<1$ such that
$$
\begin{aligned}
 \varphi(t)-f(t)&\geq0,\quad t\in[-1,1),\\
 \varphi(t)-f(t)&>E(Z)-e,\quad t\in[c_1,1),
\end{aligned}
$$
where $Z$ is an explicit configuration. For the minimizer $X$, the bound \eqref{eq:lp} and the inequality $E(X)\leq E(Z)$ give $\sum_{i<j}(\varphi-f)(\ip{x_i}{x_j})\leq E(Z)-e$. Since every term of this sum is nonnegative, it follows that $\ip{x_i}{x_j}<c_1$ for all $i\neq j$.

\subsection{Three-point bounds with types}\label{sec:typed}

The bounds of Steps 2 and 3 build on the semidefinite programming bounds based on triples of points of Schrijver \cite{Schr05} and of Bachoc and Vallentin \cite{BV08}. The first author and Woo \cite{CW} developed the corresponding three-point bounds for energy minimization. We use a variant of these bounds in which the points of a configuration have types.

For $x,y,z\in\Sd$ we write $u=\ip xy$, $v=\ip xz$ and $t=\ip yz$. We define the polynomials $Q_k$ in the variables $u,v,t$ by $Q_0=1$, $Q_1=t-uv$ and, for $k\geq2$, by the recursion
$$
\begin{aligned}
 Q_k&=2(t-uv)\,Q_{k-1}-(1-u^2)(1-v^2)\,Q_{k-2}&&\text{if }d=2,\\
 k\,Q_k&=(2k-1)(t-uv)\,Q_{k-1}-(k-1)(1-u^2)(1-v^2)\,Q_{k-2}&&\text{if }d=3.
\end{aligned}
$$
These are the polynomials $Q_k^{n-1}$ of Bachoc and Vallentin \cite[Theorem~3.2]{BV08} for $n=d+1$. Further, we let $T_i$ denote the Chebyshev polynomial of the first kind of degree $i$. The lower bound for the energy on which Steps 2 and 3 rely is stated in Proposition~\ref{prop:typed} below, and its statement requires the following two definitions.

\begin{definition}\label{def:typed}
Let $S$ be a finite set, whose elements we call \emph{types}, and let $(n_\ell)_{\ell\in S}$ be positive integers with $\sum_{\ell\in S}n_\ell=N$.
\begin{enumerate}
\item A \emph{typed configuration} is a configuration $X$ of $N$ points together with a map $\sigma:X\to S$ such that, for every $\ell\in S$, exactly $n_\ell$ points $x\in X$ have the type $\sigma(x)=\ell$.
\item Let $\nu\geq0$ be an integer and, for all $\ell\in S$ and $k\in\{0,\ldots,\nu\}$, let $F^{\ell,k}$ be a real symmetric positive semidefinite matrix whose rows and columns are indexed by $S\times\{0,\ldots,\nu-k\}$. For a typed configuration $X$ and a point $x\in X$ of type $\ell$, the \emph{kernel} $K_x:X\times X\to\R$ is defined by
$$
 K_x(y,z)=\sum_{k=0}^{\nu}\sum_{i,j=0}^{\nu-k}F^{\ell,k}_{(\sigma(y),i),(\sigma(z),j)}\,T_i(u)\,T_j(v)\,Q_k(u,v,t),
$$
where $u=\ip xy$, $v=\ip xz$ and $t=\ip yz$.
\end{enumerate}
\end{definition}

All three-point bounds of this paper rest on the following positivity property of the kernels of Definition~\ref{def:typed}: for every typed configuration $X$, we have
\begin{equation}\label{eq:positivity}
 \sum_{y,z\in X}K_x(y,z)\geq0,\quad x\in X,
\end{equation}
where $y$ and $z$ range over all points of $X$. This property extends \cite[Corollary~3.5]{BV08} to points of several types, and its proof is similar. In order to derive a lower bound for the energy from \eqref{eq:positivity}, we express the energy in terms of the kernels $K_x$, which leads to the following definition.

\needspace{11\baselineskip}
\begin{definition}\label{def:certificate}
A \emph{certificate} of degree $2\nu$ is a triple $(e,F,\lambda)$ that consists of a number $e\in\R$, of a family $F=(F^{\ell,k})$ of matrices as in Definition~\ref{def:typed} and of a function $\lambda:S^3\times[-1,1]^3\to\R$ such that every typed configuration $X$ satisfies
\begin{equation}\label{eq:identity}
 E(X)-e=\sum_{T}\lambda_T+\sum_{x\in X}\sum_{y,z\in X}K_x(y,z).
\end{equation}
Here, $T$ runs over the sets of three distinct points of $X$, and for $T=\{x,y,z\}$ we write
$$
 \lambda_T=\lambda\big(\sigma(x),\sigma(y),\sigma(z),\ip xy,\ip xz,\ip yz\big),
$$
which is required to have the same value for each of the six ways of assigning the names $x,y,z$ to the three points of $T$. The number $\lambda_T$ is called the \emph{slack} of the certificate at the triple $T$.
\end{definition}

By the positivity property \eqref{eq:positivity}, the double sum on the right-hand side of the identity \eqref{eq:identity} is nonnegative. Hence, a certificate bounds the energy of a typed configuration from below by the number $e$ plus the sum of its slacks, which is the content of the following statement.

\begin{proposition}\label{prop:typed}
Let $X$ be a typed configuration. Then every certificate satisfies $E(X)\geq e+\sum_{T}\lambda_T$. In particular, if $\lambda_T\geq0$ for all triples $T$ of $X$, then $E(X)\geq e$.
\end{proposition}

For a single type, Proposition~\ref{prop:typed} is a variant of the three-point bound of the first author and Woo \cite[Theorem~7]{CW}. Two features make it suitable for bounding the energy $E$ on a class of configurations. First, points that play a special role in the class can be assigned a type of their own, so that the bound treats them differently. Second, the slack has to be nonnegative only at those triples that occur in the class. In Section~\ref{sec:eleven}, every point has its own type, and in Section~\ref{sec:fourteen}, two nearly antipodal points share one type and the remaining twelve points share a second type.

\section{Eleven and thirteen points}\label{sec:eleven}

In this section, we outline the proof of Theorem~\ref{thm:main} for $N\in\{11,13\}$ along the five steps described in Section~\ref{sec:steps}. The proofs for eleven and for thirteen points have the same structure and differ mainly in their constants. Throughout, we fix $N\in\{11,13\}$ and set $\tilde E=40.59645051$ and $\theta=-2/25$ if $N=11$, and $\tilde E=58.853230612$ and $\theta=1/10$ if $N=13$.

\subsection{Separation and exclusion}

We start with an upper bound for the minimal energy and with the separation of the points. First, we show that there exists a configuration $\tilde X$ with rational coordinates such that $E(\tilde X)\leq\tilde E$, so that every minimizer $X$ satisfies $E(X)\leq\tilde E$. Moreover, the linear programming bound \eqref{eq:lp} gives a constant $c_1<1$ such that every configuration $X$ with $E(X)\leq\tilde E$ satisfies $\ip{x_i}{x_j}<c_1$ for all $i\neq j$. The proofs of the latter two statements are computer-assisted.

The classes of configurations of Step 2 are defined by graphs, which is reminiscent of the contact graphs in the solution of the Tammes problem for thirteen and fourteen points by Musin and Tarasov \cite{MT12,MT15}. Let $g$ be a graph on $\{0,\ldots,k-1\}$. We say that distinct points $y_0,\ldots,y_{k-1}\in\Sph$ have the \emph{pattern} $g$ if
$$
\begin{aligned}
 \ip{y_i}{y_j}&\geq\theta,\quad\text{for every edge }\{i,j\}\text{ of }g,\\
 \ip{y_i}{y_j}&\leq\theta,\quad\text{for every other pair }\{i,j\}.
\end{aligned}
$$
For the configuration $\tilde X$, the pairs of points with inner product at least $\theta$ are the edges of its convex hull. We fix a labeling $\tilde x_0,\ldots,\tilde x_{N-1}$ of the points of $\tilde X$, denote by $g_*$ the graph on $\{0,\ldots,N-1\}$ whose edges are these pairs (see Figures~\ref{fig:eleven} and~\ref{fig:thirteen}), and let $\tau_{ij}$, $0\leq i<j\leq N-1$, be rational approximations of the inner products $\ip{\tilde x_i}{\tilde x_j}$.

Step 2 is computer-assisted and has two parts. The first part is based on a graph-theoretical argument. Typed three-point bounds show that certain graphs cannot occur as the pattern of points of a configuration $X$ with $E(X)\leq\tilde E$. A computer search then shows that, up to a relabeling of the vertices, there are only three graphs on $N$ vertices for $N=11$ and nine graphs for $N=13$ that contain none of these graphs as an induced subgraph, and $g_*$ is one of them. Hence, the points of every configuration $X$ with $E(X)\leq\tilde E$ have one of these patterns after a suitable labeling. In the second part, typed three-point bounds in which every point has its own type show that the points of such a configuration $X$ have a labeling $x_0,\ldots,x_{N-1}$ with
\begin{equation}\label{eq:box}
 \abs{\ip{x_i}{x_j}-\tau_{ij}}\leq\frac1{10},\quad0\leq i<j\leq N-1.
\end{equation}
It follows that the class $\cC_*$ of Step 2 consists of all configurations whose points have a labeling satisfying \eqref{eq:box}.

\subsection{Localization}\label{sec:loc11}

The third step replaces the bound $1/10$ in \eqref{eq:box} by a much smaller constant $c_2$, which is the content of the following statement.

\begin{proposition}\label{prop:penalty}
There exists a constant $c_2>0$ such that, for every configuration $X$ with $E(X)\leq\tilde E$ and every labeling $x_0,\ldots,x_{N-1}$ of its points satisfying \eqref{eq:box}, we have
$$
 \sum_{i<j}\big(\ip{x_i}{x_j}-\tau_{ij}\big)^2<c_2^2.
$$
\end{proposition}

In particular, we have $\abs{\ip{x_i}{x_j}-\tau_{ij}}<c_2$ for all $i<j$, which gives the content of Step 3 as outlined in Section~\ref{sec:step3} with the sets $V_{ij}=\{\tau_{ij}\}$. The proof of Proposition~\ref{prop:penalty} is computer-assisted and is based on a certificate in which every point has its own type. For a constant $\beta>0$, the sum of the slacks of this certificate is bounded from below as in \eqref{eq:penaltybound}, with the penalties $\omega_{ij}(t)=\beta(t-\tau_{ij})^2$, so that Proposition~\ref{prop:typed} gives
\begin{equation}\label{eq:penalty}
 E(X)-\beta\sum_{i<j}\big(\ip{x_i}{x_j}-\tau_{ij}\big)^2\geq e.
\end{equation}
The value $e$ of the certificate is only slightly smaller than $\tilde E$. Since $E(X)\leq\tilde E$, the inequality \eqref{eq:penalty} gives Proposition~\ref{prop:penalty} for every constant $c_2$ with $c_2^2>(\tilde E-e)/\beta$, and this constant can be chosen much smaller than $1/10$.

\subsection{Rigidity and uniqueness}\label{sec:unique11}

The reference configuration $X^\circ$ of Section~\ref{sec:step4} is a configuration $p=(p_0,\ldots,p_{N-1})$ with rational coordinates, which arises from $\tilde X$ by Newton's method for the critical points of $E$. Up to errors of order $10^{-17}$, it lies on the sphere and is a critical point of $E$, and we treat $p$ as a configuration on the sphere. To describe the configurations near $p$, let $\mathcal T$ denote the space of all $x=(x_0,\ldots,x_{N-1})\in(\R^3)^{N}$ with
$$
\begin{aligned}
 \ip{p_i}{x_i}&=0,\quad i\in\{0,\ldots,N-1\},\\
 \sum_ip_i\times x_i&=0,
\end{aligned}
$$
and write $\abs x^2=\sum_i\norm{x_i}^2$. The first condition says that the vectors $x_i$ are tangential to the sphere at the points $p_i$, and the second condition excludes the infinitesimal rotations of $p$. For $v\in\mathcal T$ with $\norm{v_i}<1$ for all $i$, we define the configuration $y(v)\in(\Sph)^{N}$ by
$$
 y(v)_i=(1-\norm{v_i}^2)^{1/2}\,p_i+v_i,\quad i\in\{0,\ldots,N-1\}.
$$

Now let $X$ be a minimizer of $E$, and let $x_0,\ldots,x_{N-1}$ be a labeling of its points satisfying \eqref{eq:box}. By Proposition~\ref{prop:penalty}, the inner products of $X$ are close to those of $p$, and an elementary argument, which is based on the orthogonal Procrustes problem \cite{Schoe66}, shows that $X$ is then close to $p$ after a suitable orthogonal transformation. Specifically, there exist an orthogonal matrix $U$ and $v\in\mathcal T$ such that
\begin{equation}\label{eq:rigid11}
 (Ux_i)_i=y(v),\quad\abs v\leq c_3,
\end{equation}
where $c_3$ is a constant multiple of $c_2$. This is Step 4 with the vector space $W=\mathcal T$ and the map $Y(v)=y(v)$.

For Step 5, we use that $\varphi^{(4)}>0$. Together with Taylor's theorem, this inequality implies that $\varphi\geq P_{ij}$ on $[-1,1)$, where $P_{ij}$ denotes the Taylor polynomial of degree three of $\varphi$ at the point $\ip{p_i}{p_j}$, and therefore
\begin{equation}\label{eq:taylorbound}
 E(y(v))\geq\sum_{i<j}P_{ij}\big(\ip{y(v)_i}{y(v)_j}\big).
\end{equation}
Computer-assisted bounds show that the terms $Q$ and $C$ of order two and three of the Taylor expansion of the right-hand side of \eqref{eq:taylorbound} at $v=0$ satisfy
\begin{equation}\label{eq:QC}
 Q(x)\geq\kappa\abs x^2,\quad\abs{C(x)}\leq\gamma\abs x^3,\quad x\in\mathcal T,
\end{equation}
and that the sum of its terms of order at least four is bounded from below by $-\mu\abs v^4$ for $\abs v\leq c_3$, with constants $\kappa,\gamma,\mu>0$ such that $\kappa>\gamma c_3+\mu c_3^2$. Hence, the term of order two dominates the terms of higher order, and we obtain the inequality of Step 5 in the form
$$
 E(y(v))-E(p)\geq c_4\abs v^2-c_5\abs v,\quad v\in\mathcal T,\quad\abs v\leq c_3,
$$
with $c_4>0$.

As described in Section~\ref{sec:completion}, it follows that there exists a configuration \mbox{$z=(z_0,\ldots,z_{N-1})$} such that every minimizer $X$ of $E$ with a labeling $x_0,\ldots,x_{N-1}$ satisfying \eqref{eq:box} is of the form $x_i=Uz_i$ for an orthogonal matrix $U$.

\subsection{The minimizer and its symmetry}

Since every minimizer $X$ of $E$ satisfies $E(X)\leq\tilde E$, its points have a labeling satisfying \eqref{eq:box}. Hence, every minimizer is congruent to the configuration $z$ of Section~\ref{sec:unique11}. The coordinates of $z$ differ by at most $10^{-10}$ from those of the configuration $X_0\in(\R^3)^{N}$ that arises from $p$ when its coordinates are rounded to $15$ decimal places (see \cite{Cert11,Cert13}), and we have $\tilde E-10^{-6}<E(z)\leq\tilde E$.

Finally, we determine the symmetry group of $z$ and show that $z$ is congruent to the configuration $X_N^*$ of Section~\ref{sec:configS2}. Recall that every labeling of the points of a minimizer that satisfies \eqref{eq:box} agrees with $z$ up to an orthogonal transformation. Hence, the elements of the symmetry group of $z$ correspond to the permutations $\sigma$ of $\{0,\ldots,N-1\}$ for which $(z_{\sigma(i)})_i$ is again a labeling satisfying \eqref{eq:box}. A comparison of the inner products of $X_0$ shows that there are exactly four such permutations. They correspond to the identity, to the reflections in two orthogonal planes, and to the rotation by the angle $\pi$ about the line in which these planes intersect. Hence, the symmetry group of $z$ is the Klein four-group, and in coordinates in which the two planes are $x=0$ and $y=0$, we have $z=X_{N}(q)$ for some $q\in\mathcal Q_N$. Since $q_N^*$ minimizes the function $q\mapsto E(X_N(q))$ on $\mathcal Q_N$, we obtain $E(X_N^*)\leq E(z)$, so that $X_N^*$ is a minimizer of $E$ and therefore congruent to $z$. This completes the proof of Theorem~\ref{thm:main} for $N\in\{11,13\}$.

\section{Fourteen points}\label{sec:fourteen}

In this section, we outline the proof of Theorem~\ref{thm:main} for $N=14$ along the five steps of Section~\ref{sec:steps}. Throughout, we fix $N=14$ and write $E^*=E(X_{14}^*)$ and $q^*=q_{14}^*$.

\subsection{The candidate}\label{sec:candidate}

A computer-assisted enclosure shows that the derivative of the map $q\mapsto E(X_{14}(q))$ has exactly one zero $q_{14}^*$ in a small explicit interval around $0.45537$ (see \cite{Cert14}). Since $q_{14}^*$ is a critical point of the map $q\mapsto E(X_{14}(q))$, the principle of symmetric criticality \cite{Palais79}, applied to the action of the symmetry group $D_{6d}$ of $X_{14}^*$ on $(\Sph)^{14}$, implies that $X_{14}^*$ is a critical point of $E$ on $(\Sph)^{14}$.

We assign the type $P$ to the two poles of $X_{14}^*$ and the type $R$ to the twelve vertices of its hexagons. For types $\ell,\ell'\in\{P,R\}$, let $V_{\ell\ell'}$ denote the set of the inner products of all pairs of distinct points of $X_{14}^*$ with the types $\ell$ and $\ell'$, so that $V_{PP}=\{-1\}$ and $V_{PR}=\{q^*,-q^*\}$, and the set $V_{RR}$ has six elements.

\subsection{Separation, exclusion and localization}

For a configuration $X$, we write $m(X)=\min_{i\neq j}\ip{x_i}{x_j}$ and $M(X)=\max_{i\neq j}\ip{x_i}{x_j}$. Computer-assisted bounds similar to Proposition~\ref{prop:typed} show that there exists a constant $c_1<1$ such that every configuration $X$ with $M(X)\geq c_1$ or $m(X)\geq-0.99$ satisfies $E(X)>E^*$. Hence, Step 1 holds with this constant $c_1$, and the class $\cC_*$ of Step 2 consists of all configurations $X$ with $m(X)\leq-0.99$ and $M(X)\leq c_1$, i.e., of the configurations that contain two nearly antipodal points and no two close points.

For a configuration $X\in\cC_*$, we fix two points $A,B\in X$ with $\ip AB=m(X)$. In analogy to the poles and the vertices of the hexagons of $X_{14}^*$, we assign the type $P$ to these two points and the type $R$ to the other twelve points, and we denote by $\sigma(x)\in\{P,R\}$ the type of $x\in X$. The following statement is Step 3 with the sets $V_{\sigma(x)\sigma(y)}$.

\begin{proposition}\label{prop:cap}
There exists a constant $c_2>0$ such that every configuration $X\in\cC_*$ with $\operatorname{dist}(\ip xy,V_{\sigma(x)\sigma(y)})\geq c_2$ for some distinct $x,y\in X$ satisfies $E(X)>E^*$.
\end{proposition}

The proof of Proposition~\ref{prop:cap} is computer-assisted and uses a three-point bound as in Proposition~\ref{prop:typed} with the types $P$ and $R$.

\subsection{Rigidity and uniqueness}

The reference configuration $X^\circ$ of Section~\ref{sec:step4} is $X_{14}^*$, and the vector space $W$ is $\R^{25}$ with the Euclidean norm $\abs\cdot$. The configurations near $X_{14}^*$ are described by vectors in $\R^{25}$ as follows. We call $z$ the \emph{height} and $\alpha$ the \emph{azimuth} of a point $(\rho\cos\alpha,\rho\sin\alpha,z)\in\Sph$ with $\rho>0$. After an orthogonal transformation, a configuration near $X_{14}^*$ contains the point $(0,0,1)$ and a point with the azimuth zero, and it is described by the vector $\zeta\in\R^{25}$ that consists of the first two coordinates of the point near $(0,0,-1)$, of the heights of the twelve other points and of the azimuths of eleven of them. Let $X(\zeta)$ denote the configuration with the vector $\zeta$, and let $\zeta^*$ be the vector with $X(\zeta^*)=X_{14}^*$.

Now let $X$ be a configuration with $E(X)\leq E^*$. By Steps 1 to 3, we have $X\in\cC_*$, and every inner product $\ip xy$ of two distinct points $x,y\in X$ differs from an element of $V_{\sigma(x)\sigma(y)}$ by less than $c_2$. In coordinates with $A=(0,0,1)$, an elementary argument based on these bounds shows that six of the twelve points of type $R$ have heights close to $q^*$ and six have heights close to $-q^*$, and that these twelve points are, up to errors of order $c_2$, the vertices of two regular hexagons, which are rotated by $\pi/6$ relative to one another. It follows that $X$ is congruent to $X(\zeta^*+D)$ for some $D\in\R^{25}$ with $\abs D\leq c_3$, where $c_3$ is a constant multiple of $c_2$. This is Step 4 with the map $Y(w)=X(\zeta^*+w)$.

For Step 5, let $Q(D)$ and $C(D)$ denote the terms of order two and three of the Taylor expansion of the function $D\mapsto E(X(\zeta^*+D))$ at $D=0$, and let $R(D)$ denote its remainder of order four. Computer-assisted bounds show that there exist constants $\kappa,\gamma,\mu>0$ with $\kappa>\gamma c_3+\mu c_3^2$ such that
$$
 Q(D)\geq\kappa\abs D^2,\quad\abs{C(D)}\leq\gamma\abs D^3,\quad\abs{R(D)}\leq\mu\abs D^4
$$
for all $D\in\R^{25}$ with $\abs D\leq c_3$. Since $X_{14}^*$ is a critical point of $E$, the term of order one of the Taylor expansion vanishes, and we obtain
$$
 E(X)-E^*\geq\abs D^2\big(\kappa-\gamma\abs D-\mu\abs D^2\big)\geq c_4\abs D^2,
$$
where $c_4=\kappa-\gamma c_3-\mu c_3^2>0$. This is the inequality of Step 5 with $c_5=0$. Since $E(X)\leq E^*$, it follows that $D=0$, i.e., $X$ is congruent to $X_{14}^*$, which proves Theorem~\ref{thm:main} for $N=14$.

\section{Fifteen and sixteen points}\label{sec:fifteen}

In this section, we outline the proof of Theorem~\ref{thm:main} for $N\in\{15,16\}$ along the five steps of Section~\ref{sec:steps}. The proof has the same structure as the proof for eleven and thirteen points in Section~\ref{sec:eleven}, but the number of graphs that have to be considered in Step 2 is much larger. Two additional arguments reduce the number of certificates. The first argument uses that every minimizer of $E$ is a critical point of $E$. The second argument uses that the vertices of the graphs of Step 2 are points of the sphere. If we represent every edge by the arc of a great circle between its two vertices, then two of these arcs without a common end point intersect only in exceptional cases, which restricts the graphs that can occur. Throughout, we fix $N\in\{15,16\}$ and set $\theta=1/5$ if $N=15$ and $\theta=3/10$ if $N=16$.

\subsection{Energy bounds for critical points}\label{sec:critical}

Let $X=(x_0,\ldots,x_{N-1})$ be a critical point of $E$ on $(\Sph)^N$, and write $t_{ij}=\ip{x_i}{x_j}$. Then the tangential part of the gradient of $E$ vanishes at every point of $X$, i.e., we have
$$
 \sum_{k\neq i}\varphi'(t_{ik})\,(x_k-t_{ik}x_i)=0,\quad i\in\{0,\ldots,N-1\}.
$$
Taking the inner product of both sides of this identity with $x_j$ for $j\neq i$, we obtain
\begin{equation}\label{eq:equilibrium}
 \sum_{k\neq i}\varphi'(t_{ik})\,(t_{jk}-t_{ij}t_{ik})=0,\quad i\neq j.
\end{equation}
Every term of this sum depends only on the inner products of the three points $x_i,x_j,x_k$. The same holds for the slacks $\lambda_T$ in the identity \eqref{eq:identity} of a three-point bound. Hence, we can add multiples of the identities \eqref{eq:equilibrium} to the right-hand side of \eqref{eq:identity}. For a critical point of $E$, this does not change the value of the right-hand side, but it gives more freedom in the choice of the slacks $\lambda_T$ and therefore leads to stronger lower bounds for the energy. Specifically, let $S$ be a set of types as in Definition~\ref{def:typed}, and let $h_{\ell\ell'}:[-1,1)\to\R$, $\ell,\ell'\in S$, be arbitrary functions, which we call \emph{multipliers}. For a typed configuration $X$, a point $x\in X$ and $y,z\in X\setminus\{x\}$, we define
$$
 M_x(y,z)=h_{\sigma(x)\sigma(y)}(u)\,\varphi'(v)\,(t-uv),\quad u=\ip xy,\ v=\ip xz,\ t=\ip yz.
$$
By \eqref{eq:equilibrium}, the sum of $M_x(y,z)$ over all $z\in X\setminus\{x\}$ vanishes if $X$ is a critical point of $E$. Together with the positivity property \eqref{eq:positivity}, this gives the following analogue of Proposition~\ref{prop:typed}.

\begin{proposition}\label{prop:critical}
Let $e\in\R$, let $K_x$ be kernels as in Definition~\ref{def:typed}, let $\lambda_T$ be as in Definition~\ref{def:certificate}, and suppose that there exist multipliers such that every typed configuration $X$ satisfies
\begin{equation}\label{eq:identitycrit}
 E(X)-e=\sum_T\lambda_T+\sum_{x\in X}\sum_{y,z\in X}K_x(y,z)+\sum_{x\in X}\sum_{y,z\in X\setminus\{x\}}M_x(y,z).
\end{equation}
Then every typed configuration $X$ that is a critical point of $E$ satisfies $E(X)\geq e+\sum_T\lambda_T$.
\end{proposition}

The bound of Proposition~\ref{prop:critical} holds only for critical points of $E$. This suffices for our purpose, since every minimizer of $E$ is a critical point of $E$.

The identities \eqref{eq:equilibrium} are also used in Step 1. Let $X$ be a minimizer of $E$. As described in Section~\ref{sec:lp}, the linear programming bound \eqref{eq:lp} gives a constant $c_1<1$ with $t_{ij}<c_1$ for all $i\neq j$, but this constant is too large for the later steps. To obtain a smaller constant, we fix $i\neq j$ and write the energy of $X$ as

$$
 E(X)=\varphi(t_{ij})+\sum_{k\notin\{i,j\}}\big(\varphi(t_{ik})+\varphi(t_{jk})\big)+\sum_{\substack{k<l\\k,l\notin\{i,j\}}}\varphi(t_{kl}).
$$
We bound the last sum, which is the energy of the $N-2$ points $x_k$ with $k\notin\{i,j\}$, from below by a linear programming bound. Moreover, we add a multiple of the sum of the identity \eqref{eq:equilibrium} for the pair $(i,j)$ and the identity \eqref{eq:equilibrium} for the pair $(j,i)$. We obtain a lower bound for $E(X)$ that involves only the number $t_{ij}$ and the numbers $t_{ik}$ and $t_{jk}$ with $k\notin\{i,j\}$, and this lower bound exceeds the minimal energy if $t_{ij}$ is close to $c_1$. Hence, the constant $c_1$ can be replaced by a smaller one. In the same way, we obtain an open interval $J$ that contains $\theta$ and has the following property:

\begin{equation}\label{eq:gap}
 \text{if }\min\{t_{ik},t_{jk}\}\leq\theta\text{ for all }k\notin\{i,j\},\text{ then }t_{ij}\notin J.
\end{equation}

\subsection{The contact graph}\label{sec:contact}

As in Section~\ref{sec:eleven}, the classes of Step 2 are defined by graphs. For a minimizer $X$ of $E$, the \emph{contact graph} of $X$ is the graph on $\{0,\ldots,N-1\}$ in which two distinct vertices $i$ and $j$ are adjacent if $t_{ij}\geq\theta$. For an edge $\{i,j\}$ of this graph, let $A_{ij}\subset\Sph$ denote the shorter arc between $x_i$ and $x_j$ of the great circle through these two points. We say that two edges $\{i,j\}$ and $\{k,l\}$ without a common vertex \emph{cross} if $A_{ij}\cap A_{kl}\neq\emptyset$.

\begin{proposition}\label{prop:contact}
Let $N\in\{15,16\}$, and let $X$ be a minimizer of $E$ on $(\Sph)^N$. Then every vertex of the contact graph of $X$ has four, five or six neighbors. Moreover, the following holds.
\begin{enumerate}
\item If $N=15$, then every edge crosses at most one other edge, and if two edges cross, then their four vertices are pairwise adjacent.
\item If $N=16$, then no two edges cross. In particular, the contact graph is planar.
\end{enumerate}
\end{proposition}

The bounds for the number of neighbors and the property that the contact graph does not contain four pairwise adjacent vertices if $N=16$ have a computer-assisted proof and follow from Propositions~\ref{prop:typed} and~\ref{prop:critical}. The remaining part of the proof of Proposition~\ref{prop:contact} is an elementary argument on the inner products of four points of the sphere.

Next, we determine all graphs that can occur as the contact graph of a minimizer $X$ of $E$, up to a relabeling of the vertices. To do so, we construct these graphs by adding one vertex at a time, and we use Proposition~\ref{prop:contact} to restrict the possible neighbors of a new vertex. For $N=15$, suppose that the contact graph of some of the points of $X$ is already known. The arcs $A_{ij}$ of its edges divide the sphere into regions, and a new point $x_k$ lies in one of these regions. If $x_k$ is adjacent to one of the known points $x_i$ and if the edge $\{i,k\}$ does not cross a known edge, then $x_i$ lies on the boundary of this region. By Proposition~\ref{prop:contact}, the remaining case that $\{i,k\}$ crosses a known edge occurs only under restrictive conditions. For $N=16$, the arcs $A_{ij}$ form a plane graph, and Euler's formula shows that a contact graph with $m$ edges contains at least $2m-56$ triangles, whereas three-point bounds show that the number of triangles is at most $2m-55$. With these restrictions, a computer search shows that, up to a relabeling of the vertices, the contact graph of $X$ is one of $251\,095$ graphs for $N=15$ and one of $54\,425$ graphs for $N=16$.

Only one of these graphs is the contact graph of $X_N^*$. The other graphs define the classes $\cC\neq\cC_*$ of Step 2, i.e., we have to show that none of them is the contact graph of a minimizer of $E$. For most of these graphs, this follows from a lower bound for the energy that only involves polynomials of one variable. Let $I_{ij}\subset[-1,c_1]$, $i<j$, be intervals with $t_{ij}\in I_{ij}$, which are determined by the graph and by \eqref{eq:gap}, and let $Z^{(1)},\ldots,Z^{(5)}$ be real symmetric positive semidefinite matrices of order $N$. Since the matrices $(L_k(t_{ij}))_{i,j}$ are positive semidefinite, the Schur product theorem gives
\begin{equation}\label{eq:zonal}
 E(X)\geq-\sum_{k=1}^5\tr Z^{(k)}+\sum_{i<j}\min_{t\in I_{ij}}\Big(\varphi(t)-2\sum_{k=1}^5Z^{(k)}_{ij}L_k(t)\Big).
\end{equation}
This is a linear programming bound in which the coefficients of the polynomials depend on the pair of points. With \eqref{eq:zonal} and with typed three-point bounds, we exclude all graphs except for the contact graph of $X_N^*$, and we show in addition that the points of $X$ have a labeling with
\begin{equation}\label{eq:box1516}
 \ip{x_i}{x_j}\in I_{ij}^*,\quad0\leq i<j\leq N-1,
\end{equation}
where $I_{ij}^*$ are explicit intervals. Hence, the class $\cC_*$ of Step 2 consists of all configurations whose points have a labeling satisfying \eqref{eq:box1516}.

\subsection{Localization, rigidity and uniqueness}

Steps 3 to 5 are reminiscent of Steps 3 to 5 for eleven and thirteen points in Section~\ref{sec:eleven}, with the condition \eqref{eq:box1516} in place of \eqref{eq:box}. They show that the minimizer of $E$ is unique up to congruence.

\section{Six, seven and nine points on \texorpdfstring{$\Sthree$}{S3}}\label{sec:others}

In this section, we outline the proof of Theorem~\ref{thm:sthree} for six, seven and nine points. For six and for seven points, the proof is reminiscent of Steps 1 to 3 of Section~\ref{sec:steps} and of the local part of Section~\ref{sec:localS3}. The classes of Step 2 are defined by comparing the smallest inner products of a configuration with fixed thresholds, and the inequality \eqref{eq:step5S3} is proved analytically.

For nine points, we label the points of a configuration so that $\{x_1,x_2\}$ is a pair with the smallest inner product and $\{x_3,x_4\}$ is a pair with the smallest inner product among the remaining points. The class $\cC_*$ consists of the configurations in which the inner products $\ip{x_1}{x_2}$ and $\ip{x_3}{x_4}$ are close to $-1$ and the inner products of all other pairs of points are not. The configuration $X_9^*=Z_{5,4}$ is a degenerate critical point of $E$. This was observed numerically in \cite[Section~3.3]{BBCGKS09}, where the Hessian of $E$ at $X_9^*$ was found to have four zero eigenvalues in addition to the six that come from the rotations. To see the degeneracy directly, let $\vartheta_k=\frac{2\pi k}5$, and let $X_\epsilon$ denote the configuration that arises from $Z_{5,4}$ when the vertices $(\cos\vartheta_k,\sin\vartheta_k,0,0)$ of its pentagon are replaced by the points
$$
 (\cos\epsilon\cos\vartheta_k,\ \cos\epsilon\sin\vartheta_k,\ \sin\epsilon\cos2\vartheta_k,\ \sin\epsilon\sin2\vartheta_k),\quad k\in\{0,\ldots,4\}.
$$
A computation shows that $E(X_\epsilon)-E(X_9^*)$ is of order $\epsilon^4$, whereas $\norm{G(X_\epsilon)-G(X_9^*)}_F$ is of order $\epsilon$. Hence, no inequality of the form \eqref{eq:step5S3} holds. Instead, we use further bounds to exclude all configurations of the class $\cC_*$ outside a subset that contains $X_9^*$ and the configurations $X_\epsilon$ for small $\epsilon$. On this subset, we use a bound of the form $E(Y)\geq E(X_9^*)+\lambda(Y)$ that is sharp at $X_9^*$. The case of equality in this bound shows that a minimizer $X$ satisfies $x_2=-x_1$ and $x_4=-x_3$, and that its other five points are the vertices of a regular pentagon in the plane orthogonal to $x_1$ and $x_3$. From this, we obtain after a suitable labeling the identity $G(X)=G(X_9^*)$, which implies that $X$ is congruent to $X_9^*$.

\section{Ten points on \texorpdfstring{$\Sthree$}{S3}}\label{sec:ten}

In this section, we treat ten points on $\Sthree$ and outline the proofs of Theorem~\ref{thm:sthree} for $N=10$ and of Theorem~\ref{thm:riesz}. Throughout, $X$ denotes ten points of $\Sthree$ with the inner products $t_{ij}$, and we write $X^P=X_{10}^P$ and $X^Q=X_{10}^Q$. For a real number $s$, we define $\varphi_s:[-1,1)\to\R$ by
$$
 \varphi_s(t)=(2-2t)^{-s/2},
$$
so that $\norm{x-y}^{-s}=\varphi_s(\ip xy)$. Theorem~\ref{thm:sthree} states that if $N=10$, then for every configuration $X$ one has
\begin{equation}\label{eq:harmonic10}
 E(X)=\sum_{i<j}\varphi_2(t_{ij})\geq\frac{45}2,
\end{equation}
with equality if and only if $X$ is congruent to $X^P$ or to $X^Q$.

The proofs of Theorem~\ref{thm:riesz} for $-2<s<2$ and for $s>2$ in Sections~\ref{sec:sub} and~\ref{sec:super} have two stages. The first stage compares the Riesz energy $E_s$ with the harmonic energy $E$. The second stage combines this comparison with the lower bounds for the harmonic energy from the proof of \eqref{eq:harmonic10} to determine the minimizer of $E_s$. Both of these proofs use the following elementary statement on the sums of the powers of the numbers $1+t_{ij}$.

\begin{lemma}\label{lem:powersums}
Let $n\geq1$ be an integer. Among all $X\in(\Sthree)^{10}$, the sum $\sum_{i<j}(1+t_{ij})^n$ is minimal at $X^Q$ if $n\leq6$, and at $X^P$ if $n\geq7$.
\end{lemma}

For $n\leq3$, Lemma~\ref{lem:powersums} follows from the positive definiteness of the polynomials $L_1,L_2,L_3$ of Section~\ref{sec:lp}. For $n\geq4$, its proof is computer-assisted and uses three-point bounds as in \cite{CW}. The potentials $(1+t)^n$ were already studied in \cite[Section~5.3]{CW}, where the three-point bounds are found to be sharp for $X^Q$ if $3\leq n\leq6$ and for $X^P$ if $n\geq7$.

\subsection{The exponents \texorpdfstring{$-2<s<2$}{-2 < s < 2}}\label{sec:sub}

For $-2<s<2$, every energy $E_s$ is an integral over a family of energies $\Psi_a$, $0<a<1$, that does not depend on $s$, so that all these exponents can be treated at once. To define this family, we put
$$
 \psi_a(z)=\frac z{1-az}\quad\text{and}\quad\Psi_a(X)=\sum_{i<j}\psi_a\big(\tfrac12(1+t_{ij})\big).
$$
By Euler's integral representation of the hypergeometric function \cite[Theorem~2.2.1]{AAR99}, there exists a constant $B_s>0$ such that
\begin{equation}\label{eq:integral}
 E_s(X)-E_s(X^Q)=B_s\int_0^1a^{s/2}(1-a)^{-s/2}\,\big(\Psi_a(X)-\Psi_a(X^Q)\big)\,da.
\end{equation}
Since the factor $a^{s/2}(1-a)^{-s/2}$ is positive, the identity \eqref{eq:integral} shows that, in order to prove Theorem~\ref{thm:riesz}\textup{(i)}, it suffices to show that every configuration $X$ satisfies
\begin{equation}\label{eq:psigoal}
 \Psi_a(X)\geq\Psi_a(X^Q),\quad0<a<1,
\end{equation}
with strict inequality for some $a$ unless $X$ is congruent to $X^Q$.

As $a$ increases from $0$ to $1$, the function $\psi_a$ changes from the polynomial $z$ to the function $\frac z{1-z}$, which for $z=\frac12(1+t)$ is the harmonic potential $\varphi_2(t)$ up to a factor and an additive constant. Accordingly, small values of $a$ are treated with Lemma~\ref{lem:powersums} for $n\leq6$. For values of $a$ close to $1$, we also use the functions $\varphi_2$ and $\varphi_4=\varphi_2^2$, whose sums over the pairs of $X$ are $E(X)$ and $4E_4(X)$. This shows that, for a configuration $X$ with $t_{ij}\leq\frac12$ for all $i\neq j$, the inequalities \eqref{eq:psigoal} for all $0<a<1$ follow from the single inequality
\begin{equation}\label{eq:gate}
 \frac{55}8\Big(E(X)-\frac{45}2\Big)\geq4\,\big(E_4(X)-E_4(X^Q)\big)
\end{equation}
between the harmonic energy and the Riesz energy $E_4$, and that one of them is strict if \eqref{eq:gate} is strict.

In the second stage, which is computer-assisted, we verify \eqref{eq:gate}, with strict inequality unless $X$ is congruent to $X^Q$, or directly the inequality $E_s(X)>E_s(X^Q)$ for all configurations $X$. This verification uses the lower bounds for the harmonic energy from the proof of \eqref{eq:harmonic10} in Section~\ref{sec:harmonic10}. It follows that $X^Q$ is, up to congruence, the unique minimizer of $E_s$ for every $-2<s<2$, which proves Theorem~\ref{thm:riesz}\textup{(i)}.

\subsection{The exponent \texorpdfstring{$s=2$}{s = 2}}\label{sec:harmonic10}

We now outline the proof of the inequality \eqref{eq:harmonic10} and of its case of equality along the steps of Section~\ref{sec:strategy}.

For Step 1, the linear programming bound \eqref{eq:lp} gives a constant $c_1<1$ such that every configuration $X$ with $E(X)\leq\frac{45}2$ satisfies $\ip{x_i}{x_j}<c_1$ for all $i\neq j$. Neither of the two minimizers $X^P$ and $X^Q$ contains antipodal points, and the classes of Step 2 are therefore defined by the pairs of points with the smallest inner products. Specifically, for a configuration $X$, we consider the graph on the points of $X$ whose edges are the pairs of points with inner product at most $-39/50$. For $X^P$, this graph has no edges, and for $X^Q$, its edges are the diagonals of the two pentagons, which form two cycles of length five. Accordingly, Step 2 has two classes that are not excluded. The class $\cC_P$ consists of all configurations for which this graph has no edges. The class $\cC_Q$ consists of all configurations for which this graph is the union of two disjoint cycles of length five and in which $\ip xy\geq-17/50$ for all points $x$ and $y$ that belong to different cycles. All other configurations $X$ with $\ip{x_i}{x_j}<c_1$ for all $i\neq j$ are excluded by computer-assisted variants of the three-point bound of Proposition~\ref{prop:typed}. Hence, every configuration $X$ with $E(X)\leq\frac{45}2$ belongs to $\cC_P$ or to $\cC_Q$.

This completes Steps 1 and 2. In Step 3, we show that, after a suitable labeling, the Gram matrix of every configuration $X$ with $E(X)\leq\frac{45}2$ is close to the Gram matrix of $X^P$ or of $X^Q$, which is the content of the following statement.

\begin{proposition}\label{prop:close10}
There exists a constant $c_2>0$ such that the points of every configuration $X$ with $E(X)\leq\frac{45}2$ can be labeled so that
\begin{equation}\label{eq:close10}
 \norm{G(X)-G(X^*)}_F^2\leq2c_2^2\quad\text{for some }X^*\in\{X^P,X^Q\}.
\end{equation}
\end{proposition}

The proof of Proposition~\ref{prop:close10} is computer-assisted. On the classes $\cC_P$ and $\cC_Q$, it uses certificates for which the sum of the slacks is bounded from below by a penalty as in \eqref{eq:penaltybound}, with polynomials $\omega_{ij}$ that vanish at the inner products of $X^P$ and of $X^Q$, respectively.

As described in Section~\ref{sec:localS3}, Steps 4 and 5 are replaced by a different argument on $\Sthree$. In place of Step 5, we establish the inequality \eqref{eq:step5S3}, i.e., we show that there exists a constant $c_4>0$ such that, for $X^*\in\{X^P,X^Q\}$, every configuration $Y$ with $\norm{G(Y)-G(X^*)}_F^2\leq2c_2^2$ satisfies
\begin{equation}\label{eq:local10}
 E(Y)-\frac{45}2\geq c_4\norm{G(Y)-G(X^*)}_F^2.
\end{equation}
The proof of \eqref{eq:local10} is computer-assisted. It rests on the fact that $X^P$ and $X^Q$ are \emph{tight frames} \cite{BF03}, which means that the points $x_1^*,\ldots,x_{10}^*$ of $X^*$ satisfy $\sum_ix_i^*(x_i^*)^{\mathsf T}=\frac52I$, where $I$ denotes the identity matrix of order four. This property allows us to bound the term of order one of the Taylor expansion of $E(Y)$ at the entries of $G(X^*)$, which can be negative, from below by a quadratic form in the entries of $G(Y)-G(X^*)$.

By Proposition~\ref{prop:close10} and \eqref{eq:local10}, every configuration $X$ with $E(X)\leq\frac{45}2$ satisfies $G(X)=G(X^*)$ for some $X^*\in\{X^P,X^Q\}$ after a suitable labeling of its points. In place of Step 4, we use that two configurations with the same Gram matrix are congruent. Hence, $X$ is congruent to $X^P$ or to $X^Q$, which proves Theorem~\ref{thm:sthree} for $N=10$.

\subsection{The exponents \texorpdfstring{$s>2$}{s > 2}}\label{sec:super}

Let $s>2$. The first stage rests on a lower bound for $\varphi_s$ by a combination of $1$, $t$, $t^2$ and $\varphi_2$. Following an argument that is attributed to Yudin in \cite[Lemma~9]{CW} (see also \cite[Lemma~2.1]{CohK07}), we use Hermite interpolation of the function $(1-t)\,\varphi_s(t)$, whose fourth derivative is positive, at the two inner products $-\frac23$ and $\frac16$ of $X^P$. This interpolation gives numbers $b_0,b_1,b_2\in\R$ and $b_3>0$ such that
$$
 b_0+b_1t+b_2t^2+b_3\,\varphi_2(t)\leq\varphi_s(t),\quad-1\leq t<1,
$$
with equality exactly at $t=-\frac23$ and $t=\frac16$. Summing this inequality over the pairs of points of $X$, we obtain a multiple of $E(X)$ from $\varphi_2$, and multiples of the sums of the numbers $t_{ij}$ and $t_{ij}^2$ from $t$ and $t^2$. These two sums are minimal if and only if the numbers
$$
 \Gamma_1(X)=\Big\|\sum_ix_i\Big\|^2\qquad\text{and}\qquad\Gamma_2(X)=\Big\|\sum_ix_ix_i^{\mathsf T}-\frac52\,I\Big\|_F^2
$$
vanish, respectively, i.e., if the centroid of $X$ is the origin and if the points of $X$ form a tight frame. For the second sum, this is the characterization of the minimizers of the frame potential \cite[Theorem~7.1]{BF03}. Both conditions hold for $X^P$ and for $X^Q$. This gives numbers $\rho_s,\alpha_s,\beta_s>0$ such that every configuration $X$ satisfies
\begin{equation}\label{eq:first}
 E_s(X)-E_s(X^P)\geq\rho_s\Big(E(X)-\frac{45}2-\alpha_s\Gamma_1(X)-\beta_s\Gamma_2(X)\Big).
\end{equation}
By \eqref{eq:harmonic10}, the right-hand side of \eqref{eq:first} is nonnegative for every configuration $X$ with $\Gamma_1(X)=\Gamma_2(X)=0$. For the other configurations, the terms with $\Gamma_1(X)$ and $\Gamma_2(X)$ have to be bounded from above. For $\Gamma_2(X)$, we use a second interpolation together with Lemma~\ref{lem:powersums}, and for $\Gamma_1(X)$, we apply Theorem~\ref{thm:sthree} to the images of $X$ under conformal maps of the sphere. Inserting these two bounds into \eqref{eq:first} reduces the claim to an inequality that involves only $E(X)-\frac{45}2$ and the inner products $t_{ij}$. In the second stage, which is computer-assisted, this inequality is proved on each of the classes of Section~\ref{sec:harmonic10} for moderate values of $s$, and by estimates of the sums over the pairs for large values of $s$. Hence, every minimizer of $E_s$ is congruent to $X^P$ for every $s>2$, which proves Theorem~\ref{thm:riesz}\textup{(ii)}.

\appendix
\addtocontents{toc}{\protect\contentsline{section}{\protect\tocsection{}{}{Appendix}}{\protect\pageref*{app:prelim}}{appendix.A}}
\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}

\section{Preliminaries}\label{app:prelim}

In this appendix, we collect three facts that are used in the proofs of Theorems~\ref{thm:main}, \ref{thm:sthree} and~\ref{thm:riesz}. In Appendices~\ref{app:eleven} to~\ref{app:riesz}, we prove these theorems in full, one case per appendix. Every statement with a computer-assisted proof is stated with explicit constants, and its proof names the folders of the corresponding repository that contain the certificates. All paths are relative to the root of that repository.

\subsection{The positivity property}

The three-point bound of Proposition~\ref{prop:typed} follows from the identity \eqref{eq:identity} and the positivity property \eqref{eq:positivity}, which is the content of the following statement.

\begin{lemma}\label{pre:positivity}
Let $d\in\{2,3\}$, let $X$ be a typed configuration of points of $\Sd$, and let $K_x$, $x\in X$, be the kernels of Definition~\ref{def:typed}. Then for every $x\in X$ we have
$$
 \sum_{y,z\in X}K_x(y,z)\geq0.
$$
\end{lemma}

\begin{proof}
Fix a point $x\in X$ of type $\ell$. For $y\in X$, we write $u_y=\ip xy$ and denote by $a_y=y-u_yx$ the orthogonal projection of $y$ onto the hyperplane $x^\perp$. Then all $y,z\in X$ satisfy
$$
 \ip{a_y}{a_z}=\ip yz-u_yu_z,\quad\norm{a_y}^2\norm{a_z}^2=(1-u_y^2)(1-u_z^2).
$$

First, we show that for every $k\in\{0,\ldots,\nu\}$ the matrix
$$
 M_k=\big(Q_k(u_y,u_z,\ip yz)\big)_{y,z\in X}
$$
is positive semidefinite. To that end, let $p_k$ denote the Chebyshev polynomial of the first kind of degree $k$ if $d=2$, and the Legendre polynomial of degree $k$ if $d=3$. A comparison of the recursion for $Q_k$ in Section~\ref{sec:typed} with the three-term recursion for $p_k$ shows by induction on $k$ that
$$
 Q_k(u_y,u_z,\ip yz)=\norm{a_y}^k\norm{a_z}^k\,p_k\Big(\frac{\ip{a_y}{a_z}}{\norm{a_y}\norm{a_z}}\Big)
$$
if $a_y\neq0$ and $a_z\neq0$, and that $Q_k(u_y,u_z,\ip yz)=0$ if $k\geq1$ and one of the vectors $a_y$ and $a_z$ vanishes. The vectors $a_y/\norm{a_y}$ with $a_y\neq0$ lie on the unit sphere of $x^\perp$, which is a sphere of dimension $d-1$, and the polynomial $p_k$ is positive definite on this sphere by the theorem of Schoenberg \cite{Schoe42}. Hence, the matrix $M_k$ arises from a positive semidefinite matrix by multiplying its rows and columns by the numbers $\norm{a_y}^k$ and, if $k\geq1$, by adding rows and columns of zeros. For $k=0$, every entry of $M_0$ is equal to one. In both cases, $M_k$ is positive semidefinite.

Now let $B_k$ denote the matrix whose rows are indexed by $X$, whose columns are indexed by $S\times\{0,\ldots,\nu-k\}$, and whose entry in the row $y$ and the column $(m,i)$ is $T_i(u_y)$ if $\sigma(y)=m$ and zero otherwise. By the definition of the kernel $K_x$, we have
$$
 \sum_{y,z\in X}K_x(y,z)=\sum_{k=0}^{\nu}\tr\big(F^{\ell,k}\,B_k^{\mathsf T}M_kB_k\big).
$$
The matrices $F^{\ell,k}$ and $B_k^{\mathsf T}M_kB_k$ are positive semidefinite, and the trace of the product of two positive semidefinite matrices is nonnegative. This proves the claim.
\end{proof}

\subsection{Existence of minimizers}

The next lemma shows that all energies considered in this paper attain their minimum.

\begin{lemma}\label{pre:existence}
Let $d\geq1$ and $N\geq2$ be integers, and let $f:[-1,1)\to\R$ be a continuous function with $f(t)\to\infty$ as $t\to1$. For $X=(x_1,\ldots,x_N)\in(\Sd)^N$, let $E_f(X)=\sum_{i<j}f(\ip{x_i}{x_j})$ if the points of $X$ are pairwise distinct, and $E_f(X)=+\infty$ otherwise. Then $E_f$ attains its minimum on $(\Sd)^N$, and the points of every minimizer are pairwise distinct.
\end{lemma}

\begin{proof}
We extend $f$ to $[-1,1]$ by $f(1)=+\infty$. Then $f$ is lower semicontinuous and bounded from below, and $E_f(X)=\sum_{i<j}f(\ip{x_i}{x_j})$ for every $X\in(\Sd)^N$. Hence, $E_f$ is a lower semicontinuous function on the compact set $(\Sd)^N$ with values in $(-\infty,+\infty]$, and it attains its minimum. Since $E_f$ is finite at every configuration of pairwise distinct points, the minimum is finite, and the points of every minimizer are pairwise distinct.
\end{proof}

For $f=\varphi$, Lemma~\ref{pre:existence} shows that the harmonic energy $E$ attains its minimum on $(\Sd)^N$.

\subsection{Configurations with the same Gram matrix}

The following lemma is the exact form of rigidity that is used in Section~\ref{sec:localS3}.

\begin{lemma}\label{pre:gram}
Let $x_1,\ldots,x_N$ and $y_1,\ldots,y_N$ be vectors in $\R^n$ with $\ip{x_i}{x_j}=\ip{y_i}{y_j}$ for all $i,j\in\{1,\ldots,N\}$. Then there exists an orthogonal matrix $U\in\R^{n\times n}$ such that $x_i=Uy_i$ for all $i\in\{1,\ldots,N\}$. In particular, two configurations $X,Y\in(\Sd)^N$ with $G(X)=G(Y)$ are congruent.
\end{lemma}

\begin{proof}
For all $c_1,\ldots,c_N\in\R$, we have
$$
 \Big\|\sum_ic_ix_i\Big\|^2=\sum_{i,j}c_ic_j\ip{x_i}{x_j}=\sum_{i,j}c_ic_j\ip{y_i}{y_j}=\Big\|\sum_ic_iy_i\Big\|^2.
$$
Hence, the map $\sum_ic_iy_i\mapsto\sum_ic_ix_i$ is a well-defined linear isometry from the span of $y_1,\ldots,y_N$ onto the span of $x_1,\ldots,x_N$. In particular, these two subspaces have the same dimension, and so do their orthogonal complements. Extending the map by a linear isometry between the orthogonal complements, we obtain an orthogonal matrix $U$ with $x_i=Uy_i$ for all $i$.
\end{proof}

\section{Eleven points on \texorpdfstring{$\Sph$}{S2}}\label{app:eleven}

In this appendix, we prove Theorem~\ref{thm:main} for $N=11$. The certificates are contained in the repository \cite{Cert11}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. We use the notation of Section~\ref{sec:eleven}. In particular, we have $\varphi(t)=(2-2t)^{-1/2}$, $\tilde E=40.59645051$ and $\theta=-2/25$, and the points of a configuration are labeled by $0,\ldots,10$. The local part of the proof in Section~\ref{el:sec:local} is formulated for $N$ points, so that it also applies to thirteen points in Appendix~\ref{app:thirteen}.

\subsection{Steps 1 to 3}\label{el:sec:global}

We start with an upper bound for the minimal energy and with Step 1.

\begin{proposition}\label{el:sep}
The following statements hold.
\begin{enumerate}
\item There exists a configuration $\tilde X$ of eleven points of $\Sph$ with rational coordinates such that $E(\tilde X)\leq\tilde E$.
\item Every configuration $X$ with $E(X)\leq\tilde E$ satisfies $\ip{x_i}{x_j}<\frac{73}{100}$ for all $i\neq j$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. For \textup{(i)}, lower bounds for the distances between the points of $\tilde X$ are verified in exact arithmetic. For \textup{(ii)}, we use the linear programming bound \eqref{eq:lp} with a polynomial $f$ of degree $9$. The inequalities $\varphi-f\geq0$ on $[-1,1)$ and $\varphi-f>\tilde E-e$ on $[\frac{73}{100},\frac{9997}{10000}]$ are verified in exact arithmetic, and for $t>\frac{9997}{10000}$ we have $\varphi(t)>\tilde E$. In the repository \cite{Cert11}, the certificates are contained in \path{Certificates/G1_UpperBound/} and \path{Certificates/G2_LinearProgramming/}.
\end{proof}

Hence, Step 1 holds with $c_1=\frac{73}{100}$. Recall from Section~\ref{sec:eleven} that distinct points $y_0,\ldots,y_{k-1}\in\Sph$ have the pattern $g$ for a graph $g$ on $\{0,\ldots,k-1\}$ if $\ip{y_i}{y_j}\geq\theta$ for every edge $\{i,j\}$ of $g$ and $\ip{y_i}{y_j}\leq\theta$ for every other pair $\{i,j\}$. The first part of Step 2 is the content of the following statement.

\begin{proposition}\label{el:patterns}
There exist three graphs $g_*$, $g_1$ and $g_2$ on $\{0,\ldots,10\}$ such that the points of every configuration $X$ with $E(X)\leq\tilde E$ have a labeling $x_0,\ldots,x_{10}$ with one of the patterns $g_*$, $g_1$ and $g_2$.
\end{proposition}

\begin{proof}
The proof is computer-assisted and has two parts. In the first part, we show for each graph $g$ of an explicit list of $5215$ graphs on $7$ to $11$ vertices that no configuration $X$ with $E(X)\leq\tilde E$ contains points with the pattern $g$. For a graph $g$ on $k$ vertices, this follows from Proposition~\ref{prop:typed} with a certificate of degree $6$ in which each of the $k$ points with the pattern $g$ has its own type and the other $11-k$ points share one type. The value $e$ of this certificate exceeds $\tilde E$, and its slacks are nonnegative for all inner products that satisfy the inequalities of the pattern $g$ and the bound of Proposition~\ref{el:sep}\textup{(ii)}. Moreover, no five points of $\Sph$ have the pattern without edges, because $\theta<0$ and $\R^3$ does not contain five vectors $v_1,\ldots,v_5$ with pairwise negative inner products. Indeed, a nontrivial relation $\sum_{i\leq4}\lambda_iv_i=0$ would give a vector $w=\sum_{\lambda_i>0}\lambda_iv_i=\sum_{\lambda_i<0}(-\lambda_i)v_i$ with $\norm w^2\leq0$, whereas one of the two representations of $w$ shows that $\ip w{v_5}<0$.

In the second part, an exhaustive enumeration, which adds the vertices of a graph one at a time, shows that every graph on eleven vertices that contains neither one of these $5215$ graphs nor the graph on five vertices without edges as an induced subgraph is isomorphic to one of three graphs $g_*$, $g_1$ and $g_2$. In the repository \cite{Cert11}, the certificates of the first part are contained in \path{Certificates/G3_Exclusions/}, and the enumeration is contained in \path{Certificates/G4_Enumeration/}.
\end{proof}

The graph $g_*$ is the graph of Section~\ref{sec:eleven}, i.e., its edges are the pairs $\{i,j\}$ with $\ip{\tilde x_i}{\tilde x_j}\geq\theta$ for a labeling $\tilde x_0,\ldots,\tilde x_{10}$ of the points of $\tilde X$. Let $\tau_{ij}$, $0\leq i<j\leq10$, denote the rational approximations of the inner products $\ip{\tilde x_i}{\tilde x_j}$ that are part of the certificate of Proposition~\ref{el:penalty} below, and let $I_{ij}$ denote the interval that arises from
$$
 \Big[\max\Big\{\tau_{ij}-\frac1{10},-1\Big\},\ \tau_{ij}+\frac1{10}\Big]
$$
when its end points are rounded outwards to four decimal places. In particular, every labeling that satisfies \eqref{eq:box} satisfies $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$. The second part of Step 2 is the content of the following statement.

\begin{proposition}\label{el:box}
Let $X$ be a configuration with $E(X)\leq\tilde E$, and let $x_0,\ldots,x_{10}$ be a labeling of its points with one of the patterns $g_*$, $g_1$ and $g_2$. Then $\ip{x_i}{x_j}\in I_{ij}$ for all $0\leq i<j\leq10$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. The set of all families $(t_{ij})_{i<j}$ of numbers in $[-1,\frac{73}{100}]$ that satisfy the inequalities of one of the three patterns and for which $t_{ij}\notin I_{ij}$ for some $i<j$ is covered by $474$ sets, each of which is a product of intervals. For each of these sets, we use Proposition~\ref{prop:typed} with a certificate of degree $6$ in which every point has its own type. The value $e$ of this certificate exceeds $\tilde E$, and its slacks are nonnegative for all inner products in the set. In the repository \cite{Cert11}, the certificates are contained in \path{Certificates/G5_Cells/}.
\end{proof}

By Propositions~\ref{el:sep}, \ref{el:patterns} and~\ref{el:box}, the points of every configuration $X$ with $E(X)\leq\tilde E$ have a labeling with $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$. This completes Step 2. The next statement is Step 3.

\begin{proposition}\label{el:penalty}
Let $X$ be a configuration with $\ip{x_i}{x_j}\leq\frac{73}{100}$ for all $i\neq j$, and let $x_0,\ldots,x_{10}$ be a labeling of its points with $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$. Then
$$
 E(X)-\frac9{1000}\sum_{i<j}\big(\ip{x_i}{x_j}-\tau_{ij}\big)^2>\tilde E-10^{-6}.
$$
\end{proposition}

\begin{proof}
The proof is computer-assisted. It uses Proposition~\ref{prop:typed} with a certificate of degree $6$ in which every point has its own type. The value $e$ of this certificate exceeds $\tilde E-10^{-6}$, and for all inner products with $\ip{x_i}{x_j}\in I_{ij}$, the sum of its slacks is bounded from below as in \eqref{eq:penaltybound} with the penalties $\omega_{ij}(t)=\frac9{1000}(t-\tau_{ij})^2$. In the repository \cite{Cert11}, the certificate is contained in \path{Certificates/G6_InnerBox/}.
\end{proof}

Since every labeling that satisfies \eqref{eq:box} satisfies $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$, Proposition~\ref{el:penalty} gives Proposition~\ref{prop:penalty} with $c_2=9000^{-1/2}$. We summarize Steps 1 to 3 as follows.

\begin{corollary}\label{el:steps}
Let $X$ be a configuration of eleven points with $E(X)\leq\tilde E$. Then $E(X)>\tilde E-10^{-6}$, and the points of $X$ have a labeling $x_0,\ldots,x_{10}$ with
$$
 \sum_{i<j}\big(\ip{x_i}{x_j}-\tau_{ij}\big)^2<\frac1{9000}.
$$
\end{corollary}

\begin{proof}
By Proposition~\ref{el:sep}\textup{(ii)}, we have $\ip{x_i}{x_j}<\frac{73}{100}$ for all $i\neq j$. By Propositions~\ref{el:patterns} and~\ref{el:box}, the points of $X$ have a labeling with $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$. For this labeling, Proposition~\ref{el:penalty} and the inequality $E(X)\leq\tilde E$ give both claims.
\end{proof}

\subsection{The local part}\label{el:sec:local}

In this section, we carry out Steps 4 and 5 for a reference configuration that satisfies seven conditions. These conditions are verified for eleven points in Section~\ref{el:sec:constants} and for thirteen points in Appendix~\ref{app:thirteen}.

Throughout this section, let $4\leq N\leq13$, let $p=(p_0,\ldots,p_{N-1})\in(\Sph)^N$, and let $t_{ij}=\ip{p_i}{p_j}$. We assume that $t_{ij}<1$ for all $i\neq j$ and define
$$
 \alpha_{ij}=\varphi'(t_{ij}),\quad\beta_{ij}=\frac12\varphi''(t_{ij}),\quad\varsigma_{ij}=\frac16\varphi'''(t_{ij}),\quad i\neq j.
$$
For $x=(x_0,\ldots,x_{N-1})\in(\R^3)^N$, we write $\abs x^2=\sum_i\norm{x_i}^2$, and we say that $x$ is \emph{tangential} if $\ip{p_i}{x_i}=0$ for all $i$. For $i\neq j$, we define
$$
\begin{aligned}
 L_{ij}(x)&=\ip{p_i}{x_j}+\ip{x_i}{p_j},\\
 \psi_{ij}(x)&=\ip{x_i}{x_j}-\frac12t_{ij}\big(\norm{x_i}^2+\norm{x_j}^2\big),\\
 \rho_{ij}(x)&=-\frac12\big(\norm{x_i}^2\ip{p_i}{x_j}+\norm{x_j}^2\ip{x_i}{p_j}\big),
\end{aligned}
$$
and we consider the quadratic form $Q$, the cubic form $C$, the quadratic form $\pi$ and the vectors $F_i$ given by
$$
\begin{aligned}
 Q(x)&=\sum_{i<j}\big(\alpha_{ij}\psi_{ij}(x)+\beta_{ij}L_{ij}(x)^2\big),\\
 C(x)&=\sum_{i<j}\big(\varsigma_{ij}L_{ij}(x)^3+2\beta_{ij}L_{ij}(x)\psi_{ij}(x)+\alpha_{ij}\rho_{ij}(x)\big),\\
 \pi(x)&=\sum_i\ip{p_i}{x_i}^2+\Big\|\sum_ip_i\times x_i\Big\|^2,\\
 F_i&=\sum_{j\neq i}\alpha_{ij}p_j.
\end{aligned}
$$
As in Section~\ref{sec:unique11}, we let $\mathcal T$ denote the space of all tangential $x\in(\R^3)^N$ with $\sum_ip_i\times x_i=0$, i.e., the space of all $x$ with $\pi(x)=0$, and for $v\in\mathcal T$ with $\norm{v_i}<1$ for all $i$, we define $y(v)\in(\Sph)^N$ by $y(v)_i=(1-\norm{v_i}^2)^{1/2}p_i+v_i$. Finally, we fix numbers $\tau_{ij}\in\R$, $0\leq i<j\leq N-1$, and constants $A,B,C_0,\kappa,\sigma,\gamma>0$ and $\eta,h\geq0$ with $A\leq7$, $B\leq10$ and $C_0\leq18$, and we assume that the following conditions hold.
\begin{enumerate}[label=\textnormal{(H\arabic*)},leftmargin=3.2em]
\item\label{el:H1} $t_{ij}\leq\frac{63}{100}$ for all $i\neq j$.
\item\label{el:H2} $\sum_{j\neq i}\alpha_{ij}\leq A$, $\sum_{j\neq i}\beta_{ij}\leq B$ and $\sum_{j\neq i}\varsigma_{ij}\leq C_0$ for all $i$.
\item\label{el:H3} $\sum_i\norm{F_i-\ip{F_i}{p_i}p_i}^2\leq\eta^2$.
\item\label{el:H4} $Q(x)+(2^{14}+1)\,\pi(x)\geq\kappa\abs x^2$ for all $x\in(\R^3)^N$.
\item\label{el:H5} $\sum_{i<j}L_{ij}(x)^2+65\,\pi(x)\geq\sigma^2\abs x^2$ for all $x\in(\R^3)^N$.
\item\label{el:H6} $\abs{C(x)}\leq\gamma\abs x^3$ for all tangential $x\in(\R^3)^N$.
\item\label{el:H7} $\sum_{i<j}(t_{ij}-\tau_{ij})^2\leq h^2$.
\end{enumerate}
The condition \ref{el:H3} says that $p$ is a critical point of $E$ up to the error $\eta$, and the conditions \ref{el:H4} and \ref{el:H6} are the bounds \eqref{eq:QC}.

\subsubsection{Rigidity}

Step 4 rests on the following two lemmas. The first lemma provides the orthogonal transformation that moves a configuration close to $p$.

\begin{lemma}\label{el:align}
Let $x_0,\ldots,x_{N-1}\in\R^3$. Then there exists an orthogonal matrix $U$ such that the matrix $S=\sum_i(Ux_i)p_i^{\mathsf T}$ is symmetric and positive semidefinite.
\end{lemma}

\begin{proof}
The function $U\mapsto\sum_i\ip{p_i}{Ux_i}$ is continuous on the compact group of orthogonal matrices. Let $U$ be a maximizer of this function, and let $S=\sum_i(Ux_i)p_i^{\mathsf T}$. Then every orthogonal matrix $G$ satisfies $\tr(GS)=\sum_i\ip{p_i}{GUx_i}\leq\tr(S)$.

First, let $K$ be a skew-symmetric matrix. The matrices $\exp(sK)$, $s\in\R$, are orthogonal, so that the function $s\mapsto\tr(\exp(sK)S)$ has a maximum at $s=0$. Hence, we have $\tr(KS)=0$ for every skew-symmetric matrix $K$, which implies that $S$ is symmetric.

Next, let $w\in\R^3$ be a unit vector. The matrix $G=I-2ww^{\mathsf T}$ is orthogonal, and we obtain $\tr(S)-2\ip w{Sw}=\tr(GS)\leq\tr(S)$. Hence, we have $\ip w{Sw}\geq0$, i.e., $S$ is positive semidefinite.
\end{proof}

The second lemma is an inequality in the spirit of the orthogonal Procrustes problem \cite{Schoe66}. It bounds the distance between two configurations in terms of the difference of their Gram matrices.

\begin{lemma}\label{el:procrustes}
Let $y_0,\ldots,y_{N-1}\in\R^3$ be such that the matrix $S=\sum_iy_ip_i^{\mathsf T}$ is symmetric and positive semidefinite, and let $d_i=y_i-p_i$. Then
$$
 \sum_{i,j}\big(\ip{y_i}{y_j}-\ip{p_i}{p_j}\big)^2\geq\frac23\sum_{i,j}\ip{p_i}{d_j}^2.
$$
\end{lemma}

\begin{proof}
Let $P$ and $D$ denote the matrices with the columns $p_0,\ldots,p_{N-1}$ and $d_0,\ldots,d_{N-1}$, respectively, and let $W=DD^{\mathsf T}$, $H=DP^{\mathsf T}$ and $R=PP^{\mathsf T}$. Then $S=R+H$, and since $S$ and $R$ are symmetric, so is $H$. The left-hand side of the claim is $\tr(M^2)$ for the symmetric matrix
$$
 M=(P+D)^{\mathsf T}(P+D)-P^{\mathsf T}P=P^{\mathsf T}D+D^{\mathsf T}P+D^{\mathsf T}D.
$$
Expanding $M^2$ and using that $\tr(AB)=\tr(BA)$ and that $H$ is symmetric, we obtain
$$
\begin{aligned}
 \tr(M^2)&=\tr(W^2)+4\tr(WH)+2\tr(H^2)+2\tr(WR)\\
 &=\tr\Big(\big(W+\tfrac43H\big)^2\Big)+\frac29\tr(H^2)+\frac43\tr(WS)+\frac23\tr(WR).
\end{aligned}
$$
The first two terms are nonnegative, because $W+\frac43H$ and $H$ are symmetric. Moreover, we have $\tr(WS)=\sum_i\ip{d_i}{Sd_i}\geq0$ and $\tr(WR)=\sum_{i,j}\ip{p_i}{d_j}^2$, which proves the claim.
\end{proof}

We are prepared to carry out Step 4.

\begin{proposition}\label{el:rigidity}
Let $c_2>0$, let $\delta=c_2+h$, and define
$$
 \varrho_0=\frac{195\,\delta^2}{\sigma^2},\quad\varrho_1=\frac{17\,\delta^2}{16\,(\sigma^2-25\varrho_0)},\quad\varrho_2=\frac{257\,\delta^2}{256\,(\sigma^2-145\varrho_1)}.
$$
Suppose that $\varrho_0<1$, $25\varrho_0<\sigma^2$ and $145\varrho_1<\sigma^2$. Let $X$ be a configuration of $N$ points, and let $x_0,\ldots,x_{N-1}$ be a labeling of its points with $\sum_{i<j}(\ip{x_i}{x_j}-\tau_{ij})^2\leq c_2^2$. Then there exist an orthogonal matrix $U$ and $v\in\mathcal T$ such that
$$
 Ux_i=y(v)_i,\quad i\in\{0,\ldots,N-1\},\quad\abs v^2\leq\varrho_2.
$$
\end{proposition}

\begin{proof}
Let $U$ be the orthogonal matrix of Lemma~\ref{el:align}, and let $y_i=Ux_i$, $d_i=y_i-p_i$ and $\Delta_{ij}=\ip{y_i}{y_j}-t_{ij}$. Since $\norm{y_i}=\norm{p_i}=1$, we have $\ip{p_i}{d_i}=-\frac12\norm{d_i}^2$. Since the matrix $S=\sum_iy_ip_i^{\mathsf T}$ is symmetric, we have $\sum_ip_i\times y_i=0$ and therefore $\sum_ip_i\times d_i=0$. It follows that
\begin{equation}\label{el:pid}
 \pi(d)=\sum_i\ip{p_i}{d_i}^2=\frac14\sum_i\norm{d_i}^4\leq\frac14\abs d^4.
\end{equation}
Moreover, the triangle inequality and \ref{el:H7} give
\begin{equation}\label{el:delta}
 \Big(\sum_{i<j}\Delta_{ij}^2\Big)^{1/2}\leq\Big(\sum_{i<j}\big(\ip{x_i}{x_j}-\tau_{ij}\big)^2\Big)^{1/2}+\Big(\sum_{i<j}(\tau_{ij}-t_{ij})^2\Big)^{1/2}\leq\delta.
\end{equation}

First, we show that $\abs d^2\leq\varrho_0$. Using $L_{ij}(d)^2\leq2\ip{p_i}{d_j}^2+2\ip{d_i}{p_j}^2$ and the first identity in \eqref{el:pid}, we have
$$
 \sum_{i<j}L_{ij}(d)^2+65\,\pi(d)\leq65\sum_{i,j}\ip{p_i}{d_j}^2\leq\frac{195}2\sum_{i,j}\Delta_{ij}^2=195\sum_{i<j}\Delta_{ij}^2,
$$
where the second inequality is Lemma~\ref{el:procrustes} and where we used that $\Delta_{ii}=0$. Together with \ref{el:H5} and \eqref{el:delta}, this gives $\sigma^2\abs d^2\leq195\,\delta^2$.

Next, we improve this bound. Since $L_{ij}(d)=\Delta_{ij}-\ip{d_i}{d_j}$, every $\vartheta>0$ satisfies
$$
 \sum_{i<j}L_{ij}(d)^2\leq(1+\vartheta)\sum_{i<j}\Delta_{ij}^2+\Big(1+\frac1\vartheta\Big)\sum_{i<j}\ip{d_i}{d_j}^2\leq(1+\vartheta)\,\delta^2+\frac12\Big(1+\frac1\vartheta\Big)\abs d^4.
$$
Together with \ref{el:H5} and \eqref{el:pid}, we obtain for every $\varrho\geq\abs d^2$ the estimate
$$
 \Big(\sigma^2-\Big(\frac12+\frac1{2\vartheta}+\frac{65}4\Big)\varrho\Big)\abs d^2\leq(1+\vartheta)\,\delta^2.
$$
With $\vartheta=\frac1{16}$ and $\varrho=\varrho_0$, this gives $\abs d^2\leq\varrho_1$, and with $\vartheta=\frac1{256}$ and $\varrho=\varrho_1$, it gives $\abs d^2\leq\varrho_2$.

Finally, we define $v_i=d_i+\frac12\norm{d_i}^2p_i$. Then $\ip{p_i}{v_i}=0$ and $\sum_ip_i\times v_i=\sum_ip_i\times d_i=0$, so that $v\in\mathcal T$, and we have $\abs v\leq\abs d$. Moreover, $y_i=(1-\frac12\norm{d_i}^2)\,p_i+v_i$, and since $\norm{y_i}=1$ and $\norm{d_i}^2\leq\varrho_0<1$, it follows that $1-\frac12\norm{d_i}^2=(1-\norm{v_i}^2)^{1/2}$, i.e., $y=y(v)$.
\end{proof}

\subsubsection{The inequality of Step 5}

The lower bound for the energy near $p$ rests on the following property of the function $\varphi$.

\begin{lemma}\label{el:taylor}
Let $t_0,t\in[-1,1)$. Then
$$
 \varphi(t)\geq\varphi(t_0)+\varphi'(t_0)(t-t_0)+\frac12\varphi''(t_0)(t-t_0)^2+\frac16\varphi'''(t_0)(t-t_0)^3.
$$
\end{lemma}

\begin{proof}
By Taylor's theorem, the difference of the two sides is $\frac1{24}\varphi^{(4)}(\xi)(t-t_0)^4$ for some $\xi$ between $t_0$ and $t$, and we have $\varphi^{(4)}(\xi)=105\,(2-2\xi)^{-9/2}>0$.
\end{proof}

The next statement is the inequality \eqref{eq:step5} of Step 5 with $W=\mathcal T$ and $Y(v)=y(v)$.

\begin{proposition}\label{el:step5}
Let $\mu=\frac12A+\frac{101}{50}B+\frac{25}2C_0$. Then every $v\in\mathcal T$ with $\abs v\leq\frac1{100}$ satisfies
$$
 E(y(v))-E(p)\geq-\eta\abs v+\kappa\abs v^2-\gamma\abs v^3-\mu\abs v^4.
$$
\end{proposition}

\begin{proof}
We write $y=y(v)$ and $\Delta_{ij}=\ip{y_i}{y_j}-t_{ij}$. If two points of $y$ coincide, then $E(y)=+\infty$. Otherwise, Lemma~\ref{el:taylor} with $t_0=t_{ij}$ and $t=\ip{y_i}{y_j}$ gives
\begin{equation}\label{el:minorant}
 E(y)-E(p)\geq\sum_{i<j}\big(\alpha_{ij}\Delta_{ij}+\beta_{ij}\Delta_{ij}^2+\varsigma_{ij}\Delta_{ij}^3\big).
\end{equation}

First, we expand $\Delta_{ij}$ in terms of $v$. To that end, we write $a_i=\norm{v_i}$ and $1-(1-a_i^2)^{1/2}=\frac12a_i^2+\epsilon_i$, so that $y_i=(1-\frac12a_i^2-\epsilon_i)\,p_i+v_i$. Since $a_i\leq\frac1{100}$, we have
\begin{equation}\label{el:eps}
 0\leq\epsilon_i=\frac{a_i^4}{2\,(1+(1-a_i^2)^{1/2})^2}\leq\frac17a_i^4.
\end{equation}
A direct computation shows that $\Delta_{ij}=L_{ij}(v)+\psi_{ij}(v)+\rho_{ij}(v)+\omega_{ij}$, where
$$
 \omega_{ij}=\big((\tfrac12a_i^2+\epsilon_i)(\tfrac12a_j^2+\epsilon_j)-\epsilon_i-\epsilon_j\big)\,t_{ij}-\epsilon_i\ip{p_i}{v_j}-\epsilon_j\ip{v_i}{p_j}.
$$
Inserting this expansion into the right-hand side of \eqref{el:minorant} and collecting the terms that are homogeneous of degree one, two and three in $v$, we obtain
\begin{equation}\label{el:expansion}
 \sum_{i<j}\big(\alpha_{ij}\Delta_{ij}+\beta_{ij}\Delta_{ij}^2+\varsigma_{ij}\Delta_{ij}^3\big)=\sum_i\ip{F_i}{v_i}+Q(v)+C(v)+R,
\end{equation}
where we abbreviate $L_{ij}=L_{ij}(v)$, $\psi_{ij}=\psi_{ij}(v)$ and $\rho_{ij}=\rho_{ij}(v)$ and where
$$
 R=\sum_{i<j}\Big(\alpha_{ij}\omega_{ij}+\beta_{ij}\big((\Delta_{ij}-L_{ij})^2+2L_{ij}(\rho_{ij}+\omega_{ij})\big)+\varsigma_{ij}\big(\Delta_{ij}^3-L_{ij}^3\big)\Big).
$$
Here, we used that $\sum_{i<j}\alpha_{ij}L_{ij}(v)=\sum_i\ip{F_i}{v_i}$.

Next, we bound the first three terms on the right-hand side of \eqref{el:expansion}. Since $v$ is tangential, the Cauchy-Schwarz inequality and \ref{el:H3} give $\sum_i\ip{F_i}{v_i}=\sum_i\ip{F_i-\ip{F_i}{p_i}p_i}{v_i}\geq-\eta\abs v$. Since $\pi(v)=0$, the condition \ref{el:H4} gives $Q(v)\geq\kappa\abs v^2$, and \ref{el:H6} gives $C(v)\geq-\gamma\abs v^3$.

It remains to show that $R\geq-\mu\abs v^4$. To do so, we fix $i<j$ and write $m=a_i+a_j$ and $n=a_i^2+a_j^2$, so that $m^2\leq2n$, $n\leq m^2$, $m\leq\frac1{50}$ and $n\leq\frac1{5000}$. Since $\abs{t_{ij}}\leq1$ and $\abs{\ip{p_i}{v_j}}\leq a_j$, the definitions and \eqref{el:eps} give
$$
 \abs{L_{ij}}\leq m,\quad\abs{\psi_{ij}}\leq n,\quad\abs{\rho_{ij}}\leq\frac14mn,\quad\abs{\omega_{ij}}\leq\frac14n^2.
$$
It follows that $\abs{\Delta_{ij}-L_{ij}}\leq n+\frac14mn+\frac14n^2\leq\frac{101}{100}n$ and $\abs{\Delta_{ij}}\leq\frac{103}{100}m$, and therefore
$$
\begin{aligned}
 2\abs{L_{ij}}\abs{\rho_{ij}+\omega_{ij}}&\leq\frac12m^2n+\frac12mn^2\leq\frac{101}{100}n^2,\\
 \abs{\Delta_{ij}^3-L_{ij}^3}&\leq\abs{\Delta_{ij}-L_{ij}}\big(\Delta_{ij}^2+\abs{\Delta_{ij}L_{ij}}+L_{ij}^2\big)\leq\frac{25}4n^2.
\end{aligned}
$$
Omitting the nonnegative term $\beta_{ij}(\Delta_{ij}-L_{ij})^2$ and using $n^2\leq2(a_i^4+a_j^4)$ and \ref{el:H2}, we obtain
$$
 R\geq-\sum_{i<j}\Big(\frac14\alpha_{ij}+\frac{101}{100}\beta_{ij}+\frac{25}4\varsigma_{ij}\Big)\,2\,(a_i^4+a_j^4)\geq-\mu\sum_ia_i^4\geq-\mu\abs v^4.
$$
Combining this bound with \eqref{el:minorant}, \eqref{el:expansion} and the bounds for the first three terms proves the claim.
\end{proof}

\subsubsection{Uniqueness}

We say that a configuration $Z=(Z_0,\ldots,Z_{N-1})$ is a \emph{critical point} of $E$ if, for every $i$, the vector $\sum_{j\neq i}\varphi'(\ip{Z_i}{Z_j})Z_j$ is a multiple of $Z_i$. Every minimizer of $E$ is a critical point of $E$, because the derivative of the function $s\mapsto E(Z^s)$ at $s=0$ is $\ip{\sum_{j\neq i}\varphi'(\ip{Z_i}{Z_j})Z_j}{w}$, where $w$ is orthogonal to $Z_i$ and where $Z^s$ arises from $Z$ when $Z_i$ is replaced by $(Z_i+sw)/\norm{Z_i+sw}$. The following statement replaces the convexity argument of Section~\ref{sec:completion} by a direct comparison of two minimizers.

\begin{proposition}\label{el:unique}
Let $0\leq r\leq10^{-6}$ be such that $1500\,r<\kappa$. Let $v,v'\in\mathcal T$ with $\abs v\leq r$ and $\abs{v'}\leq r$ be such that $y(v)$ is a critical point of $E$ and $E(y(v'))\leq E(y(v))$. Then $v'=v$.
\end{proposition}

\begin{proof}
Let $Z=y(v)$, $Z'=y(v')$ and $e=Z'-Z$. Since $\norm{y(v)_i-p_i}^2=2-2(1-\norm{v_i}^2)^{1/2}\leq\frac{51}{50}\norm{v_i}^2$, we have
\begin{equation}\label{el:near}
 \norm{Z_i-p_i}\leq\frac{101}{100}r,\quad\norm{Z_i'-p_i}\leq\frac{101}{100}r,\quad\norm{e_i}\leq\frac{101}{50}r.
\end{equation}
Let $t_{ij}^Z=\ip{Z_i}{Z_j}$, so that $\abs{t_{ij}^Z-t_{ij}}\leq\frac{101}{50}r$, and let $\alpha_{ij}^Z$, $\beta_{ij}^Z$, $\varsigma_{ij}^Z$, $L_{ij}^Z$, $\psi_{ij}^Z$ and $Q^Z$ be defined as $\alpha_{ij}$, $\beta_{ij}$, $\varsigma_{ij}$, $L_{ij}$, $\psi_{ij}$ and $Q$ with $Z$ in place of $p$. By \ref{el:H1}, all inner products $t_{ij}$, $t_{ij}^Z$ and $\ip{Z_i'}{Z_j'}$ with $i\neq j$ are at most $t'=0.631$, and we have
\begin{equation}\label{el:derivatives}
 \varphi''(t')\leq6.5,\quad\frac12\varphi'''(t')\leq22,\quad\frac16\varphi^{(4)}(t')\leq69.
\end{equation}

First, we bound $E(Z')-E(Z)$ from below. The numbers $\Delta_{ij}=\ip{Z_i'}{Z_j'}-t_{ij}^Z$ satisfy $\Delta_{ij}=L_{ij}^Z(e)+\ip{e_i}{e_j}$, and Lemma~\ref{el:taylor} gives
$$
 E(Z')-E(Z)\geq\sum_{i<j}\big(\alpha_{ij}^Z\Delta_{ij}+\beta_{ij}^Z\Delta_{ij}^2+\varsigma_{ij}^Z\Delta_{ij}^3\big).
$$
Since $Z$ is a critical point of $E$, the vector $F_i^Z=\sum_{j\neq i}\alpha_{ij}^ZZ_j$ satisfies $F_i^Z=\ip{F_i^Z}{Z_i}Z_i$, and since $\norm{Z_i}=\norm{Z_i+e_i}=1$, we have $\ip{Z_i}{e_i}=-\frac12\norm{e_i}^2$. It follows that
$$
 \sum_{i<j}\alpha_{ij}^ZL_{ij}^Z(e)=\sum_i\ip{F_i^Z}{e_i}=-\frac12\sum_i\norm{e_i}^2\sum_{j\neq i}\alpha_{ij}^Zt_{ij}^Z,
$$
and therefore $\sum_{i<j}\alpha_{ij}^Z\Delta_{ij}=\sum_{i<j}\alpha_{ij}^Z\psi_{ij}^Z(e)$. Moreover, we have $\Delta_{ij}^2\geq L_{ij}^Z(e)^2-2\abs{L_{ij}^Z(e)}\norm{e_i}\norm{e_j}$. We write $n_{ij}=\norm{e_i}^2+\norm{e_j}^2$ and $\bar e=\max_i\norm{e_i}$. Then $\abs{L_{ij}^Z(e)}\leq\norm{e_i}+\norm{e_j}$ and $\abs{\Delta_{ij}}\leq(1+\frac12\bar e)(\norm{e_i}+\norm{e_j})$, which gives $2\abs{L_{ij}^Z(e)}\norm{e_i}\norm{e_j}\leq2\bar en_{ij}$ and $\abs{\Delta_{ij}}^3\leq\frac{401}{100}\bar en_{ij}$. Hence,
\begin{equation}\label{el:uni1}
 E(Z')-E(Z)\geq Q^Z(e)-\bar e\sum_{i<j}\Big(2\beta_{ij}^Z+\frac{401}{100}\varsigma_{ij}^Z\Big)n_{ij}.
\end{equation}

Next, we compare the right-hand side of \eqref{el:uni1} with $Q(e)$. By the mean value theorem and \eqref{el:derivatives}, we have
$$
 \abs{\alpha_{ij}^Z-\alpha_{ij}}\leq14\,r,\quad\abs{\beta_{ij}^Z-\beta_{ij}}\leq45\,r,\quad\abs{\varsigma_{ij}^Z-\varsigma_{ij}}\leq140\,r.
$$
Moreover, \eqref{el:near} gives $\abs{\psi_{ij}^Z(e)-\psi_{ij}(e)}\leq\frac{101}{100}rn_{ij}$ and $\abs{L_{ij}^Z(e)^2-L_{ij}(e)^2}\leq\frac{101}{25}rn_{ij}$, and we have $\abs{\psi_{ij}^Z(e)}\leq n_{ij}$ and $L_{ij}^Z(e)^2\leq2n_{ij}$. Using $\sum_{i<j}k_{ij}n_{ij}=\sum_i\norm{e_i}^2\sum_{j\neq i}k_{ij}$ for symmetric coefficients $k_{ij}$, the bounds \ref{el:H2} and $N\leq13$, we obtain
$$
 \abs{Q^Z(e)-Q(e)}\leq\sum_{i<j}\Big(104\,r+\frac{101}{100}r\,\alpha_{ij}+\frac{101}{25}r\,\beta_{ij}\Big)n_{ij}\leq1300\,r\abs e^2.
$$
In the same way, the sum in \eqref{el:uni1} is at most $(2B+\frac{401}{100}C_0+1)\abs e^2\leq94\abs e^2$, and $\bar e\leq\frac{101}{50}r$.

Finally, we bound $\pi(e)$. Since $v,v'\in\mathcal T$, we have $\sum_ip_i\times e_i=\sum_ip_i\times v_i'-\sum_ip_i\times v_i=0$. Moreover, $\ip{p_i}{e_i}=-\frac12\norm{e_i}^2+\ip{p_i-Z_i}{e_i}$, so that $\abs{\ip{p_i}{e_i}}\leq\frac{101}{50}r\norm{e_i}$ by \eqref{el:near}. Hence, $\pi(e)\leq5r^2\abs e^2$. Combining \ref{el:H4} with \eqref{el:uni1} and the bounds above, we obtain
$$
 0\geq E(Z')-E(Z)\geq\big(\kappa-5\,(2^{14}+1)\,r^2-1300\,r-190\,r\big)\abs e^2\geq(\kappa-1500\,r)\abs e^2.
$$
Since $1500\,r<\kappa$, it follows that $e=0$, i.e., $y(v')=y(v)$. Since $v_i$ is the component of $y(v)_i$ that is orthogonal to $p_i$, this implies $v'=v$.
\end{proof}

We combine the three propositions of this section in the following statement, which contains Steps 4 and 5 and the completion of the proof as described in Section~\ref{sec:completion}.

\begin{theorem}\label{el:localthm}
Let $c_2>0$, let $\varrho_0,\varrho_1,\varrho_2$ be defined as in Proposition~\ref{el:rigidity}, and suppose that $\varrho_0<1$, $25\varrho_0<\sigma^2$ and $145\varrho_1<\sigma^2$. Let $c_3$ be a number with $\varrho_2\leq c_3^2\leq10^{-4}$, and let
$$
 c_4=\kappa-\gamma c_3-\mu c_3^2,\quad c_5=\eta,
$$
where $\mu$ is the constant of Proposition~\ref{el:step5}. Suppose that $c_4>0$, $c_5\leq10^{-6}c_4$ and $1500\,c_5<\kappa c_4$. Then the following holds.
\begin{enumerate}
\item Let $X$ be a minimizer of $E$ on $(\Sph)^N$, and let $x_0,\ldots,x_{N-1}$ be a labeling of its points with $\sum_{i<j}(\ip{x_i}{x_j}-\tau_{ij})^2\leq c_2^2$. Then there exist an orthogonal matrix $U$ and $v\in\mathcal T$ with $\abs v\leq c_5/c_4$ such that $Ux_i=y(v)_i$ for all $i$.
\item Let $X$ and $X'$ be minimizers of $E$ on $(\Sph)^N$ with labelings $x_0,\ldots,x_{N-1}$ and $x_0',\ldots,x_{N-1}'$ as in \textup{(i)}. Then there exists an orthogonal matrix $U$ such that $x_i'=Ux_i$ for all $i$.
\end{enumerate}
\end{theorem}

\begin{proof}
For \textup{(i)}, Proposition~\ref{el:rigidity} gives an orthogonal matrix $U$ and $v\in\mathcal T$ with $Ux_i=y(v)_i$ for all $i$ and $\abs v\leq c_3$. By \ref{el:H1}, the points of $p$ are pairwise distinct, and since $X$ is a minimizer, we have $E(y(v))=E(X)\leq E(p)$. Hence, Proposition~\ref{el:step5} gives
$$
 0\geq E(y(v))-E(p)\geq-c_5\abs v+\abs v^2\big(\kappa-\gamma\abs v-\mu\abs v^2\big)\geq c_4\abs v^2-c_5\abs v,
$$
which implies that $\abs v\leq c_5/c_4$.

For \textup{(ii)}, we apply \textup{(i)} to $X$ and to $X'$ and obtain orthogonal matrices $U_1,U_2$ and $v,v'\in\mathcal T$ with $U_1x_i=y(v)_i$ and $U_2x_i'=y(v')_i$ for all $i$ and with $\abs v\leq r$ and $\abs{v'}\leq r$, where $r=c_5/c_4$. The configurations $y(v)$ and $y(v')$ are minimizers of $E$. In particular, $y(v)$ is a critical point of $E$ and $E(y(v'))=E(y(v))$. Hence, Proposition~\ref{el:unique} gives $v'=v$, and the claim holds with $U=U_2^{\mathsf T}U_1$.
\end{proof}

\subsection{The constants for eleven points}\label{el:sec:constants}

In this section, we show that the conditions of Section~\ref{el:sec:local} hold for $N=11$. The reference configuration arises from the following computer-assisted statement by projecting its points to the sphere.

\begin{proposition}\label{el:g7}
Let $N=11$ and $\nu=2^{-59}$. There exist $\tilde p=(\tilde p_0,\ldots,\tilde p_{10})\in(\R^3)^{11}$ with rational coordinates and rational numbers $a_{ij}=a_{ji}$, $b_{ij}=b_{ji}$ and $c_{ij}=c_{ji}$, $i\neq j$, with the following properties. Let $\tilde t_{ij}=\ip{\tilde p_i}{\tilde p_j}$, and let $\tilde L_{ij}$, $\tilde\psi_{ij}$, $\tilde\rho_{ij}$, $\tilde Q$, $\tilde C$, $\tilde\pi$ and $\tilde F_i$ be defined as $L_{ij}$, $\psi_{ij}$, $\rho_{ij}$, $Q$, $C$, $\pi$ and $F_i$ in Section~\ref{el:sec:local}, with $\tilde p_i$, $\tilde t_{ij}$, $a_{ij}$, $b_{ij}$ and $c_{ij}$ in place of $p_i$, $t_{ij}$, $\alpha_{ij}$, $\beta_{ij}$ and $\varsigma_{ij}$. Then the following holds for the constants
$$
 \tilde A=\frac{2615}{512},\quad\tilde B=\frac{1643}{256},\quad\tilde C_0=\frac{5089}{512},\quad\tilde\kappa=\frac{371}{8192},\quad\tilde\sigma^2=\frac{3643}{1024},\quad\tilde\gamma=\frac{113}{32}
$$
and $\tilde\eta=6.4\cdot10^{-18}$, $\tilde h=2^{-45/2}$.
\begin{enumerate}
\item $\abs{\norm{\tilde p_i}^2-1}\leq\nu$ for all $i$, and $\tilde t_{ij}\leq\frac58$ for all $i\neq j$.
\item $\abs{a_{ij}-\varphi'(\tilde t_{ij})}\leq\nu$, $\abs{b_{ij}-\frac12\varphi''(\tilde t_{ij})}\leq\frac32\nu$ and $\abs{c_{ij}-\frac16\varphi'''(\tilde t_{ij})}\leq\frac52\nu$ for all $i\neq j$.
\item $\sum_{j\neq i}a_{ij}\leq\tilde A$, $\sum_{j\neq i}b_{ij}\leq\tilde B$ and $\sum_{j\neq i}c_{ij}\leq\tilde C_0$ for all $i$.
\item $\sum_i\norm{\tilde F_i-\ip{\tilde F_i}{\tilde p_i}\tilde p_i}^2\leq\tilde\eta^2$.
\item $\tilde Q(x)+2^{14}\,\tilde\pi(x)\geq\tilde\kappa\abs x^2$ for all $x\in(\R^3)^{N}$.
\item $\sum_{i<j}\tilde L_{ij}(x)^2+64\,\tilde\pi(x)\geq\tilde\sigma^2\abs x^2$ for all $x\in(\R^3)^{N}$.
\item $\abs{\tilde C(x)}\leq\tilde\gamma\abs x^3$ for all $x\in(\R^3)^{N}$ with $\ip{\tilde p_i}{x_i}=0$ for all $i$.
\item $\sum_{i<j}(\tilde t_{ij}-\tau_{ij})^2\leq\tilde h^2$ for the numbers $\tau_{ij}$ of Section~\ref{el:sec:global}.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. The configuration $\tilde p$ arises from $\tilde X$ by Newton's method for the critical points of $E$, and its coordinates and the numbers $a_{ij},b_{ij},c_{ij}$ are multiples of $2^{-60}$. The statements \textup{(i)} to \textup{(iv)} and \textup{(viii)} are inequalities between rational numbers. The statements \textup{(v)} and \textup{(vi)} say that two symmetric matrices of order $33$ with rational entries are positive semidefinite. For \textup{(vii)}, the Cauchy-Schwarz inequality bounds $\tilde C(x)^2$ by $\abs x^4$ times a quadratic form in $x$, and the statement follows from the fact that a symmetric matrix of order $33$ with rational entries is positive semidefinite. All these properties are verified in exact arithmetic. In the repository \cite{Cert11}, the data and the certificates are contained in \path{Certificates/G7_LocalConstants/}.
\end{proof}

The statements of Proposition~\ref{el:g7} concern the configuration $\tilde p$, whose points do not lie on the sphere exactly, and the approximate coefficients $a_{ij},b_{ij},c_{ij}$. The next lemma transfers them to the configuration $p$ with the points $p_i=\tilde p_i/\norm{\tilde p_i}$.

\begin{lemma}\label{el:transfer}
Let $4\leq N\leq13$ and $\nu=2^{-59}$, and suppose that $\tilde p\in(\R^3)^N$ and numbers $a_{ij},b_{ij},c_{ij}$ and $\tau_{ij}$ satisfy the statements \textup{(i)} to \textup{(viii)} of Proposition~\ref{el:g7} for some constants $\tilde A\leq6.9$, $\tilde B\leq9.9$, $\tilde C_0\leq17.9$ and $\tilde\kappa,\tilde\sigma,\tilde\gamma,\tilde\eta,\tilde h$. Then the configuration $p$ with the points $p_i=\tilde p_i/\norm{\tilde p_i}$ satisfies the conditions \ref{el:H1} to \ref{el:H7} with the constants
$$
\begin{gathered}
 A=\tilde A+10^{-12},\quad B=\tilde B+10^{-12},\quad C_0=\tilde C_0+10^{-12},\quad\eta=\tilde\eta+2\cdot10^{-15},\\
 \kappa=\tilde\kappa-10^{-12},\quad\sigma^2=\tilde\sigma^2-10^{-12},\quad\gamma=\tilde\gamma+10^{-12},\quad h=\tilde h+10^{-15}.
\end{gathered}
$$
\end{lemma}

\begin{proof}
Let $m_i=\norm{\tilde p_i}$, so that $\tilde p_i=m_ip_i$ and $\tilde t_{ij}=m_im_jt_{ij}$. By \textup{(i)}, we have $\abs{m_i-1}\leq\nu$ and therefore
\begin{equation}\label{el:tr1}
 \norm{\tilde p_i-p_i}\leq\nu,\quad\abs{\tilde t_{ij}-t_{ij}}\leq3\nu.
\end{equation}
In particular, $t_{ij}\leq\frac58+3\nu$, which gives \ref{el:H1}. On the interval $[-1,\frac{16}{25}]$, we have $\varphi''\leq7$, $\frac12\varphi'''\leq24$ and $\frac16\varphi^{(4)}\leq77$. Hence, the mean value theorem, \eqref{el:tr1} and \textup{(ii)} give
\begin{equation}\label{el:tr2}
 \abs{\alpha_{ij}-a_{ij}}\leq22\nu,\quad\abs{\beta_{ij}-b_{ij}}\leq74\nu,\quad\abs{\varsigma_{ij}-c_{ij}}\leq234\nu.
\end{equation}
Since $N\leq13$ and $12\cdot234\,\nu\leq10^{-12}$, the condition \ref{el:H2} follows from \textup{(iii)}. The condition \ref{el:H7} follows from \textup{(viii)}, \eqref{el:tr1} and the triangle inequality, because $(\frac12N(N-1))^{1/2}\cdot3\nu\leq10^{-15}$.

Next, we prove \ref{el:H3}. By \eqref{el:tr1}, \eqref{el:tr2} and \textup{(iii)}, we have $\norm{F_i-\tilde F_i}\leq12\cdot22\nu+\tilde A\nu\leq271\nu$ and $\norm{\tilde F_i}\leq\tilde A(1+\nu)$. Since $\ip{\tilde F_i}{\tilde p_i}\tilde p_i=m_i^2\ip{\tilde F_i}{p_i}p_i$, the vectors $G_i=F_i-\ip{F_i}{p_i}p_i$ and $\tilde G_i=\tilde F_i-\ip{\tilde F_i}{\tilde p_i}\tilde p_i$ satisfy
$$
 G_i-\tilde G_i=(F_i-\tilde F_i)-\ip{F_i-\tilde F_i}{p_i}p_i+(m_i^2-1)\ip{\tilde F_i}{p_i}p_i,
$$
so that $\norm{G_i-\tilde G_i}\leq271\nu+7\nu$. Together with \textup{(iv)}, we obtain $(\sum_i\norm{G_i}^2)^{1/2}\leq\tilde\eta+\sqrt{13}\cdot278\,\nu\leq\tilde\eta+2\cdot10^{-15}$.

For the remaining conditions, let $x\in(\R^3)^N$, and write $s_{ij}=\norm{x_i}+\norm{x_j}$, $n_{ij}=\norm{x_i}^2+\norm{x_j}^2$ and $q_{ij}=\norm{x_i}^3+\norm{x_j}^3$, so that $s_{ij}^2\leq2n_{ij}$, $s_{ij}^3\leq4q_{ij}$ and $s_{ij}n_{ij}\leq2q_{ij}$. By \eqref{el:tr1}, we have
\begin{equation}\label{el:tr3}
 \abs{\tilde L_{ij}(x)-L_{ij}(x)}\leq\nu s_{ij},\quad\abs{\tilde\psi_{ij}(x)-\psi_{ij}(x)}\leq\frac32\nu n_{ij},\quad\abs{\tilde\rho_{ij}(x)-\rho_{ij}(x)}\leq\frac14\nu s_{ij}n_{ij},
\end{equation}
and moreover $\abs{L_{ij}(x)}\leq s_{ij}$, $\abs{\psi_{ij}(x)}\leq n_{ij}$ and $\abs{\rho_{ij}(x)}\leq\frac14s_{ij}n_{ij}$. Further, we have $\ip{\tilde p_i}{x_i}^2\leq(1+\nu)\ip{p_i}{x_i}^2$ and $\norm{\sum_i\tilde p_i\times x_i}\leq\norm{\sum_ip_i\times x_i}+\nu\sqrt N\abs x$. Using the inequality $(u+w)^2\leq(1+\nu)u^2+(1+\nu^{-1})w^2$, we obtain
\begin{equation}\label{el:tr4}
 \tilde\pi(x)\leq(1+\nu)\,\pi(x)+26\,\nu\abs x^2.
\end{equation}

We now prove \ref{el:H5} and \ref{el:H4}. By \eqref{el:tr3}, we have $\abs{\tilde L_{ij}(x)^2-L_{ij}(x)^2}\leq5\nu n_{ij}$, and $\sum_{i<j}n_{ij}=(N-1)\abs x^2$. Hence, \textup{(vi)} and \eqref{el:tr4} give
$$
 \tilde\sigma^2\abs x^2\leq\sum_{i<j}L_{ij}(x)^2+60\,\nu\abs x^2+64\,(1+\nu)\,\pi(x)+1664\,\nu\abs x^2,
$$
which implies \ref{el:H5}, because $1724\,\nu\leq10^{-12}$. In the same way, \eqref{el:tr2} and \eqref{el:tr3} give
$$
 \abs{\tilde Q(x)-Q(x)}\leq\sum_{i<j}\Big(22\nu+\frac32\nu a_{ij}+148\nu+5\nu b_{ij}\Big)n_{ij}\leq2101\,\nu\abs x^2,
$$
and \textup{(v)} and \eqref{el:tr4} give $\tilde\kappa\abs x^2\leq Q(x)+2101\,\nu\abs x^2+(2^{14}+1)\,\pi(x)+2^{14}\cdot26\,\nu\abs x^2$. This implies \ref{el:H4}, because $(2101+2^{14}\cdot26)\,\nu\leq10^{-12}$.

Finally, we prove \ref{el:H6}. Let $x$ be tangential, so that $\ip{\tilde p_i}{x_i}=0$ for all $i$. By \eqref{el:tr2} and \eqref{el:tr3}, the three terms of $\tilde C(x)-C(x)$ that belong to a pair $i<j$ are bounded by
$$
 \big(234+\tfrac{301}{100}c_{ij}\big)\nu s_{ij}^3,\quad\big(148+\tfrac{251}{50}b_{ij}\big)\nu s_{ij}n_{ij},\quad\big(\tfrac{11}2+\tfrac14a_{ij}\big)\nu s_{ij}n_{ij},
$$
respectively. Since $\sum_{i<j}k_{ij}q_{ij}=\sum_i\norm{x_i}^3\sum_{j\neq i}k_{ij}$ for symmetric coefficients $k_{ij}$ and $\sum_i\norm{x_i}^3\leq\abs x^3$, we obtain $\abs{\tilde C(x)-C(x)}\leq15300\,\nu\abs x^3\leq10^{-12}\abs x^3$, and \ref{el:H6} follows from \textup{(vii)}.
\end{proof}

From now on, let $p$ denote the configuration with the points $p_i=\tilde p_i/\norm{\tilde p_i}$, where $\tilde p$ is the configuration of Proposition~\ref{el:g7}. This is the reference configuration of Section~\ref{sec:unique11}. By Lemma~\ref{el:transfer}, the conditions \ref{el:H1} to \ref{el:H7} hold for $N=11$ with
$$
\begin{gathered}
 A\leq5.108,\quad B\leq6.419,\quad C_0\leq9.94,\quad\eta\leq3\cdot10^{-15},\\
 \kappa\geq0.04528,\quad\sigma^2\geq3.5576,\quad\gamma\leq3.5313,\quad h\leq1.7\cdot10^{-7}.
\end{gathered}
$$ For $c_2=9000^{-1/2}$, we have $\delta^2=(c_2+h)^2\leq1.1112\cdot10^{-4}$, and the numbers of Proposition~\ref{el:rigidity} satisfy
$$
 \varrho_0\leq0.0061,\quad\varrho_1\leq3.5\cdot10^{-5},\quad\varrho_2\leq3.15\cdot10^{-5}.
$$
Hence, Theorem~\ref{el:localthm} applies with $c_3=0.00562$. The constant of Proposition~\ref{el:step5} satisfies $\mu\leq140$, and we obtain
$$
 c_4=\kappa-\gamma c_3-\mu c_3^2\geq0.021,\quad c_5\leq3\cdot10^{-15},\quad\frac{c_5}{c_4}\leq2\cdot10^{-13}.
$$
Together with Corollary~\ref{el:steps}, this leads to the following statement.

\begin{corollary}\label{el:z}
There exists $v^*\in\mathcal T$ with $\abs{v^*}\leq2\cdot10^{-13}$ such that the configuration $z=y(v^*)$ has the following property. If $X$ is a minimizer of $E$ on $(\Sph)^{11}$ and if $x_0,\ldots,x_{10}$ is a labeling of its points with $\sum_{i<j}(\ip{x_i}{x_j}-\tau_{ij})^2<\frac1{9000}$, then there exists an orthogonal matrix $U$ such that $x_i=Uz_i$ for all $i$. Moreover, $z$ is a minimizer of $E$, and every minimizer of $E$ is congruent to $z$.
\end{corollary}

\begin{proof}
By Lemma~\ref{pre:existence}, the energy $E$ has a minimizer $X^1$ on $(\Sph)^{11}$. By Proposition~\ref{el:sep}\textup{(i)}, every minimizer $X$ satisfies $E(X)\leq E(\tilde X)\leq\tilde E$, so that its points have a labeling as in the claim by Corollary~\ref{el:steps}. We fix such a labeling of the points of $X^1$. By Theorem~\ref{el:localthm}\textup{(i)}, there exist an orthogonal matrix $U_1$ and $v^*\in\mathcal T$ with $\abs{v^*}\leq c_5/c_4$ such that $U_1x_i^1=y(v^*)_i$ for all $i$. Then $z=y(v^*)$ is a minimizer of $E$, and the property of $z$ follows from Theorem~\ref{el:localthm}\textup{(ii)}, applied to $z$ with the labeling $z_0,\ldots,z_{10}$ and to $X$.
\end{proof}

\subsection{The symmetry of the minimizer}

It remains to show that the configuration $z$ of Corollary~\ref{el:z} is congruent to $X_{11}^*$. To that end, we consider the two permutations
$$
 \sigma_A=(1\ 7)(2\ 9)(3\ 8)(6\ 10),\quad\sigma_B=(1\ 10)(4\ 5)(6\ 7)
$$
of $\{0,\ldots,10\}$, which commute. The permutation $\sigma_A$ fixes $0,4,5$, and $\sigma_B$ fixes $0,2,3,8,9$. As in Section~\ref{sec:eleven}, let $X_0=(x_0^0,\ldots,x_{10}^0)\in(\R^3)^{11}$ denote the configuration that arises from $\tilde p$ when its coordinates are rounded to $15$ decimal places. The coordinates of $X_0$ are listed in the file \path{README.md} of the repository \cite{Cert11}.

\begin{proposition}\label{el:sym0}
For $\sigma\in\{\sigma_A,\sigma_B\}$ and all $i,j\in\{0,\ldots,10\}$, we have
$$
 \abs{\ip{x_{\sigma(i)}^0}{x_{\sigma(j)}^0}-\ip{x_i^0}{x_j^0}}\leq2\cdot10^{-15}.
$$
\end{proposition}

\begin{proof}
The proof is computer-assisted. The inner products of the points of $X_0$ are rational numbers with the denominator $10^{30}$, and the inequalities are verified in exact arithmetic. In the repository \cite{Cert11}, the verification is contained in \path{LeanCode/N11/Structure/}.
\end{proof}

Proposition~\ref{el:sym0} and the uniqueness of the minimizer imply that the two permutations are induced by orthogonal transformations.

\begin{lemma}\label{el:sym1}
For $\sigma\in\{\sigma_A,\sigma_B\}$, there exists an orthogonal matrix $U_\sigma$ such that $z_{\sigma(i)}=U_\sigma z_i$ for all $i\in\{0,\ldots,10\}$.
\end{lemma}

\begin{proof}
Every coordinate of $\tilde p_i$ differs from the corresponding coordinate of $x_i^0$ by at most $5\cdot10^{-16}$, so that $\abs{\tilde t_{ij}-\ip{x_i^0}{x_j^0}}\leq2\cdot10^{-15}$ for all $i,j$. Together with Proposition~\ref{el:sym0}, we obtain $\abs{\tilde t_{\sigma(i)\sigma(j)}-\tilde t_{ij}}\leq6\cdot10^{-15}$. Moreover, we have $\norm{z_i-p_i}\leq\frac{101}{100}\abs{v^*}$ as in \eqref{el:near}, which gives $\abs{\ip{z_i}{z_j}-t_{ij}}\leq5\cdot10^{-13}$, and $\abs{t_{ij}-\tilde t_{ij}}\leq3\cdot2^{-59}$ by \eqref{el:tr1}. Hence, for $\sigma\in\{\sigma_A,\sigma_B\}$ and for the identity $\sigma$, we have $\abs{\ip{z_{\sigma(i)}}{z_{\sigma(j)}}-\tilde t_{ij}}\leq10^{-12}$ for all $i<j$, and Proposition~\ref{el:g7}\textup{(viii)} gives
$$
 \Big(\sum_{i<j}\big(\ip{z_{\sigma(i)}}{z_{\sigma(j)}}-\tau_{ij}\big)^2\Big)^{1/2}\leq\sqrt{55}\cdot10^{-12}+2^{-45/2}<9000^{-1/2}.
$$
Thus, $z_{\sigma(0)},\ldots,z_{\sigma(10)}$ is a labeling of the points of the minimizer $z$ as in Corollary~\ref{el:z}, and the claim follows from this corollary.
\end{proof}

In order to identify the matrices $U_\sigma$, we need that the points of $z$ span $\R^3$, which follows from the next lemma.

\begin{lemma}\label{el:span}
Let $N\geq3$, and let $X$ be a configuration of $N$ points of $\Sph$ that lie in a two-dimensional subspace of $\R^3$. Then
$$
 E(X)\geq\frac N4\sum_{k=1}^{N-1}\frac1{\sin(k\pi/N)}.
$$
In particular, $E(X)>48$ if $N=11$, and $E(X)>72$ if $N=13$.
\end{lemma}

\begin{proof}
The points of $X$ lie on a great circle. We label them in cyclic order as $x_0,\ldots,x_{N-1}$ and extend the labeling periodically by $x_{i+N}=x_i$. For $k\in\{1,\ldots,N-1\}$ and $i\in\{0,\ldots,N-1\}$, let $g_{i,k}\in(0,2\pi)$ denote the angle from $x_i$ to $x_{i+k}$ in the direction of the labeling. Then $\norm{x_i-x_{i+k}}=2\sin(g_{i,k}/2)$ and $\sum_ig_{i,k}=2\pi k$. Since every pair of points occurs exactly twice among the pairs $(x_i,x_{i+k})$, we have
$$
 E(X)=\frac14\sum_{k=1}^{N-1}\sum_{i=0}^{N-1}\frac1{\sin(g_{i,k}/2)}.
$$
The function $g\mapsto1/\sin(g/2)$ is convex on $(0,2\pi)$, so that Jensen's inequality gives $\sum_i1/\sin(g_{i,k}/2)\geq N/\sin(k\pi/N)$ for every $k$, which proves the claim. The two numerical bounds follow by evaluating the sum.
\end{proof}

The next lemma identifies the matrices $U_\sigma$ of Lemma~\ref{el:sym1}. We state it for $N$ points, because it is also used for thirteen points.

\begin{lemma}\label{el:reflections}
Let $N\geq3$, and let $z=(z_0,\ldots,z_{N-1})$ be a configuration of points of $\Sph$ that span $\R^3$. Let $\sigma_A\neq\sigma_B$ be commuting permutations of $\{0,\ldots,N-1\}$ such that $\sigma_A^2$ and $\sigma_B^2$ are the identity and such that each of $\sigma_A$ and $\sigma_B$ fixes at least three elements. Suppose that, for $\sigma\in\{\sigma_A,\sigma_B\}$, there exists an orthogonal matrix $U_\sigma$ with $z_{\sigma(i)}=U_\sigma z_i$ for all $i$. Then $U_{\sigma_A}$ and $U_{\sigma_B}$ are the reflections in two orthogonal planes through the origin.
\end{lemma}

\begin{proof}
We write $U_A=U_{\sigma_A}$ and $U_B=U_{\sigma_B}$.

First, we show that $U_A$ and $U_B$ are reflections in planes through the origin. Let $\sigma\in\{\sigma_A,\sigma_B\}$. Since $\sigma^2$ is the identity, the matrix $U_\sigma^2$ fixes every point of $z$, and therefore $U_\sigma^2=I$. Hence, $U_\sigma$ is symmetric, and its eigenvalues are $1$ and $-1$. The points $z_i$ with $\sigma(i)=i$ are eigenvectors for the eigenvalue $1$, and there are at least three such points, which are pairwise distinct. A one-dimensional subspace contains only two points of $\Sph$, so that the eigenvalue $1$ has multiplicity at least two. Since $\sigma$ is not the identity and the points of $z$ are pairwise distinct, we have $U_\sigma\neq I$. Hence, the eigenvalue $1$ has multiplicity two, i.e., $U_\sigma$ is the reflection in a plane through the origin.

Next, we show that the planes of $U_A$ and $U_B$ are orthogonal. Since $\sigma_A\sigma_B=\sigma_B\sigma_A$, the matrices $U_AU_B$ and $U_BU_A$ agree on the points of $z$, and therefore $U_AU_B=U_BU_A$. Let $w$ be a unit vector that is orthogonal to the plane of $U_B$. Then $U_BU_Aw=U_AU_Bw=-U_Aw$, so that $U_Aw=\pm w$. If $U_Aw=-w$, then $U_A=U_B$, which is impossible, because $\sigma_A\neq\sigma_B$ and the points of $z$ are pairwise distinct. Hence, $U_Aw=w$, i.e., $w$ lies in the plane of $U_A$.
\end{proof}

We now determine the form of the minimizer.

\begin{proposition}\label{el:form}
The configuration $z$ is congruent to $X_{11}(q)$ for some $q\in\mathcal Q_{11}$.
\end{proposition}

\begin{proof}
Let $U_A=U_{\sigma_A}$ and $U_B=U_{\sigma_B}$ be the orthogonal matrices of Lemma~\ref{el:sym1}. Since $E(z)\leq\tilde E<48$, Lemma~\ref{el:span} shows that the points of $z$ span $\R^3$. Hence, Lemma~\ref{el:reflections} shows that $U_A$ and $U_B$ are the reflections in two orthogonal planes through the origin.

We choose an orthonormal basis of $\R^3$ in which $U_B$ is the reflection in the plane $x=0$ and $U_A$ is the reflection in the plane $y=0$. The point $z_0$ is fixed by $U_A$ and by $U_B$, and after replacing the third basis vector by its negative if necessary, we have $z_0=(0,0,1)$. The points $z_2,z_3,z_8,z_9$ are fixed by $U_B$, and $U_A$ exchanges $z_2$ with $z_9$ and $z_3$ with $z_8$. Since these points are pairwise distinct, there exist $\zeta_0,\zeta_1\in(-1,1)$ such that
$$
 \{z_2,z_9\}=\big\{\big(0,\pm(1-\zeta_0^2)^{1/2},\zeta_0\big)\big\},\quad\{z_3,z_8\}=\big\{\big(0,\pm(1-\zeta_1^2)^{1/2},\zeta_1\big)\big\}.
$$
The points $z_4$ and $z_5$ are fixed by $U_A$ and exchanged by $U_B$, so that $\{z_4,z_5\}=\{(\pm(1-\zeta_2^2)^{1/2},0,\zeta_2)\}$ for some $\zeta_2\in(-1,1)$. The remaining points $z_1,z_6,z_7,z_{10}$ form one orbit of the group generated by $U_A$ and $U_B$, and none of them is fixed by $U_A$ or by $U_B$. Hence, they are the four points $(\pm\xi,\pm(1-\xi^2-\zeta_3^2)^{1/2},\zeta_3)$ with independent signs for some $\xi,\zeta_3\in\R$ with $\xi^2+\zeta_3^2<1$. A comparison with \eqref{eq:family11} shows that, in the chosen basis, the set of the points of $z$ is $X_{11}(q)$ for $q=(\zeta_0,\zeta_1,\zeta_2,\zeta_3,\xi)\in\mathcal Q_{11}$.
\end{proof}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $N=11$]
By Corollary~\ref{el:z}, the configuration $z$ is a minimizer of $E$, and every minimizer of $E$ is congruent to $z$. By Proposition~\ref{el:form}, we have $E(z)=E(X_{11}(q))$ for some $q\in\mathcal Q_{11}$. Since $q_{11}^*$ minimizes the function $q\mapsto E(X_{11}(q))$ on $\mathcal Q_{11}$, we obtain $E(X_{11}^*)\leq E(z)$. Hence, $X_{11}^*$ is a minimizer of $E$ and therefore congruent to $z$. It follows that every $X\in(\Sph)^{11}$ satisfies $E(X)\geq E(X_{11}^*)$, with equality if and only if $X$ is congruent to $X_{11}^*$.
\end{proof}

\begin{remark}
The proof gives the following additional information. By Corollaries~\ref{el:steps} and~\ref{el:z}, we have $\tilde E-10^{-6}<E(X_{11}^*)\leq\tilde E$, and the coordinates of $z$ differ from those of $X_0$ by at most $10^{-10}$. The repository \cite{Cert11} also contains a proof that the identity, the two reflections $U_A$ and $U_B$ and the rotation $U_AU_B$ are the only orthogonal transformations that map the set of the points of $z$ to itself, and that the convex hull of $z$ has $18$ triangular faces.
\end{remark}

\section{Thirteen points on \texorpdfstring{$\Sph$}{S2}}\label{app:thirteen}

In this appendix, we prove Theorem~\ref{thm:main} for $N=13$. The certificates are contained in the repository \cite{Cert13}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. The proof has the same structure as the proof for eleven points in Appendix~\ref{app:eleven}, and the local part is the one of Section~\ref{el:sec:local}. We use the notation of Section~\ref{sec:eleven}, i.e., $\varphi(t)=(2-2t)^{-1/2}$, $\tilde E=58.853230612$ and $\theta=1/10$, and the points of a configuration are labeled by $0,\ldots,12$.

\subsection{Steps 1 to 3}\label{th:sec:global}

As for eleven points, we start with an upper bound for the minimal energy and with Step 1.

\begin{proposition}\label{th:sep}
The following statements hold.
\begin{enumerate}
\item There exists a configuration $\tilde X$ of thirteen points of $\Sph$ with rational coordinates such that $E(\tilde X)\leq\tilde E$.
\item Every configuration $X$ with $E(X)\leq\tilde E$ satisfies $\ip{x_i}{x_j}<\frac{773}{1000}$ for all $i\neq j$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and proceeds as the proof of Proposition~\ref{el:sep}. For \textup{(ii)}, the polynomial $f$ in the linear programming bound \eqref{eq:lp} has degree $9$, the inequality $\varphi-f>\tilde E-e$ is verified on $[\frac{773}{1000},\frac{49993}{50000}]$, and for $t>\frac{49993}{50000}$ we have $\varphi(t)>\tilde E$. In the repository \cite{Cert13}, the certificates are contained in \path{Certificates/G1_UpperBound/} and \path{Certificates/G2_LinearProgramming/}.
\end{proof}

Hence, Step 1 holds with $c_1=\frac{773}{1000}$. The first part of Step 2 is the content of the following statement, in which patterns are defined as in Section~\ref{sec:eleven} with the threshold $\theta=1/10$.

\begin{proposition}\label{th:patterns}
There exist nine graphs on $\{0,\ldots,12\}$ such that the points of every configuration $X$ with $E(X)\leq\tilde E$ have a labeling $x_0,\ldots,x_{12}$ with the pattern of one of these nine graphs.
\end{proposition}

\begin{proof}
The proof is computer-assisted and has two parts. In the first part, we show for each graph $g$ of an explicit list of $2504$ graphs on $7$, $8$, $9$ or $13$ vertices that no configuration $X$ with $E(X)\leq\tilde E$ contains points with the pattern $g$. For a graph $g$ on $k$ vertices, this follows from Proposition~\ref{prop:typed} with a certificate of degree $6$, $8$ or $10$ in which each of the $k$ points with the pattern $g$ has its own type and the other $13-k$ points share one type. The value $e$ of this certificate exceeds $\tilde E$, and its slacks are nonnegative for all inner products that satisfy the inequalities of the pattern $g$ and the bound of Proposition~\ref{th:sep}\textup{(ii)}. In the second part, an exhaustive enumeration, which adds the vertices of a graph one at a time, shows that every graph on thirteen vertices that contains none of these $2504$ graphs as an induced subgraph is isomorphic to one of nine graphs. In the repository \cite{Cert13}, the certificates of the first part are contained in \path{Certificates/G3_Exclusions/}, and the enumeration is contained in \path{Certificates/G4_Enumeration/}.
\end{proof}

One of the nine graphs is the graph $g_*$ of Section~\ref{sec:eleven}, which has $33$ edges. Let $\tau_{ij}$, $0\leq i<j\leq12$, denote the rational approximations of the inner products $\ip{\tilde x_i}{\tilde x_j}$ that are part of the certificate of Proposition~\ref{th:penalty} below. We define $J_{ij}=[\frac1{10},\frac{773}{1000}]$ if $\{i,j\}$ is an edge of $g_*$ and $J_{ij}=[-1,\frac1{10}]$ otherwise, and we let $I_{ij}$ denote the intersection of $J_{ij}$ with the interval that arises from $[\tau_{ij}-\frac1{10},\tau_{ij}+\frac1{10}]$ when its end points are rounded outwards to four decimal places. The second part of Step 2 is the content of the following statement.

\begin{proposition}\label{th:box}
Let $X$ be a configuration with $E(X)\leq\tilde E$ whose points have a labeling with the pattern of one of the nine graphs of Proposition~\ref{th:patterns}. Then the points of $X$ have a labeling $x_0,\ldots,x_{12}$ with $\ip{x_i}{x_j}\in I_{ij}$ for all $0\leq i<j\leq12$.
\end{proposition}

\begin{proof}
The proof is computer-assisted and has two parts. Let $\mathcal K$ denote the set of all families $(t_{ij})_{i<j}$ with $t_{ij}\in J_{ij}$ for all $i<j$. In the first part, we consider two sets $\mathcal A$ and $\mathcal B$ that arise from $\mathcal K$ when the interval $J_{ij}$ is replaced by $[-1,\frac{773}{1000}]$ for eight pairs $\{i,j\}$ each. We verify that, after a relabeling of the vertices, the inner products of every labeling that has one of the nine patterns and satisfies the bound of Proposition~\ref{th:sep}\textup{(ii)} form a family in $\mathcal A$ or in $\mathcal B$. In the second part, the set of all families in $\mathcal A\cup\mathcal B$ with $t_{ij}\notin I_{ij}$ for some $i<j$ is covered by finitely many products of intervals. For each of these products, we use Proposition~\ref{prop:typed} with a certificate of degree $6$ or $8$ in which every point has its own type. The value $e$ of this certificate exceeds $\tilde E$, and its slacks are nonnegative for all inner products in the product. In the repository \cite{Cert13}, the certificates are contained in \path{Certificates/G5_Cells/}.
\end{proof}

The next statement is Step 3. Its first part ensures that every labeling that satisfies \eqref{eq:box} satisfies $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$.

\begin{proposition}\label{th:penalty}
The following statements hold.
\begin{enumerate}
\item We have $\frac{201}{1000}\leq\tau_{ij}\leq\frac{672}{1000}$ if $\{i,j\}$ is an edge of $g_*$, and $\tau_{ij}\leq-\frac1{1000}$ otherwise.
\item Let $X$ be a configuration, and let $x_0,\ldots,x_{12}$ be a labeling of its points with $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$. Then
$$
 E(X)-\frac3{1000}\sum_{i<j}\big(\ip{x_i}{x_j}-\tau_{ij}\big)^2>\tilde E-10^{-7}.
$$
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. Statement \textup{(i)} consists of inequalities between rational numbers. Statement \textup{(ii)} uses Proposition~\ref{prop:typed} with a certificate of degree $6$ in which every point has its own type. The value $e$ of this certificate exceeds $\tilde E-10^{-7}$, and for all inner products with $\ip{x_i}{x_j}\in I_{ij}$, the sum of its slacks is bounded from below as in \eqref{eq:penaltybound} with the penalties $\omega_{ij}(t)=\frac3{1000}(t-\tau_{ij})^2$. In the repository \cite{Cert13}, the certificate is contained in \path{Certificates/G6_InnerBox/}, and the verification of \textup{(i)} is contained in \path{Certificates/Theorem/}.
\end{proof}

In particular, Proposition~\ref{prop:penalty} holds for $N=13$ with $c_2=30000^{-1/2}$. We summarize Steps 1 to 3 as follows.

\begin{corollary}\label{th:steps}
Let $X$ be a configuration of thirteen points with $E(X)\leq\tilde E$. Then $E(X)>\tilde E-10^{-7}$, and the points of $X$ have a labeling $x_0,\ldots,x_{12}$ with
$$
 \sum_{i<j}\big(\ip{x_i}{x_j}-\tau_{ij}\big)^2<\frac1{30000}.
$$
\end{corollary}

\begin{proof}
By Propositions~\ref{th:sep}\textup{(ii)}, \ref{th:patterns} and~\ref{th:box}, the points of $X$ have a labeling with $\ip{x_i}{x_j}\in I_{ij}$ for all $i<j$. For this labeling, Proposition~\ref{th:penalty}\textup{(ii)} and the inequality $E(X)\leq\tilde E$ give both claims.
\end{proof}

\subsection{The constants for thirteen points}

The local part of the proof is Theorem~\ref{el:localthm}. Its conditions follow from the next statement, which is the analogue of Proposition~\ref{el:g7}. Let $R_1$ and $R_2$ denote the reflections of $\R^3$ in the planes $x=0$ and $y=0$, respectively, and let
$$
 \sigma_1=(5\ 6)(7\ 8)(9\ 11)(10\ 12),\quad\sigma_2=(1\ 2)(3\ 4)(9\ 10)(11\ 12)
$$
be permutations of $\{0,\ldots,12\}$.

\begin{proposition}\label{th:g7}
Let $N=13$ and $\nu=2^{-59}$. There exist $\tilde p=(\tilde p_0,\ldots,\tilde p_{12})\in(\R^3)^{13}$ with rational coordinates and rational numbers $a_{ij}=a_{ji}$, $b_{ij}=b_{ji}$ and $c_{ij}=c_{ji}$, $i\neq j$, with the following properties.
\begin{enumerate}
\item The statements \textup{(i)} to \textup{(viii)} of Proposition~\ref{el:g7} hold with the numbers $\tau_{ij}$ of Section~\ref{th:sec:global} and with the constants
$$
 \tilde A=\frac{3475}{512},\quad\tilde B=\frac{1249}{128},\quad\tilde C_0=\frac{18291}{1024},\quad\tilde\kappa=\frac{39}{2048},\quad\tilde\sigma^2=\frac{1085}{256},\quad\tilde\gamma=\frac{89}{16}
$$
and $\tilde\eta=9.8\cdot10^{-18}$, $\tilde h=2^{-22}$.
\item We have $\tilde p_{\sigma_m(i)}=R_m\tilde p_i$ for all $i\in\{0,\ldots,12\}$ and $m\in\{1,2\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and proceeds as the proof of Proposition~\ref{el:g7}, with symmetric matrices of order $39$. Statement \textup{(ii)} consists of identities between rational numbers. In the repository \cite{Cert13}, the data and the certificates of \textup{(i)} are contained in \path{Certificates/G7_LocalConstants/}, and the verification of \textup{(ii)} is contained in \path{Certificates/Theorem/}.
\end{proof}

Let $p$ denote the configuration with the points $p_i=\tilde p_i/\norm{\tilde p_i}$, which is the reference configuration of Section~\ref{sec:unique11} for $N=13$. By Lemma~\ref{el:transfer}, the conditions \ref{el:H1} to \ref{el:H7} hold for $N=13$ with
$$
\begin{gathered}
 A\leq6.788,\quad B\leq9.758,\quad C_0\leq17.863,\quad\eta\leq3\cdot10^{-15},\\
 \kappa\geq0.019042,\quad\sigma^2\geq4.2382,\quad\gamma\leq5.5626,\quad h\leq2.4\cdot10^{-7}.
\end{gathered}
$$
For $c_2=30000^{-1/2}$, we have $\delta^2=(c_2+h)^2\leq3.3337\cdot10^{-5}$, and the numbers of Proposition~\ref{el:rigidity} satisfy
$$
 \varrho_0\leq0.00154,\quad\varrho_1\leq8.44\cdot10^{-6},\quad\varrho_2\leq7.9\cdot10^{-6}.
$$
Hence, Theorem~\ref{el:localthm} applies with $c_3=0.002811$. The constant of Proposition~\ref{el:step5} satisfies $\mu\leq247$, and we obtain
$$
 c_4=\kappa-\gamma c_3-\mu c_3^2\geq0.00145,\quad c_5\leq3\cdot10^{-15},\quad\frac{c_5}{c_4}\leq3\cdot10^{-12}.
$$
As for eleven points, this leads to the following statement.

\begin{corollary}\label{th:z}
There exists $v^*\in\mathcal T$ with $\abs{v^*}\leq3\cdot10^{-12}$ such that the configuration $z=y(v^*)$ has the following property. If $X$ is a minimizer of $E$ on $(\Sph)^{13}$ and if $x_0,\ldots,x_{12}$ is a labeling of its points with $\sum_{i<j}(\ip{x_i}{x_j}-\tau_{ij})^2<\frac1{30000}$, then there exists an orthogonal matrix $U$ such that $x_i=Uz_i$ for all $i$. Moreover, $z$ is a minimizer of $E$, and every minimizer of $E$ is congruent to $z$.
\end{corollary}

\begin{proof}
The proof is the proof of Corollary~\ref{el:z}, with Proposition~\ref{th:sep}\textup{(i)} and Corollary~\ref{th:steps} in place of Proposition~\ref{el:sep}\textup{(i)} and Corollary~\ref{el:steps}.
\end{proof}

\subsection{The symmetry of the minimizer}

It remains to show that the configuration $z$ of Corollary~\ref{th:z} is congruent to $X_{13}^*$. The permutations $\sigma_1$ and $\sigma_2$ commute, $\sigma_1$ fixes $0,1,2,3,4$, and $\sigma_2$ fixes $0,5,6,7,8$.

\begin{lemma}\label{th:sym1}
For $\sigma\in\{\sigma_1,\sigma_2\}$, there exists an orthogonal matrix $U_\sigma$ such that $z_{\sigma(i)}=U_\sigma z_i$ for all $i\in\{0,\ldots,12\}$.
\end{lemma}

\begin{proof}
By Proposition~\ref{th:g7}\textup{(ii)}, the inner products $t_{ij}=\ip{p_i}{p_j}$ satisfy $t_{\sigma(i)\sigma(j)}=t_{ij}$ for all $i,j$. Moreover, we have $\norm{z_i-p_i}\leq\frac{101}{100}\abs{v^*}$ as in \eqref{el:near}, which gives $\abs{\ip{z_i}{z_j}-t_{ij}}\leq7\cdot10^{-12}$. Hence, for $\sigma\in\{\sigma_1,\sigma_2\}$ and for the identity $\sigma$, we have $\abs{\ip{z_{\sigma(i)}}{z_{\sigma(j)}}-t_{ij}}\leq7\cdot10^{-12}$ for all $i<j$, and \ref{el:H7} gives
$$
 \Big(\sum_{i<j}\big(\ip{z_{\sigma(i)}}{z_{\sigma(j)}}-\tau_{ij}\big)^2\Big)^{1/2}\leq\sqrt{78}\cdot7\cdot10^{-12}+2.4\cdot10^{-7}<30000^{-1/2}.
$$
Thus, $z_{\sigma(0)},\ldots,z_{\sigma(12)}$ is a labeling of the points of the minimizer $z$ as in Corollary~\ref{th:z}, and the claim follows from this corollary.
\end{proof}

We now determine the form of the minimizer.

\begin{proposition}\label{th:form}
The configuration $z$ is congruent to $X_{13}(q)$ for some $q\in\mathcal Q_{13}$.
\end{proposition}

\begin{proof}
Let $U_1=U_{\sigma_1}$ and $U_2=U_{\sigma_2}$ be the orthogonal matrices of Lemma~\ref{th:sym1}. Since $E(z)\leq\tilde E<72$, Lemma~\ref{el:span} shows that the points of $z$ span $\R^3$. Hence, Lemma~\ref{el:reflections} shows that $U_1$ and $U_2$ are the reflections in two orthogonal planes through the origin.

We choose an orthonormal basis of $\R^3$ in which $U_1$ is the reflection in the plane $x=0$ and $U_2$ is the reflection in the plane $y=0$. The point $z_0$ is fixed by $U_1$ and by $U_2$, and after replacing the third basis vector by its negative if necessary, we have $z_0=(0,0,1)$. The points $z_1,z_2,z_3,z_4$ are fixed by $U_1$, and $U_2$ exchanges $z_1$ with $z_2$ and $z_3$ with $z_4$. Since these points are pairwise distinct, there exist $\zeta_0,\zeta_1\in(-1,1)$ such that
$$
 \{z_1,z_2\}=\big\{\big(0,\pm(1-\zeta_0^2)^{1/2},\zeta_0\big)\big\},\quad\{z_3,z_4\}=\big\{\big(0,\pm(1-\zeta_1^2)^{1/2},\zeta_1\big)\big\}.
$$
In the same way, the points $z_5,z_6,z_7,z_8$ are fixed by $U_2$, and $U_1$ exchanges $z_5$ with $z_6$ and $z_7$ with $z_8$, so that there exist $\zeta_2,\zeta_3\in(-1,1)$ with
$$
 \{z_5,z_6\}=\big\{\big(\pm(1-\zeta_2^2)^{1/2},0,\zeta_2\big)\big\},\quad\{z_7,z_8\}=\big\{\big(\pm(1-\zeta_3^2)^{1/2},0,\zeta_3\big)\big\}.
$$
The remaining points $z_9,z_{10},z_{11},z_{12}$ form one orbit of the group generated by $U_1$ and $U_2$, and none of them is fixed by $U_1$ or by $U_2$. Hence, they are the four points $(\pm\xi,\pm(1-\xi^2-\zeta_4^2)^{1/2},\zeta_4)$ with independent signs for some $\xi,\zeta_4\in\R$ with $\xi^2+\zeta_4^2<1$. A comparison with \eqref{eq:family13} shows that, in the chosen basis, the set of the points of $z$ is $X_{13}(q)$ for $q=(\zeta_0,\zeta_1,\zeta_2,\zeta_3,\xi,\zeta_4)\in\mathcal Q_{13}$.
\end{proof}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $N=13$]
By Corollary~\ref{th:z}, the configuration $z$ is a minimizer of $E$, and every minimizer of $E$ is congruent to $z$. By Proposition~\ref{th:form}, we have $E(z)=E(X_{13}(q))$ for some $q\in\mathcal Q_{13}$. Since $q_{13}^*$ minimizes the function $q\mapsto E(X_{13}(q))$ on $\mathcal Q_{13}$, we obtain $E(X_{13}^*)\leq E(z)$. Hence, $X_{13}^*$ is a minimizer of $E$ and therefore congruent to $z$. It follows that every $X\in(\Sph)^{13}$ satisfies $E(X)\geq E(X_{13}^*)$, with equality if and only if $X$ is congruent to $X_{13}^*$.
\end{proof}

\begin{remark}
By Corollaries~\ref{th:steps} and~\ref{th:z}, we have $\tilde E-10^{-7}<E(X_{13}^*)\leq\tilde E$. The repository \cite{Cert13} also contains a proof that the identity, the two reflections $U_1$ and $U_2$ and the rotation $U_1U_2$ are the only orthogonal transformations that map the set of the points of $z$ to itself, and that the convex hull of $z$ has $22$ triangular faces and $33$ edges, which are the edges of the graph $g_*$.
\end{remark}

\section{Fourteen points on \texorpdfstring{$\Sph$}{S2}}\label{app:fourteen}

In this appendix, we prove Theorem~\ref{thm:main} for $N=14$. The certificates are contained in the repository \cite{Cert14}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. We use the notation of Section~\ref{sec:fourteen}. In particular, we have $\varphi(t)=(2-2t)^{-1/2}$, $E^*=E(X_{14}^*)$ and $q^*=q_{14}^*$, and we set
$$
 r^*=\big(1-(q^*)^2\big)^{1/2},\quad\tau=1.95\cdot10^{-4}.
$$
Moreover, the decimal numbers $0.8$, $-0.98$ and $-0.99$ that occur as bounds for inner products stand for the nearest binary floating-point numbers of double precision, which are the numbers that are stored in the certificates.

\subsection{The candidate}

We start with the definition of $q_{14}^*$ in Section~\ref{sec:config14}, which rests on the following statement.

\begin{proposition}\label{fo:height}
Let
$$
 q_0=0.45536779516246300350924502372107445741075259468695.
$$
Then the derivative of the map $q\mapsto E(X_{14}(q))$ has exactly one zero $q_{14}^*$ in the interval $[q_0-10^{-40},q_0+10^{-40}]$. Moreover, we have $\abs{q_{14}^*-q_0}\leq2\cdot10^{-51}$ and $\abs{E^*-69.3063632966264}\leq10^{-12}$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. In interval arithmetic, we verify that the derivative of the map $q\mapsto E(X_{14}(q))$ changes its sign on the interval and that the second derivative is positive there, and we enclose $q_{14}^*$ and $E^*$. In the repository \cite{Cert14}, the certificate is contained in \path{Certificates/Height.lean}, \path{Certificates/HeightSound.lean} and \path{Certificates/N14Cert/Height/}.
\end{proof}

In particular, we have $0.45536<q^*<0.45537$ and $0.8903<r^*<0.8904$. Recall that a configuration $Z$ is a critical point of $E$ if, for every $x\in Z$, the vector $\sum_{y\in Z\setminus\{x\}}\varphi'(\ip xy)\,y$ is a multiple of $x$. The next lemma is the statement of Section~\ref{sec:candidate} that follows from the principle of symmetric criticality. We give a direct proof.

\begin{lemma}\label{fo:critical}
The configuration $X_{14}^*$ is a critical point of $E$.
\end{lemma}

\begin{proof}
For $0<q<1$ and $x\in X_{14}(q)$, let $G_x$ denote the component of the vector $\sum_{y\neq x}\varphi'(\ip xy)\,y$ that is orthogonal to $x$, where $y$ ranges over the points of $X_{14}(q)$. If $U$ is an orthogonal matrix that maps the set $X_{14}(q)$ to itself, then $G_{Ux}=UG_x$ for all $x\in X_{14}(q)$. We use this identity for three orthogonal matrices.

First, let $U$ be the rotation about the third coordinate axis by the angle $\pi/3$, and let $x$ be one of the two poles. Then $Ux=x$, so that $UG_x=G_x$. Since $G_x$ is orthogonal to $x$, it follows that $G_x=0$.

Next, let $x=(r\cos a,r\sin a,z)$ be a vertex of one of the two hexagons, where $r=(1-q^2)^{1/2}$ and $z=\pm q$, and let $U$ be the reflection in the plane that is spanned by $x$ and $(0,0,1)$. Since $a$ is a multiple of $\pi/6$, the matrix $U$ maps $X_{14}(q)$ to itself, and it fixes $x$. Hence, $G_x$ lies in this plane, and since $G_x$ is orthogonal to $x$, we have $G_x=g_xm_x$ for some $g_x\in\R$, where $m_x=(-z\cos a,-z\sin a,r)$. The rotation about the third coordinate axis by the angle $\pi/3$ maps $m_x$ to $m_{Ux}$, so that $g_x$ has the same value $g_+$ for the six vertices with $z=q$ and the same value $g_-$ for the six vertices with $z=-q$. Further, let $U$ be the rotation about the third coordinate axis by the angle $\pi/6$ followed by the reflection in the plane $z=0$. Then $U$ maps $X_{14}(q)$ to itself, it exchanges the two hexagons, and it satisfies $Um_x=-m_{Ux}$. Hence, we have $g_-=-g_+$.

Finally, we compute the derivative of the map $q\mapsto E(X_{14}(q))$. The derivative of a vertex $x$ with respect to $q$ is $\frac1rm_x$ if $z=q$ and $-\frac1rm_x$ if $z=-q$, and the poles do not depend on $q$. Since these derivatives are orthogonal to $x$, the chain rule gives
$$
 \frac{d}{dq}E(X_{14}(q))=\frac6rg_+-\frac6rg_-=\frac{12}rg_+.
$$
For $q=q^*$, the left-hand side vanishes. Hence, we have $g_+=g_-=0$, i.e., $G_x=0$ for all $x\in X_{14}^*$.
\end{proof}

As in Section~\ref{sec:candidate}, the two poles of $X_{14}^*$ have the type $P$, and the twelve vertices of its hexagons have the type $R$. The sets of the inner products of the pairs of distinct points of $X_{14}^*$ with given types are
$$
 V_{PP}=\{-1\},\quad V_{PR}=\{q^*,-q^*\},\quad V_{RR}=V_=\cup V_{\neq},
$$
where the sets
$$
\begin{aligned}
 V_=&=\big\{(q^*)^2+\kappa\,(r^*)^2:\kappa\in\{\tfrac12,-\tfrac12,-1\}\big\},\\
 V_{\neq}&=\big\{-(q^*)^2+\kappa\,(r^*)^2:\kappa\in\{\tfrac{\sqrt3}2,0,-\tfrac{\sqrt3}2\}\big\}
\end{aligned}
$$
contain the inner products of two vertices of the same hexagon and of different hexagons, respectively. Here, $\kappa$ is the cosine of the difference of the azimuths of the two vertices. A direct evaluation with the bounds for $q^*$ shows that
\begin{equation}\label{fo:gap}
 \abs{g-g'}>0.018,\quad g\in V_=,\quad g'\in V_{\neq}.
\end{equation}

\subsection{Steps 1 to 3}

As in Section~\ref{sec:fourteen}, we write $m(X)$ and $M(X)$ for the smallest and the largest inner product of two distinct points of a configuration $X$. The next statement contains Steps 1 and 2.

\begin{proposition}\label{fo:cases}
Let $X$ be a configuration of fourteen points.
\begin{enumerate}
\item If $M(X)\geq0.8$, then $E(X)>E^*+0.086$.
\item If $m(X)\geq-0.99$, then $E(X)>E^*+3.6\cdot10^{-4}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and uses three certificates. For \textup{(i)}, we use the three-point bound of \cite[Theorem~7]{CW}, which is the case of a single type of Proposition~\ref{prop:typed}, with a certificate of degree $16$. Its slack is nonnegative, and it is bounded from below by a positive constant at all triples that contain two points with an inner product of at least $0.8$. Since such a pair of points lies in twelve triples, this bound gives $E(X)>E^*+0.086$. For \textup{(ii)}, the case $m(X)\geq-0.98$ is covered by a certificate of degree $40$ with a single type, whose value $e$ exceeds $E^*+3.6\cdot10^{-4}$ and whose slack is nonnegative for all inner products in $[-0.98,1)$. The case $-0.99\leq m(X)\leq-0.98$ is covered by a certificate of degree $20$ with $e>E^*+3.6\cdot10^{-4}$ and with two types, where two points with the inner product $m(X)$ have the type $P$ and the other twelve points have the type $R$. In the repository \cite{Cert14}, the certificates are contained in the folders \path{Case0Pos}, \path{Case0Close}, \path{Case0Id}, \path{Case1}, \path{Case1Id}, \path{Case2Ppr}, \path{Case2Prr}, \path{Case2Rrr} and \path{Case2Id} of \path{Certificates/N14Cert/}, and the rational data from which they were generated are contained in \path{Certificates/Source/Certificates/}.
\end{proof}

Hence, Step 1 holds with $c_1=0.8$, and the class $\cC_*$ of Step 2 consists of all configurations $X$ with $m(X)\leq-0.99$ and $M(X)\leq0.8$. For $X\in\cC_*$, we fix two points $P,Q\in X$ with $\ip PQ=m(X)$, assign the type $P$ to these two points and the type $R$ to the other twelve points, and denote by $\sigma(x)\in\{P,R\}$ the type of $x\in X$. For a triple $T$ of points of $X$, let $s(T)\in\R^3$ denote the triple of its inner products, and let $\mathcal N_T\subseteq\R^3$ denote the set of the triples of inner products of all triples of points of $X_{14}^*$ with the same types as $T$, in every order that is compatible with the types. We set
$$
 \operatorname{dist}(T)=\min_{s\in\mathcal N_T}\norm{s(T)-s}.
$$
The following statement is Step 3. Its third part is Proposition~\ref{prop:cap} with $c_2=\tau$.

\begin{proposition}\label{fo:cap}
Let $X\in\cC_*$. Then the following holds.
\begin{enumerate}
\item We have $E(X)>E^*-3.65\cdot10^{-13}$.
\item If $\operatorname{dist}(T)\geq\frac1{100}$ for some triple $T$ of points of $X$, then $E(X)>E^*$.
\item If $\operatorname{dist}(\ip xy,V_{\sigma(x)\sigma(y)})\geq\tau$ for some distinct $x,y\in X$, then $E(X)>E^*$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. It uses Proposition~\ref{prop:typed} with one certificate of degree $20$ with the types $P$ and $R$ and with $0<E^*-e<3.65\cdot10^{-13}$. Its slack $\lambda_T$ is nonnegative at all triples $T$ of all configurations $X\in\cC_*$, and it satisfies
\begin{equation}\label{fo:thresholds}
 \lambda_T\geq4\cdot10^{-14}\ \text{ if }\ \operatorname{dist}(T)\geq\tau,\qquad\lambda_T\geq10^{-12}\ \text{ if }\ \operatorname{dist}(T)\geq\frac1{100}.
\end{equation}
Statement \textup{(i)} follows from $E(X)\geq e$, and statement \textup{(ii)} from $E(X)-e\geq10^{-12}>E^*-e$. For \textup{(iii)}, observe that every coordinate of an element of $\mathcal N_T$ belongs to the set $V_{\ell\ell'}$ of the types $\ell,\ell'$ of the corresponding pair of points. Hence, each of the twelve triples $T$ that contain $x$ and $y$ satisfies $\operatorname{dist}(T)\geq\tau$, and Proposition~\ref{prop:typed} gives $E(X)-e\geq12\cdot4\cdot10^{-14}>E^*-e$. The bounds \eqref{fo:thresholds} are verified by a Taylor expansion of the slack near each element of the sets $\mathcal N_T$ and by subdivision elsewhere. In the repository \cite{Cert14}, the certificates are contained in the folders \path{CapPpr}, \path{CapPrr}, \path{CapRrr}, \path{CapId}, \path{LocalN*}, \path{AnnN*} and \path{CoreN*} of \path{Certificates/N14Cert/}, and the rational data from which they were generated are contained in \path{Certificates/Source/Certificates/CaseIII_cap_D20/}.
\end{proof}

Propositions~\ref{fo:cases} and~\ref{fo:cap} have the following consequence for the inner products of a configuration $X$ with $E(X)\leq E^*$.

\begin{lemma}\label{fo:types}
Let $X$ be a configuration with $E(X)\leq E^*$, and let $P,Q\in X$ with $\ip PQ=m(X)$. Then the following holds.
\begin{enumerate}
\item We have $\ip PQ\leq-1+\tau$.
\item For every $x\in X\setminus\{P,Q\}$, there exists $\epsilon(x)\in\{1,-1\}$ such that
$$
 \abs{\ip Px-\epsilon(x)\,q^*}\leq\tau,\quad\abs{\ip Qx+\epsilon(x)\,q^*}\leq\tau.
$$
\item For all distinct $x,y\in X\setminus\{P,Q\}$, we have $\operatorname{dist}(\ip xy,V_=)\leq\tau$ if $\epsilon(x)=\epsilon(y)$, and $\operatorname{dist}(\ip xy,V_{\neq})\leq\tau$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
By Proposition~\ref{fo:cases}, we have $X\in\cC_*$. Hence, Proposition~\ref{fo:cap}\textup{(iii)} shows that $\operatorname{dist}(\ip xy,V_{\sigma(x)\sigma(y)})<\tau$ for all distinct $x,y\in X$. For the pair $P,Q$, this is \textup{(i)}.

For \textup{(ii)}, let $x\in X\setminus\{P,Q\}$. Then there exist $\epsilon,\epsilon'\in\{1,-1\}$ with $\abs{\ip Px-\epsilon q^*}\leq\tau$ and $\abs{\ip Qx-\epsilon'q^*}\leq\tau$. By \textup{(i)}, we have $\abs{\ip Px+\ip Qx}\leq\norm{P+Q}=(2+2\ip PQ)^{1/2}\leq(2\tau)^{1/2}<2q^*-2\tau$, which implies that $\epsilon'=-\epsilon$.

For \textup{(iii)}, let $x,y\in X\setminus\{P,Q\}$ be distinct, and let $g\in V_=\cup V_{\neq}$ with $\abs{\ip xy-g}\leq\tau$. Suppose by contradiction that $g\in V_{\neq}$ and $\epsilon(x)=\epsilon(y)$, or that $g\in V_=$ and $\epsilon(x)\neq\epsilon(y)$. We consider the triple $T=\{P,x,y\}$ with $s(T)=(\ip Px,\ip Py,\ip xy)$. The elements of $\mathcal N_T$ are the triples $(\epsilon q^*,\epsilon'q^*,g')$ with $\epsilon,\epsilon'\in\{1,-1\}$, where $g'\in V_=$ if $\epsilon=\epsilon'$ and $g'\in V_{\neq}$ otherwise. If $(\epsilon,\epsilon')\neq(\epsilon(x),\epsilon(y))$, then the distance between $s(T)$ and such a triple is at least $2q^*-\tau$. Otherwise, \eqref{fo:gap} shows that this distance is at least $\abs{g-g'}-\tau>\frac1{100}$. Hence, we have $\operatorname{dist}(T)\geq\frac1{100}$, and Proposition~\ref{fo:cap}\textup{(ii)} gives $E(X)>E^*$, which is a contradiction.
\end{proof}

\subsection{Step 4}

As in Section~\ref{sec:fourteen}, a configuration near $X_{14}^*$ is described by $25$ coordinates. For $\zeta=(\alpha,\beta,z_1,\ldots,z_{12},\vartheta_2,\ldots,\vartheta_{12})\in\R^{25}$ with $\alpha^2+\beta^2<1$ and $\abs{z_i}<1$, and for $\vartheta_1=0$, we denote by $X(\zeta)$ the configuration that consists of the points $(0,0,1)$ and $(\alpha,\beta,-(1-\alpha^2-\beta^2)^{1/2})$ and of the twelve points
$$
 \big((1-z_i^2)^{1/2}\cos\vartheta_i,\ (1-z_i^2)^{1/2}\sin\vartheta_i,\ z_i\big),\quad1\leq i\leq12.
$$
Let $\zeta^*\in\R^{25}$ denote the vector with $\alpha=\beta=0$, with $z_i=q^*$ and $\vartheta_i=(i-1)\frac\pi3$ for $1\leq i\leq6$, and with $z_i=-q^*$ and $\vartheta_i=(i-7)\frac\pi3+\frac\pi6$ for $7\leq i\leq12$, so that $X(\zeta^*)=X_{14}^*$. The following statement is Step 4 with the map $Y(w)=X(\zeta^*+w)$ and with $c_3=0.0075$.

\begin{proposition}\label{fo:rigidity}
Let $X$ be a configuration with $E(X)\leq E^*$. Then $X$ is congruent to $X(\zeta^*+D)$ for some $D\in\R^{25}$ with $\abs D\leq0.0075$ whose coordinates have absolute value at most $\frac1{125}$.
\end{proposition}

\begin{proof}
Let $P,Q\in X$ with $\ip PQ=m(X)$, and let $\epsilon(x)$, $x\in X\setminus\{P,Q\}$, be the signs of Lemma~\ref{fo:types}. Exchanging $P$ and $Q$ replaces every $\epsilon(x)$ by $-\epsilon(x)$. Hence, we may assume that there exists a point $x^0\in X\setminus\{P,Q\}$ with $\epsilon(x^0)=1$. After an orthogonal transformation, we have $P=(0,0,1)$, and for every $x\in X\setminus\{P,Q\}$ we write
$$
 x=(\rho_x\cos\vartheta_x,\rho_x\sin\vartheta_x,z_x),\quad\rho_x=(1-z_x^2)^{1/2},
$$
where $\vartheta_{x^0}=0$. We set $\theta=3.6\,\tau$ and $K_==\{\frac12,-\frac12,-1\}$, $K_{\neq}=\{\frac{\sqrt3}2,0,-\frac{\sqrt3}2\}$.

\textbf{Step 1.} We bound the heights and the cosines of the differences of the azimuths. Since $z_x=\ip Px$, Lemma~\ref{fo:types}\textup{(ii)} gives $\abs{z_x-\epsilon(x)\,q^*}\leq\tau$. The derivative of the function $z\mapsto(1-z^2)^{1/2}$ has absolute value at most $0.52$ for $\abs z\leq q^*+\tau$, so that
\begin{equation}\label{fo:rho}
 \abs{\rho_x-r^*}\leq0.52\,\tau.
\end{equation}
Now let $x,y\in X\setminus\{P,Q\}$ be distinct. By Lemma~\ref{fo:types}\textup{(iii)}, there exist a sign $\epsilon\in\{1,-1\}$ and a number $\kappa$ with $\abs{\ip xy-\epsilon(q^*)^2-\kappa(r^*)^2}\leq\tau$, where $\epsilon=1$ and $\kappa\in K_=$ if $\epsilon(x)=\epsilon(y)$, and $\epsilon=-1$ and $\kappa\in K_{\neq}$ otherwise. Since $\ip xy=z_xz_y+\rho_x\rho_y\cos(\vartheta_x-\vartheta_y)$, we have
$$
 \rho_x\rho_y\big(\cos(\vartheta_x-\vartheta_y)-\kappa\big)=\big(\ip xy-\epsilon(q^*)^2-\kappa(r^*)^2\big)-\big(z_xz_y-\epsilon(q^*)^2\big)-\kappa\big(\rho_x\rho_y-(r^*)^2\big).
$$
The three terms on the right-hand side have absolute values at most $\tau$, $2q^*\tau+\tau^2$ and $1.04\,r^*\tau+\tau^2$, respectively, and we have $\rho_x\rho_y\geq(r^*-0.52\,\tau)^2$ by \eqref{fo:rho}. Evaluating these bounds, we obtain
\begin{equation}\label{fo:cos}
 \abs{\cos(\vartheta_x-\vartheta_y)-\kappa}\leq\theta
\end{equation}
for some $\kappa\in K_=$ if $\epsilon(x)=\epsilon(y)$, and for some $\kappa\in K_{\neq}$ otherwise.

\textbf{Step 2.} We assign a direction to every point $x\in X\setminus\{P,Q,x^0\}$. By \eqref{fo:cos} for the points $x$ and $x^0$, there exists $\kappa_x$ with $\abs{\cos\vartheta_x-\kappa_x}\leq\theta$, where $\kappa_x\in K_=$ if $\epsilon(x)=1$ and $\kappa_x\in K_{\neq}$ if $\epsilon(x)=-1$. The number $\kappa_x$ is unique, because two elements of $K_=$ or of $K_{\neq}$ differ by at least $\frac12$. Let $d_x\in(0,2\pi)$ denote the angle with $\cos d_x=\kappa_x$ for which $\sin d_x$ has the same sign as $\sin\vartheta_x$ if $\kappa_x\neq-1$, and let $d_x=\pi$ if $\kappa_x=-1$. Then $d_x=j\frac\pi6$ for some $j\in\{1,\ldots,11\}$, and $j$ is even if and only if $\epsilon(x)=1$. We choose $\vartheta_x$ such that $\delta_x=\vartheta_x-d_x$ satisfies $-\pi<\delta_x\leq\pi$, and we claim that
\begin{equation}\label{fo:dev}
 \abs{\delta_x}\leq2.1\,\theta\ \text{ if }\ d_x\neq\pi,\qquad\abs{\delta_x}\leq0.038\ \text{ if }\ d_x=\pi.
\end{equation}
If $d_x=\pi$, then $\cos\delta_x=-\cos\vartheta_x\geq1-\theta$, which gives the second bound. Now let $d_x\neq\pi$, and write $c=\cos\vartheta_x$, $s=\abs{\sin\vartheta_x}$, $\kappa=\kappa_x$ and $\lambda=\abs{\sin d_x}=(1-\kappa^2)^{1/2}$. Since $\sin\vartheta_x$ and $\sin d_x$ have the same sign, we have
$$
 \abs{\sin\delta_x}=\abs{s\kappa-c\lambda}=\Big|\frac{\kappa\,(\kappa^2-c^2)}{s+\lambda}-(c-\kappa)\,\lambda\Big|\leq\theta\Big(\frac{\abs\kappa\,(2\abs\kappa+\theta)}{s+\lambda}+\lambda\Big),
$$
and $\cos\delta_x=c\kappa+s\lambda$. For each of the values $\abs\kappa\in\{\frac12,\frac{\sqrt3}2,0\}$, the bound $s\geq(1-(\abs\kappa+\theta)^2)^{1/2}$ shows that $\abs{\sin\delta_x}\leq2.01\,\theta$ and $\cos\delta_x>0$, which gives the first bound in \eqref{fo:dev}.

\textbf{Step 3.} We show that the map $x\mapsto d_x$ is a bijection from $X\setminus\{P,Q,x^0\}$ onto $\{j\frac\pi6:1\leq j\leq11\}$. Since both sets have eleven elements, it suffices to show that this map is injective. Suppose that $d_x=d_y$ for two distinct points $x$ and $y$. Then $\epsilon(x)=\epsilon(y)$, and \eqref{fo:dev} gives $\cos(\vartheta_x-\vartheta_y)=\cos(\delta_x-\delta_y)\geq\cos(0.076)>0.99$. This contradicts \eqref{fo:cos}, because the elements of $K_=$ are at most $\frac12$.

\textbf{Step 4.} We improve the second bound in \eqref{fo:dev}. Let $x$ and $y$ be the points with $d_x=\pi$ and $d_y=\frac\pi3$, which exist by Step 3. Then $\epsilon(x)=\epsilon(y)=1$ and $\vartheta_x-\vartheta_y=\frac{2\pi}3+\omega$, where $\omega=\delta_x-\delta_y$ satisfies $\abs\omega\leq0.04$ by \eqref{fo:dev}. Hence, $\cos(\vartheta_x-\vartheta_y)$ lies between $-0.54$ and $-0.46$, so that \eqref{fo:cos} holds with $\kappa=-\frac12$. Since $\cos(\frac{2\pi}3+\omega)+\frac12=\frac12(1-\cos\omega)-\frac{\sqrt3}2\sin\omega$, we obtain
$$
 \frac{\sqrt3}2\abs{\sin\omega}\leq\theta+\frac12(1-\cos\omega)\leq\theta+\frac1{100}\abs\omega.
$$
Together with $\abs{\sin\omega}\geq0.999\abs\omega$, this gives $\abs\omega\leq1.2\,\theta$ and therefore
\begin{equation}\label{fo:dev2}
 \abs{\delta_x}\leq\abs\omega+\abs{\delta_y}\leq3.3\,\theta\ \text{ if }\ d_x=\pi.
\end{equation}

\textbf{Step 5.} We bound the first two coordinates of $Q$. To that end, we write $Q=(\alpha,\beta,-w)$, where $w=-\ip PQ\in[1-\tau,1]$ by Lemma~\ref{fo:types}\textup{(i)}. For $x\in X\setminus\{P,Q\}$, we have $\rho_x(\alpha\cos\vartheta_x+\beta\sin\vartheta_x)=\ip Qx+wz_x$, and Lemma~\ref{fo:types}\textup{(ii)} gives
$$
 \abs{\ip Qx+wz_x}\leq\abs{\ip Qx+\epsilon(x)\,q^*}+w\abs{z_x-\epsilon(x)\,q^*}+(1-w)\,q^*\leq(2+q^*)\,\tau.
$$
For $x=x^0$, this bound and \eqref{fo:rho} give $\abs\alpha\leq2.76\,\tau$. For the point $x$ with $d_x=\frac\pi2$, we have $\abs{\cos\vartheta_x}\leq\theta$, and we obtain $\abs\beta\leq2.8\,\tau$.

\textbf{Step 6.} We conclude the proof. Let $x_1=x^0$, let $x_i$ be the point with $d_{x_i}=(i-1)\frac\pi3$ for $2\leq i\leq6$, and let $x_i$ be the point with $d_{x_i}=(i-7)\frac\pi3+\frac\pi6$ for $7\leq i\leq12$. Then $X=X(\zeta)$ for the vector $\zeta\in\R^{25}$ with the coordinates $\alpha$, $\beta$, $z_{x_i}$ and $\vartheta_{x_i}$, and the coordinates of $D=\zeta-\zeta^*$ are $\alpha$, $\beta$, $z_{x_i}-\epsilon(x_i)\,q^*$ and $\delta_{x_i}$. By Steps 1, 2, 4 and 5, we have
$$
 \abs D^2\leq2\,(2.8\,\tau)^2+12\,\tau^2+10\,(2.1\,\theta)^2+(3.3\,\theta)^2\leq741\,\tau^2,
$$
so that $\abs D\leq27.3\,\tau<0.0075$, and every coordinate of $D$ has absolute value at most $3.3\,\theta<\frac1{125}$.
\end{proof}

\subsection{Step 5 and the proof of Theorem~\ref{thm:main} for fourteen points}

The last ingredient is the expansion of the energy in the coordinates $\zeta$. We write $\abs\cdot$ for the Euclidean norm on $\R^{25}$.

\begin{proposition}\label{fo:local}
There exist functions $L,Q,C:\R^{25}\to\R$, which are homogeneous of degree one, two and three, respectively, such that all $D\in\R^{25}$ satisfy
$$
 Q(D)\geq0.0482\abs D^2,\quad\abs{C(D)}\leq5.04\abs D^3,
$$
and such that all $D\in\R^{25}$ whose coordinates have absolute value at most $\frac1{125}$ satisfy
$$
 \abs{E(X(\zeta^*+D))-E^*-L(D)-Q(D)-C(D)}\leq147\abs D^4.
$$
\end{proposition}

\begin{proof}
The proof is computer-assisted. The functions $L$, $Q$ and $C$ are the terms of order one, two and three of the Taylor expansion of the function $D\mapsto E(X(\zeta^*+D))$ at $D=0$, and the Taylor coefficients up to order four are enclosed on the given box in interval arithmetic. The bound for $Q$ follows from the positive definiteness of a symmetric matrix with rational entries, and the bound for $C$ from the Cauchy-Schwarz inequality as in the proof of Proposition~\ref{el:g7}. In the repository \cite{Cert14}, the certificates are contained in \path{Certificates/N14Cert/Local/}, and the rational data from which they were generated are contained in \path{Certificates/Source/Certificates/Local/}.
\end{proof}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $N=14$]
Let $X$ be a configuration with $E(X)\leq E^*$. By Proposition~\ref{fo:rigidity}, the configuration $X$ is congruent to $X(\zeta^*+D)$ for some $D\in\R^{25}$ with $\abs D\leq0.0075$ whose coordinates have absolute value at most $\frac1{125}$.

First, we show that $L(D)=0$. By Proposition~\ref{fo:local}, we have $E(X(\zeta^*+sD))-E^*=sL(D)+O(s^2)$ as $s\to0$, i.e., $L(D)$ is the derivative of the function $s\mapsto E(X(\zeta^*+sD))$ at $s=0$. This derivative vanishes, because $X_{14}^*$ is a critical point of $E$ by Lemma~\ref{fo:critical} and because the derivative of every point of $X(\zeta^*+sD)$ with respect to $s$ is orthogonal to this point.

Hence, Proposition~\ref{fo:local} gives
$$
 E(X)-E^*\geq\abs D^2\big(0.0482-5.04\abs D-147\abs D^2\big)\geq c_4\abs D^2,
$$
where $c_4=0.0482-5.04\cdot0.0075-147\cdot0.0075^2>0.002$. This is the inequality of Step 5 with $c_5=0$. Since $E(X)\leq E^*$, it follows that $D=0$, i.e., $X$ is congruent to $X_{14}^*$ and $E(X)=E^*$. This shows that every $X\in(\Sph)^{14}$ satisfies $E(X)\geq E^*$, with equality if and only if $X$ is congruent to $X_{14}^*$.
\end{proof}

\section{\texorpdfstring{Fifteen points on $\Sph$}{Fifteen points on S2}}\label{app:fifteen}

In this appendix, we prove Theorem~\ref{thm:main} and Proposition~\ref{prop:contact} for $N=15$. The certificates are contained in the repository \cite{Cert15}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. The certificates of the enumeration and of the bounds for the single graphs are too large to be stored in full. They are generated by the programs in \path{scripts/}, and the file \path{README.md} describes how the complete verification is carried out. We use the notation of Section~\ref{sec:fifteen}. In particular, we have $\varphi(t)=(2-2t)^{-1/2}$ and $\theta=1/5$, and we set
$$
 \tilde E=80.670244115.
$$
The points of a configuration are labeled by $0,\ldots,14$, and we write $t_{ij}=\ip{x_i}{x_j}$. Parts of the proof are formulated for $N\in\{15,16\}$, so that they also apply to sixteen points in Appendix~\ref{app:sixteen}.

\subsection{Step 1}\label{ff:sec:sep}

Recall from Section~\ref{el:sec:local} that every minimizer of $E$ is a critical point of $E$. We start with a lower bound for the energy of a critical point that singles out two points.

\begin{lemma}\label{ff:pair}
Let $N\in\{15,16\}$, and let $X$ be a configuration of $N$ points that is a critical point of $E$. Let $x,y\in X$ be distinct points with $t=\ip xy>-1$, and let $\mathcal Z=X\setminus\{x,y\}$. Let $f=\sum_{k=0}^\nu f_kL_k$ be a polynomial with $f_1,\ldots,f_\nu>0$ and $f\leq\varphi$ on $[-1,1)$, and for $k\geq1$ let $\Phi_k:\Sph\to\R^{2k+1}$ be a map with $\ip{\Phi_k(z)}{\Phi_k(z')}=L_k(\ip z{z'})$ for all $z,z'\in\Sph$. For $c\in\R$ and $q_k\in\R^{2k+1}$, we define
$$
\begin{aligned}
 \rho(a,b)&=(b-ta)\,\varphi'(a)+(a-tb)\,\varphi'(b),\\
 g(z)&=\varphi(\ip xz)+\varphi(\ip yz)+c\,\rho\big(\ip xz,\ip yz\big)+\sum_{k=1}^\nu\ip{q_k}{\Phi_k(z)},\\
 e_0&=\big(1+c\,(1+t)\big)\,\varphi(t)+\tfrac12\big((N-2)^2f_0-(N-2)f(1)\big)-\sum_{k=1}^\nu\frac{\norm{q_k}^2}{2f_k}.
\end{aligned}
$$
Then $E(X)\geq e_0+\sum_{z\in\mathcal Z}g(z)$.
\end{lemma}

\begin{proof}
By \eqref{eq:equilibrium} for the pair $(x,y)$ and for the pair $(y,x)$, we have
$$
 2\,\varphi'(t)(1-t^2)+\sum_{z\in\mathcal Z}\rho\big(\ip xz,\ip yz\big)=0.
$$
Since $\varphi'=\varphi^3$, the first term is $(1+t)\,\varphi(t)$. Hence, adding $c$ times this identity to the energy, we obtain
\begin{equation}\label{ff:pair1}
 E(X)=\big(1+c\,(1+t)\big)\,\varphi(t)+\sum_{z\in\mathcal Z}\Big(\varphi(\ip xz)+\varphi(\ip yz)+c\,\rho\big(\ip xz,\ip yz\big)\Big)+E(\mathcal Z).
\end{equation}
Let $s_k=\sum_{z\in\mathcal Z}\Phi_k(z)$. Since $f\leq\varphi$ and $L_0=1$, we have
$$
\begin{aligned}
 E(\mathcal Z)&\geq\frac12\Big(\sum_{z,z'\in\mathcal Z}f(\ip z{z'})-(N-2)f(1)\Big)\\
 &=\frac12\big((N-2)^2f_0-(N-2)f(1)\big)+\frac12\sum_{k=1}^\nu f_k\norm{s_k}^2.
\end{aligned}
$$
Inserting the inequality $\frac12f_k\norm{s_k}^2\geq\ip{q_k}{s_k}-\norm{q_k}^2/(2f_k)$ and \eqref{ff:pair1} proves the claim.
\end{proof}

The maps $\Phi_k$ of Lemma~\ref{ff:pair} exist by the addition theorem for spherical harmonics. The numbers $c$, the polynomial $f$ and the vectors $q_k$ can depend on $x$ and $y$. Lemma~\ref{ff:pair} reduces a lower bound for $E(X)$ to an inequality for the three inner products of the points $x,y,z$. For example, if $e_0+(N-2)\,g(z)>\tilde E$ for all $z\in\mathcal Z$, then $E(X)>\tilde E$. The following statement contains Step 1 with $c_1=\frac{701}{1000}$ and the property \eqref{eq:gap} with $J=(-\frac9{25},\frac{111}{200})$.

\begin{proposition}\label{ff:sep}
There exists a configuration $\tilde X$ of fifteen points of $\Sph$ with rational coordinates such that $E(\tilde X)\leq\tilde E$. Moreover, let $X$ be a configuration of fifteen points with $E(X)\leq\tilde E$ that is a critical point of $E$, and let $i,j,k,l$ be pairwise distinct labels. Then the following holds.
\begin{enumerate}
\item We have $t_{ij}<\frac{701}{1000}$.
\item If $\min\{t_{im},t_{jm}\}\leq\theta$ for all $m\notin\{i,j\}$, then $t_{ij}<-\frac9{25}$ or $t_{ij}>\frac{111}{200}$.
\item If $t_{jk}\geq\theta$, then $t_{ij}<0.6944$ or $t_{ik}<0.686$.
\item If $t_{ij}\geq0.683$, $t_{ik},t_{il}\geq0.64$ and $t_{jk},t_{jl}\geq\theta$, then $t_{ik}+t_{il}<1.34$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. The inequality $E(\tilde X)\leq\tilde E$ is verified in exact arithmetic. For \textup{(i)}, the linear programming bound \eqref{eq:lp} with a polynomial $f$ of degree $11$ shows that $t_{ij}<\frac45$ for all $i\neq j$. All other bounds follow from Lemma~\ref{ff:pair} with $x=x_i$ and $y=x_j$. The interval of the possible values of $t=t_{ij}$ is divided into finitely many intervals. On each of them, the polynomial $f$ and the number $c$ are fixed, and the vectors $q_k$ are chosen such that $\sum_k\ip{q_k}{\Phi_k(z)}$ and $\sum_k\norm{q_k}^2/(2f_k)$ are polynomials in $\ip xz$, $\ip yz$ and $t$. This is possible, because the maps $\Phi_k$ can be defined in an orthonormal basis that contains the directions of $x+y$ and $x-y$. Let $r=\norm{x-z}$ and $s=\norm{y-z}$. After multiplication by $r^3s^3$, a lower bound for $e_0+13\,g(z)$ becomes a polynomial inequality in $r,s,t$, which is verified on products of intervals.

For \textup{(i)}, we verify $e_0+13\,g(z)>\tilde E$ for $t\in[0.76,0.8)$ and then for $t\in[0.701,0.76)$. For \textup{(ii)}, we verify the same inequality for $t\in[-0.36,0.5551)$ and all $z$ with $\min\{\ip xz,\ip yz\}\leq\theta$.

For \textup{(iii)}, let $\delta=0.00123$, and suppose that $t_{ij}\geq0.6944$, $t_{ik}\geq0.686$ and $t_{jk}\geq\theta$. We verify that $e_0+13\,g(z)>\tilde E-13\,\delta$ for all $z$ and that $e_0+13\,g(z)>\tilde E+156\,\delta$ if $\ip xz\geq0.686$ and $\ip yz\geq\theta$. Using the second inequality for $z=x_k$ and the first one for the other twelve points, we obtain $E(X)>\tilde E$, because $12\cdot13=156$.

For \textup{(iv)}, let $\delta=0.00286$, and suppose that the assumptions hold and that $t_{ik}+t_{il}\geq1.34$. For a number $\lambda\geq0$, we verify that $e_0+13\,g(z)>\tilde E-26\,\delta$ for all $z$ and that $e_0+13\,g(z)>\tilde E+143\,\delta+13\lambda\,(\ip xz-0.67)$ if $\ip xz\geq0.64$ and $\ip yz\geq\theta$. Using the second inequality for $z\in\{x_k,x_l\}$ and the first one for the other eleven points, we obtain $E(X)>\tilde E$, because $11\cdot26=2\cdot143$.

In the repository \cite{Cert15}, the configuration $\tilde X$ is contained in \path{Certificates/Upper/}, the certificates of \textup{(i)} and \textup{(ii)} are contained in \path{Certificates/Separation/}, and the certificates of \textup{(iii)} and \textup{(iv)} are contained in \path{Certificates/Angles/}.
\end{proof}

By Proposition~\ref{ff:sep}, a minimizer $X$ of $E$ satisfies $E(X)\leq E(\tilde X)\leq\tilde E$. Throughout Sections~\ref{ff:sec:geometry} to~\ref{ff:sec:box}, we fix a critical point $X=(x_0,\ldots,x_{14})$ of $E$ with $E(X)\leq\tilde E$, and we consider its contact graph, i.e., the graph on $\{0,\ldots,14\}$ in which $i$ and $j$ are adjacent if $t_{ij}\geq\theta$. We identify a label $i$ with the point $x_i$, and we call adjacent points \emph{neighbors}.

\subsection{Patterns in the contact graph}\label{ff:sec:geometry}

The exclusion of patterns in Step 2 uses the following refinement of the patterns of Section~\ref{sec:eleven}. Let $g$ be a graph on $\{0,\ldots,k-1\}$, and let $C$ be a subset of its vertices. We say that the contact graph of $X$ \emph{contains} the pair $(g,C)$ if there exist distinct labels $i_0,\ldots,i_{k-1}$ such that $i_a$ and $i_b$ are adjacent if and only if $\{a,b\}$ is an edge of $g$ and such that, for every $a\in C$, all neighbors of $i_a$ are among $i_0,\ldots,i_{k-1}$.

\begin{proposition}\label{ff:patterns}
The following statements hold.
\begin{enumerate}
\item Every vertex of the contact graph of $X$ has four, five or six neighbors.
\item There exists an explicit list of $70$ pairs $(g,C)$ that are not contained in the contact graph of $X$. This list contains the complete graph on five vertices with $C=\emptyset$.
\item Let $A$ and $B$ be disjoint sets of vertices of the contact graph of $X$ with $\abs A,\abs B\geq2$ and $\abs A+\abs B\geq11$. Then there exists an edge between $A$ and $B$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. In every case, the contrary assumption gives a typed configuration in which the inner products of the points of two given types lie in a given interval, and a three-point bound shows that $E(X)>\tilde E$.

For \textup{(i)}, let $n$ be the number of neighbors of a vertex $i$. For $n\leq2$, a linear programming bound suffices, in which the coefficients depend on whether a point is equal to $x_i$. For $n=3$, we use Proposition~\ref{prop:typed} with three types, which are assigned to $x_i$, to its three neighbors and to the other eleven points. For $n\geq8$, we assign the three types to $x_i$, to eight neighbors of $x_i$ and to the other six points. For $n=7$, we use Proposition~\ref{prop:critical} with three types, which are assigned to $x_i$, to its seven neighbors and to the other seven points. In this case, the kernel $K_x$ is zero unless $x=x_i$, the multiplier $h_{\ell\ell'}$ is zero unless $\ell'$ is the type of $x_i$, and the two remaining multipliers are polynomials. The slack of a triple that does not contain $x_i$ is zero, and the resulting bound is $E(X)>80.67124$.

For \textup{(ii)}, we assign a type of its own to each of the points $x_{i_0},\ldots,x_{i_{k-1}}$ and one further type to the other points. The inner products of adjacent points lie in $[\theta,c_1]$, those of nonadjacent points lie in $[-1,\theta]$, and for $a\in C$, the inner products of $x_{i_a}$ with the points of the last type lie in $[-1,\theta]$. The statement then follows from Proposition~\ref{prop:typed}.

For \textup{(iii)}, it suffices to consider disjoint sets $A'\subset A$ and $B'\subset B$ or $A'\subset B$ and $B'\subset A$ with $\abs{A'}=j$ and $\abs{B'}=11-j$ for some $j\in\{2,3,4,5\}$. If there were no edge between $A'$ and $B'$, then Proposition~\ref{prop:typed} with three types, which are assigned to $A'$, to $B'$ and to the other four points, would show that $E(X)>\tilde E$.

In the repository \cite{Cert15}, the certificates of \textup{(i)} are contained in \path{Certificates/Separation/} and \path{Certificates/Seven/}, those of \textup{(ii)} in \path{Certificates/Patches/}, and those of \textup{(iii)} in \path{Certificates/Cuts/}.
\end{proof}

For comparison, the proof for eleven points in Proposition~\ref{el:patterns} uses $5215$ excluded graphs. The smaller number of excluded patterns is possible because of the following geometric properties of the contact graph.

\begin{lemma}\label{ff:five}
No vertex of the contact graph has five pairwise nonadjacent neighbors.
\end{lemma}

\begin{proof}
Suppose that $o\in X$ has five pairwise nonadjacent neighbors $y_1,\ldots,y_5$. Let $u_i=\ip o{y_i}\in[\theta,c_1]$, and let $w_i$ be the unit vector in the direction of $y_i-u_io$. Since $\ip{y_i}{y_j}<\theta$ for $i\neq j$, we have
$$
 \ip{w_i}{w_j}<\frac{\theta-u_iu_j}{(1-u_i^2)^{1/2}(1-u_j^2)^{1/2}}\leq\frac{\theta-\theta^2}{1-\theta^2}=\frac16,
$$
where the second inequality holds, because the derivative of the second term with respect to $u_i$ has the sign of $\theta u_i-u_j<0$. The vectors $w_i$ lie in a plane. If $\vartheta_{ij}$ denotes the angle between $w_i$ and $w_j$, then the function $q(t)=(1+t)(t-\frac16)$ satisfies
$$
 q(\cos\vartheta_{ij})=\frac13+\frac56\cos\vartheta_{ij}+\frac12\cos2\vartheta_{ij}.
$$
Since $\sum_{i,j}\cos m\vartheta_{ij}\geq0$ for $m\in\{1,2\}$, we obtain $\sum_{i,j=1}^5q(\ip{w_i}{w_j})\geq\frac{25}3$. The five terms with $i=j$ are equal to $q(1)=\frac53$, and all other terms are at most zero, because $q\leq0$ on $[-1,\frac16]$. Hence, all other terms vanish, and since $\ip{w_i}{w_j}<\frac16$, we have $w_j=-w_i$ for all $i\neq j$. This is impossible for five vectors.
\end{proof}

The next lemma is the key step for the geometry of the contact graph. It says that two common neighbors of two points can only be nonadjacent if they lie on different sides of the plane through these points.

\begin{lemma}\label{ff:sides}
Let $p\neq q$ be points of $X$, and let $x\neq y$ be common neighbors of $p$ and $q$ that lie in the same closed half-space bounded by the plane through $0$, $p$ and $q$. Then $x$ and $y$ are adjacent.
\end{lemma}

\begin{proof}
Let $t=\ip pq$, $u=\ip px$, $v=\ip py$, $u'=\ip qx$ and $v'=\ip qy$. Since $\ip{p+q}x\geq2\theta>0$, we have $q\neq-p$. The numbers $u,v,u',v'$ lie in $[\theta,c_1)$.

First, let $t<\theta$. We denote by $\bar x=x-up$, $\bar y=y-vp$ and $\bar q=q-tp$ the projections to the plane orthogonal to $p$. Then we have $\ip{\bar q}{\bar x}=u'-tu\geq\theta-tu>0$ and $\ip{\bar q}{\bar y}>0$, so that the angles between $\bar q$ and the vectors $\bar x$ and $\bar y$ are less than $\frac\pi2$. By assumption, $\bar x$ and $\bar y$ lie on the same side of the line spanned by $\bar q$. After exchanging $x$ and $y$ if necessary, we may assume that the angle between $\bar x$ and $\bar q$ is not smaller than the angle between $\bar y$ and $\bar q$. Then the angle between $\bar x$ and $\bar y$ is at most the angle between $\bar x$ and $\bar q$, and therefore
$$
 \ip{\bar x}{\bar y}\geq\ip{\bar x}{\bar q}\,\frac{\norm{\bar y}}{\norm{\bar q}}\geq(\theta-tu)\Big(\frac{1-v^2}{1-t^2}\Big)^{1/2}.
$$
If $uv\geq\theta$, then $\ip xy=uv+\ip{\bar x}{\bar y}\geq\theta$. If $uv<\theta$, then the identity
$$
 (\theta-tu)^2(1-v^2)-(\theta-uv)^2(1-t^2)=(v-t)\big((u-t\theta)(\theta-uv)+(u-v\theta)(\theta-tu)\big)
$$
has a nonnegative right-hand side. Hence, we have $\ip{\bar x}{\bar y}\geq\theta-uv$ and therefore $\ip xy\geq\theta$.

Next, let $t\geq\theta$. For the determinants $D=\det(p,q,x)$ and $D'=\det(p,q,y)$, the decomposition of $x$ and $y$ into their components in the plane spanned by $p$ and $q$ and orthogonal to it gives
\begin{equation}\label{ff:sides1}
 (1-t^2)(1-\ip xy)=(u-tu')(u-v)+(u'-tu)(u'-v')+D(D-D').
\end{equation}
By assumption, we have $DD'\geq0$, and after exchanging $x$ and $y$ if necessary, we may assume that $\abs D\leq\abs{D'}$. Then $D(D-D')\leq0$. By Proposition~\ref{ff:sep}\textup{(i)} and~\textup{(iii)}, applied to the triples of pairwise adjacent points $p,q,x$ and $p,q,y$, the numbers $u,v,u',v'$ lie in $[\theta,b]$, where
\begin{equation}\label{ff:sides2}
 b=\begin{cases}0.701,&t\leq0.686,\\0.6944,&0.686<t\leq0.6944,\\0.686,&t>0.6944.\end{cases}
\end{equation}
Since $\abs{u-tu'}+\abs{u'-tu}$ is the maximum of $(1-t)(u+u')$ and $(1+t)\abs{u-u'}$, the right-hand side of \eqref{ff:sides1} is at most
$$
 \max\big\{2b\,(b-\theta)(1-t),\ (b-\theta)^2(1+t)\big\}.
$$
Both numbers are at most $(1-\theta)(1-t^2)$. For the first number, this follows from $2b\,(b-\theta)<0.71<0.96\leq(1-\theta)(1+t)$. For the second number, it follows from $(b-\theta)^2\leq(1-\theta)(1-t)$, which holds in each of the three cases of \eqref{ff:sides2}, because it holds at the largest value of $t$. Hence, \eqref{ff:sides1} gives $1-\ip xy\leq1-\theta$, i.e., $x$ and $y$ are adjacent.
\end{proof}

In particular, two points do not have three pairwise nonadjacent common neighbors, because two of the three neighbors lie in the same closed half-space. The next lemma concerns four pairwise adjacent points.

\begin{lemma}\label{ff:four}
Let $y_1,\ldots,y_4\in X$ be pairwise adjacent, and let $\sum_i\alpha_iy_i=0$ be a nontrivial linear relation. Then two of the coefficients $\alpha_i$ are positive and two are negative.
\end{lemma}

\begin{proof}
Since the inner products $\ip{y_i}{y_j}$ are positive, the relation has a positive and a negative coefficient. Suppose that the claim does not hold. Then, after a relabeling, we have $y_1=\alpha y_2+\beta y_3+\gamma y_4$ with $\alpha,\beta,\gamma\geq0$. Let $S=\alpha+\beta+\gamma$, $m=\min\{\alpha,\beta,\gamma\}$ and $u_i=\ip{y_1}{y_i}$. Since the inner products of $y_2,y_3,y_4$ are at least $\theta$, we have
\begin{equation}\label{ff:four1}
 1=\norm{y_1}^2\geq\frac45\big(\alpha^2+\beta^2+\gamma^2\big)+\frac15S^2\geq\frac7{15}S^2.
\end{equation}
If $u_2,u_3,u_4\leq0.683$, then $1=\alpha u_2+\beta u_3+\gamma u_4\leq0.683\,S$, which contradicts \eqref{ff:four1}, because $0.683^2<\frac7{15}$.

Hence, the largest of the numbers $u_i$, say $u_2$, satisfies $u_2>0.683$. We claim that $u_2+u_3+u_4\leq2.044$. Otherwise, since $u_i<0.701$ for all $i$, we have $u_3+u_4>1.343$ and $u_3,u_4>0.642$, which contradicts Proposition~\ref{ff:sep}\textup{(iv)}. It follows that
$$
 1=\alpha u_2+\beta u_3+\gamma u_4\leq0.701\,S-m\,\big(3\cdot0.701-u_2-u_3-u_4\big)\leq0.701\,S-0.059\,m.
$$
On the other hand, we have $\alpha^2+\beta^2+\gamma^2\geq m^2+\frac12(S-m)^2$. With $\xi=m/S$, this inequality and \eqref{ff:four1} give
$$
 \frac35-\frac45\xi+\frac65\xi^2\leq\frac1{S^2}\leq(0.701-0.059\,\xi)^2.
$$
This is impossible, because the difference of the two sides is a quadratic polynomial in $\xi$ with positive leading coefficient and negative discriminant.
\end{proof}

We draw the following consequence for triangles of the contact graph.

\begin{lemma}\label{ff:triangle}
Three pairwise adjacent points of $X$ have at most one common neighbor. Moreover, let $a,b,c,d\in X$ be pairwise adjacent. Then there are no three points $y_b,y_c,y_d\in X$ such that $y_b$ is adjacent to $a$ and $b$ but not to $c$ and $d$, $y_c$ is adjacent to $a$ and $c$ but not to $b$ and $d$, and $y_d$ is adjacent to $a$ and $d$ but not to $b$ and $c$.
\end{lemma}

\begin{proof}
Suppose that the pairwise adjacent points $a,b,c$ have two common neighbors $d$ and $d'$. By Lemma~\ref{ff:four}, in the linear relation of $a,b,c,d$, two of the points $a,b,c$ have a coefficient whose sign differs from that of the coefficient of $d$. The same holds for $d'$. Hence, there is a point among $a,b,c$, say $a$, that has this property for $d$ and for $d'$, i.e., we have $d=\alpha a+\beta b+\gamma c$ and $d'=\alpha'a+\beta'b+\gamma'c$ with $\alpha,\alpha'>0$. It follows that the numbers $\det(b,c,d)=\alpha\det(b,c,a)$ and $\det(b,c,d')=\alpha'\det(b,c,a)$ do not have opposite signs, and Lemma~\ref{ff:sides} shows that $d$ and $d'$ are adjacent. Thus, $a,b,c,d,d'$ are pairwise adjacent, which contradicts Proposition~\ref{ff:patterns}\textup{(ii)}.

For the second claim, let $\alpha a+\beta b+\gamma c+\delta d=0$ be a nontrivial linear relation. Since $y_b$ is a common neighbor of $a$ and $b$ that is not adjacent to $c$ and $d$, Lemma~\ref{ff:sides} shows that $c$ and $d$ lie in the open half-space that is bounded by the plane through $0,a,b$ and does not contain $y_b$. Applying the linear form $\det(a,b,\cdot)$ to the linear relation, we see that $\gamma$ and $\delta$ have opposite signs. In the same way, the points $y_c$ and $y_d$ show that $\beta$ and $\delta$ have opposite signs and that $\beta$ and $\gamma$ have opposite signs, which is impossible.
\end{proof}

The graph that is induced by the contact graph on the neighbors of a vertex $i$ is called the \emph{link} of $i$. Lemmas~\ref{ff:five}, \ref{ff:sides} and~\ref{ff:triangle} reduce the number of possible links to $31$.

\begin{proposition}\label{ff:links}
The link of every vertex is isomorphic to one of $31$ graphs, of which four have four vertices, $13$ have five vertices and $14$ have six vertices. Each of these graphs has an edge, and among any three vertices of such a graph that are contained in triangles of the graph, there are two adjacent ones.
\end{proposition}

\begin{proof}
The proof is computer-assisted. Starting with the vertex $i$, the neighbors of $i$ are added one at a time, with every possible set of edges to the earlier neighbors. A graph is discarded if it contains one of the pairs of Proposition~\ref{ff:patterns}\textup{(ii)}, where $C$ contains $i$ only if all neighbors of $i$ have been added, or if it violates Proposition~\ref{ff:patterns}\textup{(i)}, Lemma~\ref{ff:five}, Lemma~\ref{ff:triangle} or the property that two points do not have three pairwise nonadjacent common neighbors. Exactly $31$ graphs remain, and their stated properties are verified by inspection. In the repository \cite{Cert15}, the list of these graphs is contained in \path{Certificates/Graph/}, and the enumeration is contained in \path{Certificates/Separation/} and \path{LeanCode/N15/Graph/}.
\end{proof}

\subsection{Crossings}\label{ff:sec:crossing}

As in Section~\ref{sec:contact}, we assign to every edge $\{p,q\}$ of the contact graph the shorter arc between $p$ and $q$ of the great circle through these two points. This arc consists of the normalized vectors $\alpha p+\beta q$ with $\alpha,\beta\geq0$. The first lemma shows that the arcs and the triangles of the contact graph do not contain further points of $X$.

\begin{lemma}\label{ff:arcs}
Let $p,q,r\in X$ be pairwise adjacent. Then $p,q,r$ are linearly independent, and no other point of $X$ is of the form $\alpha p+\beta q+\gamma r$ with $\alpha,\beta,\gamma\geq0$. Moreover, the arc of an edge contains no points of $X$ except for its two end points.
\end{lemma}

\begin{proof}
Let $x=\alpha p+\beta q$ with $\alpha,\beta\geq0$ be a point of $X$ with $x\notin\{p,q\}$, where $p$ and $q$ are adjacent. Let $S=\alpha+\beta$, so that $S\geq\norm x=1$. Then $\ip xp\geq\theta S\geq\theta$ and $\ip xq\geq\theta$, and therefore $\ip xp,\ip xq<0.701$. It follows that $1=\alpha\ip xp+\beta\ip xq\leq0.701\,S$, whereas $1=\norm x^2\geq\frac45(\alpha^2+\beta^2)+\frac15S^2\geq\frac35S^2$. This is impossible, because $0.701^2<\frac35$. Hence, the arc of an edge contains no further points of $X$. If three pairwise adjacent points were linearly dependent, then one of them would be a nonnegative combination of the other two, because their inner products are positive, which we have just excluded.

Finally, let $x=\alpha p+\beta q+\gamma r$ with $\alpha,\beta,\gamma\geq0$ be a further point of $X$. Then $\alpha+\beta+\gamma\geq1$, so that $x$ is adjacent to $p$, $q$ and $r$. This contradicts Lemma~\ref{ff:four}.
\end{proof}

By Lemma~\ref{ff:arcs}, the arcs of two edges with a common vertex intersect only in this vertex. The following lemma describes the edges that cross.

\begin{lemma}\label{ff:cross}
Let $\{a,c\}$ and $\{b,d\}$ be two edges that cross. Then the points $a,b,c,d$ are pairwise adjacent. The points $b$ and $d$ are the only common neighbors of $a$ and $c$, and the points $a$ and $c$ are the only common neighbors of $b$ and $d$. Moreover, the edges $\{a,b\}$, $\{b,c\}$, $\{c,d\}$ and $\{d,a\}$ do not cross any edge.
\end{lemma}

\begin{proof}
Since the arcs intersect, there exist $\alpha,\beta,\gamma,\delta>0$ with
\begin{equation}\label{ff:cross1}
 \alpha a+\gamma c=\beta b+\delta d.
\end{equation}

First, we show that $a$ and $b$ are adjacent. Suppose that $\ip ab<\theta$. We define $(V,W)=(0.701,0.686)$ if $\ip cd\leq0.686$, $(V,W)=(0.6944,0.6944)$ if $0.686<\ip cd\leq0.6944$, and $(V,W)=(0.686,0.701)$ if $\ip cd>0.6944$. Then we have $\ip cd\leq W$, and Proposition~\ref{ff:sep}\textup{(i)} and~\textup{(iii)}, applied to the triples $a,c,d$ and $b,c,d$, gives $\ip ad\leq V$ and $\ip bc\leq V$. Since $\ip ac,\ip bd\geq\theta$, expanding twice the squared norm of the difference of the two sides of \eqref{ff:cross1} gives
$$
\begin{aligned}
 0\geq{}&(1-\theta)(\alpha+\beta)^2+(1-W)(\gamma+\delta)^2-2(V-\theta)(\alpha+\beta)(\gamma+\delta)\\
 &+(1+\theta)(\alpha-\beta)^2+(1+W)(\gamma-\delta)^2+2(V+\theta)(\alpha-\beta)(\gamma-\delta).
\end{aligned}
$$
In each of the three cases, we have $(V-\theta)^2<(1-\theta)(1-W)$ and $(V+\theta)^2\leq(1+\theta)(1+W)$. Hence, the first line is positive and the second line is nonnegative, which is a contradiction. Therefore, $a$ and $b$ are adjacent. Exchanging the roles of $a$ and $c$ and of $b$ and $d$, we see that $a,b,c,d$ are pairwise adjacent.

Next, let $y$ be a common neighbor of $a$ and $c$ with $y\notin\{b,d\}$. Applying the linear form $\det(a,c,\cdot)$ to \eqref{ff:cross1}, we see that $b$ and $d$ do not lie in the same open half-space bounded by the plane through $0,a,c$. Hence, $y$ lies in the same closed half-space as one of the points $b$ and $d$, say $b$, and Lemma~\ref{ff:sides} shows that $y$ and $b$ are adjacent. Then $d$ and $y$ are two common neighbors of the pairwise adjacent points $a,b,c$, which contradicts Lemma~\ref{ff:triangle}. The statement on $b$ and $d$ follows in the same way.

Finally, suppose that $\{a,b\}$ crosses an edge $\{y,y'\}$. By what we have shown, $y$ and $y'$ are the only common neighbors of $a$ and $b$, so that $\{y,y'\}=\{c,d\}$. Hence, there is a linear relation between $a,b,c,d$ in which the coefficients of $a$ and $b$ have the same sign. By \eqref{ff:cross1}, there is also a linear relation in which these coefficients have opposite signs, and all coefficients of both relations are nonzero. Since any three of the points $a,b,c,d$ are linearly independent by Lemma~\ref{ff:arcs}, the linear relation between them is unique up to a factor, which is a contradiction. The same argument applies to the other three edges.
\end{proof}

By Lemma~\ref{ff:cross}, an edge $\{a,c\}$ crosses at most one other edge, namely the edge between the two common neighbors of $a$ and $c$. Together with Proposition~\ref{ff:patterns}\textup{(i)}, this proves Proposition~\ref{prop:contact} for $N=15$.

\subsection{Enumeration of the contact graphs}\label{ff:sec:enumeration}

An edge of the contact graph is called \emph{plain} if it does not cross any edge. We call a connected graph \emph{$k$-connected} if it has more than $k$ vertices and remains connected after the deletion of any $k-1$ vertices.

\begin{lemma}\label{ff:connected}
The contact graph of $X$ is $4$-connected, and the graph on the points of $X$ whose edges are the plain edges is $3$-connected.
\end{lemma}

\begin{proof}
Suppose that the contact graph is disconnected after the deletion of at most three vertices. Then the remaining vertices, of which there are at least twelve, can be divided into two nonempty sets $A$ and $B$ without edges between them. By Proposition~\ref{ff:patterns}\textup{(iii)}, one of these sets has only one element, which then has at most three neighbors. This contradicts Proposition~\ref{ff:patterns}\textup{(i)}.

For the second claim, suppose that the graph of the plain edges is disconnected after the deletion of two vertices $u$ and $w$. Then the other thirteen vertices can be divided into two nonempty sets $A$ and $B$ without plain edges between them. Let $\{a,c\}$ be an edge of the contact graph with $a\in A$ and $c\in B$, which exists, because the contact graph is $4$-connected. This edge crosses an edge $\{b,d\}$, and by Lemma~\ref{ff:cross}, the four edges between $\{a,c\}$ and $\{b,d\}$ are plain. If $b\notin\{u,w\}$, then one of the plain edges $\{a,b\}$ and $\{b,c\}$ joins $A$ and $B$, which is impossible. Hence, we have $\{b,d\}=\{u,w\}$, and since an edge crosses at most one other edge, $\{a,c\}$ is the only edge of the contact graph between $A$ and $B$. If $A=\{a\}$, then $a$ has only the neighbors $u$, $w$ and $c$, and if $A\neq\{a\}$, then the contact graph is disconnected after the deletion of $u,w,a$. Both statements are impossible.
\end{proof}

The contact graph is built by adding its points one at a time. For a set $A$ of points of $X$, we call a set $D$ of edges with end points in $A$ a \emph{drawing} on $A$ if no two edges of $D$ cross and if every edge of the contact graph with end points in $A$ that does not belong to $D$ crosses an edge of $D$. Thus, a drawing on $A$ arises from the contact graph on $A$ when one edge is deleted from every pair of edges that cross. We regard a drawing as a plane graph with the vertex set $A$. For instance, the edges of three pairwise adjacent points form a drawing.

\begin{lemma}\label{ff:insert}
Let $D$ be a connected drawing on $A$, and let $v\in X\setminus A$ be a point with a neighbor in $A$. Let $A_v$ denote the set of all neighbors $z\in A$ of $v$ for which the edge $\{v,z\}$ does not cross an edge with end points in $A$, and let $D'=D\cup\{\{v,z\}:z\in A_v\}$. Then the following holds.
\begin{enumerate}
\item The set $D'$ is a connected drawing on $A\cup\{v\}$.
\item The points of $A_v$ lie on the boundary of the face of $D$ that contains $v$. If two points $i,j\in A_v$ are adjacent, then the edge $\{i,j\}$ belongs to $D$ and to the boundary of this face, and the triangle with the vertices $i,j,v$ is a face of $D'$.
\item There are at most two neighbors $z\in A\setminus A_v$ of $v$. For every such $z$, the edge $\{v,z\}$ crosses an edge $\{i,j\}\in D$ with $i,j\in A_v$, and $z$ is the only common neighbor of $i$ and $j$ in $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
First, let $z\in A\setminus A_v$ be a neighbor of $v$. Then $\{v,z\}$ crosses an edge $\{i,j\}$ with $i,j\in A$. This edge does not cross any other edge. Since $v\notin A$, it therefore does not cross an edge of $D$, and it follows that $\{i,j\}\in D$. By Lemma~\ref{ff:cross}, the edges $\{v,i\}$ and $\{v,j\}$ are plain, so that $i,j\in A_v$, and $v$ and $z$ are the only common neighbors of $i$ and $j$. This proves the second part of \textup{(iii)}, and it shows that $A_v$ is not empty and that $D'$ is a connected drawing on $A\cup\{v\}$, i.e., \textup{(i)} holds.

Moreover, $i$ and $j$ are the only common neighbors of $v$ and $z$. If $z'\in A\setminus A_v$ is another neighbor of $v$, then $z'\notin\{i,j\}$, so that $z$ and $z'$ are not adjacent. Since $z,i,j$ are pairwise adjacent, every neighbor $z\in A\setminus A_v$ of $v$ is contained in a triangle of the link of $v$. By Proposition~\ref{ff:links}, three points with this property are not pairwise nonadjacent. Hence, there are at most two such neighbors.

For \textup{(ii)}, let $z\in A_v$. The arc from $v$ to $z$ does not meet the edges and the vertices of $D$ except for the point $z$, so that $z$ lies on the boundary of the face that contains $v$. Let $i,j\in A_v$ be adjacent. If $\{i,j\}\notin D$, then $\{i,j\}$ crosses an edge of $D$, whose end points are the only common neighbors of $i$ and $j$. This is impossible, because $v$ is a common neighbor of $i$ and $j$ and $v\notin A$. Hence, $\{i,j\}\in D$. By Lemma~\ref{ff:arcs}, the closed triangle with the vertices $i,j,v$ contains no further points of $X$. An edge of $D$ that meets the open triangle would therefore intersect the boundary of the triangle in two points. Since it does not cross the edges $\{v,i\}$, $\{v,j\}$ and $\{i,j\}$, these two points would be $i$ and $j$, which is impossible, because the arc between $i$ and $j$ does not meet the open triangle. Thus, the open triangle does not meet $D$, which proves \textup{(ii)}.
\end{proof}

Since the contact graph is connected, Lemma~\ref{ff:insert} shows that every connected drawing can be extended to a drawing on $X$ by adding the missing points one at a time. The next lemma restricts the faces of the drawings that occur.

\begin{lemma}\label{ff:faces}
Let $D$ be a connected drawing on $A$, and let $F$ be a face of $D$.
\begin{enumerate}
\item If $F$ does not contain a point of $X\setminus A$, then the boundary of $F$ is a cycle of $D$, and two vertices of this cycle that are not consecutive are not adjacent in the contact graph.
\item Let $C\neq\emptyset$ be a set of points of $A$ all of whose neighbors belong to $A$, and suppose that $F$ contains a point of $X\setminus A$. Then at least three points on the boundary of $F$ do not belong to $C$. Moreover, we have $\abs{\mathcal L}+14-\abs A\geq4$, where $\mathcal L$ consists of all points on the boundary of $F$ that do not belong to $C$ and of all $z\in A\setminus C$ that are the only common neighbor in $A$ of the end points $i,j\notin C$ of an edge on the boundary of $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, we extend $D$ to a drawing on $X$ by Lemma~\ref{ff:insert}. Since every added edge lies in a face that contains the added point, $F$ is a face of this extension. Hence, we may assume that $A=X$. By the definition of a drawing, all plain edges belong to $D$. Therefore, $D$ is $3$-connected by Lemma~\ref{ff:connected}, and the boundary of every face of $D$ is a cycle without chords in $D$ \cite[Section~4.2]{Die17}.

Suppose that the boundary of $F$ contains two vertices $u$ and $w$ that are adjacent in the contact graph but not consecutive. Then $\{u,w\}\notin D$, so that $\{u,w\}$ crosses an edge $\{i,j\}\in D$, and the four edges between $\{u,w\}$ and $\{i,j\}$ are plain and belong to $D$. As in the proof of Lemma~\ref{ff:insert}\textup{(ii)}, the triangles with the vertices $i,j,u$ and $i,j,w$ are faces of $D$. We delete the edge $\{i,j\}$ from $D$ and obtain a plane graph $D_1$, in which these two triangles form a single face $F_1$ with the boundary vertices $u,i,w,j$ in this cyclic order. The graph $D_1$ contains all plain edges and is therefore $3$-connected. Since $F$ is different from the two triangles, it is a face of $D_1$ that is different from $F_1$. Hence, there is a closed curve that passes through $F$ and $F_1$ and meets $D_1$ only in the points $u$ and $w$. This curve separates $i$ from $j$, so that $D_1$ is disconnected after the deletion of $u$ and $w$, which is a contradiction.

For \textup{(ii)}, let $v\in X\setminus A$ be a point in $F$, and let $c\in C$. Every path from $v$ to $c$ that consists of plain edges has a first vertex in $A$. Since the edges of the path before this vertex do not meet $D$, this vertex lies on the boundary of $F$, and since it has a neighbor outside of $A$, it does not belong to $C$. If there were at most two points on the boundary of $F$ that do not belong to $C$, then Lemma~\ref{ff:connected} would give a path of plain edges from $v$ to $c$ that avoids these points, which is impossible. For the second claim, the point $v$ has at least four neighbors, of which at most $14-\abs A$ do not belong to $A$. Let $z\in A$ be a neighbor of $v$. Then $z\notin C$. If $z\in A_v$, then $z$ lies on the boundary of $F$ by Lemma~\ref{ff:insert}\textup{(ii)}. Otherwise, $\{v,z\}$ crosses an edge $\{i,j\}$ with $i,j\in A_v$, which lies on the boundary of $F$, and $z$ is the only common neighbor of $i$ and $j$ in $A$. Since $i$ and $j$ are neighbors of $v$, they do not belong to $C$. In both cases, we have $z\in\mathcal L$, which proves the claim.
\end{proof}

The classes of Step 2 are the contact graphs, of which there are finitely many by the following statement.

\begin{proposition}\label{ff:graphs}
The contact graph of $X$ is isomorphic to a graph of an explicit list of $251\,095$ graphs on fifteen vertices.
\end{proposition}

\begin{proof}
The proof is computer-assisted. We choose a vertex $i_0$ of the contact graph that minimizes a score, which depends only on the link of the vertex. By Proposition~\ref{ff:links}, there are $31$ possibilities for the link of $i_0$, and this link has an edge. We start with the drawing that consists of a triangle with the vertex $i_0$ and add the other neighbors of $i_0$ by Lemma~\ref{ff:insert}. This leads to $84$ drawings, which describe all possibilities up to a relabeling of the points.

From these drawings on, the search proceeds as follows. A state consists of a set $A$, of the contact graph on $A$, of a drawing $D$ on $A$ with its faces, and of a set $C\subset A$ of points all of whose neighbors belong to $A$. We choose a point $i\in A\setminus C$ and distinguish two cases. Either all neighbors of $i$ belong to $A$, and $i$ is added to $C$, or there exists a neighbor $v\notin A$ of $i$. In the second case, the point $v$ lies in one of the faces of $D$ with $i$ on the boundary, and Lemma~\ref{ff:insert} gives a finite list of possibilities for the neighbors of $v$ in $A$ and for the faces of the new drawing. Among all neighbors $v\notin A$ of $i$, we can choose one for which the set of its neighbors in $A$ is maximal with respect to a fixed total order, which reduces the number of orders in which the points are added. Every state is discarded that violates one of the Propositions~\ref{ff:patterns} and~\ref{ff:links}, Lemma~\ref{ff:faces}, the conclusion of Lemma~\ref{ff:connected}, or the minimality of the score of $i_0$.

The search ends with $847\,608$ graphs on fifteen vertices. Of these graphs, $160\,509$ violate Proposition~\ref{ff:patterns}\textup{(iii)}, and each of the others is isomorphic to a graph of the list. In the repository \cite{Cert15}, the list is contained in \path{Certificates/Census/}, the initial drawings are contained in \path{Certificates/Graph/}, the correctness of the search is proved in \path{LeanCode/N15/Graph/}, and the search is generated by the programs in \path{scripts/graph/}.
\end{proof}

\subsection{Steps 2 and 3}\label{ff:sec:box}

Most of the graphs of Proposition~\ref{ff:graphs} are excluded by the bound \eqref{eq:zonal}, which we state and prove for $N\in\{15,16\}$.

\begin{lemma}\label{ff:zonal}
Let $N\in\{15,16\}$, let $Z^{(1)},\ldots,Z^{(5)}$ be real symmetric positive semidefinite matrices of order $N$, and let $I_{ij}\subset[-1,1)$, $i<j$, be closed intervals. Then every configuration $X$ of $N$ points with $t_{ij}\in I_{ij}$ for all $i<j$ satisfies \eqref{eq:zonal}.
\end{lemma}

\begin{proof}
By Schoenberg's theorem \cite{Schoe42}, the matrix $(L_k(t_{ij}))_{i,j}$ is positive semidefinite for every $k$. By the Schur product theorem, so is the matrix $(Z^{(k)}_{ij}L_k(t_{ij}))_{i,j}$, and the sum of its entries is nonnegative. Since $t_{ii}=1$ and $L_k(1)=1$, we obtain
$$
 0\leq\sum_{k=1}^5\tr Z^{(k)}+2\sum_{i<j}\sum_{k=1}^5Z^{(k)}_{ij}L_k(t_{ij}).
$$
Subtracting the right-hand side from $E(X)=\sum_{i<j}\varphi(t_{ij})$ proves the claim.
\end{proof}

The intervals $I_{ij}$ are determined by the contact graph and by the following lower bound for the inner product of two points with common neighbors.

\begin{lemma}\label{ff:common}
Let $x_1,\ldots,x_n\in\Sph$ be common neighbors of $p,q\in\Sph$, i.e., $\ip p{x_i},\ip q{x_i}\geq\theta$ for all $i$, and suppose that $\ip{x_i}{x_j}\leq c_1$ for all $i\neq j$. If $n\geq1$, then
$$
 \ip pq\geq\frac{2n\theta^2}{1+(n-1)c_1}-1.
$$
\end{lemma}

\begin{proof}
Let $s=\sum_ix_i$. Then $\norm s^2\leq n+n(n-1)c_1$, and the Cauchy-Schwarz inequality gives
$$
 4n^2\theta^2\leq\ip{p+q}s^2\leq\norm{p+q}^2\norm s^2\leq(2+2\ip pq)\,n\,\big(1+(n-1)c_1\big),
$$
which proves the claim.
\end{proof}

Let $G$ denote the group of permutations of $\{0,\ldots,14\}$ that is generated by
\begin{equation}\label{ff:perms}
\begin{aligned}
 \sigma_1&=(0\ 12\ 8)(1\ 2\ 9)(3\ 13\ 6)(4\ 7\ 11)(5\ 14\ 10),\\
 \sigma_2&=(1\ 10)(2\ 14)(3\ 7)(4\ 13)(5\ 9)(6\ 11)(8\ 12).
\end{aligned}
\end{equation}
We have $\sigma_1^3=\sigma_2^2=1$ and $\sigma_2\sigma_1\sigma_2=\sigma_1^{-1}$, so that $G$ has order six. The following statement completes Step 2 and contains the bounds of Step 3.

\begin{proposition}\label{ff:box}
There exist closed intervals $I_{ij}^*\subset I_{ij}'\subset[-1,1)$ and rational numbers $\tau_{ij}$, $i\neq j$, which are symmetric in $i$ and $j$, such that the following holds.
\begin{enumerate}
\item We have $I_{\sigma(i)\sigma(j)}^*=I_{ij}^*$ for all $\sigma\in G$, and $[\tau_{ij}-\frac{59}{1000},\tau_{ij}+\frac{59}{1000}]\subset I_{ij}^*$.
\item Let $X$ be a critical point of $E$ with $E(X)\leq\tilde E$. Then the points of $X$ have a labeling with $t_{ij}\in I_{ij}'$ for all $i<j$.
\item Let $X$ be a configuration with $t_{ij}\in I_{ij}'$ for all $i<j$. Then
$$
 E(X)-\frac3{1000}\sum_{i<j}(t_{ij}-\tau_{ij})^2>\tilde E-1.019\cdot10^{-5}.
$$
\item Let $X$ be a configuration with $t_{ij}\in I_{ij}^*$ for all $i<j$. Then
$$
 E(X)-\frac1{100}\sum_{i<j}(t_{ij}-\tau_{ij})^2>\tilde E-5.4\cdot10^{-7}.
$$
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. Statement \textup{(i)} consists of identities and inequalities between rational numbers. The intervals $I_{ij}^*$ and $I_{ij}'$ are listed in Section~2 of the file \path{AnalyticArguments/analytic_arguments.pdf} of the repository \cite{Cert15}.

For \textup{(ii)}, let $g$ be the contact graph of $X$, which we may assume to be one of the graphs of Proposition~\ref{ff:graphs} after a relabeling. If $i$ and $j$ have $n\geq1$ common neighbors, then Proposition~\ref{ff:sep}\textup{(i)} and Lemma~\ref{ff:common} show that $t_{ij}$ lies in $[\theta,c_1]$ if $i$ and $j$ are adjacent and in $[2n\theta^2/(1+(n-1)c_1)-1,\theta]$ otherwise. If $i$ and $j$ have no common neighbor, then Proposition~\ref{ff:sep}\textup{(ii)} shows that $t_{ij}$ lies in $[\frac{111}{200},c_1]$ if $i$ and $j$ are adjacent and in $[-1,-\frac9{25}]$ otherwise. This defines intervals $I_{ij}$ with $t_{ij}\in I_{ij}$ that depend only on $g$. For $251\,094$ of the graphs, Lemma~\ref{ff:zonal} shows that $E(X)>\tilde E$, where for some of the graphs, the product of the intervals $I_{ij}$ is first divided into smaller products, with different matrices $Z^{(k)}$ for each of them. Hence, $g$ is the remaining graph $g_*$.

The graph $g_*$ has $39$ edges, and its automorphism group has order $12$. The product of the intervals $I_{ij}$ of $g_*$ is covered by finitely many products of intervals. After a relabeling by an automorphism of $g_*$, each of them is contained in the product $\prod_{i<j}I_{ij}'$ or in one of $44$ exceptional products. One of the exceptional products requires that $t_{14},t_{46}\leq0$ with $-t_{14}-t_{46}\geq0.3544$ and $t_{16}\leq-0.9375$, which is impossible, because $\norm{x_1+x_6}^2=2+2t_{16}\leq\frac18<0.3544^2$. Of the others, $32$ are excluded by Proposition~\ref{prop:typed} with several types, and $11$ are excluded by Lemma~\ref{ff:zonal} after further subdivisions. In these subdivisions, we use that a labeling can be chosen for which one of the numbers $t_{ij}$ is extremal in its orbit under the automorphism group. In total, Lemma~\ref{ff:zonal} is applied $9\,285\,907$ times. In each case, the minima in \eqref{eq:zonal} are bounded from below in exact arithmetic by the coefficients of polynomials in the Bernstein basis, with $r=(2-2t)^{1/2}$ as a variable.

Statements \textup{(iii)} and \textup{(iv)} use Proposition~\ref{prop:typed} with certificates in which every point has its own type. The sums of their slacks are bounded from below as in \eqref{eq:penaltybound} with the penalties $\omega_{ij}(t)=\frac3{1000}(t-\tau_{ij})^2$ and $\omega_{ij}(t)=\frac1{100}(t-\tau_{ij})^2$, respectively.

In the repository \cite{Cert15}, the certificates of \textup{(ii)} are contained in \path{Certificates/Zonal/}, \path{Certificates/Typed/} and \path{Certificates/Cover/}, those of \textup{(iii)} in \path{Certificates/Wide/}, and those of \textup{(iv)} in \path{Certificates/Inner/}. The numbers $\tau_{ij}$ are contained in \path{Certificates/Local/}.
\end{proof}

We summarize Steps 1 to 3 as follows.

\begin{corollary}\label{ff:steps}
Let $X$ be a minimizer of $E$ on $(\Sph)^{15}$. Then the points of $X$ have a labeling with $t_{ij}\in I_{ij}^*$ for all $i<j$. Moreover, every labeling with this property satisfies $\sum_{i<j}(t_{ij}-\tau_{ij})^2<54\cdot10^{-6}$.
\end{corollary}

\begin{proof}
Since $X$ is a critical point of $E$ with $E(X)\leq\tilde E$, Proposition~\ref{ff:box}\textup{(ii)} gives a labeling with $t_{ij}\in I_{ij}'$ for all $i<j$. For this labeling, Proposition~\ref{ff:box}\textup{(iii)} gives $\sum_{i<j}(t_{ij}-\tau_{ij})^2<0.0034<(\frac{59}{1000})^2$, so that $t_{ij}\in I_{ij}^*$ by Proposition~\ref{ff:box}\textup{(i)}. The second claim follows from Proposition~\ref{ff:box}\textup{(iv)} and $E(X)\leq\tilde E$.
\end{proof}

\subsection{The local part}\label{ff:sec:local}

In this section, we carry out Steps 4 and 5 for $N\in\{15,16\}$ under four conditions. The argument is a variant of the argument of Section~\ref{el:sec:local}, in which the term of order three is absorbed by the term of order two and in which the points of the reference configuration are not projected to the sphere.

Let $N\in\{15,16\}$, let $p=(p_0,\ldots,p_{N-1})\in(\R^3)^N$, and let $q_{ij}=\ip{p_i}{p_j}$. For $x\in(\R^3)^N$, we define $\abs x$, $L_{ij}(x)$ and $\pi(x)$ as in Section~\ref{el:sec:local}, and we define $\psi_{ij}(x)=\ip{x_i}{x_j}-\frac12q_{ij}(\norm{x_i}^2+\norm{x_j}^2)$. Further, let $\tau_{ij}$, $a_{ij}$ and $b_{ij}$ be real numbers, $i\neq j$, which are symmetric in $i$ and $j$, and let $\nu\in[0,10^{-17}]$. We assume that the following conditions hold.
\begin{enumerate}[label=\textnormal{(K\arabic*)},leftmargin=3.2em]
\item\label{ff:K1} $\abs{\norm{p_i}^2-1}\leq\nu$ for all $i$, $q_{ij}\leq\frac23$ for all $i\neq j$, and $\sum_{i<j}(q_{ij}-\tau_{ij})^2\leq2^{-70}$.
\item\label{ff:K2} $\abs{a_{ij}-\varphi'(q_{ij})}\leq\nu$ and $\abs{b_{ij}-\frac12\varphi''(q_{ij})}\leq\frac32\nu$ for all $i\neq j$.
\item\label{ff:K3} $\sum_{i<j}L_{ij}(x)^2+64\,\pi(x)\geq4\abs x^2$ for all $x\in(\R^3)^N$.
\item\label{ff:K4} $\sum_{i<j}\big(a_{ij}\psi_{ij}(x)+b_{ij}L_{ij}(x)^2\big)+2^{14}\,\pi(x)\geq\frac1{16}\abs x^2$ for all $x\in(\R^3)^N$.
\end{enumerate}
The first statement is Step 4.

\begin{proposition}\label{ff:rigidity}
Let $c_2>0$ be such that $\delta=c_2+10^{-10}$ satisfies $\delta^2\leq55\cdot10^{-6}$. Let $X$ be a configuration of $N$ points with a labeling such that $\sum_{i<j}(t_{ij}-\tau_{ij})^2\leq c_2^2$. Then there exists an orthogonal matrix $U$ such that the points $y_i=\norm{p_i}Ux_i$ and the vectors $d_i=y_i-p_i$ have the following properties. The matrix $\sum_iy_ip_i^{\mathsf T}$ is symmetric, and we have
\begin{equation}\label{ff:gauge}
 \ip{p_i}{d_i}=-\frac12\norm{d_i}^2,\quad\sum_ip_i\times d_i=0,\quad\abs d^2\leq\frac{27}{100}\,\delta^2,\quad\Big(\sum_{i<j}\Delta_{ij}^2\Big)^{1/2}\leq\delta,
\end{equation}
where $\Delta_{ij}=\ip{y_i}{y_j}-q_{ij}$.
\end{proposition}

\begin{proof}
The proofs of Lemmas~\ref{el:align} and~\ref{el:procrustes} do not use that the points $p_i$ lie on the sphere. We apply Lemma~\ref{el:align} to the points $\norm{p_i}x_i$ and obtain an orthogonal matrix $U$ such that the matrix $\sum_iy_ip_i^{\mathsf T}$ is symmetric and positive semidefinite. The first two identities in \eqref{ff:gauge} follow from $\norm{y_i}=\norm{p_i}$ and from the symmetry of this matrix. By \ref{ff:K1}, we have $\abs{\norm{p_i}\norm{p_j}-1}\leq3\nu$, and therefore
$$
 \Big(\sum_{i<j}\Delta_{ij}^2\Big)^{1/2}\leq\Big(\sum_{i<j}(t_{ij}-\tau_{ij})^2\Big)^{1/2}+2^{-35}+3\sqrt{120}\,\nu\leq\delta.
$$
Moreover, $\Delta_{ii}=0$ for all $i$, and \eqref{ff:gauge} gives $\pi(d)=\sum_i\ip{p_i}{d_i}^2\leq\frac14\abs d^4$.

As in the proof of Proposition~\ref{el:rigidity}, we have $\sum_{i<j}L_{ij}(d)^2+64\,\pi(d)\leq64\sum_{i,j}\ip{p_i}{d_j}^2$, and Lemma~\ref{el:procrustes} shows that this is at most $192\sum_{i<j}\Delta_{ij}^2$. Together with \ref{ff:K3}, we obtain $\abs d^2\leq48\,\delta^2$. Further, since $L_{ij}(d)=\Delta_{ij}-\ip{d_i}{d_j}$ and $\sum_{i<j}\ip{d_i}{d_j}^2\leq\frac12\abs d^4$, we have
$$
 4\abs d^2\leq\frac{17}{16}\sum_{i<j}\Delta_{ij}^2+17\sum_{i<j}\ip{d_i}{d_j}^2+64\,\pi(d)\leq\frac{17}{16}\,\delta^2+\frac{49}2\abs d^4.
$$
Inserting $\abs d^4\leq48\,\delta^2\abs d^2$ and $\delta^2\leq55\cdot10^{-6}$, we obtain $3.9353\abs d^2\leq\frac{17}{16}\,\delta^2$, which proves the claim.
\end{proof}

Let $\mathcal S$ denote the set of all configurations $Z=(Z_0,\ldots,Z_{N-1})$ with
$$
 \norm{Z_i-p_i}\leq5\cdot10^{-6}\quad\text{for all $i$,}\quad\text{such that }\sum_i\norm{p_i}Z_ip_i^{\mathsf T}\text{ is symmetric.}
$$
For instance, the configuration $\hat p$ with the points $\hat p_i=p_i/\norm{p_i}$ belongs to $\mathcal S$. The following statement contains the inequality \eqref{eq:step5} of Step 5, which is the case $Z=\hat p$, and the uniqueness of the minimizer.

\begin{proposition}\label{ff:unique}
Let $Z,Z'\in\mathcal S$, and let $\eta_Z=(\sum_i\norm{B_i}^2)^{1/2}$ with $B_i=\sum_{j\neq i}\varphi'(\ip{Z_i}{Z_j})\,(Z_j-\ip{Z_i}{Z_j}Z_i)$. Then
$$
 E(Z')-E(Z)\geq\frac3{100}\abs{Z'-Z}^2-\eta_Z\abs{Z'-Z}.
$$
In particular, if $Z$ is a critical point of $E$ and $E(Z')\leq E(Z)$, then $Z'=Z$.
\end{proposition}

\begin{proof}
Let $\zeta=5\cdot10^{-6}$, $e=Z'-Z$ and $n_{ij}=\norm{e_i}^2+\norm{e_j}^2$, and for $i\neq j$ let
$$
 t=\ip{Z_i}{Z_j},\quad\Delta=\ip{Z_i'}{Z_j'}-t,\quad\alpha=\varphi'(t),\quad\beta=\frac12\varphi''(t),\quad\gamma=\frac16\varphi'''(t),
$$
where we omit the indices $i$ and $j$. We have $\norm{e_i}\leq2\zeta$ and $\abs{t-q_{ij}}\leq10.05\cdot10^{-6}$, so that $t\leq0.67$. On $[-1,0.67]$, we have $\varphi\leq\frac54$, and since $\varphi'=\varphi^3$, we obtain $\varphi'\leq2$, $\varphi''\leq\frac{75}8$, $\frac12\varphi''\leq5$, $\frac12\varphi'''\leq37$ and $\frac16\varphi'''\leq12$. Together with \ref{ff:K2}, it follows that
\begin{equation}\label{ff:coefficients}
\begin{gathered}
 \abs{\alpha-a_{ij}}\leq95\cdot10^{-6},\quad\abs{\beta-b_{ij}}\leq373\cdot10^{-6},\\
 0\leq a_{ij}\leq2,\quad0\leq\beta\leq5,\quad0\leq\gamma\leq12.
\end{gathered}
\end{equation}

By Lemma~\ref{el:taylor}, we have $E(Z')-E(Z)\geq\sum_{i<j}(\alpha\Delta+\beta\Delta^2+\gamma\Delta^3)$. Since $\norm{Z_i}=\norm{Z_i'}=1$, we have $\ip{Z_i}{e_i}=-\frac12\norm{e_i}^2$, and as in the proof of Proposition~\ref{el:unique}, we obtain
$$
 \sum_{i<j}\alpha\Delta=\sum_i\ip{B_i}{e_i}+\sum_{i<j}\alpha\,\tilde\psi,\quad\tilde\psi=\ip{e_i}{e_j}-\frac12t\,n_{ij}.
$$
We compare the summands with the terms of the quadratic form in \ref{ff:K4}. First, we have $\abs{\tilde\psi}\leq n_{ij}$ and $\abs{\tilde\psi-\psi_{ij}(e)}\leq5.05\cdot10^{-6}n_{ij}$, and therefore $\alpha\tilde\psi\geq a_{ij}\psi_{ij}(e)-106\cdot10^{-6}n_{ij}$. Next, we have $\Delta=L_{ij}(e)+\chi$ with
$$
 \abs\chi=\abs{\ip{Z_i-p_i}{e_j}+\ip{e_i}{Z_j-p_j}+\ip{e_i}{e_j}}\leq2\zeta\,(\norm{e_i}+\norm{e_j}),
$$
which gives $\chi^2\leq8\zeta^2n_{ij}$, and $L_{ij}(e)^2\leq2.03\,n_{ij}$. Using $2L_{ij}(e)\chi\geq-\zeta L_{ij}(e)^2-\zeta^{-1}\chi^2$ and \eqref{ff:coefficients}, we obtain
$$
 \beta\Delta^2\geq b_{ij}L_{ij}(e)^2-\big(2.03\cdot373\cdot10^{-6}+5\cdot10.03\,\zeta\big)\,n_{ij}\geq b_{ij}L_{ij}(e)^2-1010\cdot10^{-6}n_{ij}.
$$
Finally, $\Delta=\ip{e_i}{Z_j'}+\ip{Z_i}{e_j}$ gives $\abs\Delta\leq\norm{e_i}+\norm{e_j}\leq4\zeta$ and $\Delta^2\leq2n_{ij}$, so that $\gamma\Delta^3\geq-96\,\zeta\,n_{ij}=-480\cdot10^{-6}n_{ij}$. Since $(106+1010+480)\cdot10^{-6}\leq\frac1{500}$ and $\sum_{i<j}n_{ij}=(N-1)\abs e^2\leq15\abs e^2$, the condition \ref{ff:K4} gives
\begin{equation}\label{ff:unique1}
 E(Z')-E(Z)\geq-\eta_Z\abs e+\Big(\frac1{16}-\frac3{100}\Big)\abs e^2-2^{14}\,\pi(e).
\end{equation}

It remains to bound $\pi(e)$. We have $\abs{\ip{p_i}{e_i}}\leq\abs{\ip{Z_i}{e_i}}+\zeta\norm{e_i}\leq2\zeta\norm{e_i}$. Moreover, since $Z,Z'\in\mathcal S$, we have $\sum_i\norm{p_i}\,p_i\times e_i=0$, and therefore $\norm{\sum_ip_i\times e_i}\leq\sum_i\abs{1-\norm{p_i}}\norm{p_i}\norm{e_i}\leq5\nu\abs e$. Hence, $\pi(e)\leq(4\zeta^2+25\nu^2)\abs e^2\leq1.01\cdot10^{-10}\abs e^2$, and the claim follows from \eqref{ff:unique1}.
\end{proof}

\subsection{The local part for fifteen points}

The conditions of Section~\ref{ff:sec:local} follow from the next statement. Its additional properties are needed because the bound of Corollary~\ref{ff:steps} alone does not imply that a minimizer belongs to $\mathcal S$.

\begin{proposition}\label{ff:data}
Let $N=15$ and $\nu=5\cdot10^{-115}$. There exist $p\in(\R^3)^{15}$ with rational coordinates and rational numbers $a_{ij},b_{ij},c_{ij},w_{ij}$, $i\neq j$, which are symmetric in $i$ and $j$, such that the following holds.
\begin{enumerate}
\item The conditions \ref{ff:K1} to \ref{ff:K4} hold with the numbers $\tau_{ij}$ of Proposition~\ref{ff:box}.
\item We have $\abs{c_{ij}-\frac16\varphi'''(q_{ij})}\leq\frac52\nu$, $0\leq2c_{ij}\leq5b_{ij}$, $0\leq b_{ij}\leq5$ and $0\leq w_{ij}\leq\frac{97}{100}b_{ij}$ for all $i\neq j$.
\item We have $\sum_{i<j}(a_{ij}\psi_{ij}(x)+w_{ij}L_{ij}(x)^2)+128\,\pi(x)\geq\frac1{128}\abs x^2$ for all $x\in(\R^3)^{15}$.
\item The vectors $F_i=\sum_{j\neq i}a_{ij}p_j$ satisfy $\sum_i\norm{F_i-\ip{F_i}{p_i}p_i}^2\leq10^{-224}$.
\item We have $\det(p_0,p_1,p_2)<-\frac15$ and $\det(p_0,p_{10},p_{14})<-\frac15$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. The coordinates of $p$ and the other numbers are rational numbers whose denominators are powers of two, and $p$ arises from a numerical approximation of the minimizer by Newton's method. The conditions \ref{ff:K3} and \ref{ff:K4} and statement \textup{(iii)} say that three symmetric matrices of order $45$ with rational entries are positive semidefinite, and all other statements are inequalities between rational numbers. All these properties are verified in exact arithmetic. In the repository \cite{Cert15}, the data and the certificates are contained in \path{Certificates/Local/}, and the verification of \textup{(v)} is contained in \path{LeanCode/N15/Candidate/}.
\end{proof}

From now on, let $p$ be the configuration of Proposition~\ref{ff:data}, and let $\hat p$ be the configuration with the points $\hat p_i=p_i/\norm{p_i}$. The following statement is the inequality \eqref{eq:step5} of Step 5 for $N=15$ on a larger neighborhood of $\hat p$.

\begin{lemma}\label{ff:cost}
Let $X$ be a configuration of fifteen points with a labeling such that $\sum_{i<j}(t_{ij}-\tau_{ij})^2\leq54\cdot10^{-6}$, and let $d$ be defined as in Proposition~\ref{ff:rigidity}. Then
$$
 E(X)-E(\hat p)\geq\frac3{1000}\abs d^2-10^{-110}\abs d.
$$
\end{lemma}

\begin{proof}
For $c_2^2=54\cdot10^{-6}$, the number $\delta=c_2+10^{-10}$ satisfies $\delta^2\leq55\cdot10^{-6}$ and $\delta\leq0.0075$. Hence, Proposition~\ref{ff:rigidity} gives $\abs d^2\leq15\cdot10^{-6}$ and $\abs{\Delta_{ij}}\leq0.0075$.

First, we fix $i<j$. Let $m=\norm{p_i}\norm{p_j}$, $\hat t=\ip{\hat p_i}{\hat p_j}=q_{ij}/m$ and $\hat\Delta=t_{ij}-\hat t=\Delta_{ij}/m$. By Lemma~\ref{el:taylor}, we have
$$
 \varphi(t_{ij})-\varphi(\hat t)\geq\varphi'(\hat t)\hat\Delta+\frac12\varphi''(\hat t)\hat\Delta^2+\frac16\varphi'''(\hat t)\hat\Delta^3.
$$
Since $\abs{m-1}\leq3\nu$ and $\hat t\leq0.67$, the bounds for the derivatives of $\varphi$ in the proof of Proposition~\ref{ff:unique} and Proposition~\ref{ff:data} show that replacing $\varphi'(\hat t)$, $\frac12\varphi''(\hat t)$, $\frac16\varphi'''(\hat t)$ and $\hat\Delta$ by $a_{ij}$, $b_{ij}$, $c_{ij}$ and $\Delta_{ij}$ changes the right-hand side by at most $50\,\nu\abs{\Delta_{ij}}$. Since $2c_{ij}\leq5b_{ij}$, we have $b_{ij}\Delta_{ij}^2+c_{ij}\Delta_{ij}^3\geq(1-\frac52\cdot0.0075)\,b_{ij}\Delta_{ij}^2\geq\frac{98}{100}b_{ij}\Delta_{ij}^2$, and since $L_{ij}(d)=\Delta_{ij}-\ip{d_i}{d_j}$, we have
$$
 w_{ij}L_{ij}(d)^2\leq\frac{97}{100}b_{ij}\Big(\frac{101}{100}\Delta_{ij}^2+101\ip{d_i}{d_j}^2\Big)\leq\frac{98}{100}b_{ij}\Delta_{ij}^2+500\ip{d_i}{d_j}^2.
$$
It follows that
\begin{equation}\label{ff:cost1}
 \varphi(t_{ij})-\varphi(\hat t)\geq a_{ij}\Delta_{ij}+w_{ij}L_{ij}(d)^2-500\ip{d_i}{d_j}^2-50\,\nu\abs{\Delta_{ij}}.
\end{equation}

Next, we sum \eqref{ff:cost1} over all $i<j$. By the first identity in \eqref{ff:gauge}, we have
$$
 \sum_{i<j}a_{ij}\Delta_{ij}=\sum_i\ip{F_i}{d_i}+\sum_{i<j}a_{ij}\ip{d_i}{d_j}=\sum_i\ip{F_i-\ip{F_i}{p_i}p_i}{d_i}+\sum_{i<j}a_{ij}\psi_{ij}(d),
$$
and the first sum on the right-hand side is at least $-10^{-112}\abs d$ by Proposition~\ref{ff:data}\textup{(iv)}. Moreover, $\Delta_{ij}=\ip{d_i}{y_j}+\ip{p_i}{d_j}$ gives $\sum_{i<j}\abs{\Delta_{ij}}\leq15\sum_i\norm{d_i}\leq60\abs d$. Using $\sum_{i<j}\ip{d_i}{d_j}^2\leq\frac12\abs d^4$, $\pi(d)\leq\frac14\abs d^4$ and Proposition~\ref{ff:data}\textup{(iii)}, we obtain
$$
 E(X)-E(\hat p)\geq\Big(\frac1{128}-(32+250)\abs d^2\Big)\abs d^2-\big(10^{-112}+3000\,\nu\big)\abs d.
$$
Since $\frac1{128}-282\cdot15\cdot10^{-6}\geq\frac3{1000}$ and $10^{-112}+3000\,\nu\leq10^{-110}$, the claim follows.
\end{proof}

This leads to the following statement.

\begin{corollary}\label{ff:z}
There exists a minimizer $z=(z_0,\ldots,z_{14})$ of $E$ on $(\Sph)^{15}$ with $z\in\mathcal S$ and $\ip{z_i}{z_j}\in I_{ij}^*$ for all $i<j$ such that the following holds. If $X$ is a minimizer of $E$ and if $x_0,\ldots,x_{14}$ is a labeling of its points with $\ip{x_i}{x_j}\in I_{ij}^*$ for all $i<j$, then there exists an orthogonal matrix $U$ such that $x_i=Uz_i$ for all $i$. In particular, every minimizer of $E$ is congruent to $z$.
\end{corollary}

\begin{proof}
Let $X$ be a minimizer of $E$, which exists by Lemma~\ref{pre:existence}. By Corollary~\ref{ff:steps}, its points have a labeling with $\ip{x_i}{x_j}\in I_{ij}^*$ for all $i<j$, and every such labeling satisfies the assumption of Lemma~\ref{ff:cost}. Let $U$ and $d$ be as in Proposition~\ref{ff:rigidity}. Since $E(X)\leq E(\hat p)$, Lemma~\ref{ff:cost} gives $\abs d\leq10^{-107}$. Hence, the points $Z_i=Ux_i$ satisfy $\norm{Z_i-p_i}\leq\norm{d_i}+\nu\leq5\cdot10^{-6}$, so that $Z\in\mathcal S$. Moreover, $Z$ is a critical point of $E$.

We fix one minimizer with such a labeling and let $z$ be the corresponding configuration in $\mathcal S$. For every other minimizer with such a labeling, the corresponding configuration $Z$ satisfies $E(Z)=E(z)$, and Proposition~\ref{ff:unique} gives $Z=z$, which proves the claim.
\end{proof}

\subsection{The symmetry of the minimizer}

It remains to show that the configuration $z$ of Corollary~\ref{ff:z} is congruent to $X_{15}^*$. Let $\sigma_1$ and $\sigma_2$ be the permutations \eqref{ff:perms}.

\begin{lemma}\label{ff:sym}
There exist rotations $U_1$ and $U_2$ of $\R^3$ with $z_{\sigma_m(i)}=U_mz_i$ for all $i\in\{0,\ldots,14\}$ and $m\in\{1,2\}$. The rotation $U_1$ has the angle $\frac{2\pi}3$ or $-\frac{2\pi}3$, the rotation $U_2$ has the angle $\pi$, and the axes of $U_1$ and $U_2$ are orthogonal.
\end{lemma}

\begin{proof}
Let $m\in\{1,2\}$. By Proposition~\ref{ff:box}\textup{(i)}, the labeling $z_{\sigma_m(0)},\ldots,z_{\sigma_m(14)}$ of the points of $z$ satisfies $\ip{z_{\sigma_m(i)}}{z_{\sigma_m(j)}}\in I_{\sigma_m(i)\sigma_m(j)}^*=I_{ij}^*$ for all $i<j$. Hence, Corollary~\ref{ff:z} gives an orthogonal matrix $U_m$ with $z_{\sigma_m(i)}=U_mz_i$ for all $i$.

Since $z\in\mathcal S$, Proposition~\ref{ff:data}\textup{(v)} shows that $\det(z_0,z_1,z_2)$ and $\det(z_0,z_{10},z_{14})$ are negative. In particular, the points of $z$ span $\R^3$, so that $U_1^3=U_2^2=I$ and $U_2U_1U_2=U_1^{-1}$ by the relations between $\sigma_1$ and $\sigma_2$, and $U_1$ and $U_2$ are different from $I$. Since $U_1^3=I$, we have $\det U_1=1$, so that $U_1$ is a rotation by the angle $\pm\frac{2\pi}3$. Since $\sigma_2$ maps $0,1,2$ to $0,10,14$, we have $\det(z_0,z_{10},z_{14})=\det(U_2)\det(z_0,z_1,z_2)$ and therefore $\det U_2=1$. Hence, $U_2$ is a rotation by the angle $\pi$. Finally, let $w$ be a unit vector on the axis of $U_1$. Then $U_1^{-1}U_2w=U_2U_1w=U_2w$, so that $U_2w=\pm w$. If $U_2w=w$, then $U_1$ and $U_2$ have the same axis and commute, which is impossible, because $U_2U_1U_2=U_1^{-1}\neq U_1$. Hence, $U_2w=-w$, i.e., the axes are orthogonal.
\end{proof}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $N=15$]
By Lemma~\ref{ff:sym}, we can choose an orthonormal basis of $\R^3$ in which $U_1$ is a rotation about the $z$-axis and $U_2$ is the rotation about the $x$-axis by the angle $\pi$. In this basis, $U_1$ and $U_2$ generate the group $D_3$ of Section~\ref{sec:config15}. Since $\sigma_2(0)=0$, the point $z_0$ is fixed by $U_2$, and after replacing the first two basis vectors by their negatives if necessary, we have $z_0=(1,0,0)$. Hence, $z_0$, $z_{12}=U_1z_0$ and $z_8=U_1^2z_0$ are the points $(\cos\frac{2\pi j}3,\sin\frac{2\pi j}3,0)$, $j\in\{0,1,2\}$. The group $G$ acts simply transitively on $\{1,2,5,9,10,14\}$ and on $\{3,4,6,7,11,13\}$. Hence, the other twelve points of $z$ are the points $gz_5$ and $gz_3$ with $g\in D_3$, and we have $z=X_{15}(z_5,z_3)$ up to the labeling.

By Corollary~\ref{ff:z}, the configuration $z$ is a minimizer of $E$, and every minimizer of $E$ is congruent to $z$. By the definition of $X_{15}^*$, we have $E(X_{15}^*)\leq E(z)$. Hence, $X_{15}^*$ is a minimizer of $E$ and therefore congruent to $z$, which proves the claim.
\end{proof}

\begin{remark}
The repository \cite{Cert15} also contains a proof that the symmetry group of $z$ consists of the six rotations generated by $U_1$ and $U_2$, that the convex hull of $z$ has $39$ edges and $26$ triangular faces, and that the first $100$ decimal places of the minimal energy are known.
\end{remark}

\section{\texorpdfstring{Sixteen points on $\Sph$}{Sixteen points on S2}}\label{app:sixteen}

In this appendix, we prove Theorem~\ref{thm:main} and Proposition~\ref{prop:contact} for $N=16$. The certificates are contained in the repository \cite{Cert16}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. We use the notation of Section~\ref{sec:fifteen}. In particular, we have $\varphi(t)=(2-2t)^{-1/2}$ and $\theta=3/10$, and we set
$$
 \tilde E=92.911655302545.
$$
The points of a configuration are labeled by $0,\ldots,15$, and we write $t_{ij}=\ip{x_i}{x_j}$. Lemmas~\ref{ff:pair}, \ref{ff:zonal} and~\ref{ff:common} and the local part of Section~\ref{ff:sec:local} apply to $N=16$.

\subsection{Step 1 and excluded patterns}\label{sx:sec:sep}

The first statement contains Step 1 with $c_1=\frac{717}{1000}$ and the property \eqref{eq:gap} with $J=(-\frac3{20},\frac12)$.

\begin{proposition}\label{sx:sep}
There exists a configuration $\tilde X$ of sixteen points of $\Sph$ with rational coordinates such that $E(\tilde X)\leq\tilde E$. Moreover, let $X$ be a configuration of sixteen points with $E(X)\leq\tilde E$ that is a critical point of $E$, and let $i\neq j$. Then the following holds.
\begin{enumerate}
\item We have $t_{ij}<\frac{717}{1000}$.
\item If $\min\{t_{im},t_{jm}\}\leq\theta$ for all $m\notin\{i,j\}$, then $t_{ij}<-\frac3{20}$ or $t_{ij}>\frac12$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and proceeds as the proof of Proposition~\ref{ff:sep}. The linear programming bound \eqref{eq:lp} with a polynomial $f$ of degree $16$ shows that $t_{ij}<\frac45$ for all $i\neq j$. Then Lemma~\ref{ff:pair} is used to show that $e_0+14\,g(z)>\tilde E$ for $t\in[0.76,0.8)$ and for $t\in[0.717,0.76)$, which gives \textup{(i)}, and for $t\in[-0.15,0.5001)$ and all $z$ with $\min\{\ip xz,\ip yz\}\leq\theta$, which gives \textup{(ii)}. In the repository \cite{Cert16}, the configuration $\tilde X$ is contained in \path{Certificates/Upper/}, and the certificates of \textup{(i)} and \textup{(ii)} are contained in \path{Certificates/Separation/}.
\end{proof}

By Proposition~\ref{sx:sep}, a minimizer $X$ of $E$ satisfies $E(X)\leq E(\tilde X)\leq\tilde E$. Throughout Sections~\ref{sx:sec:sep} to~\ref{sx:sec:enumeration}, we fix a critical point $X=(x_0,\ldots,x_{15})$ of $E$ with $E(X)\leq\tilde E$, and we consider its contact graph, in which $i$ and $j$ are adjacent if $t_{ij}\geq\theta$. As in Appendix~\ref{app:fifteen}, we identify a label $i$ with the point $x_i$, and we use the notion of a pair $(g,C)$ that is contained in the contact graph from Section~\ref{ff:sec:geometry}. We denote by $P_n$ a path with $n$ vertices, by $C_n$ a cycle with $n$ vertices and by $K_{2,3}$ the complete bipartite graph with parts of two and three vertices.

\begin{proposition}\label{sx:patterns}
The following statements hold.
\begin{enumerate}
\item Every vertex of the contact graph of $X$ has four, five or six neighbors.
\item There exists an explicit list of pairs $(g,C)$ that are not contained in the contact graph of $X$. This list contains the graph $K_{2,3}$ with $C=\emptyset$, and it contains, with $C=\emptyset$, the graph on $\{a,b,u,v,w,y\}$ with the edges $\{a,u\}$, $\{a,v\}$, $\{a,w\}$, $\{b,u\}$, $\{b,v\}$, $\{b,w\}$, $\{u,v\}$, $\{u,y\}$, $\{b,y\}$, $\{w,y\}$.
\item Two nonadjacent vertices of the contact graph of $X$ have at most three common neighbors.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and proceeds as the proof of Proposition~\ref{ff:patterns}. For \textup{(ii)}, we use Proposition~\ref{prop:typed}, where each of the points of the pattern has its own type and the other points share one type. The list consists of $42$ pairs that describe the neighbors of a single vertex and of $7664$ further pairs. For \textup{(i)}, an enumeration of the possible neighborhoods that is based on the first $42$ pairs shows that every vertex has between three and seven neighbors. The case of $n\in\{3,7\}$ neighbors of a vertex $i$ is excluded by Proposition~\ref{prop:typed} with three types, which are assigned to $x_i$, to its $n$ neighbors and to the other $15-n$ points. For \textup{(iii)}, we use Proposition~\ref{prop:typed} with three types, which are assigned to two nonadjacent points, to four common neighbors of these points and to the other ten points. In the repository \cite{Cert16}, the certificates are contained in \path{Certificates/Cones/}, \path{Certificates/Separation/}, \path{Certificates/Patches/} and \path{Certificates/LinkTable/}.
\end{proof}

\subsection{Four pairwise adjacent points}\label{sx:sec:four}

In contrast to the case of fifteen points, the contact graph does not contain four pairwise adjacent points. The proof combines Proposition~\ref{prop:critical} with the following inequality, which uses that the points lie in $\R^3$.

\begin{lemma}\label{sx:square}
Let $y_1,\ldots,y_4\in\Sph$ be points with $\theta\leq\ip{y_i}{y_j}\leq\frac{717}{1000}$ for all $i\neq j$, and let $p=\frac{13}{20}$. Then the points can be labeled such that
$$
\begin{aligned}
 H(y_1,\ldots,y_4)={}&\sum_{i\in\{1,2\}}\sum_{j\in\{3,4\}}\Big(\ip{y_i}{y_j}-p+\frac{25}{16}\big(\ip{y_i}{y_j}-p\big)^2\Big)\\
 &-p\,\big(\ip{y_1}{y_2}+\ip{y_3}{y_4}-2\theta\big)\geq0.
\end{aligned}
$$
\end{lemma}

\begin{proof}
Let $c_1=\frac{717}{1000}$, and consider a nontrivial linear relation between $y_1,\ldots,y_4$. Since the inner products are positive, it has a positive and a negative coefficient. We claim that two of its coefficients are positive and two are negative. Otherwise, after a relabeling, a positive multiple of $y_1$ is a convex combination $y$ of $y_2,y_3,y_4$. Then $\norm y^2\geq\theta+\frac13(1-\theta)=\frac8{15}$, and $\norm y=\ip y{y_1}\leq c_1$, which is impossible, because $c_1^2<\frac8{15}$.

Hence, after a relabeling, there exist $A,B\in(-1,1)$ and $\lambda>0$ such that the vectors
$$
 y=\tfrac12\big((1+A)y_1+(1-A)y_2\big),\quad y'=\tfrac12\big((1+B)y_3+(1-B)y_4\big)
$$
satisfy $y=\lambda y'$. Let $u=\ip{y_1}{y_2}$ and $u'=\ip{y_3}{y_4}$. If $A\geq0$, then $\ip y{y_1}=\frac12(1+u)+\frac12A(1-u)\geq p+(1-p)\abs A$, and $\ip{y'}{y_1}\leq c_1$. The case $A<0$ is similar, with $y_2$ in place of $y_1$, and the same argument applies to $y'$. We obtain
$$
 p+(1-p)\abs A\leq c_1\lambda,\quad p+(1-p)\abs B\leq c_1\lambda^{-1}.
$$
Multiplying these two inequalities gives $\abs A+\abs B\leq0.41$. Let $V=A^2+B^2$ and $D=u+u'-2\theta$, so that $V\leq0.17$ and $0\leq D\leq0.84$. We have
$$
 \norm y^2=\frac{1+u}2+\frac{1-u}2A^2\geq p+\frac7{20}A^2+\frac{83}{200}(u-\theta),
$$
and the analogous estimate holds for $y'$. Since $y$ and $y'$ are positive multiples of each other, we obtain
$$
 \ip y{y'}^2=\norm y^2\norm{y'}^2\geq p^2+p\Big(\frac7{20}V+\frac{83}{200}D\Big)\geq\Big(p+\frac{21}{125}V+\frac{13}{80}D\Big)^2,
$$
where the last inequality follows from $V^2\leq0.17\,V$, $VD\leq0.17\,D$ and $D^2\leq0.84\,D$. Let $V'=V+A^2B^2$. Since $A^2B^2\leq\frac14V^2\leq\frac1{20}V$, this gives
\begin{equation}\label{sx:square1}
 4\ip y{y'}\geq4p+\frac{16}{25}V'+pD.
\end{equation}
On the other hand, we have $4\ip y{y'}=\sum_{i,j}\omega_{ij}\ip{y_i}{y_j}$, where $i\in\{1,2\}$, $j\in\{3,4\}$ and where the weights $\omega_{ij}$ are the four products $(1\pm A)(1\pm B)$. They satisfy $\sum_{i,j}(\omega_{ij}-1)=0$ and $\sum_{i,j}(\omega_{ij}-1)^2=4V'$. With $s_{ij}=\ip{y_i}{y_j}$ and the inequality $(\omega-1)(s-p)\leq\frac4{25}(\omega-1)^2+\frac{25}{16}(s-p)^2$, we obtain
$$
 4\ip y{y'}=\sum_{i,j}s_{ij}+\sum_{i,j}(\omega_{ij}-1)(s_{ij}-p)\leq\sum_{i,j}s_{ij}+\frac{16}{25}V'+\frac{25}{16}\sum_{i,j}(s_{ij}-p)^2.
$$
Together with \eqref{sx:square1}, this proves the claim.
\end{proof}

\begin{proposition}\label{sx:nofour}
The contact graph of $X$ does not contain four pairwise adjacent vertices.
\end{proposition}

\begin{proof}
The proof is computer-assisted. Suppose that four points of $X$ are pairwise adjacent. By Proposition~\ref{sx:sep}\textup{(i)} and Lemma~\ref{sx:square}, they can be labeled as $y_1,\ldots,y_4$ such that $H(y_1,\ldots,y_4)\geq0$. We assign a type of its own to each of these four points and one further type to the other twelve points. For a number $\mu\geq0$, we use Proposition~\ref{prop:critical} with the function $E(X)-\mu H(y_1,\ldots,y_4)$ in place of $E(X)$, for which the proof is the same. The certificate is symmetric with respect to the permutations of the four points that preserve the function $H$, so that its slacks are given by five polynomials. They are nonnegative for all inner products that occur, and the certificate gives
$$
 E(X)\geq E(X)-\mu H(y_1,\ldots,y_4)>92.913>\tilde E,
$$
which is a contradiction. In the repository \cite{Cert16}, the certificate is contained in \path{Certificates/Estimates/Crossing/}.
\end{proof}

As in Section~\ref{sec:contact}, we assign to every edge of the contact graph the shorter arc between its two vertices of the great circle through them. The next statement contains Proposition~\ref{prop:contact} for $N=16$.

\begin{lemma}\label{sx:planar}
The arc of an edge contains no points of $X$ except for its two end points, and no two edges of the contact graph cross.
\end{lemma}

\begin{proof}
Let $c_1=\frac{717}{1000}$. Let $\{u,v\}$ be an edge, and suppose that $x\in X\setminus\{u,v\}$ lies on its arc. Then a convex combination $y$ of $u$ and $v$ satisfies $y=\norm yx$, so that $\norm y=\ip yx\leq c_1$. This is impossible, because $\norm y^2\geq\frac12(1+\theta)=0.65>c_1^2$.

Now suppose that the edges $\{u,v\}$ and $\{x,y\}$ cross. Then there exist $a,b,c,d>0$ with $au+bv=cx+dy$. We claim that $u$ and $x$ are adjacent. Otherwise, we have $\ip ux\leq\theta$. Since the inner products of the edges are at least $\theta$ and all inner products are at most $c_1$, the squared norm of the difference of the two sides is at least
$$
\begin{aligned}
 &a^2+b^2+c^2+d^2+0.6\,(ab+cd-ac)-1.434\,(ad+bc+bd)\\
 &\quad=0.35\,(s-0.6\,r)^2+0.0155\,r^2+0.003\,sr\\
 &\qquad+0.5085\,(s'+r')^2+0.1415\,s'^2+0.35\,r'^2,
\end{aligned}
$$
where $s=a+c$, $r=b+d$, $s'=a-c$ and $r'=b-d$. This number is positive, which is a contradiction. By symmetry, every end point of $\{u,v\}$ is adjacent to every end point of $\{x,y\}$. Hence, $u,v,x,y$ are pairwise adjacent, which contradicts Proposition~\ref{sx:nofour}.
\end{proof}

We also need the following bound for the number of triangles that contain a given edge.

\begin{lemma}\label{sx:book}
Two adjacent vertices of the contact graph have at most two common neighbors.
\end{lemma}

\begin{proof}
Let $u$ and $v$ be adjacent, and let $t=\ip uv$, $\alpha=\norm{u+v}$ and $\beta=\norm{u-v}$. Suppose that $u$ and $v$ have three common neighbors. Two of them lie in the same closed half-space bounded by the plane through $0$, $u$ and $v$. We choose an orthonormal basis whose first two vectors are $(u+v)/\alpha$ and $(u-v)/\beta$ and in which the third coordinates of these two neighbors are nonnegative. Since the inner products of a common neighbor with $u$ and $v$ lie in $[0.3,0.717]$, its coordinates $(a,b,c)$ satisfy
\begin{equation}\label{sx:book1}
 a^2+b^2+c^2=1,\quad0.6+\beta\abs b\leq\alpha a\leq1.434-\beta\abs b.
\end{equation}
We show that the squared distance of the two neighbors is less than $\frac75$.

First, let $t\leq0.55$. Then $1.61\leq\alpha\leq1.762$ and $\beta\geq0.948$, and \eqref{sx:book1} gives $0.34\leq a\leq0.891-0.58\abs b$, $\abs b\leq0.44$ and $0.45\leq c\leq0.95$ for each of the two neighbors. Hence, their squared distance is at most $0.551^2+0.88^2+0.5^2<\frac75$.

Next, let $t\geq0.55$. Then $1.76\leq\alpha\leq1.854$ and $\beta\geq0.752$, and \eqref{sx:book1} gives $0.32\leq a\leq0.815-0.42\abs b$, $\abs b\leq0.555$ and $0.57\leq c\leq0.95$. If one of the two neighbors satisfies $\abs b\leq0.44$, then their squared distance is at most $0.495^2+0.995^2+0.38^2<\frac75$. Otherwise, \eqref{sx:book1} gives $0.5\leq a\leq0.631$ and $c\leq0.75$ for both neighbors, and their squared distance is at most $0.131^2+1.11^2+0.18^2<\frac75$.

In all cases, the inner product of the two neighbors is greater than $1-\frac7{10}=\theta$. Hence, $u$, $v$ and the two neighbors are pairwise adjacent, which contradicts Proposition~\ref{sx:nofour}.
\end{proof}

\subsection{The numbers of edges and triangles}\label{sx:sec:counts}

Let $m$ denote the number of edges of the contact graph of $X$, let $n_\triangle$ denote the number of its triangles, i.e., of the sets of three pairwise adjacent vertices, and let $n_4$ denote the number of its vertices with four neighbors. We set
$$
 h=n_\triangle-2m+56.
$$
By Lemma~\ref{sx:planar}, the contact graph is a plane graph, and Euler's formula leads to the following restrictions.

\begin{lemma}\label{sx:euler}
We have $h\geq0$, $3n_\triangle\leq2m$ and $2m-3n_\triangle\neq1$.
\end{lemma}

\begin{proof}
Let $n_F$ be the number of faces of the contact graph. By Euler's formula, we have $n_F\geq m-14$. Since every vertex has at least four neighbors, the boundary of every face has at least three edges, counted with multiplicity, and the boundary of a face with exactly three edges is a triangle. Moreover, a triangle is the boundary of at most one face, because otherwise it would be a connected component of the contact graph. Hence, at most $n_\triangle$ faces have exactly three edges, and counting the edges of all faces gives $2m\geq4n_F-n_\triangle\geq4m-56-n_\triangle$, i.e., $h\geq0$.

For an edge $\varepsilon$, let $q_\varepsilon$ be the number of triangles that contain $\varepsilon$. By Lemma~\ref{sx:book}, we have $q_\varepsilon\leq2$, and therefore $3n_\triangle=\sum_\varepsilon q_\varepsilon\leq2m$. If $2m-3n_\triangle=1$, then exactly one edge $\varepsilon$ satisfies $q_\varepsilon=1$, and all other edges satisfy $q_\varepsilon=2$. This is impossible, because the sum of the numbers $q_\varepsilon$ over all edges at a given vertex is even.
\end{proof}

The opposite inequalities for $m$, $h$ and $n_4$ follow from three-point bounds.

\begin{proposition}\label{sx:linear}
The contact graph of $X$ satisfies
$$
\begin{aligned}
 m&\geq35.233,&n_4+0.800\,m-0.365\,h&\leq38.368,\\
 h&\leq1.785,&n_4-2.133\,m+12.400\,h&\leq-59.853,\\
 m-1.538\,h&\geq34.719,&n_4+0.939\,m+3.232\,h&\leq45.685.
\end{aligned}
$$
\end{proposition}

\begin{proof}
The proof is computer-assisted. Let $n_\wedge$ be the number of pairs of edges with a common vertex. For real numbers $\alpha_1,\alpha_2,\alpha_3$, we consider the function
$$
 E(X)+\alpha_1m+\alpha_2n_\triangle+\alpha_3n_\wedge,
$$
which is a sum over the triples of points of $X$, because the numbers $m$, $n_\triangle$ and $n_\wedge$ can be computed from the numbers of edges in all triples. Hence, with a single type, Propositions~\ref{prop:typed} and~\ref{prop:critical} apply with this function in place of $E(X)$. The slack of a triple is required to be nonnegative on four sets of inner products, which are determined by the number of edges in the triple. For three of the six inequalities, we also use that, for every edge and for every nonadjacent pair, the numbers of neighbors of its two vertices lie between four and six, and that the two vertices of an edge have at most two common neighbors. These inequalities are multiplied by nonnegative polynomials in the inner product of the two vertices and are added to the identity \eqref{eq:identitycrit}. Each certificate gives a lower bound for the function above, and together with $E(X)\leq\tilde E$, we obtain a linear inequality for $m$, $n_\triangle$ and $n_\wedge$. Since every vertex has $n\in\{4,5,6\}$ neighbors and $\frac12n(n-1)=5n-15$ for $n\in\{5,6\}$, whereas $\frac12n(n-1)=5n-14$ for $n=4$, we have
$$
 n_\wedge=10m-240+n_4,\quad n_\triangle=2m-56+h.
$$
Inserting these identities, dividing by a positive number and rounding the coefficients gives the six inequalities. In the repository \cite{Cert16}, the certificates are contained in \path{Certificates/Estimates/}.
\end{proof}

\begin{corollary}\label{sx:counts}
We have $h\in\{0,1\}$. If $h=0$, then $36\leq m\leq42$, and if $h=1$, then $37\leq m\leq40$.
\end{corollary}

\begin{proof}
By Lemma~\ref{sx:euler} and Proposition~\ref{sx:linear}, we have $h\in\{0,1\}$ and $m\geq36$, and the third inequality gives $m\geq37$ if $h=1$. Moreover, Lemma~\ref{sx:euler} shows that the number $2m-3n_\triangle=168-4m-3h$ is nonnegative and different from $1$, which gives $m\leq42$ if $h=0$ and $m\leq40$ if $h=1$.
\end{proof}

\subsection{Enumeration of the contact graphs}\label{sx:sec:enumeration}

The \emph{link} of a vertex is the graph that is induced by the contact graph on its neighbors. By Proposition~\ref{sx:nofour} and Lemma~\ref{sx:book}, a link contains no triangles, and each of its vertices has at most two neighbors in the link. Hence, every link is a disjoint union of paths and of cycles of length at least four. Most of these graphs are excluded by Proposition~\ref{sx:patterns}\textup{(ii)}.

\begin{proposition}\label{sx:links}
The link of every vertex is isomorphic to one of the following fifteen graphs, where $+$ denotes a disjoint union.
\begin{enumerate}
\item $C_4$, $P_4$, $2P_2$, $P_3+P_1$ or $P_2+2P_1$ if the vertex has four neighbors.
\item $C_5$, $P_5$, $P_3+P_2$, $P_4+P_1$ or $2P_2+P_1$ if the vertex has five neighbors.
\item $C_6$, $P_6$, $P_4+P_2$, $2P_3$ or $P_5+P_1$ if the vertex has six neighbors.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. As in the proof of Proposition~\ref{ff:links}, the neighbors of a vertex are added one at a time, and a graph is discarded if it contains one of the pairs of Proposition~\ref{sx:patterns}\textup{(ii)}. In the repository \cite{Cert16}, the enumeration is contained in \path{Certificates/Graph/} and \path{Certificates/LinkTable/}.
\end{proof}

The enumeration starts with a vertex whose link is one of only five graphs. Such a vertex exists by the following statement.

\begin{proposition}\label{sx:root}
The contact graph of $X$ has a vertex whose link is isomorphic to $C_4$, $P_4$, $2P_2$, $P_3+P_1$ or $C_5$.
\end{proposition}

\begin{proof}
For a vertex $i$, let $d_i$ be the number of its neighbors, and let $l_i$ be the number of edges of its link, so that $\sum_id_i=2m$ and $\sum_il_i=3n_\triangle$.

First, suppose that $d_i\geq5$ for all $i$ and that no link is isomorphic to $C_5$. Then Proposition~\ref{sx:links} gives $l_i\leq2d_i-6$ for all $i$, and Lemma~\ref{sx:euler} gives
$$
 6m-168\leq3n_\triangle=\sum_il_i\leq4m-96.
$$
Hence, we have $m\leq36$, which contradicts $2m=\sum_id_i\geq80$.

It remains to consider the case that $d_i=4$ for some $i$. Suppose that the claim does not hold. Then the link of every vertex with four neighbors is $P_2+2P_1$. We define $w_i=1$ if $d_i=4$ and $w_i=d_i-l_i$ if $d_i\in\{5,6\}$. By Proposition~\ref{sx:links}, we have $w_i\geq0$. Let $n_6$ be the number of vertices with six neighbors. Since $3d_i-10-l_i$ is equal to $w_i$ if $d_i\in\{4,5\}$ and to $w_i+2$ if $d_i=6$, we have
\begin{equation}\label{sx:root1}
 \sum_iw_i+2n_6=6m-160-3n_\triangle=8-3h\leq8.
\end{equation}
Proposition~\ref{sx:links} also shows the following. If an edge is contained in at most one triangle, then its two vertices satisfy $w_i\geq1$. A vertex with $d_i\in\{5,6\}$ belongs to at most one edge that is not contained in a triangle, and if there is such an edge, then $w_i\geq2$.

Let $d_i=4$. Every edge at $i$ is contained in at most one triangle, and exactly two of these edges, say $\{i,j\}$ and $\{i,k\}$, are not contained in a triangle. Hence, $i$ and its four neighbors have positive weights. Suppose that $d_j=4$. Since $\{i,j\}$ is not contained in a triangle, the neighbors of $i$ and the neighbors of $j$ are eight distinct vertices with positive weights. By \eqref{sx:root1}, all of these weights are equal to one, and all other weights are zero. In particular, we have $w_k=1$ and therefore $d_k=4$, and the same argument for $i$ and $k$ shows that $j$ and $k$ have the same neighbors. Since the link of $j$ is $P_2+2P_1$, three of these neighbors are pairwise nonadjacent. Together with the nonadjacent vertices $j$ and $k$, they form a graph $K_{2,3}$, which contradicts Proposition~\ref{sx:patterns}\textup{(ii)}. It follows that $d_j,d_k\neq4$ and $w_j,w_k\geq2$.

If there were a second vertex $i'$ with four neighbors, then the corresponding vertices $j'$ and $k'$ would be different from $j$ and $k$, because $j$ and $k$ belong to at most one edge that is not contained in a triangle. Then the sum of all weights would be at least $2+4\cdot2$, which contradicts \eqref{sx:root1}. Hence, $i$ is the only vertex with four neighbors. The weights of $i$ and of its four neighbors have the sum at least $7$, so that $n_6=0$ by \eqref{sx:root1}. Thus, all other fifteen vertices have five neighbors, and $\sum_id_i=79$ is odd, which is impossible.
\end{proof}

The next statement restricts the common neighbors of two nonadjacent vertices. It replaces the separate exclusion of many patterns by three excluded patterns and an argument in the tangent plane at one point.

\begin{proposition}\label{sx:common}
Two nonadjacent vertices of the contact graph of $X$ have at most three common neighbors. If they have three common neighbors, then exactly two of the three pairs of these neighbors are adjacent.
\end{proposition}

\begin{proof}
The first claim is Proposition~\ref{sx:patterns}\textup{(iii)}. Let $a$ and $b$ be nonadjacent points with the common neighbors $u,v,w$. The points $u,v,w$ are not pairwise nonadjacent, because the contact graph does not contain $K_{2,3}$, and they are not pairwise adjacent by Proposition~\ref{sx:nofour}. Hence, it suffices to derive a contradiction from the assumption that $\{u,v\}$ is the only edge between $u,v,w$. After exchanging $u$ and $v$ if necessary, we may assume that $\ip vw\leq\ip uw$. By Proposition~\ref{sx:patterns}\textup{(i)}, the point $u$ has a neighbor $y\notin\{a,b,v\}$, and $y\neq w$, because $u$ and $w$ are nonadjacent. Since $a$ and $b$ are common neighbors of $u$ and $v$, Lemma~\ref{sx:book} shows that $y$ and $v$ are nonadjacent. We claim that
\begin{equation}\label{sx:common1}
 \text{$y$ is adjacent to $w$ and to at least one of the points $a$ and $b$.}
\end{equation}
Assuming \eqref{sx:common1}, we obtain the desired contradiction as follows. If $y$ is adjacent to $a$ and to $b$, then $a$ and $b$ have the four common neighbors $u,v,w,y$, which contradicts the first claim. If $y$ is adjacent to exactly one of them, say to $b$, then the contact graph contains the second graph of Proposition~\ref{sx:patterns}\textup{(ii)}, which is impossible as well.

To prove \eqref{sx:common1}, we write every point $x\in\{a,b,v,w,y\}$ as $x=r_xu+h_x\hat x$ with $r_x=\ip ux$, $h_x=(1-r_x^2)^{1/2}$ and a unit vector $\hat x$ that is orthogonal to $u$. Then we have $r_x\in[0.3,0.717]$ for $x\in\{a,b,v,y\}$ and $r_w<0.3$.

\textbf{Step 1.} We bound the inner products of the unit vectors $\hat x$. Let $x,x'\in\{a,b,v,y\}$ be distinct. Then
\begin{equation}\label{sx:common2}
 \ip{\hat x}{\hat x'}\leq0.756,\quad\ip{\hat x}{\hat x'}\leq0.231\ \text{ if }\ip x{x'}\leq\theta,\quad\ip{\hat x}{\hat x'}\geq-0.442\ \text{ if }\ip x{x'}\geq\theta.
\end{equation}
Indeed, the function $r\mapsto(1-r^2)^{1/2}$ is concave, and evaluating it at the end points of the interval shows that $(1-r^2)^{1/2}\geq1.1385-0.616\,r\geq0.6968$ for $r\in[0.3,0.717]$. For $c\in\{0.756,0.231\}$, we replace $h_x$ and $h_{x'}$ in $r_xr_{x'}+c\,h_xh_{x'}$ by this lower bound and obtain a function that is affine in $r_x$ and in $r_{x'}$ and therefore attains its minimum at a vertex of the square $[0.3,0.717]^2$. This minimum is at least $0.717$ for $c=0.756$ and at least $0.3$ for $c=0.231$. Since $\ip x{x'}=r_xr_{x'}+h_xh_{x'}\ip{\hat x}{\hat x'}$, the first two bounds follow. The third bound follows from $0.717^2-0.442\cdot0.6968^2<0.3$.

We choose coordinates in the plane orthogonal to $u$ such that $\hat v=(1,0)$, and we write $\hat x_1$ and $\hat x_2$ for the two coordinates of $\hat x$. By \eqref{sx:common2}, we have $\hat a_1,\hat b_1\in[-0.442,0.756]$, $\hat y_1\leq0.231$, $\ip{\hat a}{\hat b}\leq0.231$ and $\ip{\hat a}{\hat y},\ip{\hat b}{\hat y}\leq0.756$. Moreover, we have $\hat w_1\leq0.231$. Indeed, the assumption $\ip vw\leq\ip uw$ gives $h_vh_w\hat w_1=\ip vw-r_vr_w\leq(1-r_v)r_w$, which implies the claim if $r_w\leq0$. If $r_w>0$, then it follows from $(1-r_v)/h_v\leq0.734$ and $r_w/h_w\leq0.3/0.9537$. Finally, we have $\ip{\hat a}{\hat w}>0$ and $\ip{\hat b}{\hat w}>0$, because $\ip aw,\ip bw\geq0.3$ and $r_ar_w,r_br_w<0.3$.

\textbf{Step 2.} We show that $\hat y$ lies in the interior of the shorter arc between $\hat a$ and $\hat b$. If two unit vectors lie on the same closed side of the first coordinate axis and have first coordinates in $[l,l']$, then their inner product is at least $ll'+(1-l^2)^{1/2}(1-l'^2)^{1/2}$. This number is larger than $0.231$ for $[l,l']=[-0.442,0.756]$ and larger than $0.756$ for $[l,l']=[-0.442,0.231]$. Hence, $\hat a$ and $\hat b$ lie strictly on different sides of the first coordinate axis. Moreover, we have $\hat w_1<0$. Otherwise, we would have $0\leq\hat w_1\leq0.231$, and the inner product of $\hat w$ with one of the vectors $\hat a$ and $\hat b$ would be at most $0.756\cdot0.231-(1-0.756^2)^{1/2}(1-0.231^2)^{1/2}<0$.

Since $\ip{\hat a}{\hat w},\ip{\hat b}{\hat w}>0$ and $\hat w_1<0$, the vectors $\hat a$ and $\hat b$ lie in an open half-circle that contains $(-1,0)$ but not $(1,0)$, so that the shorter arc between them contains $(-1,0)$. If $\hat y$ lies on the same closed side of the first coordinate axis as $\hat a$, then $\hat y_1<\hat a_1$, because otherwise $\hat a_1$ and $\hat y_1$ would lie in $[-0.442,0.231]$ and we would have $\ip{\hat a}{\hat y}>0.756$. The same holds for $\hat b$ in place of $\hat a$. This proves the claim of Step 2, so that $\hat y=\lambda\hat a+\mu\hat b$ for some $\lambda,\mu>0$.

\textbf{Step 3.} Let $s=\ip{\hat y}{\hat w}$, which is positive by Step 2. We have
$$
 0=\ip{\hat y}{\hat w-s\hat y}=\lambda\,\big(\ip{\hat a}{\hat w}-s\ip{\hat a}{\hat y}\big)+\mu\,\big(\ip{\hat b}{\hat w}-s\ip{\hat b}{\hat y}\big),
$$
so that one of the two terms in parentheses is at most zero, and by symmetry we may assume that it is the first one, i.e.,
\begin{equation}\label{sx:common3}
 0<\ip{\hat a}{\hat w}\leq s\ip{\hat a}{\hat y}\leq\ip{\hat a}{\hat y}.
\end{equation}
Since $\hat a,\hat w,\hat y$ are unit vectors in a plane, we have $(\ip{\hat a}{\hat w}-s\ip{\hat a}{\hat y})^2=(1-s^2)(1-\ip{\hat a}{\hat y}^2)$. By \eqref{sx:common3}, the left-hand side is less than $s^2\ip{\hat a}{\hat y}^2$. Hence, we have $s^2>1-\ip{\hat a}{\hat y}^2\geq1-0.756^2$ and therefore $s>0.65$.

\textbf{Step 4.} We show that $r_w\geq-0.04$. Let $c\in\{a,b\}$ be such that $\hat c_2\hat w_2\leq0$. Since $\ip{\hat c}{\hat w}>0$ and $\hat w_1<0$, we have $\hat c_1<0$ and $\hat c_1+\ip{\hat c}{\hat w}=\hat c_1(1+\hat w_1)+\hat c_2\hat w_2\leq0$. Since $c$ is adjacent to $v$ and to $w$, we have $h_vh_c\hat c_1\geq0.3-r_vr_c$ and $h_ch_w\ip{\hat c}{\hat w}\geq0.3-r_cr_w$, and therefore
$$
 (0.3-r_vr_c)\,h_w+(0.3-r_cr_w)\,h_v\leq0.
$$
If $r_w<-0.04$, then the left-hand side is at least $0.3-0.717^2+0.312\cdot0.6968>0$, which is a contradiction.

\textbf{Step 5.} We prove \eqref{sx:common1}. By Step 4, we have $r_w\in[-0.04,0.3)$ and therefore $h_w\geq0.95$. Together with Step 3, we obtain
$$
 \ip yw=r_yr_w+h_yh_ws\geq-0.04\cdot0.717+0.6968\cdot0.95\cdot0.65>0.3,
$$
i.e., $y$ and $w$ are adjacent. Next, since $0.95+0.6968\leq h_w+h_y$ and $r_y+r_w\leq1.017$, we have
$$
 h_w-h_y=\frac{r_y+r_w}{h_w+h_y}\,(r_y-r_w)\leq0.65\,(r_y-r_w).
$$
Moreover, $0.65\,(0.3-r_ar_w)\leq r_ah_w$. These two inequalities give
$$
 (0.3-r_ar_w)\,h_y-(0.3-r_ar_y)\,h_w=r_ah_w(r_y-r_w)-(h_w-h_y)(0.3-r_ar_w)\geq0.
$$
Since $a$ and $w$ are adjacent, we obtain together with \eqref{sx:common3} that
$$
 \frac{0.3-r_ar_y}{h_y}\leq\frac{0.3-r_ar_w}{h_w}\leq h_a\ip{\hat a}{\hat w}\leq h_a\ip{\hat a}{\hat y},
$$
i.e., $\ip ay\geq0.3$. Hence, $y$ is adjacent to $a$, which completes the proof.
\end{proof}

We are prepared for the enumeration of the contact graphs.

\begin{proposition}\label{sx:graphs}
The contact graph of $X$ is isomorphic to a graph of an explicit list of $54\,425$ graphs on sixteen vertices.
\end{proposition}

\begin{proof}
The proof is computer-assisted. We choose a vertex $i_0$ whose link is the first graph in the list $C_4$, $P_4$, $2P_2$, $P_3+P_1$, $C_5$ that occurs as a link, and among all such vertices, we choose one for which the sum of the numbers of neighbors of its neighbors is maximal. We start with the graph on $i_0$ and its neighbors and add the other vertices one at a time. A state consists of a graph on a subset $A$ of the vertices and of a set $C\subset A$ of vertices all of whose neighbors belong to $A$. For a vertex $i\in A\setminus C$, either all neighbors of $i$ belong to $A$, and $i$ is added to $C$, or a neighbor $v\notin A$ of $i$ is added to $A$, with every possible set of neighbors in $A\setminus C$. Every state is discarded that violates one of the Propositions~\ref{sx:patterns}, \ref{sx:nofour}, \ref{sx:linear}, \ref{sx:links} and~\ref{sx:common}, Lemmas~\ref{sx:book} and~\ref{sx:euler}, or the choice of $i_0$. Here, the conditions on $m$, $n_\triangle$ and $n_4$ are used in the form of bounds for the numbers of edges and triangles that can still be added.

The first part of the search ends with $20\,086$ graphs on eleven vertices. In the second part, each of these graphs is extended to sixteen vertices, where the last two vertices are added simultaneously. Every graph on sixteen vertices that is not discarded is isomorphic to a graph of the list. In the repository \cite{Cert16}, the list and the first part of the search are contained in \path{Certificates/Graph/}, and the second part is contained in \path{Certificates/Fan/}.
\end{proof}

\subsection{Steps 2 and 3}\label{sx:sec:box}

We now describe the labeling of the points near the configuration $X_{16}^*$. Let $\mathcal G_{16}$ be the group of Section~\ref{sec:config16}. It consists of the twelve maps that permute the three coordinates cyclically and then change the signs of an even number of coordinates. For $\alpha>0$ and $\xi\in\R^3$, we consider the sixteen points
\begin{equation}\label{sx:orbit}
 \alpha(1,1,1),\ \alpha(1,-1,-1),\ \alpha(-1,1,-1),\ \alpha(-1,-1,1)\quad\text{and}\quad g\xi,\ g\in\mathcal G_{16}.
\end{equation}
We fix a labeling of these points by $0,\ldots,15$ that does not depend on $\alpha$ and $\xi$, and we assume that the label $0$ belongs to the point $\alpha(1,1,1)$ and that the label $4$ belongs to the point $\xi$. For $g\in\mathcal G_{16}$, let $\sigma_g$ be the permutation of $\{0,\ldots,15\}$ such that $g$ maps the point with the label $i$ to the point with the label $\sigma_g(i)$ for all $i$ and all $\alpha$ and $\xi$.

\begin{proposition}\label{sx:box}
There exist closed intervals $I_{ij}^*\subset[-1,1)$ and rational numbers $\tau_{ij}$, $i\neq j$, which are symmetric in $i$ and $j$, such that the following holds.
\begin{enumerate}
\item We have $I_{\sigma_g(i)\sigma_g(j)}^*=I_{ij}^*$ for all $g\in\mathcal G_{16}$.
\item Let $X$ be a critical point of $E$ with $E(X)\leq\tilde E$. Then the points of $X$ have a labeling with $t_{ij}\in I_{ij}^*$ for all $i<j$.
\item Let $X$ be a configuration with $t_{ij}\in I_{ij}^*$ for all $i<j$. Then
$$
 E(X)-\frac3{1000}\sum_{i<j}(t_{ij}-\tau_{ij})^2>\tilde E-2.2\cdot10^{-13}.
$$
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. The intervals $I_{ij}^*$ are listed in Section~2 of the file \path{AnalyticArguments/analytic_arguments.pdf} of the repository \cite{Cert16}, where the points have a different labeling, and \textup{(i)} is verified by inspection.

For \textup{(ii)}, we proceed as in the proof of Proposition~\ref{ff:box}. The contact graph of $X$ determines intervals $I_{ij}$ with $t_{ij}\in I_{ij}$ by Proposition~\ref{sx:sep} and Lemma~\ref{ff:common}. For $54\,400$ of the graphs of Proposition~\ref{sx:graphs}, Lemma~\ref{ff:zonal} shows that $E(X)>\tilde E$, where the product of the intervals is divided into smaller products if necessary. For $24$ of the remaining $25$ graphs, the set of the possible inner products is covered by finitely many products of intervals. Of these products, $51$ are excluded by Proposition~\ref{prop:typed}, and ten are excluded by Lemma~\ref{ff:zonal}. The last graph is the graph with $42$ edges that is the contact graph of $X_{16}^*$. The corresponding products of intervals are contained, after a relabeling, in $\prod_{i<j}I_{ij}^*$ or in one of $96$ other products, which are excluded by Proposition~\ref{prop:typed}.

Statement \textup{(iii)} uses Proposition~\ref{prop:typed} with a certificate in which every point has its own type, and the sum of its slacks is bounded from below as in \eqref{eq:penaltybound} with the penalties $\omega_{ij}(t)=\frac3{1000}(t-\tau_{ij})^2$.

In the repository \cite{Cert16}, the certificates of \textup{(ii)} are contained in \path{Certificates/Zonal/}, \path{Certificates/Cover/} and \path{Certificates/Typed/}, and those of \textup{(iii)} are contained in \path{Certificates/Inner/}.
\end{proof}

\begin{corollary}\label{sx:steps}
Let $X$ be a minimizer of $E$ on $(\Sph)^{16}$. Then the points of $X$ have a labeling with $\sum_{i<j}(t_{ij}-\tau_{ij})^2<74\cdot10^{-12}$.
\end{corollary}

\begin{proof}
Since $X$ is a critical point of $E$ with $E(X)\leq\tilde E$, the claim follows from Proposition~\ref{sx:box}\textup{(ii)} and~\textup{(iii)}.
\end{proof}

\subsection{Steps 4 and 5}

For sixteen points, the bound of Corollary~\ref{sx:steps} is so small that Propositions~\ref{ff:rigidity} and~\ref{ff:unique} apply directly, with a reference configuration that has the symmetry of $X_{16}^*$.

\begin{proposition}\label{sx:data}
There exist rational numbers $\alpha>0$, $a_{ij},b_{ij}$, $i\neq j$, and a point $\xi\in\R^3$ with rational coordinates such that the configuration $p=(p_0,\ldots,p_{15})$ of the points \eqref{sx:orbit} satisfies the conditions \ref{ff:K1} to \ref{ff:K4} for $N=16$ and $\nu=10^{-17}$ with the numbers $\tau_{ij}$ of Proposition~\ref{sx:box}.
\end{proposition}

\begin{proof}
The proof is computer-assisted. We set
$$
\begin{aligned}
 \alpha&=2^{-60}\cdot665639541039271463,\\
 \xi&=2^{-60}\cdot(1049379861547423760,\ 386369727851398091,\ -280621338040538513).
\end{aligned}
$$
The conditions \ref{ff:K3} and \ref{ff:K4} say that two symmetric matrices of order $48$ with rational entries are positive semidefinite, and the other conditions are inequalities between rational numbers. All these properties are verified in exact arithmetic. In the repository \cite{Cert16}, the data and the certificates are contained in \path{Certificates/Local/}.
\end{proof}

From now on, let $p$ be the configuration of Proposition~\ref{sx:data}, and let $\mathcal S$ be the corresponding set of configurations of Section~\ref{ff:sec:local}. We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $N=16$]
Let $X$ be a minimizer of $E$, which exists by Lemma~\ref{pre:existence}, and consider the labeling of its points from Corollary~\ref{sx:steps}. With $c_2^2=74\cdot10^{-12}$, the number $\delta=c_2+10^{-10}$ satisfies $\delta^2\leq75\cdot10^{-12}$. Hence, Proposition~\ref{ff:rigidity} gives an orthogonal matrix $U$ such that the points $Z_i=Ux_i$ satisfy
$$
 \norm{Z_i-p_i}\leq\norm{d_i}+\nu\leq\Big(\frac{27}{100}\cdot75\cdot10^{-12}\Big)^{1/2}+10^{-17}\leq5\cdot10^{-6},
$$
so that $Z\in\mathcal S$. Moreover, $Z$ is a minimizer and therefore a critical point of $E$. If $X'$ is another minimizer and $Z'\in\mathcal S$ is the corresponding configuration, then $E(Z')=E(Z)$, and Proposition~\ref{ff:unique} gives $Z'=Z$. Hence, there is a configuration $z\in\mathcal S$ such that $z$ is a minimizer of $E$ and every minimizer of $E$ is congruent to $z$.

Next, we show that $z$ is invariant under $\mathcal G_{16}$. Let $g\in\mathcal G_{16}$, let $\sigma=\sigma_g$, and define the configuration $z'$ by $z_{\sigma(i)}'=gz_i$ for all $i$. Since $p_{\sigma(i)}=gp_i$ and $\norm{p_{\sigma(i)}}=\norm{p_i}$, we have $\norm{z_{\sigma(i)}'-p_{\sigma(i)}}=\norm{z_i-p_i}$ for all $i$, and the matrix
$$
 \sum_i\norm{p_i}z_i'p_i^{\mathsf T}=g\Big(\sum_i\norm{p_i}z_ip_i^{\mathsf T}\Big)g^{\mathsf T}
$$
is symmetric. Hence, $z'\in\mathcal S$, and since $E(z')=E(z)$, Proposition~\ref{ff:unique} gives $z'=z$, i.e., we have $z_{\sigma_g(i)}=gz_i$ for all $i$ and all $g\in\mathcal G_{16}$.

The cyclic permutation $g$ of the coordinates satisfies $\sigma_g(0)=0$, because $p_0=\alpha(1,1,1)$. Hence, the three coordinates of $z_0$ are equal, and since $z_0$ is close to $p_0$, they are positive, so that $z_0=\frac1{\sqrt3}(1,1,1)$. Applying the elements of $\mathcal G_{16}$ to $z_0$ and to $z_4$, we see that the points of $z$ are the four points \eqref{eq:tetrahedron} and the twelve points $gz_4$ with $g\in\mathcal G_{16}$, i.e., we have $z=X_{16}(z_4)$ up to the labeling. By the definition of $X_{16}^*$, we have $E(X_{16}^*)\leq E(z)$. Hence, $X_{16}^*$ is a minimizer of $E$ and therefore congruent to $z$, which proves the claim.
\end{proof}

\begin{remark}
The repository \cite{Cert16} also contains a proof that the symmetry group of $z$ is $\mathcal G_{16}$, that the convex hull of $z$ has $42$ edges and $28$ triangular faces, and that the first $100$ decimal places of the minimal energy are known.
\end{remark}

\section{Six points on \texorpdfstring{$\Sthree$}{S3}}\label{app:six}

In this appendix, we prove Theorem~\ref{thm:sthree} for $N=6$. The certificates are contained in the repository \cite{Cert6}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. Throughout, we have $\varphi(t)=(2-2t)^{-1}$, the points of a configuration $X$ are labeled by $1,\ldots,6$, and we write $t_{ij}=\ip{x_i}{x_j}$ and $m(X)=\min_{i\neq j}t_{ij}$. Moreover, we write $X^P=X_6^P$ and $X^Q=X_6^Q$.

\subsection{The two configurations}

We label the points of $X^P$ such that $x_1,x_2$ are the points $(0,0,0,\pm1)$ and $x_3,\ldots,x_6$ are the vertices of the tetrahedron, and we label the points of $X^Q=Z_{3,3}$ such that $x_1,x_2,x_3$ and $x_4,x_5,x_6$ are the vertices of the two triangles. Then the entries $t_{ij}^P$ and $t_{ij}^Q$, $i<j$, of the Gram matrices $G(X^P)$ and $G(X^Q)$ are
\begin{equation}\label{six:gram}
 t_{ij}^P=\begin{cases}-1,&(i,j)=(1,2),\\0,&i\leq2<j,\\-\frac13,&3\leq i<j,\end{cases}\qquad t_{ij}^Q=\begin{cases}-\frac12,&i<j\leq3\text{ or }4\leq i<j,\\0,&i\leq3<j.\end{cases}
\end{equation}

\begin{lemma}\label{six:configs}
We have $E(X^P)=E(X^Q)=\frac{13}2$, and the configurations $X^P$ and $X^Q$ are not congruent.
\end{lemma}

\begin{proof}
Since $\varphi(-1)=\frac14$, $\varphi(0)=\frac12$, $\varphi(-\frac13)=\frac38$ and $\varphi(-\frac12)=\frac13$, the identities \eqref{six:gram} give
$$
 E(X^P)=\frac14+8\cdot\frac12+6\cdot\frac38=\frac{13}2,\quad E(X^Q)=6\cdot\frac13+9\cdot\frac12=\frac{13}2.
$$
Congruent configurations have the same inner products up to a relabeling of the points. Since $X^P$ contains two points with the inner product $-1$ and $X^Q$ does not, the two configurations are not congruent.
\end{proof}

\subsection{Steps 1 to 3}

The first step is the separation of the points.

\begin{proposition}\label{six:sep}
Every configuration $X$ of six points of $\Sthree$ with $E(X)\leq\frac{13}2$ satisfies $t_{ij}<\frac{17}{50}$ for all $i\neq j$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. It uses the linear programming bound \eqref{eq:lp} with a polynomial $f$ of degree two with rational coefficients such that $\varphi-f\geq0$ on $[-1,1)$ and $\varphi-f>\frac{13}2-e$ on $[\frac{17}{50},1)$. These two inequalities follow from two polynomial identities with rational coefficients. In the repository \cite{Cert6}, the polynomial and the identities are contained in \path{LeanCode/S3N6/Separation.lean} and in \path{Certificates/Source/certificates/LP_N6.json}.
\end{proof}

Hence, Step 1 holds with $c_1=\frac{17}{50}$. In Step 2, the configurations $X$ with $t_{ij}\leq\frac{17}{50}$ for all $i\neq j$ are divided into six classes according to the value of $m(X)$. The class $\cC_Q$ consists of the configurations with $m(X)\geq-\frac7{10}$ and contains $X^Q$, and the class $\cC_P$ consists of the configurations with $m(X)\leq-\frac{99}{100}$ and contains $X^P$. The remaining four classes are excluded by part \textup{(ii)} of the following statement, and its parts \textup{(i)} and \textup{(iii)} are the bounds \eqref{eq:slackbound} and \eqref{eq:penaltybound} of Step 3 for the classes $\cC_Q$ and $\cC_P$.

\begin{proposition}\label{six:cells}
Let $X$ be a configuration of six points of $\Sthree$ with $t_{ij}\leq\frac{17}{50}$ for all $i\neq j$, and let $x_1,\ldots,x_6$ be a labeling of its points with $t_{12}=m(X)$.
\begin{enumerate}
\item If $m(X)\geq-\frac7{10}$, then
$$
 E(X)>\frac{13}2-\frac1{400000}+\frac1{201}\sum_{i<j}t_{ij}^2\,(2t_{ij}+1)^2.
$$
\item If $-\frac{99}{100}\leq m(X)\leq-\frac7{10}$, then $E(X)>\frac{13}2$.
\item If $m(X)\leq-\frac{99}{100}$, then
$$
 E(X)>\frac{13}2-\frac1{13000}+\frac1{21}\Big((1+t_{12})+\sum_{i\leq2<j}t_{ij}^2+\sum_{3\leq i<j}\big(t_{ij}+\tfrac13\big)^2\Big).
$$
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and uses six certificates as in Proposition~\ref{prop:typed}. For \textup{(i)}, the certificate has degree $12$ and a single type, and the sum of its slacks is bounded from below as in \eqref{eq:penaltybound} by the penalty in the statement. For \textup{(ii)}, the interval $[-\frac{99}{100},-\frac7{10}]$ is divided into four intervals with the end points $-\frac{24}{25}$, $-\frac9{10}$ and $-\frac45$, and for each of them a certificate of degree $16$ shows that $E(X)>\frac{13}2$. For \textup{(iii)}, the certificate has degree $16$ and the sum of its slacks is bounded from below by the penalty in the statement. In the certificates for \textup{(ii)} and \textup{(iii)}, the points $x_1$ and $x_2$ share one type and the other four points share a second type. In the repository \cite{Cert6}, the certificates are contained in \path{Certificates/Cells/}, and the rational data from which they were generated are contained in \path{Certificates/Source/certificates/}.
\end{proof}

The penalty in \textup{(i)} vanishes exactly at the inner products $0$ and $-\frac12$ of $X^Q$, and it does not determine which pairs of points have an inner product close to $-\frac12$. This is settled by the following statement on graphs, which is used in Section~\ref{six:sec:Q}.

\begin{proposition}\label{six:graphs}
Every graph on the vertices $1,\ldots,6$ with exactly six edges has one of the following three properties.
\begin{enumerate}
\item The graph is the union of two disjoint triangles.
\item The graph contains four pairwise adjacent vertices.
\item There exist a vertex $w$ and positive integers $\zeta_i$, $i\neq w$, such that every vertex $i\neq w$ satisfies
$$
 21\sum_{j\sim i,\ j\neq w}\zeta_j+\sum_{j\not\sim i,\ j\neq i,w}\zeta_j<40\,\zeta_i,
$$
where $j\sim i$ means that $i$ and $j$ are adjacent.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted. For each of the $5005$ graphs with six edges, one of the three properties is verified, where the vertex $w$ and the integers $\zeta_i$ in \textup{(iii)} are part of the certificate. In the repository \cite{Cert6}, the certificate is contained in \path{Certificates/Graph/}.
\end{proof}

\subsection{Two lemmas}

The local inequalities at $X^Q$ and at $X^P$ rest on the following two lemmas. The first lemma is an identity for the function $\varphi$.

\begin{lemma}\label{six:pot}
Let $a,t\in[-1,1)$. Then
$$
 \varphi(t)=\varphi(a)+\frac{t-a}{2(1-a)^2}+\frac{(t-a)^2}{2(1-t)(1-a)^2}.
$$
In particular, if $\mu>0$ satisfies $2\mu\,(1-t)(1-a)^2\leq1$, then $\varphi(t)\geq\varphi(a)+\frac{t-a}{2(1-a)^2}+\mu\,(t-a)^2$.
\end{lemma}

\begin{proof}
We have $\varphi(t)-\varphi(a)=\frac{t-a}{2(1-t)(1-a)}$ and $\frac1{1-t}-\frac1{1-a}=\frac{t-a}{(1-t)(1-a)}$, which gives the identity. The second claim follows from the identity.
\end{proof}

The second lemma concerns the quadratic form of the Gram matrix. For points $x_1,\ldots,x_N\in\Sthree$ with the inner products $t_{ij}$ and for $c\in\R^N$, we have
\begin{equation}\label{six:form}
 \Big\|\sum_ic_ix_i\Big\|^2=\sum_ic_i^2+2\sum_{i<j}c_ic_jt_{ij}.
\end{equation}

\begin{lemma}\label{six:pert}
Let $N\geq2$, let $c\in\R^N$, and let $d_{ij}\in\R$ for $1\leq i<j\leq N$.
\begin{enumerate}
\item If $\abs{d_{ij}}\leq\delta$ for all $i<j$, then $2\sum_{i<j}c_ic_jd_{ij}\geq-(N-1)\,\delta\sum_ic_i^2$.
\item If $\sum_{i<j}d_{ij}^2\leq\frac12\nu^2$ for some $\nu\geq0$, then $2\sum_{i<j}c_ic_jd_{ij}\geq-\nu\sum_ic_i^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, we use $2\abs{c_ic_j}\leq c_i^2+c_j^2$ and the fact that every index lies in $N-1$ pairs. For \textup{(ii)}, the Cauchy-Schwarz inequality and the bound $\sum_{i<j}c_i^2c_j^2\leq\frac12(\sum_ic_i^2)^2$ give
$$
 2\,\Big|\sum_{i<j}c_ic_jd_{ij}\Big|\leq2\Big(\sum_{i<j}c_i^2c_j^2\Big)^{1/2}\Big(\sum_{i<j}d_{ij}^2\Big)^{1/2}\leq\nu\sum_ic_i^2.
$$
\end{proof}

\subsection{The local inequality at \texorpdfstring{$X^Q$}{XQ}}\label{six:sec:localQ}

The next statement is the inequality \eqref{eq:step5S3} for $X_N^*=X^Q$ with $c_4=\frac1{400}$. For a configuration $X$ with the labeling $x_1,\ldots,x_6$, we write $\Delta_{ij}=t_{ij}-t_{ij}^Q$, so that $\norm{G(X)-G(X^Q)}_F^2=2\sum_{i<j}\Delta_{ij}^2$. We say that a pair $i<j$ is of the first kind if $j\leq3$ or $i\geq4$, and of the second kind otherwise.

\begin{proposition}\label{six:localQ}
Let $X$ be a configuration of six points of $\Sthree$, and let $x_1,\ldots,x_6$ be a labeling of its points with $\abs{\Delta_{ij}}\leq\frac1{40}$ for all $i<j$. Then
$$
 E(X)\geq\frac{13}2+\frac1{200}\sum_{i<j}\Delta_{ij}^2.
$$
\end{proposition}

\begin{proof}
Let $s$ and $s'$ denote the sums of $\Delta_{ij}^2$ over the six pairs of the first kind and over the nine pairs of the second kind, respectively.

\textbf{Step 1.} We bound the energy from below. By Lemma~\ref{six:pot} with $a=-\frac12$ and $\mu=\frac{80}{549}$ for the pairs of the first kind and with $a=0$ and $\mu=\frac{20}{41}$ for the pairs of the second kind, we have
$$
 E(X)\geq\frac{13}2+\frac29\sum_{\text{first kind}}\big(t_{ij}+\tfrac12\big)+\frac12\sum_{\text{second kind}}t_{ij}+\frac{80}{549}\,s+\frac{20}{41}\,s'.
$$
Let $w_+=\sum_ix_i$ and $w_-=x_1+x_2+x_3-x_4-x_5-x_6$. By \eqref{six:form}, the sum of the two linear terms is $\frac{13}{72}\norm{w_+}^2-\frac5{72}\norm{w_-}^2$, and we obtain
\begin{equation}\label{six:Q1}
 E(X)\geq\frac{13}2-\frac5{72}\norm{w_-}^2+\frac{80}{549}\,s+\frac{20}{41}\,s'.
\end{equation}

\textbf{Step 2.} Let $\Gamma$ denote the space of all $g\in\R^6$ with $g_1+g_2+g_3=0$ and $g_4+g_5+g_6=0$. We show that every $g\in\Gamma$ satisfies
\begin{equation}\label{six:Q2}
 \Big\|\sum_ig_ix_i\Big\|^2\geq\frac{11}8\sum_ig_i^2.
\end{equation}
By \eqref{six:form} and \eqref{six:gram}, the left-hand side is $\sum_ig_i^2-\sum_{\text{first kind}}g_ig_j+2\sum_{i<j}g_ig_j\Delta_{ij}$. Since $g\in\Gamma$, we have $\sum_{\text{first kind}}g_ig_j=-\frac12\sum_ig_i^2$, and Lemma~\ref{six:pert}\textup{(i)} with $\delta=\frac1{40}$ shows that the last term is at least $-\frac18\sum_ig_i^2$.

\textbf{Step 3.} We show that $w_-=\sum_ig_ix_i$ for some $g\in\Gamma$. By \eqref{six:Q2}, the four vectors $x_1-x_3$, $x_2-x_3$, $x_4-x_6$ and $x_5-x_6$ are linearly independent. Hence, they span $\R^4$, and their linear combinations are the vectors $\sum_ig_ix_i$ with $g\in\Gamma$.

\textbf{Step 4.} We bound $\norm{w_-}^2$. Let $\epsilon=(1,1,1,-1,-1,-1)$ and $d_i=\ip{x_i}{w_-}=\sum_j\epsilon_jt_{ij}$, where $t_{ii}=1$. Since $\sum_j\epsilon_jt_{ij}^Q=0$ for every $i$, we have $d_i=\sum_{j\neq i}\epsilon_j\Delta_{ij}$. Let $p\in\Gamma$ denote the vector that arises from $d$ when the mean of $d_1,d_2,d_3$ is subtracted from these three numbers and the mean of $d_4,d_5,d_6$ from the other three numbers. For the vector $g\in\Gamma$ of Step 3, we have $\norm{w_-}^2=\sum_ig_id_i=\sum_ig_ip_i$, and \eqref{six:Q2} gives
$$
 0\leq\sum_i\big(\tfrac{11}8g_i-p_i\big)^2=\big(\tfrac{11}8\big)^2\sum_ig_i^2-\frac{11}4\norm{w_-}^2+\sum_ip_i^2\leq-\frac{11}8\norm{w_-}^2+\sum_ip_i^2.
$$

\textbf{Step 5.} We show that $\sum_ip_i^2\leq\frac{11}4s+\frac{66}7s'$. For an index $i$, let $S_i$ denote the sum of the two numbers $\Delta_{ij}$ over the pairs of the first kind that contain $i$, and let $S_i'$ denote the sum of the three numbers $\Delta_{ij}$ over the pairs of the second kind that contain $i$. Then $d_i=\epsilon_i(S_i-S_i')$. Let $\bar S$ and $\bar S'$ arise from $S$ and $S'$ by subtracting the means over $\{1,2,3\}$ and over $\{4,5,6\}$ as above, so that $p_i=\epsilon_i(\bar S_i-\bar S_i')$. The identity $\frac{11}4a^2+\frac{11}7b^2-(a-b)^2=\frac1{28}(7a+4b)^2$ gives $p_i^2\leq\frac{11}4\bar S_i^2+\frac{11}7\bar S_i'^2$. If $\alpha,\beta,\gamma$ are the three numbers $\Delta_{ij}$ of the pairs in $\{1,2,3\}$, then $\bar S_1^2+\bar S_2^2+\bar S_3^2=\alpha^2+\beta^2+\gamma^2-\frac13(\alpha+\beta+\gamma)^2$, and the same holds for $\{4,5,6\}$, so that $\sum_i\bar S_i^2\leq s$. Moreover, $\sum_i\bar S_i'^2\leq\sum_iS_i'^2\leq6s'$, because every pair of the second kind contains two indices.

\textbf{Step 6.} We conclude the proof. By \eqref{six:Q1} and Steps 4 and 5, we have
$$
 E(X)-\frac{13}2\geq-\frac5{72}\cdot\frac8{11}\Big(\frac{11}4s+\frac{66}7s'\Big)+\frac{80}{549}\,s+\frac{20}{41}\,s'=\frac5{732}\,s+\frac{10}{861}\,s',
$$
and both coefficients exceed $\frac1{200}$.
\end{proof}

\subsection{The local inequality at \texorpdfstring{$X^P$}{XP}}

The next statement is the inequality \eqref{eq:step5S3} for $X_N^*=X^P$ with $c_4=\frac1{100}$. In this section, we write $\Delta_{ij}=t_{ij}-t_{ij}^P$.

\begin{proposition}\label{six:localP}
Let $X$ be a configuration of six points of $\Sthree$, and let $x_1,\ldots,x_6$ be a labeling of its points with $\sum_{i<j}\Delta_{ij}^2\leq\frac9{5000}$. Then
$$
 E(X)\geq\frac{13}2+\frac1{50}\sum_{i<j}\Delta_{ij}^2.
$$
\end{proposition}

\begin{proof}
Let $s'$ and $s''$ denote the sums of $\Delta_{ij}^2$ over the eight pairs with $i\leq2<j$ and over the six pairs with $3\leq i<j$, respectively. By assumption, we have $\abs{\Delta_{ij}}\leq\frac1{20}$ for all $i<j$, and $\Delta_{12}=1+t_{12}\geq0$. The proof follows the steps of the proof of Proposition~\ref{six:localQ}.

\textbf{Step 1.} By Lemma~\ref{six:pot} with $a=-1$ and $\mu=\frac1{16}$ for the pair $(1,2)$, with $a=0$ and $\mu=\frac{10}{21}$ for the pairs with $i\leq2<j$, and with $a=-\frac13$ and $\mu=\frac{135}{664}$ for the pairs with $3\leq i<j$, we have
$$
 E(X)\geq\frac{13}2+\frac18\Delta_{12}+\frac12\sum_{i\leq2<j}t_{ij}+\frac9{32}\sum_{3\leq i<j}\big(t_{ij}+\tfrac13\big)+\frac1{16}\Delta_{12}^2+\frac{10}{21}\,s'+\frac{135}{664}\,s''.
$$
Let $w_1=x_1+x_2$ and $w_2=x_3+x_4+x_5+x_6$. By \eqref{six:form}, the three linear terms are $\frac1{16}\norm{w_1}^2$, $\frac12\ip{w_1}{w_2}$ and $\frac9{64}\norm{w_2}^2$, and with $w=w_1-\frac67w_2$ we have the identity
$$
 \frac1{16}\norm{w_1}^2+\frac12\ip{w_1}{w_2}+\frac9{64}\norm{w_2}^2=\frac3{20}\Big\|w_1+\frac76w_2\Big\|^2+\frac1{1344}\norm{w_2}^2-\frac7{80}\norm w^2.
$$
Hence,
\begin{equation}\label{six:P1}
 E(X)\geq\frac{13}2-\frac7{80}\norm w^2+\frac1{16}\Delta_{12}^2+\frac{10}{21}\,s'+\frac{135}{664}\,s''.
\end{equation}

\textbf{Step 2.} Let $\Gamma$ denote the space of all $g=(a,-a,g_3,g_4,g_5,g_6)\in\R^6$ with $g_3+g_4+g_5+g_6=0$, and let $\Theta(g)=4a^2+\frac43\sum_{i\geq3}g_i^2$ for $g\in\Gamma$. We show that every $g\in\Gamma$ satisfies
\begin{equation}\label{six:P2}
 \Big\|\sum_ig_ix_i\Big\|^2\geq\frac{191}{200}\,\Theta(g).
\end{equation}
By \eqref{six:form} and \eqref{six:gram}, the left-hand side is $\Theta(g)+2\sum_{i<j}g_ig_j\Delta_{ij}$. Lemma~\ref{six:pert}\textup{(ii)} with $\nu=\frac3{50}$ shows that the last term is at least $-\frac3{50}\sum_ig_i^2$, and we have $\frac3{50}\sum_ig_i^2\leq\frac9{200}\,\Theta(g)$.

\textbf{Step 3.} By \eqref{six:P2}, the vectors $x_1-x_2$, $x_3-x_6$, $x_4-x_6$ and $x_5-x_6$ are linearly independent. Hence, they span $\R^4$, and there exists $g\in\Gamma$ with $w=\sum_ig_ix_i$.

\textbf{Step 4.} Let $\epsilon=(1,1,-\frac67,-\frac67,-\frac67,-\frac67)$ and $d_i=\ip{x_i}w=\sum_j\epsilon_jt_{ij}$. Since $\sum_j\epsilon_jt_{ij}^P=0$ for every $i$, we have $d_i=\sum_{j\neq i}\epsilon_j\Delta_{ij}$. Let $e=d_1-d_2$, and for $i\geq3$ let $p_i$ denote the difference of $d_i$ and the mean of $d_3,\ldots,d_6$. For the vector $g=(a,-a,g_3,\ldots,g_6)$ of Step 3, we have $\norm w^2=\sum_ig_id_i=ae+\sum_{i\geq3}g_ip_i$. With $\lambda=\frac{200}{191}$ and $\Lambda=\frac14e^2+\frac34\sum_{i\geq3}p_i^2$, the inequality \eqref{six:P2} gives
$$
 0\leq4\big(a-\tfrac\lambda4e\big)^2+\frac43\sum_{i\geq3}\big(g_i-\tfrac{3\lambda}4p_i\big)^2=\Theta(g)-2\lambda\norm w^2+\lambda^2\Lambda\leq-\lambda\norm w^2+\lambda^2\Lambda,
$$
i.e., $\norm w^2\leq\frac{200}{191}\Lambda$.

\textbf{Step 5.} We show that $\Lambda\leq\frac{1899}{392}s'+\frac{486}{245}s''$. First, we have $e=-\frac67\sum_{j\geq3}(t_{1j}-t_{2j})$ and therefore $\frac14e^2\leq\frac{72}{49}s'$. Next, for $i\geq3$ let $S_i'=t_{1i}+t_{2i}$, and let $S_i''$ denote the sum of the three numbers $\Delta_{ij}$ over the pairs in $\{3,4,5,6\}$ that contain $i$. Then $d_i=S_i'-\frac67S_i''$ and $p_i=\bar S_i'-\frac67\bar S_i''$, where $\bar S'$ and $\bar S''$ arise from $S'$ and $S''$ by subtracting their means. The identity $\frac94a^2+\frac95b^2-(a-b)^2=\frac1{20}(5a+4b)^2$ with $b=\frac67\bar S_i''$ gives $p_i^2\leq\frac94\bar S_i'^2+\frac{324}{245}\bar S_i''^2$. Moreover, we have $\sum_{i\geq3}\bar S_i'^2\leq\sum_{i\geq3}S_i'^2\leq2s'$ and
$$
 \sum_{i\geq3}\bar S_i''^2=s''-2\,(\Delta_{34}\Delta_{56}+\Delta_{35}\Delta_{46}+\Delta_{36}\Delta_{45})\leq2s''.
$$
Combining these bounds gives the claim.

\textbf{Step 6.} By \eqref{six:P1} and Steps 4 and 5, we have
$$
 E(X)-\frac{13}2\geq\frac1{16}\Delta_{12}^2+\Big(\frac{10}{21}-\frac{35}{382}\cdot\frac{1899}{392}\Big)s'+\Big(\frac{135}{664}-\frac{35}{382}\cdot\frac{486}{245}\Big)s'',
$$
where $\frac{35}{382}=\frac7{80}\cdot\frac{200}{191}$. The coefficients of $s'$ and $s''$ are $\frac{2075}{64176}$ and $\frac{19143}{887768}$, and all three coefficients exceed $\frac1{50}$.
\end{proof}

\subsection{The class \texorpdfstring{$\cC_Q$}{CQ}}\label{six:sec:Q}

For the configurations of the class $\cC_Q$, the labeling of Proposition~\ref{six:localQ} is provided by the following statement.

\begin{proposition}\label{six:graph}
Let $X$ be a configuration of six points of $\Sthree$ with $E(X)\leq\frac{13}2$ such that every inner product $t$ of two distinct points of $X$ satisfies $\abs t\leq\frac1{40}$ or $\abs{t+\frac12}\leq\frac1{40}$. Then the points of $X$ have a labeling $x_1,\ldots,x_6$ with $\abs{t_{ij}-t_{ij}^Q}\leq\frac1{40}$ for all $i<j$.
\end{proposition}

\begin{proof}
We fix a labeling of the points of $X$ and consider the graph on $\{1,\ldots,6\}$ whose edges are the pairs $\{i,j\}$ with $\abs{t_{ij}+\frac12}\leq\frac1{40}$.

First, we show that this graph has exactly six edges. Let $k$ denote the number of its edges. We have $\varphi(t_{ij})\geq\frac{20}{61}$ for every edge and $\varphi(t_{ij})\geq\frac{20}{41}$ for every other pair, so that
$$
 \frac{13}2\geq E(X)\geq15\cdot\frac{20}{41}-\frac{400}{2501}\,k,
$$
which gives $k>5$. Moreover, we have $t_{ij}\leq-\frac{19}{40}$ for every edge and $t_{ij}\leq\frac1{40}$ for every other pair, so that \eqref{six:form} gives $0\leq\norm{\sum_ix_i}^2\leq6+\frac34-k$ and therefore $k<7$.

By Proposition~\ref{six:graphs}, the graph has one of the properties \textup{(i)}, \textup{(ii)} and \textup{(iii)} of that proposition. Next, we show that the property \textup{(ii)} does not hold. If four points of $X$ were pairwise adjacent, then the square of the norm of their sum would be at most $4-12\cdot\frac{19}{40}<0$ by \eqref{six:form}.

Further, we show that the property \textup{(iii)} does not hold. Suppose that $w$ and $\zeta_i$ are as in \textup{(iii)}. Let $\beta_{ij}=\frac{21}{40}$ if $\{i,j\}$ is an edge and $\beta_{ij}=\frac1{40}$ otherwise, so that $\abs{t_{ij}}\leq\beta_{ij}$ for all $i\neq j$ and $\sum_{j\neq i,w}\beta_{ij}\zeta_j<\zeta_i$ for all $i\neq w$. Since five vectors in $\R^4$ are linearly dependent, there exist numbers $c_i$, $i\neq w$, which are not all zero, with $\sum_{i\neq w}c_ix_i=0$. Let $i\neq w$ be an index for which $M=\abs{c_i}/\zeta_i$ is maximal. Then $M>0$, and the inner product of the relation with $x_i$ gives
$$
 \abs{c_i}=\Big|\sum_{j\neq i,w}c_jt_{ij}\Big|\leq M\sum_{j\neq i,w}\beta_{ij}\zeta_j<M\zeta_i=\abs{c_i},
$$
which is a contradiction.

Hence, the graph is the union of two disjoint triangles. We relabel the points such that the vertices of these triangles are $\{1,2,3\}$ and $\{4,5,6\}$. Then $\abs{t_{ij}+\frac12}\leq\frac1{40}$ for the pairs of the first kind and $\abs{t_{ij}}\leq\frac1{40}$ for the pairs of the second kind, which is the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sthree} for six points}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:sthree} for $N=6$]
By Lemma~\ref{six:configs}, it remains to show that every configuration $X$ of six points of $\Sthree$ with $E(X)\leq\frac{13}2$ is congruent to $X^P$ or to $X^Q$. Let $X$ be such a configuration. By Proposition~\ref{six:sep}, we have $t_{ij}<\frac{17}{50}$ for all $i\neq j$, and we fix a labeling of the points of $X$ with $t_{12}=m(X)$. By Proposition~\ref{six:cells}\textup{(ii)}, we have $m(X)<-\frac{99}{100}$ or $m(X)>-\frac7{10}$.

First, let $m(X)<-\frac{99}{100}$. We write $\Delta_{ij}=t_{ij}-t_{ij}^P$. Proposition~\ref{six:cells}\textup{(iii)} and the inequality $E(X)\leq\frac{13}2$ give
$$
 \Delta_{12}+\sum_{(i,j)\neq(1,2)}\Delta_{ij}^2<\frac{21}{13000}.
$$
Since $0\leq\Delta_{12}\leq\frac1{100}$, we have $\Delta_{12}^2\leq\Delta_{12}$ and therefore $\sum_{i<j}\Delta_{ij}^2<\frac{21}{13000}<\frac9{5000}$. Hence, Proposition~\ref{six:localP} applies, and together with $E(X)\leq\frac{13}2$ it shows that $\Delta_{ij}=0$ for all $i<j$, i.e., $G(X)=G(X^P)$. By Lemma~\ref{pre:gram}, the configuration $X$ is congruent to $X^P$.

Now let $m(X)>-\frac7{10}$. Proposition~\ref{six:cells}\textup{(i)} and the inequality $E(X)\leq\frac{13}2$ show that every inner product $t$ of two distinct points of $X$ satisfies $t^2(2t+1)^2<\frac{201}{400000}$. We claim that $\abs t\leq\frac1{40}$ or $\abs{t+\frac12}\leq\frac1{40}$. Otherwise, we have $t>\frac1{40}$, or $t<-\frac{21}{40}$, or $-\frac{19}{40}<t<-\frac1{40}$. In the first two cases, we have $t(2t+1)-\frac{21}{800}=2(t+\frac{21}{40})(t-\frac1{40})>0$, and in the third case, we have $-t(2t+1)-\frac{19}{800}=-2(t+\frac1{40})(t+\frac{19}{40})>0$. Hence, $t^2(2t+1)^2\geq(\frac{19}{800})^2>\frac{201}{400000}$ in all three cases, which is a contradiction. By Proposition~\ref{six:graph}, the points of $X$ have a labeling with $\abs{t_{ij}-t_{ij}^Q}\leq\frac1{40}$ for all $i<j$. For this labeling, Proposition~\ref{six:localQ} and the inequality $E(X)\leq\frac{13}2$ show that $G(X)=G(X^Q)$, and Lemma~\ref{pre:gram} shows that $X$ is congruent to $X^Q$.
\end{proof}

\section{Seven points on \texorpdfstring{$\Sthree$}{S3}}\label{app:seven}

In this appendix, we prove Theorem~\ref{thm:sthree} for $N=7$. The certificates are contained in the repository \cite{Cert7}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. Throughout, we have $\varphi(t)=(2-2t)^{-1}$, the points of a configuration $X$ are labeled by $1,\ldots,7$, and we write $t_{ij}=\ip{x_i}{x_j}$.

\subsection{The configuration}

We label the points of $X_7^*=Z_{4,3}$ such that $x_1,x_2$ and $x_3,x_4$ are the two pairs of antipodal vertices of the square and $x_5,x_6,x_7$ are the vertices of the triangle. Then the entries $t_{ij}^*$, $i<j$, of the Gram matrix $G(X_7^*)$ are
\begin{equation}\label{sev:gram}
 t_{ij}^*=\begin{cases}-1,&(i,j)\in\{(1,2),(3,4)\},\\-\frac12,&5\leq i<j,\\0,&\text{otherwise}.\end{cases}
\end{equation}
Since $\varphi(-1)=\frac14$, $\varphi(-\frac12)=\frac13$ and $\varphi(0)=\frac12$, we have
\begin{equation}\label{sev:energy}
 E(X_7^*)=2\cdot\frac14+3\cdot\frac13+16\cdot\frac12=\frac{19}2.
\end{equation}
We call the sixteen pairs $i<j$ with $t_{ij}^*=0$ the \emph{mixed} pairs.

\subsection{Steps 1 to 3}

The first step is the separation of the points.

\begin{proposition}\label{sev:sep}
Every configuration $X$ of seven points of $\Sthree$ with $E(X)\leq\frac{19}2$ satisfies $t_{ij}<\frac{37}{100}$ for all $i\neq j$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. It uses the linear programming bound \eqref{eq:lp} with a polynomial $f$ of degree two with rational coefficients such that $\varphi-f\geq0$ on $[-1,1)$ and $\varphi-f>\frac{19}2-e$ on $[\frac{37}{100},1)$. These two inequalities follow from two polynomial identities with rational coefficients. In the repository \cite{Cert7}, the polynomial and the identities are contained in \path{LeanCode/S3N7/Separation.lean}.
\end{proof}

Hence, Step 1 holds with $c_1=\frac{37}{100}$. The classes of Step 2 are defined by the smallest inner products of a configuration. We say that a labeling $x_1,\ldots,x_7$ of the points of a configuration is a \emph{chain labeling} if $t_{12}$ is the smallest of the numbers $t_{ij}$ with $1\leq i<j\leq7$, if $t_{34}$ is the smallest of the numbers $t_{ij}$ with $3\leq i<j\leq7$, and if $t_{56}$ is the smallest of the numbers $t_{ij}$ with $5\leq i<j\leq7$. Every configuration has a chain labeling, which is obtained by choosing the three pairs one after the other, and a chain labeling satisfies $t_{12}\leq t_{34}\leq t_{56}$. The inner products of a chain labeling are restricted by the following elementary lemma.

\begin{lemma}\label{sev:cap}
Let $p,q,y\in\Sthree$ and $0\leq T\leq c\leq1$ be such that $\ip pq\leq-c$ and $\ip qy\leq T$. Then
$$
 \ip py\geq-\big(cT+(1-c^2)^{1/2}(1-T^2)^{1/2}\big).
$$
\end{lemma}

\begin{proof}
Let $a=\ip pq$ and $b=\ip qy$. The vectors $p-aq$ and $y-bq$ have the norms $(1-a^2)^{1/2}$ and $(1-b^2)^{1/2}$, and their inner product is $\ip py-ab$. Hence, the Cauchy-Schwarz inequality gives $\ip py\geq ab-(1-a^2)^{1/2}(1-b^2)^{1/2}$. We write $a=-\cos\alpha$ and $b=\cos\beta$ with $\alpha,\beta\in[0,\pi]$, so that the right-hand side is $-\cos(\beta-\alpha)$. By assumption, we have $\alpha\leq\arccos c\leq\arccos T\leq\beta$. Since the cosine is decreasing on $[0,\pi]$, it follows that $\cos(\beta-\alpha)\leq\cos(\arccos T-\arccos c)=cT+(1-c^2)^{1/2}(1-T^2)^{1/2}$.
\end{proof}

The next statement contains Steps 2 and 3. Its first part excludes all classes but one, and its second part is the bound of Step 3 for the remaining class, which contains $X_7^*$.

\begin{proposition}\label{sev:cells}
Let $X$ be a configuration of seven points of $\Sthree$ with $t_{ij}\leq\frac{37}{100}$ for all $i\neq j$, and let $x_1,\ldots,x_7$ be a chain labeling of its points.
\begin{enumerate}
\item If $t_{12}>-\frac{99}{100}$, or $t_{34}>-\frac{99}{100}$, or $t_{56}<-\frac{17}{20}$, then $E(X)>\frac{19}2$.
\item If $t_{12}\leq-\frac{99}{100}$, $t_{34}\leq-\frac{99}{100}$ and $t_{56}\geq-\frac{17}{20}$, then
$$
 (1+t_{12})+(1+t_{34})+\sum_{\textnormal{mixed}}t_{ij}^2+\sum_{5\leq i<j}\big(t_{ij}+\tfrac12\big)^2\leq50\,\Big(E(X)-\frac{19}2\Big)+\frac1{600}.
$$
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and uses seven certificates as in Proposition~\ref{prop:typed}. Each certificate belongs to a case that is defined by inequalities for $t_{12}$, $t_{34}$ and $t_{56}$. The six cases of \textup{(i)} are the case $t_{12}\geq-\frac{19}{20}$, the two cases in which $t_{34}\geq-\frac{17}{20}$ and $t_{12}$ lies in $[-1,-\frac{99}{100}]$ or in $[-\frac{99}{100},-\frac{19}{20}]$, the two cases in which $t_{34}\leq-\frac{17}{20}\leq t_{56}$ and either $t_{12}\leq-\frac{99}{100}\leq t_{34}$ or $-\frac{99}{100}\leq t_{12}\leq-\frac{19}{20}$, and the case $t_{56}\leq-\frac{17}{20}$. The seventh case is the case of \textup{(ii)}. In each case, each of the pairs $\{x_1,x_2\}$, $\{x_3,x_4\}$ and $\{x_5,x_6\}$ whose inner product is at most $-\frac{17}{20}$ by the definition of the case forms a type, and the remaining points share one type. The inner products of the pairs of points are restricted to intervals as follows. All inner products are at most $\frac{37}{100}$. By the definition of a chain labeling, the inner product of two points of the last type is at least $-\frac{19}{20}$ in the first case and at least $-\frac{17}{20}$ in the other cases. Finally, if $\{p,q\}$ is one of the pairs that form a type and $\ip pq\leq-c$ with $c\in\{\frac{99}{100},\frac{19}{20},\frac{17}{20}\}$, then Lemma~\ref{sev:cap} with $T=\frac{37}{100}$ bounds the inner products of $p$ with all other points from below. For the six cases of \textup{(i)}, the value $e$ of the certificate exceeds $\frac{19}2$, and its slacks are nonnegative on these intervals. For the case of \textup{(ii)}, we have $e\geq\frac{19}2-\frac1{30000}$, and the sum of the slacks is bounded from below as in \eqref{eq:penaltybound} by $\frac1{50}$ times the left-hand side of the inequality in \textup{(ii)}. The certificate of the first case has degree $16$, and the other six certificates have degree $12$. In the repository \cite{Cert7}, the certificates are contained in the folders \path{CellA}, \path{CellB1}, \path{CellB2}, \path{CellC2}, \path{CellC3}, \path{CellD} and \path{CellC1} of \path{Certificates/}, in the order of the cases.
\end{proof}

\subsection{The local inequality}

The next statement is the inequality \eqref{eq:step5S3} for $N=7$ with $c_4=\frac1{200}$. For a configuration $X$ with the labeling $x_1,\ldots,x_7$, we write $\Delta_{ij}=t_{ij}-t_{ij}^*$, so that $\norm{G(X)-G(X_7^*)}_F^2=2\sum_{i<j}\Delta_{ij}^2$, and we denote by
$$
 \Pi(X)=\Delta_{12}+\Delta_{34}+\sum_{(i,j)\notin\{(1,2),(3,4)\}}\Delta_{ij}^2
$$
the left-hand side of the inequality in Proposition~\ref{sev:cells}\textup{(ii)}.

\begin{proposition}\label{sev:local}
Let $X$ be a configuration of seven points of $\Sthree$, and let $x_1,\ldots,x_7$ be a labeling of its points with $\Pi(X)\leq\frac1{600}$. Then
$$
 E(X)\geq\frac{19}2+\frac1{100}\sum_{i<j}\Delta_{ij}^2.
$$
\end{proposition}

The proof of Proposition~\ref{sev:local} uses the following lemma on four vectors that are close to an orthogonal basis.

\begin{lemma}\label{sev:frame}
Let $u_1,\ldots,u_4\in\R^4$, and let $\Gamma_{kl}=\ip{u_k}{u_l}$. Suppose that
$$
\begin{gathered}
 \abs{\Gamma_{11}-1}\leq\tfrac1{1200},\quad\abs{\Gamma_{22}-1}\leq\tfrac1{1200},\quad\abs{\Gamma_{33}-1}\leq\tfrac5{108},\quad\abs{\Gamma_{44}-3}\leq\tfrac1{12},\\
 \abs{\Gamma_{12}}\leq\tfrac1{24},\quad\abs{\Gamma_{13}},\abs{\Gamma_{23}},\abs{\Gamma_{34}}\leq\tfrac1{18},\quad\abs{\Gamma_{14}},\abs{\Gamma_{24}}\leq\tfrac1{12}.
\end{gathered}
$$
Then every $v\in\R^4$ satisfies
$$
 \frac45\norm v^2\leq\ip{u_1}v^2+\ip{u_2}v^2+\ip{u_3}v^2+\frac13\ip{u_4}v^2.
$$
\end{lemma}

\begin{proof}
Let $\gamma\in\R^4$. Using $2\abs{\gamma_k\gamma_l}\leq\gamma_k^2+\gamma_l^2$ for $k<l\leq3$ and $2\abs{\gamma_k\gamma_4}\leq\frac12\gamma_k^2+2\gamma_4^2$ for $k\leq3$, the assumptions give
\begin{equation}\label{sev:frame1}
 \Big\|\sum_k\gamma_ku_k\Big\|^2=\sum_{k,l}\Gamma_{kl}\gamma_k\gamma_l\geq\frac45\big(\gamma_1^2+\gamma_2^2+\gamma_3^2+3\gamma_4^2\big).
\end{equation}
In particular, the vectors $u_1,\ldots,u_4$ are linearly independent and therefore span $\R^4$. Now let $v\in\R^4$, and let $\gamma\in\R^4$ with $v=\sum_k\gamma_ku_k$. Then $\norm v^2=\sum_k\gamma_k\ip{u_k}v$, and the Cauchy-Schwarz inequality gives
$$
 \norm v^4\leq\big(\gamma_1^2+\gamma_2^2+\gamma_3^2+3\gamma_4^2\big)\Big(\ip{u_1}v^2+\ip{u_2}v^2+\ip{u_3}v^2+\frac13\ip{u_4}v^2\Big).
$$
By \eqref{sev:frame1}, the first factor on the right-hand side is at most $\frac54\norm v^2$, which proves the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sev:local}]
Since $\Delta_{12}=1+t_{12}\geq0$ and $\Delta_{34}=1+t_{34}\geq0$, the assumption gives $0\leq\Delta_{12},\Delta_{34}\leq\frac1{600}$ and $\abs{\Delta_{ij}}\leq\frac1{24}$ for all other pairs. Let $\Sigma_0=\Delta_{12}^2+\Delta_{34}^2$, let $\Sigma_1$ denote the sum of $t_{ij}^2$ over the mixed pairs, and let $\Sigma_2=\Delta_{56}^2+\Delta_{57}^2+\Delta_{67}^2$.

\textbf{Step 1.} We bound the energy from below. By Lemma~\ref{six:pot} with $a=-1$ and $\mu=\frac1{16}$ for the pairs $(1,2)$ and $(3,4)$, with $a=0$ and $\mu=\frac{12}{25}$ for the mixed pairs, and with $a=-\frac12$ and $\mu=\frac17$ for the pairs with $5\leq i<j$, and by \eqref{sev:energy}, we have
\begin{equation}\label{sev:L1}
 E(X)-\frac{19}2\geq\Lambda+\frac1{16}\Sigma_0+\frac{12}{25}\Sigma_1+\frac17\Sigma_2,\quad\Lambda=\frac18(\Delta_{12}+\Delta_{34})+\frac12\sum_{\textnormal{mixed}}t_{ij}+\frac29\sum_{5\leq i<j}\Delta_{ij}.
\end{equation}

\textbf{Step 2.} We bound the linear part $\Lambda$ from below. Let $s=x_1+x_2$, $r=x_3+x_4$ and $w=x_5+x_6+x_7$. By \eqref{six:form}, we have $\norm s^2=2\Delta_{12}$, $\norm r^2=2\Delta_{34}$ and $\norm w^2=2\sum_{5\leq i<j}\Delta_{ij}$, and the sum of $t_{ij}$ over the mixed pairs is $\ip sr+\ip sw+\ip rw$. Hence,
$$
 \Lambda=\frac1{16}\big(\norm s^2+\norm r^2\big)+\frac19\norm w^2+\frac12\big(\ip sr+\ip sw+\ip rw\big),
$$
and the identity
$$
 2\Lambda+\frac3{16}\norm{s-r}^2+\frac2{35}\Big\|s+r-\frac{15}8w\Big\|^2=\frac{207}{560}\Big\|s+r+\frac{220}{207}w\Big\|^2+\frac{37}{6624}\norm w^2
$$
shows that
\begin{equation}\label{sev:L2}
 \Lambda\geq-\frac3{32}\norm{s-r}^2-\frac1{35}\Big\|s+r-\frac{15}8w\Big\|^2.
\end{equation}

\textbf{Step 3.} We bound the two norms on the right-hand side of \eqref{sev:L2} by quadratic forms in the numbers $\Delta_{ij}$. To that end, we define
$$
\begin{aligned}
 A_1&=t_{13}+t_{14}-t_{23}-t_{24},&A_2&=t_{13}-t_{14}+t_{23}-t_{24},\\
 A_3&=t_{13}+t_{14}+t_{23}+t_{24},&A_4&=t_{13}-t_{14}-t_{23}+t_{24},
\end{aligned}
$$
and for $k\in\{5,6,7\}$ we define
$$
\begin{aligned}
 m_k&=t_{1k}-t_{2k},&g_k&=t_{1k}+t_{2k}-t_{3k}-t_{4k},\\
 m_k'&=t_{3k}-t_{4k},&h_k&=t_{1k}+t_{2k}+t_{3k}+t_{4k},
\end{aligned}
$$
and $\omega_k=\ip{x_k}w$, so that $\omega_k$ is the sum of the two numbers $\Delta_{kl}$ with $l\in\{5,6,7\}\setminus\{k\}$. Further, we consider the vectors
$$
 u_1=\frac12(x_1-x_2),\quad u_2=\frac12(x_3-x_4),\quad u_3=\frac23\Big(x_5-\frac12x_6-\frac12x_7\Big),\quad u_4=x_6-x_7.
$$
Their inner products $\Gamma_{kl}=\ip{u_k}{u_l}$ are
$$
\begin{gathered}
 \Gamma_{11}=1-\tfrac12\Delta_{12},\quad\Gamma_{22}=1-\tfrac12\Delta_{34},\quad\Gamma_{44}=3-2\Delta_{67},\\
 \Gamma_{33}=1-\tfrac49\big(\Delta_{56}+\Delta_{57}-\tfrac12\Delta_{67}\big),\quad\Gamma_{34}=\tfrac23(\Delta_{56}-\Delta_{57}),\\
 \Gamma_{12}=\tfrac14A_4,\quad\Gamma_{13}=\tfrac13\big(m_5-\tfrac12m_6-\tfrac12m_7\big),\quad\Gamma_{23}=\tfrac13\big(m_5'-\tfrac12m_6'-\tfrac12m_7'\big),\\
 \Gamma_{14}=\tfrac12(m_6-m_7),\quad\Gamma_{24}=\tfrac12(m_6'-m_7').
\end{gathered}
$$
With the bounds for the numbers $\Delta_{ij}$, it follows that the assumptions of Lemma~\ref{sev:frame} hold. For $v\in\R^4$ and $\lambda_k=\ip{x_k}v$, we have $\ip{u_3}v^2+\frac13\ip{u_4}v^2=\frac29\sum_{5\leq k<l}(\lambda_k-\lambda_l)^2$. Computing the inner products of $s-r$ and of $s+r-\frac{15}8w$ with $u_1$, $u_2$ and $x_k$, we obtain from Lemma~\ref{sev:frame} the bounds
\begin{equation}\label{sev:L3}
 \norm{s-r}^2\leq\frac54\Phi_1,\quad\Big\|s+r-\frac{15}8w\Big\|^2\leq\frac54\Phi_2,
\end{equation}
where
$$
\begin{aligned}
 \Phi_1&=\frac14A_1^2+\frac14A_2^2+\frac29\sum_{5\leq k<l}(g_k-g_l)^2,\\
 \Phi_2&=\frac14\Big(A_1-\frac{15}8\sum_km_k\Big)^2+\frac14\Big(A_2-\frac{15}8\sum_km_k'\Big)^2\\
 &\quad+\frac29\sum_{5\leq k<l}\Big(h_k-h_l-\frac{15}8(\omega_k-\omega_l)\Big)^2.
\end{aligned}
$$

\textbf{Step 4.} We conclude the proof. By \eqref{sev:L1}, \eqref{sev:L2} and \eqref{sev:L3}, we have
$$
 E(X)-\frac{19}2-\frac1{100}\sum_{i<j}\Delta_{ij}^2\geq\frac{21}{400}\Sigma_0+\frac{47}{100}\Sigma_1+\frac{93}{700}\Sigma_2-\frac{15}{128}\Phi_1-\frac1{28}\Phi_2.
$$
It remains to show that $\frac{47}{100}\Sigma_1+\frac{93}{700}\Sigma_2-\frac{15}{128}\Phi_1-\frac1{28}\Phi_2\geq0$. This is an inequality between quadratic forms in the sixteen numbers $t_{ij}$ of the mixed pairs and the three numbers $\Delta_{56},\Delta_{57},\Delta_{67}$. Expanding both sides shows that the left-hand side is equal to
$$
\begin{aligned}
 &\frac{47}{400}\big(A_3^2+A_4^2\big)+\frac{6303}{89600}\big(A_1^2+A_2^2\big)+\frac{4181}{89600}\sum_k\big(m_k^2+m_k'^2\big)\\
 &+\frac1{112}\Big(A_1+\frac{15}8\sum_km_k\Big)^2+\frac1{112}\Big(A_2+\frac{15}8\sum_km_k'\Big)^2\\
 &+\frac{225}{3584}\sum_{k<l}\big((m_k-m_l)^2+(m_k'-m_l')^2\big)+\frac{63}{1600}\sum_kg_k^2+\frac5{192}\Big(\sum_kg_k\Big)^2\\
 &+\frac{129}{2800}\sum_kh_k^2+\frac1{42}\Big(\sum_kh_k\Big)^2+\frac{327}{44800}\Sigma_2+\frac{75}{1792}\big(\Delta_{56}+\Delta_{57}+\Delta_{67}\big)^2\\
 &+\frac1{252}\sum_{k<l}\Big(2(h_k-h_l)+\frac{15}8(\omega_k-\omega_l)\Big)^2,
\end{aligned}
$$
where $k$ and $l$ range over $\{5,6,7\}$. This expression is a sum of squares with positive coefficients, which proves the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sthree} for seven points}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:sthree} for $N=7$]
By \eqref{sev:energy}, it suffices to show that every configuration $X$ of seven points of $\Sthree$ with $E(X)\leq\frac{19}2$ is congruent to $X_7^*$. Let $X$ be such a configuration. By Proposition~\ref{sev:sep}, we have $t_{ij}<\frac{37}{100}$ for all $i\neq j$, and we fix a chain labeling $x_1,\ldots,x_7$ of the points of $X$. By Proposition~\ref{sev:cells}\textup{(i)}, we have $t_{12}\leq-\frac{99}{100}$, $t_{34}\leq-\frac{99}{100}$ and $t_{56}\geq-\frac{17}{20}$, and Proposition~\ref{sev:cells}\textup{(ii)} gives $\Pi(X)\leq\frac1{600}$. Hence, Proposition~\ref{sev:local} applies, and together with $E(X)\leq\frac{19}2$ it shows that $\Delta_{ij}=0$ for all $i<j$, i.e., $G(X)=G(X_7^*)$. By Lemma~\ref{pre:gram}, the configuration $X$ is congruent to $X_7^*$.
\end{proof}

\section{Nine points on \texorpdfstring{$\Sthree$}{S3}}\label{app:nine}

In this appendix, we prove Theorem~\ref{thm:sthree} for $N=9$. The certificates are contained in the repository \cite{Cert9}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. Throughout, we have $\varphi(t)=(2-2t)^{-1}$, the points of a configuration $X$ are labeled by $1,\ldots,9$, and we write $t_{ij}=\ip{x_i}{x_j}$ and
$$
 T=\frac{1089}{2000}.
$$

\subsection{The configuration}

We label the points of $X_9^*=Z_{5,4}$ such that $x_1,x_2$ and $x_3,x_4$ are the two pairs of antipodal vertices of the square and $x_5,\ldots,x_9$ are the vertices of the pentagon in cyclic order. The inner product of two vertices of the pentagon is one of the numbers $\cos\frac{2\pi}5$ and $\cos\frac{4\pi}5$, which are the roots of the polynomial $4t^2+2t-1$. Hence, the entries $t_{ij}^*$, $i<j$, of the Gram matrix $G(X_9^*)$ are
\begin{equation}\label{nine:gram}
 t_{ij}^*=\begin{cases}-1,&(i,j)\in\{(1,2),(3,4)\},\\\cos\frac{2\pi(j-i)}5,&5\leq i<j,\\0,&\text{otherwise}.\end{cases}
\end{equation}
The two roots $t$ and $t'$ of $4t^2+2t-1$ satisfy $t+t'=-\frac12$ and $tt'=-\frac14$, which gives $\varphi(t)+\varphi(t')=1$. Since each of the two roots is the inner product of five pairs of vertices of the pentagon, we obtain
\begin{equation}\label{nine:energy}
 E(X_9^*)=2\cdot\frac14+24\cdot\frac12+5=\frac{35}2.
\end{equation}

\subsection{Step 1 and chain labelings}

The first step is the separation of the points.

\begin{proposition}\label{nine:sep}
Every configuration $X$ of nine points of $\Sthree$ with $E(X)\leq\frac{35}2$ satisfies $t_{ij}<T$ for all $i\neq j$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. It uses the linear programming bound \eqref{eq:lp} with a polynomial $f$ of degree three with rational coefficients such that $\varphi-f\geq0$ on $[-1,1)$ and $\varphi-f>\frac{35}2-e$ on $[T,1)$. These two inequalities follow from two polynomial identities with rational coefficients. In the repository \cite{Cert9}, the polynomial and the identities are contained in \path{LeanCode/S3N9/Separation.lean}.
\end{proof}

Hence, Step 1 holds with $c_1=T$. As for seven points, the classes of Step 2 are defined by the smallest inner products. We say that a labeling $x_1,\ldots,x_9$ of the points of a configuration is a \emph{chain labeling} if, for every $k\in\{0,1,2,3\}$, the number $m_k=t_{2k+1,2k+2}$ is the smallest of the numbers $t_{ij}$ with $2k+1\leq i<j\leq9$. Every configuration has a chain labeling, and a chain labeling satisfies $m_0\leq m_1\leq m_2\leq m_3$. This is the labeling of Section~\ref{sec:others}. The following lemma shows that the pairs of points with an inner product of at most $-\frac9{10}$ are disjoint.

\begin{lemma}\label{nine:near}
Let $X$ be a configuration of points of $\Sthree$ with $t_{ij}\leq T$ for all $i\neq j$.
\begin{enumerate}
\item If $t_{ij}\leq-\frac9{10}$ and $t_{il}\leq-\frac9{10}$, then $j=l$.
\item Let $x_1,\ldots,x_9$ be a chain labeling of the points of $X$, and let $k\in\{0,\ldots,4\}$ be such that $m_l\leq-\frac9{10}$ for all $l<k$, and $m_k>-\frac9{10}$ if $k<4$. Then $t_{ij}>-\frac9{10}$ for every pair $i<j$ that is not one of the pairs $(2l+1,2l+2)$ with $l<k$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, suppose that $j\neq l$. Then
$$
 0\leq\norm{x_j+2x_i+x_l}^2=6+4t_{ij}+4t_{il}+2t_{jl}\leq-\frac65+2t_{jl},
$$
so that $t_{jl}\geq\frac35>T$, which is a contradiction. For \textup{(ii)}, let $i<j$ be a pair as in the claim. If $i\leq2k$ or $j\leq2k$, then one of the two points belongs to a pair $(2l+1,2l+2)$ with $l<k$, whose inner product is at most $-\frac9{10}$, and \textup{(i)} gives $t_{ij}>-\frac9{10}$. Otherwise, we have $k<4$ and $t_{ij}\geq m_k>-\frac9{10}$ by the definition of a chain labeling.
\end{proof}

The certificates of this appendix restrict the inner products of a point of a nearly antipodal pair with the other points by the following two inequalities.

\begin{lemma}\label{nine:witness}
Let $p,p',y,q_1,q_2\in\Sthree$ and $c,T'\in\R$ with $\ip p{p'}\leq-c$, and let $\alpha\geq0$ and $\beta>0$.
\begin{enumerate}
\item If $\ip{p'}y\leq T'$, then $\ip py\geq-\alpha T'-(1+\alpha^2-2\alpha c)^{1/2}$.
\item If $\ip{p'}{q_1}\leq T'$ and $\ip{p'}{q_2}\leq T'$, then
$$
 \ip p{q_1}+\ip p{q_2}+\beta\ip{q_1}{q_2}+\beta+2\alpha T'+\frac{1+\alpha^2-2\alpha c}{2\beta}\geq0.
$$
\end{enumerate}
\end{lemma}

\begin{proof}
We have $\norm{p+\alpha p'}^2=1+\alpha^2+2\alpha\ip p{p'}\leq1+\alpha^2-2\alpha c$. For \textup{(i)}, the Cauchy-Schwarz inequality gives $\ip py=\ip{p+\alpha p'}y-\alpha\ip{p'}y\geq-\norm{p+\alpha p'}-\alpha T'$. For \textup{(ii)}, let $\nu=\norm{p+\alpha p'}$ and $w=\norm{q_1+q_2}$, so that $\beta\ip{q_1}{q_2}+\beta=\frac12\beta w^2$. In the same way, we obtain $\ip p{q_1+q_2}\geq-\nu w-2\alpha T'$, and the left-hand side of the claim is at least $\frac12\beta w^2-\nu w+\frac{\nu^2}{2\beta}=\frac1{2\beta}(\beta w-\nu)^2$.
\end{proof}

\subsection{Step 2}

The class $\cC_*$ of Section~\ref{sec:others} consists of the configurations $X$ with $t_{ij}\leq T$ for all $i\neq j$ that have a chain labeling with $m_0\leq-\frac{99}{100}$, $m_1\leq-\frac{99}{100}$ and $m_2>-\frac9{10}$. By Lemma~\ref{nine:near}, these are the configurations with exactly two pairs of points whose inner products are at most $-\frac9{10}$, for which both of these inner products are at most $-\frac{99}{100}$. The configuration $X_9^*$ belongs to $\cC_*$. All other configurations are excluded by the following statement.

\begin{proposition}\label{nine:cells}
Let $X$ be a configuration of nine points of $\Sthree$ with $t_{ij}\leq T$ for all $i\neq j$, and let $x_1,\ldots,x_9$ be a chain labeling of its points. If $m_0>-\frac{99}{100}$, or $m_1>-\frac{99}{100}$, or $m_2\leq-\frac9{10}$, then $E(X)>\frac{35}2$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. The set of all chain labelings as in the statement is covered by $114$ sets. One of them consists of the labelings with $m_0\geq-\frac{361}{400}$. Each of the others is defined by a number $p\in\{1,\ldots,4\}$, by intervals for the numbers $m_0,\ldots,m_{p-1}$ and by a lower bound $\ell$ for the numbers $t_{ij}$ with $2p<i<j$, where $\ell\leq m_p$ if $p<4$. That these sets cover is an elementary distinction of cases for the numbers $m_0,\ldots,m_3$. For each set, we use Proposition~\ref{prop:typed} with a certificate of degree $8$, $10$, $12$ or $16$ whose value $e$ exceeds $\frac{35}2$. In this certificate, each of the pairs $\{x_{2l+1},x_{2l+2}\}$ with $l<p$ forms a type, and the remaining points share one type. The slacks of the certificate are nonnegative at all triples of inner products that satisfy the inequalities of the set, the bounds $t_{ij}\leq T$, the bounds of Lemma~\ref{nine:near}\textup{(ii)}, finitely many inequalities as in Lemma~\ref{nine:witness} and the inequalities that express that the Gram matrices of the three points $x,y,z$ of a triple and of the vectors $x\pm y,z$ are positive semidefinite. In the repository \cite{Cert9}, the certificates are contained in \path{Certificates/Typed/}, and the list of the sets and the proof that they cover are contained in \path{LeanCode/S3N9/Cells.lean} and \path{LeanCode/S3N9/Cells54.lean}.
\end{proof}

\subsection{The class \texorpdfstring{$\cC_*$}{C*}}

In this section, we treat the configurations of the class $\cC_*$. For such a configuration, the bound of Step 3 is sharp only on a small part of the class, and the remaining part is excluded in two stages. Let $\mathcal A$ denote the set of all labeled configurations $X=(x_1,\ldots,x_9)$ of points of $\Sthree$ such that
$$
 t_{12}\leq-\frac{99}{100},\quad t_{34}\leq-\frac{99}{100},\quad t_{56}\leq-\frac34,\quad t_{78}\leq-\frac34,
$$
such that $t_{ij}>-\frac9{10}$ for all pairs $i<j$ other than $(1,2)$ and $(3,4)$, and such that $t_{ij}\leq T$ for all $i\neq j$. The set $\mathcal A$ is invariant under the exchange of $x_1$ and $x_2$, under the exchange of $x_3$ and $x_4$, under the exchange of the pairs $(x_1,x_2)$ and $(x_3,x_4)$, and under every relabeling of $x_5,\ldots,x_9$ that maps the pairs $\{x_5,x_6\}$ and $\{x_7,x_8\}$ to these pairs. We call the four numbers $t_{ij}$ with $i\in\{1,2\}$ and $j\in\{3,4\}$ the \emph{cross inner products} of $X$. The first stage is the content of the following statement.

\begin{proposition}\label{nine:outer}
The following statements hold.
\begin{enumerate}
\item Let $X$ be a configuration with $t_{ij}\leq T$ for all $i\neq j$, and let $x_1,\ldots,x_9$ be a chain labeling of its points with $m_0\leq-\frac{99}{100}$, $m_1\leq-\frac{99}{100}$, $m_2>-\frac9{10}$ and $m_3\geq-\frac34$. Then $E(X)>\frac{35}2$.
\item Let $X\in\mathcal A$. Suppose that $t_{12}\leq-\frac{997}{1000}$, $t_{34}\leq-\frac{997}{1000}$ and that a cross inner product of $X$ has absolute value at least $\frac1{10}$, or that $t_{12}\geq-\frac{997}{1000}$ and that a cross inner product of $X$ has absolute value at least $\frac3{10}$. Then $E(X)>\frac{35}2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and uses six certificates as in the proof of Proposition~\ref{nine:cells}. For \textup{(i)}, there is one certificate for the case $m_2\geq-\frac34$ and one for the case $m_2\leq-\frac34\leq m_3$. For \textup{(ii)}, the invariance of $\mathcal A$ shows that we may assume that the cross inner product in the statement is $t_{13}$, and there is one certificate for each of the two alternatives and for each sign of $t_{13}$. In these four certificates, each of the points $x_1,x_2,x_3,x_4,x_9$ has its own type, and the pairs $\{x_5,x_6\}$ and $\{x_7,x_8\}$ form two further types. In the repository \cite{Cert9}, the certificates are contained in \path{Certificates/Typed/}.
\end{proof}

By Proposition~\ref{nine:outer}, it remains to treat the following set of labeled configurations. We say that a labeled configuration $X\in\mathcal A$ lies in the \emph{core} if $t_{34}\leq t_{12}$ and if all cross inner products of $X$ have absolute value at most $\frac3{10}$.

\begin{lemma}\label{nine:tocore}
Let $X$ be a configuration of the class $\cC_*$ with $E(X)\leq\frac{35}2$. Then the points of $X$ have a labeling $x_1,\ldots,x_9$ that lies in the core.
\end{lemma}

\begin{proof}
Let $x_1,\ldots,x_9$ be a chain labeling with $m_0\leq-\frac{99}{100}$, $m_1\leq-\frac{99}{100}$ and $m_2>-\frac9{10}$. By Proposition~\ref{nine:outer}\textup{(i)}, we have $m_2\leq m_3<-\frac34$, and by Lemma~\ref{nine:near}\textup{(ii)} with $k=2$, we have $t_{ij}>-\frac9{10}$ for all pairs $i<j$ other than $(1,2)$ and $(3,4)$. Hence, the labeling lies in $\mathcal A$. After exchanging the pairs $(x_1,x_2)$ and $(x_3,x_4)$ if necessary, we have $t_{34}\leq t_{12}$. Suppose that a cross inner product has absolute value greater than $\frac3{10}$. If $t_{12}\leq-\frac{997}{1000}$, then also $t_{34}\leq-\frac{997}{1000}$, and the first alternative of Proposition~\ref{nine:outer}\textup{(ii)} gives $E(X)>\frac{35}2$. Otherwise, the second alternative gives $E(X)>\frac{35}2$. This is a contradiction.
\end{proof}

\subsection{A bound relative to a frame}

In the core, we use a bound that is not of the form of Proposition~\ref{prop:typed}. Its kernels are not defined by the inner products with a point of the configuration, but by the coordinates of the points with respect to two orthonormal vectors that are adapted to the two nearly antipodal pairs.

Let $X=(x_1,\ldots,x_9)$ be a labeled configuration with $t_{12}\leq-\frac{99}{100}$ and $t_{34}\leq-\frac{99}{100}$ whose cross inner products have absolute value at most $\frac3{10}$. We define
$$
 e=\frac{x_1-x_2}{\norm{x_1-x_2}},\quad e'=\frac{x_3-x_4}{\norm{x_3-x_4}},\quad f=\frac{e'-\ip e{e'}e}{(1-\ip e{e'}^2)^{1/2}}.
$$
Since $\norm{x_1-x_2}^2\geq\frac{199}{50}$ and $\norm{x_3-x_4}^2\geq\frac{199}{50}$, we have $\abs{\ip e{e'}}\leq\frac{60}{199}$, so that $f$ is well defined, and $(e,f)$ is an orthonormal pair. For a point $x\in\Sthree$, we call the number $\ip xe^2+\ip xf^2$ the \emph{height} of $x$ with respect to $X$, and we denote by $\zeta_x\in\mathbb C$ the orthogonal projection of $x$ onto the plane that is orthogonal to $e$ and $f$, which we identify with $\mathbb C$. The bound rests on the following lemma, which takes the place of Proposition~\ref{prop:typed}.

\begin{lemma}\label{nine:vr}
Let $x_1,\ldots,x_N\in\Sthree$ be pairwise distinct, let $(e,f)$ be an orthonormal pair in $\R^4$, and let $\zeta_{x_i}$ be defined as above. For finitely many integers $k_c\geq0$ and real numbers $\Psi_c(x_i)$, let
$$
 K(x_i,x_j)=\sum_c\Psi_c(x_i)\,\Psi_c(x_j)\operatorname{Re}\big((\zeta_{x_i}\overline{\zeta_{x_j}})^{k_c}\big).
$$
Suppose that real numbers $C_{ij}=C_{ji}$ and $\pi_{ij}$, $i\neq j$, and $\Lambda_i$ satisfy
\begin{equation}\label{nine:vr1}
\begin{aligned}
 \varphi(t_{ij})&\geq C_{ij}+2K(x_i,x_j)+\pi_{ij}+\pi_{ji},\quad1\leq i<j\leq N,\\
 \sum_{j\neq i}\pi_{ij}&\geq K(x_i,x_i)+\Lambda_i,\quad1\leq i\leq N.
\end{aligned}
\end{equation}
Then the configuration $X=(x_1,\ldots,x_N)$ satisfies $E(X)\geq\sum_{i<j}C_{ij}+\sum_i\Lambda_i$, and if equality holds, then equality holds in all inequalities of \eqref{nine:vr1}.
\end{lemma}

\begin{proof}
Summing the first inequality of \eqref{nine:vr1} over all pairs $i<j$ and using the second inequality, we obtain
$$
 E(X)\geq\sum_{i<j}C_{ij}+\sum_{i\neq j}K(x_i,x_j)+\sum_i\sum_{j\neq i}\pi_{ij}\geq\sum_{i<j}C_{ij}+\sum_{i,j}K(x_i,x_j)+\sum_i\Lambda_i.
$$
Moreover, we have $\sum_{i,j}K(x_i,x_j)=\sum_c\big|\sum_i\Psi_c(x_i)\,\zeta_{x_i}^{k_c}\big|^2\geq0$, which proves both claims.
\end{proof}

In the certificates of the following two statements, the numbers $\Psi_c(x_i)$, $C_{ij}$, $\pi_{ij}$ and $\Lambda_i$ are polynomials in the coordinates $\ip{x_i}e$ and $\ip{x_i}f$ of the points and in the inner products $t_{ij}$, and the inequalities \eqref{nine:vr1} follow from polynomial identities. The first statement excludes all labeled configurations in the core but those of a small part, and the second statement is the sharp bound on this part.

\begin{proposition}\label{nine:leaves}
Let $X$ be a labeled configuration in the core, and let $M$ denote the largest of the heights of $x_5,\ldots,x_9$ with respect to $X$. If $M>\frac3{100}$, or if $M\leq\frac3{100}$ and $t_{12}\geq-\frac{997}{1000}$, then $E(X)>\frac{35}2$.
\end{proposition}

\begin{proof}
The proof is computer-assisted and uses eleven certificates. If $M>\frac3{100}$, then $M$ lies in one of the intervals $[\frac3{100},\frac6{100}]$, $[\frac6{100},\frac9{100}]$, $[\frac9{100},\frac{27}{200}]$, $[\frac{27}{200},\frac15]$ and $[\frac3{20},1]$, and by the invariance of $\mathcal A$ we may assume that the height of $x_9$ or of $x_5$ is $M$. This gives ten cases, and the case $M\leq\frac3{100}$ is the eleventh case. In each case, the certificate provides the data of Lemma~\ref{nine:vr} with $\sum_{i<j}C_{ij}+\sum_i\Lambda_i>\frac{35}2$. The inequalities \eqref{nine:vr1} follow from identities which express the difference of their two sides as a sum of products of squares of polynomials and of polynomials that are nonnegative in the case under consideration, up to an error whose coefficients are bounded explicitly. The nonnegative polynomials are bounds for the coordinates $\ip{x_i}e$ and $\ip{x_i}f$ and for the inner products $t_{ij}$. These bounds follow from the inequalities that define the core and the case by elementary estimates for the vectors $e$ and $f$ and by Lemma~\ref{nine:witness}\textup{(i)}, with constants that satisfy seventeen explicit inequalities. In the repository \cite{Cert9}, the certificates are contained in \path{Certificates/VirtualRoot/}, the constants are contained in \path{LeanCode/S3N9/GramSchmidtCells.lean}, and the estimates for the vectors $e$ and $f$ are contained in \path{LeanCode/S3N9/CellLemma.lean}.
\end{proof}

\begin{proposition}\label{nine:sharp}
Let $X$ be a labeled configuration in the core whose cross inner products have absolute value at most $\frac1{10}$, and suppose that the heights of $x_5,\ldots,x_9$ with respect to $X$ are at most $\frac3{100}$. Then $E(X)\geq\frac{35}2$. If $E(X)=\frac{35}2$, then
\begin{equation}\label{nine:contacts}
\begin{aligned}
 t_{12}&=t_{34}=-1,\\
 t_{ij}&=0,\quad i\leq2<j\ \text{ or }\ i\leq4<j,\\
 4t_{ij}^2+2t_{ij}-1&=0,\quad5\leq i<j.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
The proof is computer-assisted and proceeds as the proof of Proposition~\ref{nine:leaves}, with one certificate for which $\sum_{i<j}C_{ij}+\sum_i\Lambda_i=\frac{35}2$ and for which the identities hold without an error. If $E(X)=\frac{35}2$, then equality holds in \eqref{nine:vr1} by Lemma~\ref{nine:vr}, so that every term of the sums of squares in these identities vanishes. The certificate contains terms whose vanishing gives the equations \eqref{nine:contacts}. In the repository \cite{Cert9}, the certificate is contained in \path{Certificates/Sharp/}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sthree} for nine points}

The equations \eqref{nine:contacts} determine the configuration.

\begin{lemma}\label{nine:equality}
Let $X$ be a configuration of nine points of $\Sthree$ with a labeling that satisfies \eqref{nine:contacts}. Then $X$ is congruent to $X_9^*$.
\end{lemma}

\begin{proof}
By \eqref{nine:contacts}, we have $x_2=-x_1$ and $x_4=-x_3$, the vectors $x_1$ and $x_3$ are orthogonal, and the points $x_5,\ldots,x_9$ lie on the unit circle of the plane that is orthogonal to $x_1$ and $x_3$. The inner product of two of these five points is $\cos\frac{2\pi}5$ or $\cos\frac{4\pi}5$. Hence, the angle between $x_5$ and each of the four points $x_6,\ldots,x_9$ on this circle is one of the four numbers $\pm\frac{2\pi}5$ and $\pm\frac{4\pi}5$. Since these four points are pairwise distinct, every one of the four angles occurs, i.e., the five points are the vertices of a regular pentagon. After a relabeling of $x_6,\ldots,x_9$ in cyclic order, we obtain $G(X)=G(X_9^*)$ by \eqref{nine:gram}, and Lemma~\ref{pre:gram} shows that $X$ is congruent to $X_9^*$.
\end{proof}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:sthree} for $N=9$]
By \eqref{nine:energy}, it suffices to show that every configuration $X$ of nine points of $\Sthree$ with $E(X)\leq\frac{35}2$ is congruent to $X_9^*$. Let $X$ be such a configuration. By Proposition~\ref{nine:sep}, we have $t_{ij}<T$ for all $i\neq j$, and by Proposition~\ref{nine:cells}, the configuration $X$ belongs to the class $\cC_*$. By Lemma~\ref{nine:tocore}, the points of $X$ have a labeling $x_1,\ldots,x_9$ that lies in the core. Let $M$ be defined as in Proposition~\ref{nine:leaves}. By this proposition, we have $M\leq\frac3{100}$ and $t_{12}<-\frac{997}{1000}$, and therefore also $t_{34}<-\frac{997}{1000}$. Hence, the first alternative of Proposition~\ref{nine:outer}\textup{(ii)} shows that all cross inner products of $X$ have absolute value less than $\frac1{10}$. Now Proposition~\ref{nine:sharp} applies. It gives $E(X)=\frac{35}2$ and the equations \eqref{nine:contacts}, and Lemma~\ref{nine:equality} shows that $X$ is congruent to $X_9^*$.
\end{proof}

\section{Ten points on \texorpdfstring{$\Sthree$}{S3}: the harmonic energy}\label{app:ten}

In this appendix, we prove Theorem~\ref{thm:sthree} for $N=10$. The certificates are contained in the repository \cite{Cert10}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. Throughout, we have $\varphi(t)=(2-2t)^{-1}$, the points of a configuration $X$ are labeled by $1,\ldots,10$, and we write $t_{ij}=\ip{x_i}{x_j}$. As in Section~\ref{sec:ten}, we write $X^P=X_{10}^P$ and $X^Q=X_{10}^Q$. For a real matrix $M$, we write $\norm M=\norm M_F$.

\subsection{The two configurations}

The \emph{Petersen graph} is the graph whose vertices are the ten sets $\{a,b\}$ with $0\leq a<b\leq4$ and in which two sets are adjacent if they are disjoint. We fix a labeling of these sets by $1,\ldots,10$ and label the points of $X^P$ accordingly, so that the entries of $G(X^P)$ are $t_{ij}^P=-\frac23$ if $\{i,j\}$ is an edge of the Petersen graph and $t_{ij}^P=\frac16$ for all other pairs $i<j$. We label the points of $X^Q=Z_{5,5}$ such that $x_1,\ldots,x_5$ and $x_6,\ldots,x_{10}$ are the vertices of the two pentagons and such that the angle between $x_i$ and $x_{i+1}$ is $\frac{4\pi}5$ for $i\notin\{5,10\}$. Then the entries of $G(X^Q)$ are
$$
 t_{ij}^Q=\begin{cases}\cos\frac{4\pi(j-i)}5,&i<j\leq5\text{ or }6\leq i<j,\\0,&i\leq5<j.\end{cases}
$$
We write $c_+=\cos\frac{2\pi}5$ and $c_-=\cos\frac{4\pi}5$ for the two roots of the polynomial $4t^2+2t-1$, so that $t_{ij}^Q=c_-$ if $j-i\in\{1,4\}$ and $t_{ij}^Q=c_+$ if $j-i\in\{2,3\}$ for two labels of the same pentagon.

\begin{lemma}\label{ten:configs}
The following statements hold.
\begin{enumerate}
\item We have $E(X^P)=E(X^Q)=\frac{45}2$, and the configurations $X^P$ and $X^Q$ are not congruent.
\item For $X^*\in\{X^P,X^Q\}$, the matrix $G^*=G(X^*)$ satisfies $G^*G^*=\frac52G^*$.
\item The vector $w_1\in\R^{10}$ with the entries $1$ satisfies $G(X^P)w_1=G(X^Q)w_1=0$, and the vector $w_2\in\R^{10}$ with the entries $1$ for the labels $1,\ldots,5$ and $-1$ for the labels $6,\ldots,10$ satisfies $G(X^Q)w_2=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, the Petersen graph has fifteen edges, and we have $\varphi(-\frac23)=\frac3{10}$ and $\varphi(\frac16)=\frac35$, which gives $E(X^P)=15\cdot\frac3{10}+30\cdot\frac35=\frac{45}2$. As in Appendix~\ref{app:nine}, we have $\varphi(c_+)+\varphi(c_-)=1$, and therefore $E(X^Q)=10+25\cdot\frac12=\frac{45}2$. The number $0$ is an inner product of two points of $X^Q$ and not of two points of $X^P$, so that the two configurations are not congruent.

For \textup{(ii)} and \textup{(iii)}, we first consider $X^Q$. The vertices of a regular pentagon on the unit circle of a plane add up to zero, and the sum of the matrices $xx^{\mathsf T}$ over these vertices is $\frac52$ times the orthogonal projection onto the plane. Hence, the points of $X^Q$ satisfy $\sum_ix_ix_i^{\mathsf T}=\frac52I$, which implies $G^*G^*=\frac52G^*$, and we have $G(X^Q)w_1=G(X^Q)w_2=0$. Now we consider $X^P$. Let $A$ denote the adjacency matrix of the Petersen graph, and let $J$ denote the matrix of order ten with the entries $1$. Every vertex of the Petersen graph has three neighbors, two adjacent vertices have no common neighbor, and two distinct vertices that are not adjacent have exactly one common neighbor. Hence, we have $AJ=JA=3J$ and $A^2=2I-A+J$. Since $G(X^P)=\frac56(I-A)+\frac16J$, a direct computation gives both claims for $X^P$.
\end{proof}

\subsection{Step 1 and two elementary lemmas}

The first step is the separation of the points.

\begin{proposition}\label{ten:sep}
Every configuration $X$ of ten points of $\Sthree$ with $E(X)\leq\frac{45}2$ satisfies $t_{ij}<\frac{57}{100}$ for all $i\neq j$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. It uses the linear programming bound \eqref{eq:lp} with a polynomial $f=f_0+f_1L_1+f_2L_2+f_3L_3+f_6L_6$ with rational coefficients such that $\varphi-f\geq0$ on $[-1,1)$ and $\varphi-f>\frac{45}2-e$ on $[\frac{57}{100},1)$. These two inequalities follow from sixteen polynomial identities with rational coefficients. In the repository \cite{Cert10}, the polynomial and the identities are contained in \path{LeanCode/S3N10/Separation.lean}.
\end{proof}

Hence, Step 1 holds with $c_1=\frac{57}{100}$. As in Section~\ref{sec:harmonic10}, we denote by $\Gamma(X)$ the graph on the points of a configuration $X$ whose edges are the pairs of points with inner product at most $-\frac{39}{50}$. The following lemma restricts this graph.

\begin{lemma}\label{ten:two}
Let $x,y,z\in\Sthree$ and $c\leq0$ with $\ip xy\leq c$ and $\ip xz\leq c$. Then $\ip yz\geq2c^2-1$. In particular, two points of a configuration $X$ that have a common neighbor in $\Gamma(X)$ have an inner product of at least $\frac{271}{1250}$, and $\Gamma(X)$ contains no triangle.
\end{lemma}

\begin{proof}
We have $0\leq\norm{y-2cx+z}^2=2+4c^2-4c\,(\ip xy+\ip xz)+2\ip yz\leq2-4c^2+2\ip yz$. For $c=-\frac{39}{50}$, we obtain $2c^2-1=\frac{271}{1250}>-\frac{39}{50}$.
\end{proof}

The second lemma is the classical characterization of the Petersen graph. We include its short proof.

\begin{lemma}\label{ten:petersen}
Let $\Gamma$ be a graph in which every vertex has exactly three neighbors, two adjacent vertices have no common neighbor, and two distinct vertices that are not adjacent have exactly one common neighbor. Then $\Gamma$ is isomorphic to the Petersen graph.
\end{lemma}

\begin{proof}
Let $v$ be a vertex with the neighbors $a,b,c$. No two of these three vertices are adjacent, because they have the common neighbor $v$, and $v$ is their only common neighbor. Hence, the two further neighbors $a_1,a_2$ of $a$, $b_1,b_2$ of $b$ and $c_1,c_2$ of $c$ are six distinct vertices, which are not adjacent to $v$. Since $v$ and every other vertex are adjacent or have a common neighbor, the graph has exactly these ten vertices. The vertices $a_1$ and $a_2$ are not adjacent, because they have the common neighbor $a$. The vertices $a_1$ and $b$ are not adjacent and have exactly one common neighbor, so that $a_1$ is adjacent to exactly one of $b_1,b_2$. In the same way, every one of the six vertices is adjacent to exactly one vertex of each of the two other pairs. After exchanging $b_1$ with $b_2$ and $c_1$ with $c_2$ if necessary, the vertex $a_1$ is adjacent to $b_1$ and $c_1$, and $a_2$ is adjacent to $b_2$ and $c_2$. Since $b_1$ and $c_1$ have the common neighbor $a_1$, they are not adjacent, so that $b_1$ is adjacent to $c_2$ and $b_2$ is adjacent to $c_1$. This determines the graph up to isomorphism, and the Petersen graph has the three properties of the lemma.
\end{proof}

\subsection{Step 2}

As in Section~\ref{sec:harmonic10}, the class $\cC_P$ consists of all configurations $X$ with $t_{ij}\leq\frac{57}{100}$ for all $i\neq j$ for which $\Gamma(X)$ has no edges, and the class $\cC_Q$ consists of all such configurations for which $\Gamma(X)$ is the union of two disjoint cycles of length five and in which $\ip xy\geq-\frac{17}{50}$ for all points $x$ and $y$ that belong to different cycles. All other configurations are excluded by the following statement.

\begin{proposition}\label{ten:cells}
Let $X$ be a configuration of ten points of $\Sthree$ with $t_{ij}\leq\frac{57}{100}$ for all $i\neq j$, and let $m=\min_{i\neq j}t_{ij}$. In each of the following cases, we have $E(X)>\frac{45}2$.
\begin{enumerate}
\item $m\leq-\frac{43}{50}$.
\item $m\geq-\frac{43}{50}$, and a vertex of $\Gamma(X)$ has at least three neighbors.
\item $m\geq-\frac{43}{50}$, every vertex of $\Gamma(X)$ has at most two neighbors, and $\Gamma(X)$ has an edge and is not the union of two disjoint cycles of length five.
\item $m\geq-\frac{43}{50}$, the graph $\Gamma(X)$ is the union of two disjoint cycles of length five, and $\ip xy\leq-\frac{17}{50}$ for two points $x$ and $y$ that belong to different cycles.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and uses $80$ certificates. Each certificate is a certificate as in Proposition~\ref{prop:typed} in which the slack of a triple may also depend on the types of its three pairs of points, where the type of a pair determines an interval for its inner product. The identity \eqref{eq:identity} and Lemma~\ref{pre:positivity} give the bound of Proposition~\ref{prop:typed} for these certificates without changes. In every case, the value $e$ of the certificate exceeds $\frac{45}2$, and its slacks are nonnegative for all inner products in the intervals of the pairs.

For \textup{(i)}, there are three certificates for the cases $m\leq-\frac{19}{20}$, $-\frac{19}{20}\leq m\leq-\frac9{10}$ and $-\frac9{10}\leq m\leq-\frac{43}{50}$. The two points of a pair with the inner product $m$ form one type, and the other eight points form a second type. In the first two cases, Lemma~\ref{sev:cap} with $T=\frac{57}{100}$ bounds the inner products of the points of this pair with the other points from below by $-\frac{799}{1000}$ and $-\frac{109}{125}$, respectively. For \textup{(ii)}, a point with three neighbors in $\Gamma(X)$, three of its neighbors and the other six points form three types, and the inner product of two of the three neighbors is at least $\frac{21}{100}$ by Lemma~\ref{ten:two}. For \textup{(iii)}, the graph $\Gamma(X)$ has no triangle by Lemma~\ref{ten:two}. Hence, its components are paths and cycles of length at least four, and up to isomorphism there are $75$ such graphs on ten vertices that have an edge and are not the union of two cycles of length five. There is one certificate for each of these graphs. The inner product of a pair of points lies in $[-\frac{43}{50},-\frac{39}{50}]$ if the pair is an edge, in $[\frac{21}{100},\frac{57}{100}]$ if the two points are not adjacent and have a common neighbor, and in $[-\frac{39}{50},\frac{57}{100}]$ otherwise. For \textup{(iv)}, the intervals are those of \textup{(iii)}, and the inner product of one pair of points of different cycles lies in $[-\frac{39}{50},-\frac{17}{50}]$. In the repository \cite{Cert10}, the certificates are contained in the folders \path{CellS0}, \path{CellS1}, \path{CellS2}, \path{CellK13}, \path{CellX} and in the $75$ folders \path{CellE*} of \path{Certificates/}.
\end{proof}

By Propositions~\ref{ten:sep} and~\ref{ten:cells}, every configuration $X$ with $E(X)\leq\frac{45}2$ belongs to $\cC_P$ or to $\cC_Q$. This completes Step 2.

\subsection{Step 3}

The bounds \eqref{eq:slackbound} and \eqref{eq:penaltybound} of Step 3 for the two classes are the content of the following statement.

\begin{proposition}\label{ten:penalty}
The following statements hold.
\begin{enumerate}
\item Every configuration $X\in\cC_P$ satisfies
$$
 \sum_{i<j}\big(t_{ij}+\tfrac23\big)^2\big(t_{ij}-\tfrac16\big)^2\leq100\,\Big(E(X)-\frac{45}2\Big)+\frac1{82000}.
$$
\item Let $X$ be a configuration of ten points of $\Sthree$, and let $x_1,\ldots,x_{10}$ be a labeling of its points with $t_{ij}\leq\frac{57}{100}$ for all $i\neq j$ and $t_{ij}\geq-\frac{17}{50}$ for all $i\leq5<j$. Then
$$
 \frac1{2000}\sum_{\substack{i<j\leq5\\\textnormal{or }6\leq i<j}}\big(4t_{ij}^2+2t_{ij}-1\big)^2+\frac1{100}\sum_{i\leq5<j}t_{ij}^2\leq E(X)-\frac{45}2+\frac3{25000000}.
$$
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is computer-assisted and uses two certificates as in the proof of Proposition~\ref{ten:cells}, in which all points have the same type. For \textup{(i)}, we have $e\geq\frac{45}2-\frac1{8200000}$, and the sum of the slacks is bounded from below as in \eqref{eq:penaltybound} by $\frac1{100}$ times the left-hand side of the inequality. For \textup{(ii)}, we have $e\geq\frac{45}2-\frac3{25000000}$, the pairs of points have two types according to whether $i\leq5<j$ or not, and the sum of the slacks is bounded from below by the left-hand side of the inequality. In the repository \cite{Cert10}, the certificates are contained in \path{Certificates/CellP/} and \path{Certificates/CellQ/}.
\end{proof}

The next two lemmas derive Proposition~\ref{prop:close10} with $c_2^2=\frac1{45000}$ from Proposition~\ref{ten:penalty}.

\begin{lemma}\label{ten:closeP}
Let $X\in\cC_P$ with $E(X)\leq\frac{45}2$. Then the points of $X$ have a labeling $x_1,\ldots,x_{10}$ with
$$
 \sum_{i<j}\big(t_{ij}-t_{ij}^P\big)^2\leq\frac1{45000}.
$$
\end{lemma}

\begin{proof}
We fix a labeling of the points of $X$ and write $q(t)=(t+\frac23)^2(t-\frac16)^2$. By Proposition~\ref{ten:penalty}\textup{(i)}, we have $\sum_{i<j}q(t_{ij})\leq\frac1{82000}$.

\textbf{Step 1.} We call a pair $\{i,j\}$ an \emph{edge} if $t_{ij}<-\frac14$, and we let $t_{ij}^\circ=-\frac23$ for an edge and $t_{ij}^\circ=\frac16$ for every other pair. Let $d_{ij}=t_{ij}-t_{ij}^\circ$. If $t<-\frac14$ and $q(t)\leq\frac1{82000}$, then $(t-\frac16)^2\geq\frac{25}{144}$, hence $(t+\frac23)^2\leq\frac1{10000}$, hence $(t-\frac16)^2\geq\frac{67}{100}$ and $q(t)\geq\frac{67}{100}(t+\frac23)^2$. In the same way, we obtain $q(t)\geq\frac{67}{100}(t-\frac16)^2$ if $t\geq-\frac14$ and $q(t)\leq\frac1{82000}$. It follows that
\begin{equation}\label{ten:P1}
 \sum_{i<j}d_{ij}^2\leq\frac{100}{67}\cdot\frac1{82000}=\frac1{54940},\quad\abs{d_{ij}}\leq\varepsilon=\frac{427}{100000}.
\end{equation}

\textbf{Step 2.} We show that there are exactly fifteen edges. Let $n$ denote the number of the edges, let $s=\sum_{i<j}d_{ij}$, and let $s'$ denote the sum of the numbers $d_{ij}$ over the edges. Since $\varphi$ is convex, we have $\varphi(t)\geq\frac3{10}+\frac9{50}(t+\frac23)$ and $\varphi(t)\geq\frac35+\frac{18}{25}(t-\frac16)$, and therefore
\begin{equation}\label{ten:P2}
 \frac{45}2\geq E(X)\geq27-\frac3{10}n+\frac{18}{25}s-\frac{27}{50}s',\qquad0\leq\Big\|\sum_ix_i\Big\|^2=25-\frac53n+2s.
\end{equation}
Since $\abs s\leq45\,\varepsilon$ and $\abs{s'}\leq45\,\varepsilon$, these two inequalities give $14<n<16$.

\textbf{Step 3.} For $n=15$, the two inequalities in \eqref{ten:P2} read $\frac43s\leq s'$ and $s\geq0$. Hence, \eqref{ten:P1} gives
$$
 \sum_{i<j}t_{ij}^2=\frac{15}2+\frac13s-\frac53s'+\sum_{i<j}d_{ij}^2\leq\frac{15}2+\frac1{54940}.
$$

\textbf{Step 4.} Let $G=G(X)$, let $Y$ denote the matrix with the rows $x_1,\ldots,x_{10}$, and let $B=Y^{\mathsf T}Y-\frac52I$. Then $G^2-\frac52G=YBY^{\mathsf T}$ and $\norm B^2=\tr(G^2)-25$. By the Cauchy-Schwarz inequality and Step 3, all $i,j$ satisfy
$$
 \big((G^2)_{ij}-\tfrac52G_{ij}\big)^2=\ip{x_i}{Bx_j}^2\leq\norm B^2=2\sum_{i<j}t_{ij}^2-15\leq\frac2{54940}.
$$

\textbf{Step 5.} We determine the graph of the edges. Let $G^\circ$ denote the matrix with the entries $t_{ij}^\circ$ for $i\neq j$ and with the diagonal $1$, let $n_i$ denote the number of the neighbors of $i$ in this graph, and let $n_{ij}$ denote the number of the common neighbors of $i$ and $j$, so that $n_{ii}=n_i$. Since $G^\circ=\frac56(I-A)+\frac16J$ for the adjacency matrix $A$ of the graph, we have
$$
 \big((G^\circ)^2\big)_{ij}-\frac52G^\circ_{ij}=\frac5{36}-\frac5{36}(n_i+n_j)+\frac{25}{36}\big(n_{ij}+A_{ij}-2\delta_{ij}\big).
$$
By \eqref{ten:P1}, replacing $G$ by $G^\circ$ changes the number $(G^2)_{ij}-\frac52G_{ij}$ by at most $10\,(2\varepsilon+\varepsilon^2)+\frac52\varepsilon$. Together with Step 4, it follows that the right-hand side of the last display has absolute value at most $\frac{11}{100}$. For $i=j$, the right-hand side is $\frac5{12}(n_i-3)$, so that $n_i=3$ for all $i$. For $i\neq j$, it is then $\frac{25}{36}(n_{ij}+A_{ij}-1)$, so that two adjacent vertices have no common neighbor and two distinct vertices that are not adjacent have exactly one common neighbor.

\textbf{Step 6.} By Step 5 and Lemma~\ref{ten:petersen}, we can relabel the points of $X$ such that the edges are the edges of the Petersen graph. Then $t_{ij}^\circ=t_{ij}^P$ for all $i<j$, and the claim follows from \eqref{ten:P1}.
\end{proof}

\begin{lemma}\label{ten:closeQ}
Let $X\in\cC_Q$ with $E(X)\leq\frac{45}2$. Then the points of $X$ have a labeling $x_1,\ldots,x_{10}$ with
$$
 \sum_{i<j}\big(t_{ij}-t_{ij}^Q\big)^2\leq\frac1{45000}.
$$
\end{lemma}

\begin{proof}
We label the points of $X$ such that the two cycles of $\Gamma(X)$ are $x_1,\ldots,x_5$ and $x_6,\ldots,x_{10}$ in cyclic order. Then the edges of $\Gamma(X)$ are the pairs $i<j$ with $t_{ij}^Q=c_-$. By Proposition~\ref{ten:penalty}\textup{(ii)} and $E(X)\leq\frac{45}2$, the left-hand side of the inequality of that statement is at most $\frac3{25000000}$. We claim that every pair $i<j$ of labels of the same cycle satisfies
\begin{equation}\label{ten:Q1}
 \big(4t_{ij}^2+2t_{ij}-1\big)^2\geq15\,\big(t_{ij}-t_{ij}^Q\big)^2.
\end{equation}
To prove this, we write $t=t_{ij}$ and use that $4t^2+2t-1=4(t-c_+)(t-c_-)$ and $(4t^2+2t-1)^2\leq\frac6{25000}$. If the pair is an edge of $\Gamma(X)$, then $t\leq-\frac{39}{50}$ and $t_{ij}^Q=c_-$, and \eqref{ten:Q1} follows from $(t-c_+)^2\geq1$. Otherwise, we have $t>-\frac{39}{50}$ and $t_{ij}^Q=c_+$. Then $t-c_->\frac{29}{1000}$, which gives $\abs{t-c_+}\leq\frac{134}{1000}$, hence $t-c_-\geq\frac{984}{1000}$, and \eqref{ten:Q1} follows. Since $\frac{15}{2000}=\frac3{400}\leq\frac1{100}$, we obtain $\frac3{400}\sum_{i<j}(t_{ij}-t_{ij}^Q)^2\leq\frac3{25000000}$, which implies the claim.
\end{proof}

\subsection{The local inequality}

In this section, we prove the inequality \eqref{eq:local10} with $c_4=\frac1{400}$. Let $X^*\in\{X^P,X^Q\}$ and $G^*=G(X^*)$. By Lemma~\ref{ten:configs}\textup{(ii)}, the matrices $\Pi=\frac25G^*$ and $\Pi'=I-\Pi$ are complementary orthogonal projections. We use the vectors $w_1$ and $w_2$ of Lemma~\ref{ten:configs} and the constants
$$
\begin{aligned}
 (a_1,a_2,\beta,\mu,\kappa,\varphi_3)&=\big(\tfrac{153}{250},0,\tfrac{81}{125},\tfrac{27}{1000},20,\tfrac{3888}{625}\big)&&\text{if }X^*=X^P,\\
 (a_1,a_2,\beta,\mu,\kappa,\varphi_3)&=\big(\tfrac{13}{20},\tfrac3{20},\tfrac45,\tfrac1{20},2,\tfrac{66}5\big)&&\text{if }X^*=X^Q.
\end{aligned}
$$
A direct evaluation of $\varphi'(t)=\frac12(1-t)^{-2}$ and $\varphi'''(t)=3(1-t)^{-4}$ at the numbers $-\frac23$, $\frac16$, $c_+$, $c_-$ and $0$ shows that
\begin{equation}\label{ten:lin}
 \varphi'(G^*_{ij})=\beta\,G^*_{ij}+a_1w_{1,i}w_{1,j}+a_2w_{2,i}w_{2,j},\quad\varphi'''(G^*_{ij})\leq\varphi_3,\quad i\neq j.
\end{equation}
The computer-assisted part of the local inequality is the following statement.

\begin{proposition}\label{ten:quad}
Let $X^*\in\{X^P,X^Q\}$. Then every real symmetric matrix $\Delta$ of order ten with zero diagonal satisfies
$$
\begin{aligned}
 \frac\mu2\norm\Delta^2\leq{}&\frac{a_1}5\norm{\Delta w_1}^2+\frac{a_2}5\norm{\Delta w_2}^2-\frac\beta2\tr(\Delta\Pi\Delta\Pi')\\
 &+\frac14\sum_{i\neq j}\varphi''(G^*_{ij})\,\Delta_{ij}^2+\kappa\tr(\Delta\Pi'\Delta\Pi').
\end{aligned}
$$
\end{proposition}

\begin{proof}
The proof is computer-assisted. The difference of the two sides is a quadratic form in the entries of $\Delta$. For $X^*=X^P$, its matrix has rational entries, and for $X^*=X^Q$, its matrix is of the form $M_0+\sqrt5M_1$ with rational matrices $M_0$ and $M_1$. The claim follows from the fact that three symmetric matrices of order $100$ with integer entries are positive definite, which is verified in exact arithmetic. In the repository \cite{Cert10}, the certificates are contained in \path{Certificates/Local/}.
\end{proof}

\begin{proposition}\label{ten:local}
Let $X^*\in\{X^P,X^Q\}$, let $X$ be a configuration of ten points of $\Sthree$, and let $x_1,\ldots,x_{10}$ be a labeling of its points such that $\Delta=G(X)-G(X^*)$ satisfies $\sum_{i<j}\Delta_{ij}^2\leq\frac1{45000}$. Then
$$
 E(X)\geq\frac{45}2+\frac1{200}\sum_{i<j}\Delta_{ij}^2.
$$
\end{proposition}

\begin{proof}
Let $G=G(X)$, let $Y$ denote the matrix with the rows $x_1,\ldots,x_{10}$, so that $G=YY^{\mathsf T}$, and let $r=\norm\Delta$. Then $r^2=2\sum_{i<j}\Delta_{ij}^2$, so that $r\leq\frac1{150}$ and $\abs{\Delta_{ij}}\leq\frac34r$ for all $i\neq j$.

\textbf{Step 1.} By Lemma~\ref{six:pot}, all $t_0<1$ and $\delta$ with $t_0+\delta<1$ satisfy
$$
 \varphi(t_0+\delta)-\varphi(t_0)-\varphi'(t_0)\,\delta-\frac12\varphi''(t_0)\,\delta^2=\frac{\delta^3}{2(1-t_0)^3(1-t_0-\delta)}\geq-\frac16\varphi'''(t_0)\abs\delta^3.
$$
Since $\sum_{i<j}\abs{\Delta_{ij}}^3\leq\frac38r^3$, summing over the pairs and using \eqref{ten:lin} gives
\begin{equation}\label{ten:L1}
 E(X)-\frac{45}2\geq\Lambda+\frac14\sum_{i\neq j}\varphi''(G^*_{ij})\,\Delta_{ij}^2-\frac{\varphi_3}{16}r^3,\quad\Lambda=\sum_{i<j}\varphi'(G^*_{ij})\,\Delta_{ij}.
\end{equation}

\textbf{Step 2.} We compute $\Lambda$. Let $z_k=Y^{\mathsf T}w_k\in\R^4$ for $k\in\{1,2\}$, and let $\zeta=\tr(\Pi'G)=\norm{\Pi'Y}^2$. By \eqref{ten:lin} and since the diagonal of $\Delta$ vanishes, we have $\Lambda=\frac\beta2\tr(G^*\Delta)+\frac{a_1}2\ip{w_1}{\Delta w_1}+\frac{a_2}2\ip{w_2}{\Delta w_2}$. Since $G^*=\frac52\Pi$ and $\tr G=\tr G^*=10$, we have $\tr(G^*G)=\frac52(10-\zeta)$ and $\tr(G^*G^*)=25$, and since $G^*w_k=0$, we have $\Delta w_k=Yz_k$ and $\ip{w_k}{\Delta w_k}=\norm{z_k}^2$. Hence,
\begin{equation}\label{ten:L2}
 \Lambda=\frac12\big(a_1\norm{z_1}^2+a_2\norm{z_2}^2\big)-\frac{5\beta}4\zeta.
\end{equation}

\textbf{Step 3.} We bound the terms of \eqref{ten:L2}. Let $B=Y^{\mathsf T}Y-\frac52I$. Since $\norm B^2=\tr(G^2)-25$ and $\norm\Delta^2=\tr(G^2)-2\tr(G^*G)+\tr(G^*G^*)$, we have
$$
 \norm B^2=r^2-5\zeta.
$$
In particular, $5\zeta\leq r^2$ and $\norm B\leq r$, so that $\abs{\tr(ZBZ^{\mathsf T})}\leq r\norm Z^2$ for every matrix $Z$ with four columns. For $Z=z_k^{\mathsf T}$ and for $Z=\Pi'Y$, this gives
$$
 \norm{\Delta w_k}^2=\ip{z_k}{Y^{\mathsf T}Yz_k}\leq\Big(\frac52+r\Big)\norm{z_k}^2,\qquad\Big(\frac52-r\Big)\zeta\leq\tr(\Pi'GG\Pi')=\tau_1+\tau_2,
$$
where $\tau_1=\tr(\Delta\Pi\Delta\Pi')$ and $\tau_2=\tr(\Delta\Pi'\Delta\Pi')$. Here, we used that $\Pi'G=\Pi'\Delta$. Moreover, we have $\Pi'\Delta\Pi'=(\Pi'Y)(\Pi'Y)^{\mathsf T}$ and therefore
$$
 0\leq\tau_2=\norm{\Pi'\Delta\Pi'}^2\leq\zeta^2\leq\frac{r^4}{25},\qquad0\leq\tau_1\leq r^2,\qquad\norm{\Delta w_k}^2\leq10\,r^2.
$$

\textbf{Step 4.} We conclude the proof. By Step 3, we have $\norm{z_k}^2\geq\frac25(1-\frac25r)\norm{\Delta w_k}^2$ and $\zeta\leq\frac25(1+\frac45r)(\tau_1+\tau_2)$, and \eqref{ten:L2} gives
$$
 \Lambda\geq\Big(1-\frac25r\Big)\Big(\frac{a_1}5\norm{\Delta w_1}^2+\frac{a_2}5\norm{\Delta w_2}^2\Big)-\frac\beta2\Big(1+\frac45r\Big)(\tau_1+\tau_2).
$$
We insert this bound into \eqref{ten:L1} and use Proposition~\ref{ten:quad} and the bounds of Step 3. This gives
$$
 E(X)-\frac{45}2\geq r^2\Big(\frac\mu2-\Big(\frac45(a_1+a_2)+\frac{2\beta}5+\frac{\varphi_3}{16}\Big)r-\Big(\frac\beta2\Big(1+\frac45r\Big)+\kappa\Big)\frac{r^2}{25}\Big).
$$
For $r\leq\frac1{150}$ and for both sets of constants, the factor of $r^2$ on the right-hand side is at least $\frac1{400}$. Since $r^2=2\sum_{i<j}\Delta_{ij}^2$, this proves the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sthree} for ten points}

We are prepared to complete the proof.

\begin{proof}[Proof of Theorem~\ref{thm:sthree} for $N=10$]
By Lemma~\ref{ten:configs}\textup{(i)}, it remains to show that every configuration $X$ of ten points of $\Sthree$ with $E(X)\leq\frac{45}2$ is congruent to $X^P$ or to $X^Q$. Let $X$ be such a configuration. By Propositions~\ref{ten:sep} and~\ref{ten:cells}, we have $X\in\cC_P$ or $X\in\cC_Q$. By Lemmas~\ref{ten:closeP} and~\ref{ten:closeQ}, the points of $X$ have a labeling such that $\Delta=G(X)-G(X^*)$ satisfies $\sum_{i<j}\Delta_{ij}^2\leq\frac1{45000}$ for some $X^*\in\{X^P,X^Q\}$. This is Proposition~\ref{prop:close10} with $c_2^2=\frac1{45000}$. For this labeling, Proposition~\ref{ten:local} and the inequality $E(X)\leq\frac{45}2$ show that $\Delta=0$, i.e., $G(X)=G(X^*)$. By Lemma~\ref{pre:gram}, the configuration $X$ is congruent to $X^*$.
\end{proof}

For later use in Appendix~\ref{app:riesz}, we note that the proofs of this appendix give the following lower bounds for the harmonic energy.

\begin{corollary}\label{ten:lower}
Every configuration $X$ of ten points of $\Sthree$ satisfies $E(X)\geq\frac{45}2$, with equality if and only if $X$ is congruent to $X^P$ or to $X^Q$. Moreover, every configuration $X$ with $t_{ij}\leq\frac{57}{100}$ for all $i\neq j$ that belongs neither to $\cC_P$ nor to $\cC_Q$ satisfies $E(X)>\frac{45}2$.
\end{corollary}

\section{Ten points on \texorpdfstring{$\Sthree$}{S3}: the Riesz energies}\label{app:riesz}

In this appendix, we prove Theorem~\ref{thm:riesz}. The certificates are contained in the repository \cite{CertR10}, and the Lean statement of the result is contained in the file \path{Showcase.lean} of this repository. We use the notation of Appendix~\ref{app:ten}. In particular, $\varphi(t)=(2-2t)^{-1}$ denotes the harmonic potential, $E(X)=\sum_{i<j}\varphi(t_{ij})$ denotes the harmonic energy of a configuration $X$ of ten points of $\Sthree$, and $X^P$ and $X^Q$ are the two configurations of Theorem~\ref{thm:sthree}. All statements of Appendix~\ref{app:ten} that are used here are also verified in the repository \cite{CertR10}, which contains a copy of the certificates of \cite{Cert10}.

Throughout, a finite decimal such as $.57$ or $1.005$ stands for the rational number with this decimal expansion. In the proofs, we do not write out the evaluation of explicit numerical expressions. All these evaluations are part of the verification in \cite{CertR10}.

\subsection{Notation and preliminaries}

For $X=(x_1,\ldots,x_{10})\in(\Sthree)^{10}$ with the inner products $t_{ij}$, we write
$$
\begin{gathered}
 m=\sum_ix_i,\quad S=\sum_ix_ix_i^{\mathsf T},\quad C=\Gamma_1(X)=\norm m^2,\\
 F=\Gamma_2(X)=\Big\|S-\frac52I\Big\|_F^2=\tr(S^2)-25,
\end{gathered}
$$
and, if the points of $X$ are pairwise distinct, $H=E(X)-\frac{45}2$. The two inner products of $X^P$ and the polynomial that vanishes at them are denoted by
$$
 \alpha=-\frac23,\quad\beta=\frac16,\quad g(t)=(t-\alpha)(t-\beta).
$$
Since $\norm{x_i-x_j}^{-s}=(2-2t_{ij})^{-s/2}$, the Riesz $s$-energy \eqref{eq:riesz} of $X$ is $E_s(X)=\frac1s\sum_{i<j}(2-2t_{ij})^{-s/2}$ for $s\neq0$. For $s\geq0$, we have $E_s(X)=+\infty$ if two points of $X$ coincide.

\begin{lemma}\label{rs:pairsums}
Let $X\in(\Sthree)^{10}$, let $e\in\R^4$ be a unit vector, and let $a_i=\ip e{x_i}$ and $\mu=\ip e{Se}=\sum_ia_i^2$. Then
\begin{gather}
 \sum_{i<j}t_{ij}=\frac{C-10}2,\quad\sum_{i<j}t_{ij}^2=\frac{F+15}2,\label{rs:pairsums1}\\
 \sum_{i<j}(x_i+x_j)=9m,\quad\sum_{i<j}t_{ij}\,(x_i+x_j)=(S-I)\,m,\label{rs:pairsums2}\\
 \sum_{i<j}(a_i+a_j)^2=8\mu+\ip em^2,\quad\sum_{i<j}t_{ij}a_ia_j=\frac12\big(\norm{Se}^2-\mu\big),\label{rs:pairsums3}\\
 \Big|\mu-\frac52\Big|\leq\frac12\sqrt{3F}.\label{rs:mu}
\end{gather}
\end{lemma}

\begin{proof}
The identities follow from $\sum_{i,j}t_{ij}=C$, from $\sum_{i,j}t_{ij}^2=\tr(S^2)$, from $\sum_j\ip m{x_j}x_j=Sm$ and from $\sum_ia_ix_i=Se$. For \eqref{rs:mu}, we have $\mu-\frac52=\tr\big((ee^{\mathsf T}-\frac14I)(S-\frac52I)\big)$ and $\norm{ee^{\mathsf T}-\frac14I}_F^2=\frac34$.
\end{proof}

By Lemma~\ref{ten:configs}, the configurations $X^P$ and $X^Q$ satisfy $C=F=0$. The next lemma collects the properties of divided differences that we use. For a function $f$ of class $C^n$ on an interval and for points $a_0,\ldots,a_n$ of this interval, which need not be distinct, the \emph{divided difference} of $f$ at these points is defined by
\begin{equation}\label{rs:dd}
 [a_0,\ldots,a_n]f=\int_{\Delta_n}f^{(n)}\Big(a_0+\sum_{i=1}^nu_i\,(a_i-a_0)\Big)\,du,
\end{equation}
where $\Delta_n$ denotes the set of all $u\in\R^n$ with $u_i\geq0$ and $\sum_iu_i\leq1$.

\begin{lemma}\label{rs:divdiff}
The divided difference has the following properties.
\begin{enumerate}
\item It is a continuous and symmetric function of the points $a_0,\ldots,a_n$. If $f^{(n)}\geq0$ on the convex hull of these points, then $[a_0,\ldots,a_n]f\geq0$, and if $f^{(n)}>0$ there, then $[a_0,\ldots,a_n]f>0$.
\item The polynomial $\mathcal If(x)=\sum_{k=0}^{n-1}[a_0,\ldots,a_k]f\prod_{i<k}(x-a_i)$ has degree less than $n$ and interpolates $f$ at the points $a_0,\ldots,a_{n-1}$ with their multiplicities, and every $x$ of the interval satisfies
\begin{equation}\label{rs:dd2}
 f(x)-\mathcal If(x)=\prod_{k=0}^{n-1}(x-a_k)\cdot[a_0,\ldots,a_{n-1},x]f.
\end{equation}
\item If $b$ is greater than all points $a_i$, then $[a_0,\ldots,a_n](b-x)^{-1}=\prod_{i=0}^n(b-a_i)^{-1}$. For every integer $N\geq0$, we have $[a_0,\ldots,a_n]x^N=h_{N-n}(a_0,\ldots,a_n)$, where $h_k$ denotes the sum of all monomials of degree $k$ in the points, and $h_k=0$ for $k<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are the standard properties of the Hermite-Genocchi formula \eqref{rs:dd}, see \cite{deBoor05}.
\end{proof}

\subsection{The lower bounds for the harmonic energy}

In this section, we collect the statements from the proof of Theorem~\ref{thm:sthree} for $N=10$ that are used below. The first statement refines Proposition~\ref{ten:sep}.

\begin{proposition}\label{rs:lp}
There exists a polynomial $f=f_0+f_1L_1+f_2L_2+f_3L_3+f_6L_6$ with $f_1>.313$, $2f_2>.238$, $f_3,f_6\geq0$ and $50f_0-5f(1)>\frac{45}2-\chi$ for $\chi=\frac{333}{2000}$ such that the function $\sigma=\varphi-f$ satisfies $\sigma\geq0$ on $[-1,1)$ and $\sigma\geq\chi$ on $[.57,1)$. Consequently, every configuration $X$ satisfies
\begin{equation}\label{rs:lp1}
 H>.313\,C+.238\,F-\chi+\sum_{i<j}\sigma(t_{ij}).
\end{equation}
In particular, we have $H>.313\,C+.238\,F-\frac16$, and $H>.313\,C+.238\,F$ if $t_{ij}\geq.57$ for some $i\neq j$.
\end{proposition}

\begin{proof}
The existence of $f$ is computer-assisted, and $f$ is the polynomial of the proof of Proposition~\ref{ten:sep}. In the repository \cite{CertR10}, it is contained in \path{LeanCode/S3N10/Separation.lean}. For \eqref{rs:lp1}, we write $E(X)$ as the sum of the numbers $\sigma(t_{ij})$, of the numbers $\frac12f_k\sum_{i,j}L_k(t_{ij})$ for $k\in\{1,2,3,6\}$ and of the constant $50f_0-5f(1)$. Since $L_1(t)=2t$ and $L_2(t)=4t^2-1$, we have $\sum_{i,j}L_1(t_{ij})=2C$ and $\sum_{i,j}L_2(t_{ij})=4F$, and the sums for $k\in\{3,6\}$ are nonnegative, because $L_k$ is positive definite on $\Sthree$.
\end{proof}

Next, we recall the classes of Step 2. Let $X$ be a configuration with $t_{ij}<.57$ for all $i\neq j$, and let $\Gamma(X)$ be the graph of Appendix~\ref{app:ten}, whose edges are the pairs of points with inner product at most $-.78$. We say that $X$ is of \emph{slab type} if its smallest inner product is at most $-.86$, and of \emph{ordinary type} if its smallest inner product exceeds $-.86$ and $X$ belongs neither to $\cC_P$ nor to $\cC_Q$. By Lemma~\ref{ten:two} and the proof of Proposition~\ref{ten:cells}, every configuration $X$ with $t_{ij}<.57$ for all $i\neq j$ is of slab type, of ordinary type, or belongs to $\cC_P$ or to $\cC_Q$. The following statement makes Proposition~\ref{ten:cells} quantitative.

\begin{proposition}\label{rs:margins}
Let $X$ be a configuration with $t_{ij}<.57$ for all $i\neq j$, and let $t_{\min}$ denote its smallest inner product. Then
$$
\begin{aligned}
 H&>.0122&&\text{if }t_{\min}\leq-.95,\\
 H&>.00467&&\text{if }-.95\leq t_{\min}\leq-.9,\\
 H&>.000291&&\text{if }-.9\leq t_{\min}\leq-.86,
\end{aligned}
$$
and $H>.00045$ if $X$ is of ordinary type.
\end{proposition}

\begin{proof}
The proof is computer-assisted. The numbers are lower bounds for the differences $e-\frac{45}2$ for the certificates of the proof of Proposition~\ref{ten:cells}. In the repository \cite{CertR10}, the certificates are contained in the folders \path{CellS0}, \path{CellS1}, \path{CellS2}, \path{CellK13}, \path{CellX} and \path{CellE*} of \path{Certificates/}.
\end{proof}

For the classes $\cC_P$ and $\cC_Q$, we use Proposition~\ref{ten:penalty} and Proposition~\ref{ten:local}. In the notation of this appendix, they state that every $X\in\cC_P$ satisfies
\begin{equation}\label{rs:coreP}
 \sum_{i<j}g(t_{ij})^2\leq100\,H+\frac1{82000},
\end{equation}
that every $X\in\cC_Q$ satisfies the inequality of Proposition~\ref{ten:penalty}\textup{(ii)} for a labeling in which the two cycles of $\Gamma(X)$ are $x_1,\ldots,x_5$ and $x_6,\ldots,x_{10}$, and that for $X^*\in\{X^P,X^Q\}$ and $G^*=G(X^*)$, every labeled configuration $X$ satisfies
\begin{equation}\label{rs:local}
 F\leq\norm{G(X)-G^*}_F^2,\qquad H\geq\frac1{400}\norm{G(X)-G^*}_F^2\ \text{ if }\ \norm{G(X)-G^*}_F^2\leq\frac1{22500}.
\end{equation}
Here, the first inequality is the identity $\norm B^2=r^2-5\zeta$ of the proof of Proposition~\ref{ten:local}.

\subsection{The exponents \texorpdfstring{$s>2$}{s > 2}: notation and tools}\label{rs:sec:super}

In Sections~\ref{rs:sec:super} to~\ref{rs:sec:outer}, we write $s=2p$ with $p>1$, and all configurations consist of pairwise distinct points. We use the variable $\xi=3(1+t)\in[0,6)$, which is $1$ at $t=\alpha$ and $\frac72$ at $t=\beta$, and we write $\xi_{ij}=3(1+t_{ij})$. Let
$$
 f_p(\xi)=\Big(\frac5{6-\xi}\Big)^p,\quad G_p(X)=\sum_{i<j}f_p(\xi_{ij})-15-30\cdot2^p,
$$
so that $\norm{x_i-x_j}^{-2p}=(\frac3{10})^pf_p(\xi_{ij})$ and
\begin{equation}\label{rs:Gp}
 2p\,\big(E_{2p}(X)-E_{2p}(X^P)\big)=\big(\tfrac3{10}\big)^pG_p(X).
\end{equation}
Further, we define
$$
\begin{gathered}
 L(\xi)=(\xi-1)^2\big(\xi-\tfrac72\big)^2=81\,g(t)^2,\\
 j(t)=\frac{54\,g(t)^2}{5(1-t)(23-18t)}=\frac25\cdot\frac{L(\xi)}{(6-\xi)(41-6\xi)},\\
 J=\sum_{i<j}j(t_{ij}),\quad\Gamma_0=\sum_{i<j}g(t_{ij})^2,\\
 \Delta_n=\sum_{i<j}\xi_{ij}^n-15-30\,\big(\tfrac72\big)^n,\quad n\geq0.
\end{gathered}
$$
The sums $J$ and $\Gamma_0$ are nonnegative, and each of them vanishes if and only if every $t_{ij}$ with $i\neq j$ is $\alpha$ or $\beta$. By Lemma~\ref{pre:existence}, the energy $E_{2p}$ has a minimizer. We say that a configuration $X$ is a \emph{weak competitor} at $p$ if $X$ is not congruent to $X^P$ and $G_p(X)\leq0$. By \eqref{rs:Gp}, Theorem~\ref{thm:riesz}\textup{(ii)} for $s=2p$ is equivalent to the statement that there is no weak competitor at $p$, and it follows if every minimizer of $E_{2p}$ is congruent to $X^P$.

\subsubsection{The first comparison}

For $p\geq1$, let $N_p=(p-1)p(p+1)(p+2)$ and
$$
\begin{gathered}
 D_p=p+4+(2p-4)\,2^p,\quad U_p=p+3+(p-3)\,2^p,\\
 A_p=\frac{27\,U_p}{125\,D_p},\quad B_p=\frac{9\,\big((26p-68)\,2^p+16p+68\big)}{500\,D_p},
\end{gathered}
$$
and $\Lambda_p=\frac{2^pN_p}{80D_p}(\frac58)^{p-1}$.

\begin{lemma}\label{rs:ratios}
For $p\geq1$, we have $D_p\geq1$. For $p>1$, we have $U_p>0$, $A_p>0$ and $\Lambda_p>0$. For $1<p\leq3.05$, we have
\begin{equation}\label{rs:ratios1}
 A_p<.058,\quad B_p<.156,\quad A_p<.329\,\Lambda_p,\quad B_p<1.175\,\Lambda_p.
\end{equation}
\end{lemma}

\begin{proof}
Both $D_p$ and $2^{-p}U_p$ increase with $p$, from $1$ and $0$ at $p=1$. The first two bounds in \eqref{rs:ratios1} state that two functions of the form $(a-bp)\,2^p-cp-a$, which are smallest at an end point of $[1,3.05]$, are positive. The quotients $A_p/\Lambda_p$ and $B_p/\Lambda_p$ are $(\frac85)^{p-1}$ times positive combinations of two logarithmically convex functions of $p$, whose values at $1$ and $\frac72$ bound the quotients by their limits at $p=1$. The numerical evaluations use the bounds $.693147180559<\log2<.693147180560$.
\end{proof}

Let $v(\xi)=\frac25(\xi-1)=\frac15(4+6t)$ and $f_1(\xi)=\frac5{6-\xi}=\frac{10}3\varphi(t)$. By \eqref{rs:pairsums1}, the sums of $v$, $v^2$ and $f_1$ over the pairs of a configuration are
\begin{equation}\label{rs:mixedsums}
 30+\frac35C,\quad30+\frac{24}{25}C+\frac{18}{25}F,\quad75+\frac{10}3H.
\end{equation}
Multiplication by $6-\xi$ maps the span of $1,v,v^2,f_1$ onto the polynomials of degree at most three. Hence, a function $f$ of class $C^4$ on $[0,6)$ has exactly one interpolant $\mathcal Mf$ in this span that has the value and the derivative of $f$ at $1$ and at $\frac72$, and by \eqref{rs:dd2}, the difference $f-\mathcal Mf$ is $L(\xi)/(6-\xi)$ times the divided difference of the function $\eta\mapsto(6-\eta)f(\eta)$ at the points $1,1,\frac72,\frac72,\xi$. For $f=f_p$, we denote this divided difference by
$$
 K_p(\xi)=\big[1,1,\tfrac72,\tfrac72,\xi\big]\big(\eta\mapsto5^p(6-\eta)^{1-p}\big).
$$
The next statement contains the inequality \eqref{eq:first} with $\rho_s=\frac1s(\frac3{10})^{p-1}D_p$, $\alpha_s=B_p$ and $\beta_s=A_p$.

\begin{proposition}\label{rs:first}
Let $p\geq1$. Then
\begin{equation}\label{rs:interp}
 \mathcal Mf_p=1+\frac12(p-D_p)\,v-U_pv^2+D_p\,(f_1-1),\quad f_p(\xi)-\mathcal Mf_p(\xi)=\frac{L(\xi)}{6-\xi}K_p(\xi).
\end{equation}
If $p>1$, then $K_p>0$ on $[0,6)$, and every configuration $X$ satisfies
\begin{equation}\label{rs:first1}
 \frac{2p\,\big(E_{2p}(X)-E_{2p}(X^P)\big)}{(\frac3{10})^{p-1}D_p}\geq H-A_pF-B_pC+\Lambda_pJ.
\end{equation}
\end{proposition}

\begin{proof}
The four conditions of the interpolation give the first identity in \eqref{rs:interp}, and the second identity was shown above. By \eqref{rs:dd}, the number $24K_p(\xi)$ is a mean of the fourth derivative $5^pN_p(6-\eta)^{-p-3}$ of the function $\eta\mapsto5^p(6-\eta)^{1-p}$, which is positive for $p>1$. Let $\bar m_q$ denote the corresponding mean of $(6-\eta)^{-q}$. By Lemma~\ref{rs:divdiff}\textup{(iii)} with $b=6$ and by its derivative with respect to $b$, the means $\bar m_5$ and $\bar m_6$ are explicit, and Jensen's inequality, applied separately for $p\leq2$ and for $p\geq2$, gives $\bar m_{p+3}\geq4^{1-p}\bar m_5^2/\bar m_6$. This is the inequality $\frac{L(\xi)}{6-\xi}K_p(\xi)\geq\frac{10}3D_p\Lambda_p\,j(t)$. Summing the second identity in \eqref{rs:interp} over the pairs, using \eqref{rs:mixedsums} and \eqref{rs:Gp} and dividing by $(\frac3{10})^p\frac{10}3D_p$, we obtain \eqref{rs:first1}.
\end{proof}

\begin{lemma}\label{rs:weak}
Let $1<p\leq3.05$, and let $X$ be a weak competitor at $p$. Then $X$ violates the inequality
\begin{equation}\label{rs:R}
 H+.13\,J\geq.058\,F+.156\,C,
\end{equation}
and it satisfies
\begin{equation}\label{rs:o1}
\begin{gathered}
 \max_{i<j}t_{ij}<.57,\quad H<\tfrac{26}{157},\quad.157\,C+.180\,F<\tfrac16,\\
 C<1.07,\quad F<.927,\quad J<1.28,\\
 1.66<\ip e{Se}<3.34\quad\text{for every unit vector }e\in\R^4.
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Let $X$ be a configuration that is not congruent to $X^P$ and satisfies \eqref{rs:R}, let $R$ denote the right-hand side of \eqref{rs:first1}, and let $\vartheta=\min\{1,\Lambda_p/.13\}$. By \eqref{rs:ratios1}, we have $A_p<.058\,\vartheta$ and $B_p<.156\,\vartheta$. Since $H\geq0$ by Corollary~\ref{ten:lower}, we obtain $R\geq\vartheta\,(H+.13\,J-.058\,F-.156\,C)\geq0$, with equality only if $F=C=0$ and $H+\Lambda_pJ=0$. In the case of equality, $X$ is congruent to $X^Q$ by Corollary~\ref{ten:lower}, which is impossible, because $J(X^Q)>0$. Hence, $R>0$, and $X$ is not a weak competitor by \eqref{rs:first1}.

Now let $X$ violate \eqref{rs:R}. By Proposition~\ref{rs:lp}, a pair with $t_{ij}\geq.57$ would give $H<.058\,F+.156\,C\leq.238\,F+.313\,C<H$, and in general we have $.313\,C+.238\,F-\frac16<H\leq H+.13\,J<.058\,F+.156\,C$. This implies the remaining bounds of \eqref{rs:o1}, where the last one follows from \eqref{rs:mu}.
\end{proof}

\subsubsection{The centroid}

The term with $C$ in \eqref{rs:first1} is controlled by conformal maps of the sphere. Let $e\in\R^4$ be a unit vector, let $a_i=\ip e{x_i}$ and $\mu=\ip e{Se}$, and let $\abs b<1$. The \emph{boost} $X(b)$ of a configuration $X$ consists of the points
$$
 x_i(b)=\frac{(a_i+b)\,e+(1-b^2)^{1/2}(x_i-a_ie)}{1+ba_i}.
$$
Further, let $v_e=\sum_{i<j}\varphi(t_{ij})\,(a_i+a_j)$ and $B_e=\sum_{i<j}\varphi(t_{ij})\,a_ia_j$.

\begin{proposition}\label{rs:boost}
The boost $X(b)$ is a configuration, and for $q>0$ we have
\begin{equation}\label{rs:boost1}
 \sum_{i<j}\norm{x_i(b)-x_j(b)}^{-2q}=(1-b^2)^{-q}\sum_{i<j}\norm{x_i-x_j}^{-2q}\big((1+ba_i)(1+ba_j)\big)^q.
\end{equation}
If $H<\frac{45}2+B_e$, then $v_e^2\leq4\,(\frac{45}2+B_e)\,H$.
\end{proposition}

\begin{proof}
A direct computation gives $1-\ip{x_i(b)}{x_j(b)}=\frac{(1-b^2)(1-t_{ij})}{(1+ba_i)(1+ba_j)}$ for all $i,j$, which implies the first two claims. For $q=1$, the inequality $E(X(b))\geq\frac{45}2$ of Corollary~\ref{ten:lower} and \eqref{rs:boost1} give $H+bv_e+cb^2\geq0$ for all $\abs b<1$, where $c=\frac{45}2+B_e$. If $c>H$, then letting $b\to\pm1$ gives $\abs{v_e}<2c$, and $b=-v_e/(2c)$ gives the claim.
\end{proof}

\begin{lemma}\label{rs:secant}
For $t<1$, we have $\varphi(t)=.54+.36\,t+.36\,\frac{g(t)}{1-t}$. If $t_{ij}\leq.57$ and if real numbers $r_{ij}$ satisfy $\abs{r_{ij}}\leq\abs{g(t_{ij})}/(1-t_{ij})$ for all pairs, then
\begin{equation}\label{rs:secant1}
 \Big|\sum_{i<j}r_{ij}\,(a_i+a_j)\Big|\leq\big(2.75\,(8\mu+\ip em^2)\,J\big)^{1/2},\quad\Big|\sum_{i<j}r_{ij}a_ia_j\Big|\leq\mu\,\big(\tfrac12\cdot2.75\,J\big)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
The identity is a direct computation. For $-1\leq t\leq.57$, we have $g(t)^2/(1-t)^2\leq2.75\,j(t)$, because the function $\frac{5(23-18t)}{54(1-t)}$ is increasing. The two bounds follow from the Cauchy-Schwarz inequality, from \eqref{rs:pairsums3} and from $\sum_{i<j}a_i^2a_j^2\leq\frac12\mu^2$.
\end{proof}

\begin{proposition}\label{rs:centroid}
Let $1<p\leq3.05$, and let $X$ be a weak competitor at $p$. Then every unit vector $e$ satisfies $-3.2<B_e<2.4$ and $v_e^2\leq99.6\,H$. Moreover,
\begin{equation}\label{rs:centroid1}
 C\leq12\,H+\frac5{12}J.
\end{equation}
\end{proposition}

\begin{proof}
We use the bounds \eqref{rs:o1}. By Lemma~\ref{rs:secant} and \eqref{rs:pairsums3}, we have $B_e=.27\,\ip em^2+.18\,(\norm{Se}^2-\frac52\mu)+.36\,\rho$ with $\rho=\sum_{i<j}\frac{g(t_{ij})}{1-t_{ij}}a_ia_j$, and $\abs\rho\leq\mu\,(\frac12\cdot2.75\,J)^{1/2}$ by \eqref{rs:secant1}. This gives the bounds for $B_e$, so that $H<\frac{45}2+B_e<24.9$, and Proposition~\ref{rs:boost} gives $v_e^2\leq99.6\,H$. For \eqref{rs:centroid1}, we may assume that $C>0$, and we choose $e=m/\sqrt C$. Then Lemma~\ref{rs:secant}, \eqref{rs:pairsums2} and \eqref{rs:secant1} give $\abs{v_e-.36\,(12.5+\mu)\sqrt C}\leq.36\,(2.75\,(8\mu+1.07)\,J)^{1/2}$, and therefore
$$
 .36\,(12.5+\mu)\sqrt C\leq(99.6\,H)^{1/2}+.36\,\big(2.75\,(8\mu+1.07)\,J\big)^{1/2}.
$$
By the Cauchy-Schwarz inequality, the square of the right-hand side is at most $(8.3+.36^2\cdot6.6\,(8\mu+1.07))\,(12\,H+\frac5{12}J)$, and the first factor is at most $.36^2(12.5+\mu)^2$ for $\mu<3.34$.
\end{proof}

The second tool is the equation of stationarity of a minimizer. Let
$$
 \gamma_p=5+\frac{7.5}{2^p-1},\quad M_p=\frac{p(p+1)}{2\,(2^p-1)}\Big(\frac5{3\cdot.43}\Big)^{p-1}.
$$

\begin{lemma}\label{rs:stationary}
Let $p>1$, and let $X$ be a minimizer of $E_{2p}$. Then $\sum_{i<j}(1-t_{ij})^{-p}(x_i+x_j)=0$. If $t_{ij}\leq.57$ for all pairs, $C>0$ and $e=m/\sqrt C$, then
\begin{equation}\label{rs:stationary1}
 C\,(\gamma_p+\mu)^2\leq2.75\,M_p^2\,(8\mu+C)\,J.
\end{equation}
Moreover, we have $\gamma_p>12.4$ and $M_p<1.03$ for $1<p\leq1.005$, and $\gamma_p>10.9$ and $M_p<1.33$ for $1<p\leq1.18$.
\end{lemma}

\begin{proof}
For every unit vector $e$, the function $b\mapsto E_{2p}(X(b))$ is smallest at $b=0$, and by \eqref{rs:boost1}, its derivative at $b=0$ is a positive multiple of $\ip e\Sigma$, where $\Sigma=\sum_{i<j}(1-t_{ij})^{-p}(x_i+x_j)$. Hence, $\Sigma=0$. Let $r_p(t)$ denote the error of the secant of the function $(1-t)^{-p}$ at $\alpha$ and $\beta$, divided by the slope of the secant. By \eqref{rs:pairsums2}, the equation $\Sigma=0$ reads $(\gamma_pI+S)\,m=-\sum_{i<j}r_p(t_{ij})\,(x_i+x_j)$. By \eqref{rs:dd2}, the error of the secant is $g(t)$ times the divided difference of $(1-u)^{-p}$ at $\alpha,\beta,t$. For $-1\leq t\leq.57$, the formula \eqref{rs:dd} bounds this divided difference by $\frac12p(p+1)\,.43^{1-p}$ times that of $(1-u)^{-1}$, which is $\frac{18}{25(1-t)}$ by Lemma~\ref{rs:divdiff}\textup{(iii)}. Hence, $\abs{r_p(t)}\leq M_p\abs{g(t)}/(1-t)$. Taking the inner product with $e$ and using \eqref{rs:secant1} for $r_{ij}=r_p(t_{ij})/M_p$ gives \eqref{rs:stationary1}. The bounds for $\gamma_p$ and $M_p$ follow by evaluation.
\end{proof}

\subsubsection{The mixed comparison and the power sums}

The term with $F$ in \eqref{rs:first1} is removed by a second interpolation, in which the function $\xi^7$ takes part. Let
$$
\begin{gathered}
 b_7=-\tfrac{2470885}{128},\quad V=\tfrac{825975}{64},\quad d_7=\tfrac{2473125}{64},\\
 \mathcal B(\xi)=383.4375+52.5\,\xi+.25\,\xi^2-3\,\xi^3-\xi^4,
\end{gathered}
$$
and for $p>1$ let
$$
 \lambda=\frac{U_p}V,\quad h=\frac{10}3(D_p-\lambda d_7),\quad d=\frac35\Big(\frac12(D_p-p)+\lambda b_7\Big),\quad h'=h-12\,d,
$$
and
$$
 \Phi_p(\xi)=\frac{L(\xi)\,\big((41-6\xi)\,(K_p(\xi)-\lambda\mathcal B(\xi))-\frac16d\big)}{(6-\xi)(41-6\xi)}.
$$
The following statement is the part of Lemma~\ref{lem:powersums} that concerns $X^P$. It holds for arbitrary points of $\Sthree$.

\begin{proposition}\label{rs:powers}
Let $x_1,\ldots,x_{10}\in\Sthree$, which need not be distinct, and let $n\geq7$ be an integer. Then $\Delta_n\geq0$, i.e., the sum $\sum_{i<j}(1+t_{ij})^n$ is at least its value for $X^P$.
\end{proposition}

\begin{proof}
The proof is computer-assisted for four polynomials and analytic otherwise. Let $c=\frac27$, and let $b_0,\ldots,b_3$ denote the polynomials $z^7$, $z^7(z-c)$, $z^7(z-c)^2$ and $z^7(z-c)^2(z-1)$. For each of the four functions $\eta(t)=b_r(\frac67(1+t))$, a three-point bound as in \cite[Theorem~7]{CW} with a certificate of degree $8$ shows that the sum $\sum_{i<j}\eta(t_{ij})$ is at least its value for $X^P$. In this certificate, the matrices are positive definite with rational entries, and the slack is nonnegative at all triples of inner products with a nonnegative Gram determinant. Its terms that are linear in the numbers $t_{ij}+\frac19$ and $t_{ij}^2-\frac16$ have positive coefficients and sum to nonnegative multiples of $C$ and $F$ by \eqref{rs:pairsums1}. In the repository \cite{CertR10}, these certificates are contained in \path{LeanCode/PowerLift.lean} and \path{LeanCode/MatrixChecks.lean}.

Now let $n\geq7$, and let $z=\frac27\xi$, so that $z\in\{c,1\}$ at the inner products of $X^P$. By Lemma~\ref{rs:divdiff}\textup{(ii)} for the function $f(z)=z^{n-7}$ and the points $c,c,1,1$, multiplied by $z^7$, we have
$$
 z^n=\sum_{r=0}^3d_rb_r(z)+z^7(z-c)^2(z-1)^2f_4(z),
$$
where $d_r$ is a divided difference of $f$ at $r+1$ of these points and $f_4(z)=[c,c,1,1,z]f$. By Lemma~\ref{rs:divdiff}\textup{(iii)}, we have $d_r\geq0$, and $f_4(z)\geq0$ for $z\geq0$. The last term vanishes at the inner products of $X^P$. Hence, summing over the pairs gives $\Delta_n\geq0$.
\end{proof}

\begin{proposition}\label{rs:mixed}
Let $p>1$. Every configuration $X$ satisfies
\begin{equation}\label{rs:mixed1}
 G_p(X)=\lambda\Delta_7+hH-dC+\sum_{i<j}\frac{L(\xi_{ij})}{6-\xi_{ij}}\big(K_p(\xi_{ij})-\lambda\mathcal B(\xi_{ij})\big).
\end{equation}
If $d\geq0$ and $X$ satisfies \eqref{rs:centroid1}, then
\begin{equation}\label{rs:mixed2}
 G_p(X)\geq h'H+\lambda\Delta_7+\sum_{i<j}\Phi_p(\xi_{ij})\geq h'H+\sum_{i<j}\Phi_p(\xi_{ij}).
\end{equation}
\end{proposition}

\begin{proof}
A direct computation with Lemma~\ref{rs:divdiff}\textup{(iii)} gives $\mathcal M\xi^7=1+b_7v-Vv^2+d_7(f_1-1)$ and $\xi^7-\mathcal M\xi^7=\frac{L(\xi)}{6-\xi}\mathcal B(\xi)$. We sum this identity and the second identity in \eqref{rs:interp} over the pairs and use \eqref{rs:mixedsums}. The first sum minus $\lambda$ times the second sum is \eqref{rs:mixed1}, where the sums of $v^2$ cancel because $U_p=\lambda V$. For \eqref{rs:mixed2}, we insert $-dC\geq-12\,dH-\frac5{12}dJ$ and the definition of $j$. Here, $\lambda>0$ by Lemma~\ref{rs:ratios} and $\Delta_7\geq0$ by Proposition~\ref{rs:powers}.
\end{proof}

Finally, we record a lower bound for $K_p$. Let $y=p-1$ and $(y)_k=y(y+1)\cdots(y+k-1)$. By the binomial series, we have $5^p(6-\eta)^{1-p}=5\,(\frac56)^y\sum_{k\geq0}\frac{(y)_k}{6^kk!}\eta^k$ for $\abs\eta<6$, and by \eqref{rs:dd} and Lemma~\ref{rs:divdiff}\textup{(iii)}, the divided differences of the terms of this series are nonnegative. Hence, for $\xi\in[0,6)$ and every integer $N\geq4$, we have
\begin{equation}\label{rs:Kseries}
 K_p(\xi)\geq5\,\big(\tfrac56\big)^y\sum_{k=4}^N\frac{(y)_k}{6^kk!}\,h_{k-4}\big(1,1,\tfrac72,\tfrac72,\xi\big).
\end{equation}

\subsection{The exponents \texorpdfstring{$2<s\leq2.01$}{2 < s <= 2.01}}

For a configuration $X$, we call a pair $i<j$ a \emph{far pair} if $t_{ij}<-\frac14$, and a \emph{near pair} otherwise. Let $k$ denote the number of the far pairs, let $t_{ij}^\circ=\alpha$ for a far pair and $t_{ij}^\circ=\beta$ for a near pair, and let
$$
 d_{ij}=t_{ij}-t_{ij}^\circ,\quad n=15-k,\quad Z=\sum_{i<j}d_{ij}^2,\quad S_d=\sum_{i<j}d_{ij},\quad V_d=\sum_{\textnormal{far}}d_{ij}.
$$

\begin{lemma}\label{rs:rounding}
Let $X$ be a configuration.
\begin{enumerate}
\item We have $\abs{S_d}\leq\sum_{i<j}\abs{d_{ij}}\leq\sqrt{45Z}$, and $g(t_{ij})=d_{ij}\,(d_{ij}\mp\frac56)$ for a far pair and for a near pair, respectively. If $t_{ij}<.57$, then $\abs{d_{ij}}\leq\frac5{12}$ and $g(t_{ij})^2\geq d_{ij}^2\,(\frac56-\abs{d_{ij}})^2$. Moreover,
\begin{gather}
 C=2S_d+\frac53n,\quad F=2Z+\frac23S_d-\frac{10}3V_d-\frac56n,\label{rs:roundCF}\\
 H\geq.3\,n+.72\,S_d-.54\,V_d,\quad.162\,F+.306\,C\leq H+.324\,Z+.075\,n.\label{rs:roundH}
\end{gather}
\item If the number $\sqrt F+(\frac52+2\sqrt F+\sqrt{2Z})\sqrt{2Z}$ is less than $\frac5{12}$, then $n=0$, and the points of $X$ have a labeling for which the far pairs are exactly the pairs with $t_{ij}^P=\alpha$. For this labeling, we have $\norm{G(X)-G(X^P)}_F^2=2Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Statement \textup{(i)} follows from \eqref{rs:pairsums1}, from $\beta-\alpha=\frac56$ and from the tangents of the convex function $\varphi$ at $\alpha$ and $\beta$. For \textup{(ii)}, we argue as in Steps 4 to 6 of the proof of Lemma~\ref{ten:closeP}. Let $A$ denote the adjacency matrix of the graph of the far pairs, and let $G^\circ=\frac56(I-A)+\frac16J_{10}$, where $J_{10}$ is the matrix of order ten with the entries $1$. Since $\norm{G(X)-G^\circ}_F=\sqrt{2Z}$ and $\norm{S-\frac52I}_F=\sqrt F$ and since the entries of $G(X)^2-\frac52G(X)$ are the numbers $\ip{x_i}{(S-\frac52I)x_j}$, the assumption shows that the entries of $(G^\circ)^2-\frac52G^\circ$ have absolute value less than $\frac5{12}$. As in the proof of Lemma~\ref{ten:closeP}, it follows that the graph of the far pairs satisfies the assumptions of Lemma~\ref{ten:petersen}, which gives the labeling.
\end{proof}

\begin{proposition}\label{rs:collar}
Let $1<p\leq1.005$. Then every minimizer of $E_{2p}$ is congruent to $X^P$.
\end{proposition}

\begin{proof}
Suppose that $X$ is a minimizer that is not congruent to $X^P$. Then $X$ is a weak competitor at $p$ and satisfies \eqref{rs:o1}.

\textbf{Step 1.} We show that
\begin{equation}\label{rs:collar1}
 C\leq\frac13J,\quad H+.6\,\Lambda_pJ\leq A_pF,\quad H\leq.000255\,F,\quad H<.00018.
\end{equation}
If $C>0$, then \eqref{rs:stationary1} with the constants of Lemma~\ref{rs:stationary} for $p\leq1.005$ and with \eqref{rs:o1} gives $C\leq\frac13J$. By \eqref{rs:first1} and \eqref{rs:ratios1}, we have $H+\Lambda_pJ\leq A_pF+B_pC\leq A_pF+.4\,\Lambda_pJ$. Since $U_1=0$ and $D_p\geq1$, a bound for the derivative of $U_p$ on $[1,1.005]$ gives $A_p\leq.000255$, and Proposition~\ref{rs:lp} gives $.238\,F-\frac16<H$. Together, these bounds imply \eqref{rs:collar1}.

\textbf{Step 2.} By Proposition~\ref{rs:margins} and the last bound in \eqref{rs:collar1}, the configuration $X$ belongs to $\cC_P$ or to $\cC_Q$. We show that $X\notin\cC_Q$. Suppose that $X\in\cC_Q$, and label its points as in Lemma~\ref{ten:closeQ}. As in the proof of that lemma, Proposition~\ref{ten:penalty}\textup{(ii)} shows that $r_0=\norm{G(X)-G(X^Q)}_F$ satisfies $r_0^2\leq250\,(H+\frac3{25000000})$, and \eqref{rs:local} and \eqref{rs:collar1} give $H\leq.000255\,F\leq.000255\,r_0^2$. Hence, $r_0^2<\frac1{22500}$, so that $\frac1{400}r_0^2\leq H$ by \eqref{rs:local}, and therefore $r_0=0$. Then $F=H=0$ and $J>0$, which contradicts \eqref{rs:collar1}, because $\Lambda_p>0$.

\textbf{Step 3.} Now let $X\in\cC_P$. By \eqref{rs:coreP} and $H<.00018$, the sum $\Gamma_0$ is bounded, and Lemma~\ref{rs:rounding}\textup{(i)} bounds all numbers $\abs{d_{ij}}$ and $Z$. Moreover, $C\leq\frac13J\leq\frac23\Gamma_0$, because $j\leq2g^2$ for $t<.57$. By \eqref{rs:roundCF}, we have $S_d=\frac12C-\frac56n$. If $n\geq2$, this contradicts $\abs{S_d}\leq\sqrt{45Z}$. If $n=1$, then \eqref{rs:roundCF} bounds $V_d$ from above by a negative number minus $.3\,F$, and \eqref{rs:roundH} with $H\leq.000255\,F$ bounds $F$. Since $g(t_{ij})\geq-\frac56d_{ij}$ at the fourteen far pairs, the Cauchy-Schwarz inequality gives the lower bound $\Gamma_0\geq\frac1{14}(\frac56V_d)^2$, which exceeds the upper bound $100\,H+\frac1{82000}\leq.0255\,F+\frac1{82000}$ of \eqref{rs:coreP}. If $n\leq0$, then \eqref{rs:roundH} bounds $F$ and hence $\Gamma_0$ by multiples of $Z$ plus $\frac1{82000}$, and Lemma~\ref{rs:rounding}\textup{(i)} gives $Z<.00002$ and $F<.000041$. Then $0\leq C=2S_d+\frac53n$ gives $n=0$.

\textbf{Step 4.} By Step 3, Lemma~\ref{rs:rounding}\textup{(ii)} applies, and for the labeling of that lemma we have $r_0^2=\norm{G(X)-G(X^P)}_F^2=2Z<\frac1{22500}$. As in Step 2, the inequalities $\frac1{400}r_0^2\leq H\leq.000255\,r_0^2$ give $G(X)=G(X^P)$, so that $X$ is congruent to $X^P$ by Lemma~\ref{pre:gram}. This is a contradiction.
\end{proof}

\subsection{The exponents \texorpdfstring{$2.01\leq s\leq5.4$}{2.01 <= s <= 5.4}}\label{rs:sec:middle}

In this section, we have $p=1+y$ with $.005\leq y\leq1.7$, a weak competitor is a weak competitor at $p$, and $\vartheta(y)=\min\{1,\frac75y\}$. This range is treated on each of the classes of Step 2 of Appendix~\ref{app:ten} separately, and the proof uses the certificates of these classes in more detail.

\subsubsection{The certificates of the classes}

Let $c$ be one of the $82$ cases of Propositions~\ref{ten:cells} and~\ref{ten:penalty}, i.e., one of the three cases of Proposition~\ref{ten:cells}\textup{(i)}, the case of \textup{(ii)}, one of the $75$ graphs of \textup{(iii)}, the case of \textup{(iv)}, or one of the classes $\cC_P$ and $\cC_Q$. We call $c$ a \emph{cell}, and we say that a labeled configuration $X$ \emph{lies in} $c$ if its inner products lie in the intervals of the proof of Proposition~\ref{ten:cells} or of the statement of Proposition~\ref{ten:penalty}. The $80$ cells of Proposition~\ref{ten:cells} are called \emph{ordinary}, and the $77$ ordinary cells other than those of Proposition~\ref{ten:cells}\textup{(i)} are called \emph{nonslab cells}. We denote the three cells of Proposition~\ref{ten:cells}\textup{(i)} by $\mathcal S_0,\mathcal S_1,\mathcal S_2$, in the order of the three intervals for the smallest inner product, and the cell of a graph $\gamma$ by $\mathcal E_\gamma$. The certificate of a cell $c$ assigns to every label $i$ a type $r_i$ and to every pair of labels a type $\tau_{ij}$ with an interval $I_\tau$. It consists of a number $m_c$, of polynomials $q_\tau$, which vanish for the ordinary cells, of functions $R_{ijl}$ of the inner products of three points, and of polynomials $b^r_{k\nu,\tau}$ for $0\leq k\leq8$ and for finitely many indices $\nu$, with the following property.

\begin{proposition}\label{rs:identity}
Let $c$ be a cell, and let $X$ be a labeled configuration, which need not lie in $c$. Then
\begin{equation}\label{rs:identity1}
\begin{aligned}
 H&=m_c+\sum_{i<j}q_{\tau_{ij}}(t_{ij})+\sum_{i<j<l}R_{ijl}+\sum_i\mathfrak S_i,\\
 \mathfrak S_i&=\sum_{k,\nu}\Big\|\sum_{j\neq i}b^{r_i}_{k\nu,\tau_{ij}}(t_{ij})\,Y_k(x_j-t_{ij}x_i)\Big\|^2,
\end{aligned}
\end{equation}
where $Y_k$ is a map from the orthogonal complement of $x_i$ to $\R^{2k+1}$ whose coordinates are homogeneous polynomials of degree $k$ such that $\ip{Y_k(u)}{Y_k(u')}=\norm u^k\norm{u'}^kP_k(\ip u{u'}/(\norm u\norm{u'}))$ for the Legendre polynomial $P_k$. If $t_{ij}\in I_{\tau_{ij}}$ for all pairs, then $R_{ijl}\geq0$ for all triples.
\end{proposition}

\begin{proof}
The identity \eqref{rs:identity1} is the identity \eqref{eq:identity} for the certificate of $c$, in which the sum of the kernels is written as a sum of squares as in the proof of Lemma~\ref{pre:positivity}, by the addition theorem for the Legendre polynomials. The nonnegativity of the functions $R_{ijl}$ is computer-assisted and is part of the proofs of Propositions~\ref{ten:cells} and~\ref{ten:penalty}. In the repository \cite{CertR10}, the certificates are contained in \path{Certificates/}.
\end{proof}

For an ordinary cell $c$, we have $m_c>0$, and the numbers of Proposition~\ref{rs:margins} are lower bounds for $m_{\mathcal S_0}$, $m_{\mathcal S_1}$, $m_{\mathcal S_2}$ and for the smallest number $m_0$ of the nonslab cells, which belongs to the graph of five disjoint edges. The terms with $k=0$ in \eqref{rs:identity1}, for which $Y_0=1$, give the following bound. For a type $r$ with $n_r$ labels and an index $\nu$, let $b_{r\nu\tau}=b^r_{0\nu,\tau}$ and $Y_{r\nu}=\sum_{i:r_i=r}\sum_{l\neq i}b_{r\nu,\tau_{il}}(t_{il})$. Then every labeled configuration $X$ in an ordinary cell $c$ satisfies
\begin{equation}\label{rs:retained}
 H\geq m_c+\sum_{i<k<l}R_{ikl}+\sum_{(r,\nu)}\frac{Y_{r\nu}^2}{n_r}
\end{equation}
for every set of pairs $(r,\nu)$, by the Cauchy-Schwarz inequality for the $n_r$ labels of the type $r$.

\subsubsection{The normalized inequality}

With the numbers $\lambda$, $d$, $h'$ and the function $\Phi_p$ of Section~\ref{rs:sec:super}, we define
$$
 \psi_p(t)=\frac{\Phi_p(\xi)}{h'},\quad\xi=3(1+t).
$$
All inequalities for the function $\psi_p$ in this section are inequalities between explicit functions of the two variables $y$ and $\xi$. They are verified as follows. The numbers $2^p$ and $(\frac56)^y$ are replaced by Taylor polynomials with explicit error bounds, and $K_p$ is replaced by its lower bound \eqref{rs:Kseries} with $N=36$ or $N=40$. This reduces the inequality to the positivity of polynomials in $y$ and $\xi$ on rectangles, which is verified by subdivision and by the positivity of Bernstein coefficients in exact arithmetic. We call such a verification a \emph{scalar test}. In the repository \cite{CertR10}, all scalar tests are contained in \path{LeanCode/RieszProof/}.

\begin{lemma}\label{rs:normalized}
We have $d>0$, $h'>0$ and $\lambda\geq\frac{\vartheta(y)}{300000}h'$. Consequently, every weak competitor satisfies
\begin{equation}\label{rs:normalized1}
 H+\frac{\vartheta(y)}{300000}\Delta_7+\sum_{i<j}\psi_p(t_{ij})\leq0,\quad\text{and hence}\quad H+\sum_{i<j}\psi_p(t_{ij})\leq0.
\end{equation}
\end{lemma}

\begin{proof}
The three inequalities are verified by scalar tests. For \eqref{rs:normalized1}, we divide \eqref{rs:mixed2}, which holds by \eqref{rs:centroid1}, by $h'$ and use that $G_p(X)\leq0$ and $\Delta_7\geq0$.
\end{proof}

\subsubsection{The classes \texorpdfstring{$\cC_P$}{CP} and \texorpdfstring{$\cC_Q$}{CQ}}

\begin{proposition}\label{rs:cores}
The following statements hold.
\begin{enumerate}
\item We have $\psi_p\geq-.0096\,g^2$ for $.66\leq\xi\leq4.71$. With the penalties $q_=(t)=\frac1{2000}(4t^2+2t-1)^2$ and $q_{\neq}(t)=\frac1{100}t^2$ of Proposition~\ref{ten:penalty}\textup{(ii)}, we have $q_=+\psi_p\geq-.00042\,y$ for $.42\leq\xi\leq.66$, $q_=+\psi_p\geq.00033\,y$ for $3.6504\leq\xi\leq4.71$, and $q_{\neq}+\psi_p\geq.000055\,y$ for $1.98\leq\xi\leq4.71$. Moreover, with $\Pi'=I-\frac25G(X^P)$, every real symmetric matrix $\delta$ of order ten with zero diagonal satisfies
\begin{equation}\label{rs:tangent}
 \frac4{25}\norm\delta_F^2\leq\sum_{i<j:\,t_{ij}^P=\beta}\delta_{ij}^2+10\tr(\delta\Pi'\delta\Pi').
\end{equation}
\item No weak competitor belongs to $\cC_P$ or to $\cC_Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
Statement \textup{(i)} is computer-assisted. The inequalities for $\psi_p$ are scalar tests, and \eqref{rs:tangent} states that a symmetric matrix with rational entries is positive semidefinite.

For \textup{(ii)}, let $X\in\cC_P$ be a weak competitor, so that $.66\leq\xi_{ij}<4.71$. By Lemma~\ref{rs:weak}, we have $H<\frac{26}{157}$ and $H<.058\,F+.156\,C$. By \eqref{rs:normalized1}, \textup{(i)} and \eqref{rs:coreP}, we have $0\geq H-.0096\,\Gamma_0\geq.0004\,\Gamma_0-\frac1{8200000}$, so that $\Gamma_0<.0004$. In the notation of Lemma~\ref{rs:rounding}, this gives $\abs{d_{ij}}<.026$ for all pairs and bounds $Z$ and $\sum_{i<j}\abs{d_{ij}}$. Then $C\geq0$ and \eqref{rs:roundCF} give $n\geq0$, and \eqref{rs:roundH} and $H<\frac{26}{157}$ give $n=0$. Now \eqref{rs:roundH} and $H<.058\,F+.156\,C$ bound $F$ by a multiple of $Z$, and Lemma~\ref{rs:rounding}\textup{(ii)} gives a labeling with $\delta=G(X)-G(X^P)$, $\delta_{ij}=d_{ij}$ and $\norm\delta_F^2=2Z$. As in the proof of Proposition~\ref{ten:local}, the matrix $\Pi'\delta\Pi'$ is positive semidefinite with a trace $\zeta\leq\frac15\norm\delta_F^2$, so that $\tr(\delta\Pi'\delta\Pi')\leq\zeta^2$, and \eqref{rs:tangent} gives $Z_\beta\geq.302\,Z$ for the sum $Z_\beta$ of the numbers $d_{ij}^2$ over the pairs with $t_{ij}^P=\beta$. Finally, quadratic lower bounds for $\varphi(\beta+z)$ and $\varphi(\alpha+z)$ for $\abs z\leq.026$ and \eqref{rs:roundCF} give $H\geq.306\,C+.162\,F+.724\,Z_\beta-.218\,Z\geq.306\,C+.162\,F$, which is a contradiction.

Now let $X\in\cC_Q$ be a weak competitor, labeled as in Lemma~\ref{ten:closeQ}. Then all $\xi_{ij}<4.71$. The ten edges of $\Gamma(X)$ have $.42<\xi_{ij}\leq.66$, the ten other pairs of the same cycle have a common neighbor in $\Gamma(X)$, so that $\xi_{ij}\geq3.6504$ by Lemma~\ref{ten:two}, and the $25$ other pairs have $\xi_{ij}\geq1.98$. Hence, \textup{(i)} and Proposition~\ref{ten:penalty}\textup{(ii)} give $H+\sum_{i<j}\psi_p(t_{ij})\geq.000475\,y-\frac3{25000000}>0$, which contradicts \eqref{rs:normalized1}.
\end{proof}

\subsubsection{The ordinary cells}

By Lemma~\ref{rs:weak} and Proposition~\ref{rs:cores}, the points of every weak competitor have a labeling that lies in an ordinary cell. Let $b_*=\frac1{45}(15+30\,(\frac72)^7)$ and $\ell(\xi)=\frac1{62500}\xi^6-.0106$, and for $\theta\in\R$ let
$$
 \omega_\theta(t)=\theta\Big(\frac1{300000}(\xi^7-b_*)+\ell(\xi)\,g(t)^2\Big),\quad T_\theta(X)=H+\sum_{i<j}\omega_\theta(t_{ij}).
$$
Here, $\sum_{i<j}(\xi_{ij}^7-b_*)=\Delta_7$. Let $\theta(y)=\frac54y-.3\,y^2$ for $y\leq.8$ and $\theta(y)=.88$ for $y>.8$.

\begin{proposition}\label{rs:target}
The following statements hold.
\begin{enumerate}
\item Let $\epsilon=.0059\,y/(1+4.5\,y)$ for $y\leq.2$ and $\epsilon=.00065$ for $y>.2$. Then $\psi_p+\epsilon t^2>0$ for $.42\leq\xi\leq4.71$, $\psi_p+\epsilon t^2>7.964\,\epsilon-.00045$ for $4.455\leq\xi\leq4.71$, and $\psi_p\geq\theta(y)\,\ell(\xi)\,g^2$ for $.42\leq\xi\leq4.455$.
\item Every weak competitor $X$ in a nonslab cell satisfies $t_{ij}<.485$ for all pairs and $T_{.88}(X)\leq0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Statement \textup{(i)} consists of scalar tests. For \textup{(ii)}, we have $.42\leq\xi_{ij}<4.71$ and $H>.00045$ by Proposition~\ref{rs:margins}, and $\sum_{i<j}t_{ij}^2=\frac12(15+F)<7.964$ by \eqref{rs:pairsums1} and \eqref{rs:o1}. Hence, a pair with $\xi_{kl}\geq4.455$ would give $\sum_{i<j}\psi_p(t_{ij})>-.00045$ by \textup{(i)}, which contradicts \eqref{rs:normalized1}. Next, we have $0<\theta(y)\leq\min\{.88,\vartheta(y)\}$, so that \eqref{rs:normalized1}, $\Delta_7\geq0$ and \textup{(i)} give $T_{\theta(y)}(X)\leq0$. Since $T_\theta$ is affine in $\theta$ and $T_0=H\geq0$, we also have $T_{.88}(X)\leq0$.
\end{proof}

In an ordinary cell $c$, let $N_\tau$ denote the number of the pairs $i<k$ of the type $\tau$, and let $d_{\tau r}$ denote the number of the points of such a pair that have the type $r$. Let $h_0=\varphi-\frac12$, and let $s_1,\ldots,s_7$ denote the functions
$$
 2t+\tfrac29,\quad2t^2-\tfrac13,\quad12\,h_0+\tfrac5{12}j-s_1,\quad2t^3-t+\tfrac19,\quad\xi^7/b_*-1,\quad.65\,j-s_1,\quad\tfrac{.001695}{45}-h_0.
$$
Their sums $M_\nu$ over the pairs of a configuration are $C$, $F$, $12H+\frac5{12}J-C$, $\frac18\sum_{i,k}L_3(t_{ik})$, $\Delta_7/b_*$, $.65\,J-C$ and $.001695-H$, and a weak competitor has $M_1,\ldots,M_5\geq0$ by the positive definiteness of $L_3$, by \eqref{rs:centroid1} and by Proposition~\ref{rs:powers}. For numbers $a>0$, $\delta$, $\mu_\nu\geq0$, $c_\tau$ and $z_{r\nu}$, let
$$
 \kappa_\tau=(1-a)\,h_0+\sum_{r,\nu}z_{r\nu}d_{\tau r}b_{r\nu\tau}-\sum_\nu\mu_\nu s_\nu,
$$
and let the \emph{balance} be the number $a\,(m_c+\delta)-\sum_{r,\nu}n_rz_{r\nu}^2/(4a)+\sum_\tau N_\tau c_\tau$. A \emph{window certificate} of $c$ on an interval $[y_0,y_1]$ with $.005\leq y_0<y_1\leq1.7$ consists of such rational numbers with $a\leq1$, $\delta\geq0$, $\mu_5=\mu_6=\mu_7=0$ and with a positive balance, of a function $\rho$ that is either the constant $1$ or the function $y/y_1$, and of a rational number $\varsigma$ with $300000\,\varsigma\leq\vartheta(y_0)$, or $300000\,\varsigma\leq\vartheta(y_1)$ if $\rho=y/y_1$, such that scalar tests prove for every type $\tau$ of pairs the inequality
\begin{equation}\label{rs:window}
 \rho^{-1}\psi_p+\kappa_\tau+\varsigma\,(\xi^7-b_*)>c_\tau,\quad y_0\leq y\leq y_1,\quad t\in I_\tau,\quad t\leq.485.
\end{equation}

\begin{lemma}\label{rs:pricing}
Let $X$ be a labeled configuration in an ordinary cell $c$ with $\sum_{i<k<l}R_{ikl}\geq\delta$.
\begin{enumerate}
\item Let $M_\nu\geq0$ whenever $\mu_\nu>0$, and let $f$ be a function with $\kappa_\tau(t_{ik})+f(t_{ik})\geq c_\tau$ for every pair $i<k$ of the type $\tau$. Then $H+\sum_{i<k}f(t_{ik})$ is at least the balance.
\item If $c$ has a window certificate with this $\delta$ on an interval that contains $y$, and if $t_{ik}\leq.485$ for all pairs, then $X$ is not a weak competitor.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, we multiply \eqref{rs:retained} by $a$, use $aY_{r\nu}^2/n_r\geq z_{r\nu}Y_{r\nu}-n_rz_{r\nu}^2/(4a)$ and add $(1-a)H$. In the result, the number $(1-a)H+\sum_{r,\nu}z_{r\nu}Y_{r\nu}$ is the sum of the numbers $\kappa_{\tau_{ik}}(t_{ik})$ over the pairs plus $\sum_\nu\mu_\nu M_\nu$. For \textup{(ii)}, a weak competitor has $M_1,\ldots,M_4\geq0$, and we have $0<\rho\leq1$ and $300000\,\rho\varsigma\leq\vartheta(y)$, because $\vartheta(y)$ is increasing and $\vartheta(y)/y$ is decreasing. Hence, \textup{(i)} and \eqref{rs:window} give $H+\varsigma\Delta_7+\rho^{-1}\sum_{i<k}\psi_p(t_{ik})>0$. Multiplying by $\rho$ and using $H\geq0$ and $\Delta_7\geq0$, we obtain a contradiction to \eqref{rs:normalized1}.
\end{proof}

The next two statements exclude the nonslab cells. In their computer-assisted parts, the cells are referred to by their graphs, and we write $P_k$ for a path with $k$ vertices.

\begin{proposition}\label{rs:lower}
Let $y\leq.18$.
\begin{enumerate}
\item For $0\leq\xi\leq4.71$, we have $\psi_p\geq-.0213\,y\,g^2/(1-t)$ and $\psi_p\geq\theta(y)\,\ell(\xi)\,g^2$. Exactly $65$ of the $80$ ordinary cells satisfy $m_c>\frac{639}{377090}$. The other $15$ cells are $\mathcal S_2$, the cell of the graph $P_5\cup P_2$ and $13$ other nonslab cells. Each of these $15$ cells has numbers $0<a\leq1$, $\mu_1,\ldots,\mu_7\geq0$, $z_{r\nu}$ and $c_\tau$ with a positive balance for $\delta=0$ such that $\kappa_\tau+\omega_\theta\geq c_\tau$ on $I_\tau$ for every type $\tau$ of pairs, where $\theta=.14$ for the cell of $P_5\cup P_2$ and $\theta=.216$ otherwise.
\item Let $X$ be a minimizer of $E_{2p}$ that is not congruent to $X^P$. Then $C\leq.65\,J$ and $H\leq\frac{639}{377090}$, and no labeling of the points of $X$ lies in an ordinary cell.
\end{enumerate}
\end{proposition}

\begin{proof}
Statement \textup{(i)} is computer-assisted, by scalar tests and by the comparison of rational numbers. For \textup{(ii)}, the configuration $X$ is a weak competitor, and \eqref{rs:first1} gives $H+\Lambda_pJ\leq A_pF+B_pC$, where $A_p<.05\,y$, $\Lambda_p>.13\,y$ and $B_p<1.175\,\Lambda_p$. By \eqref{rs:stationary1} with the constants of Lemma~\ref{rs:stationary} for $p\leq1.18$ and with $\mu<3.34$, we have $C<.667\,J$. Hence, $H\leq A_pF$, which bounds $F$ by Proposition~\ref{rs:lp} and then $\mu$ by \eqref{rs:mu}, and \eqref{rs:stationary1} gives $C\leq.65\,J$. Let $W=\sum_{i<j}g(t_{ij})^2/(1-t_{ij})$. Then $H\leq A_pF-.236\,\Lambda_pJ\leq y\,(.05\,F-.008\,W)$, because $J\geq\frac{54}{205}W$, and $H\leq.0213\,y\,W$ by \eqref{rs:normalized1} and \textup{(i)}. Summing the identity $\frac{625}{81}h_0=2t^3+4t^2+\frac{73}{18}t+\frac{2g^2}{1-t}-\frac2{81}$ over the pairs gives $F\leq\frac{625}{162}H-W+\frac{25}{36}$, because $\sum_{i,k}t_{ik}^3\geq0$. Eliminating $F$ and $W$ from these three inequalities gives $H\leq\frac{639}{377090}$.

It follows that $M_1,\ldots,M_7\geq0$, and by \eqref{rs:retained} a cell that contains a labeling of $X$ is one of the $15$ cells of \textup{(i)}. As in the proof of Proposition~\ref{rs:target}, \textup{(i)} gives $T_{\theta(y)}(X)\leq0$, and hence $T_\theta(X)\leq0$ for $\theta=.216>\theta(.18)$, and for $\theta=.14>\theta(.10)$ if $y\leq.10$. On the other hand, Lemma~\ref{rs:pricing}\textup{(i)} with $\delta=0$ and $f=\omega_\theta$ gives $T_\theta(X)>0$ for the number $\theta$ of the cell. For the cell of $P_5\cup P_2$ and $y\geq.10$, Lemma~\ref{rs:pricing}\textup{(ii)} applies by Proposition~\ref{rs:target}\textup{(ii)}, with the window certificate on $[.10,.20]$ of Proposition~\ref{rs:ordinary}\textup{(i)} below.
\end{proof}

\begin{proposition}\label{rs:ordinary}
The following statements hold.
\begin{enumerate}
\item Let $\varpi=\frac1{50}h_0+\omega_{.88}-\sum_\nu\mu_\nu s_\nu$ with $\mu_6=\mu_7=0$ and
$$
 10^7\,(\mu_1,\ldots,\mu_5)=(4775,0,37504,10929,114578).
$$ On each of the intervals $[-.86,-.78]$, $[-.86,.485]$, $[-.78,-.34]$, $[-.78,.485]$ and $[.21,.485]$, the function $\varpi$ is bounded from below by an explicit rational number, and for a pair $i<k$ of a nonslab cell $c$, one of these intervals contains all $t\leq.485$ of the interval of the pair. Let $\varpi_{ik}$ denote the lower bound for this interval. The number $\frac{49}{50}m_c+\sum_{i<k}\varpi_{ik}$ is positive for exactly $46$ of the $77$ nonslab cells. Of the other $31$ cells, $28$ have window certificates with $\delta=0$ on intervals that cover $[.18,1.7]$. The cell of $P_5\cup P_2$ has seven window certificates with $\delta=0$ on the intervals between consecutive numbers of $.10,.20,.30,.40,.50,.70,1,1.7$. The cell of $P_3\cup P_2\cup P_2$ has four window certificates with $\delta=.0015$ on intervals that cover $[.18,1.7]$, and every labeled configuration in this cell with $t_{ik}\leq.485$ for all pairs satisfies $\sum_{i<k<l}R_{ikl}\geq.0015$. The last cell is the cell of five disjoint edges.
\item For $y\geq.18$, no weak competitor lies in a nonslab cell other than the cell of five disjoint edges.
\end{enumerate}
\end{proposition}

\begin{proof}
Statement \textup{(i)} is computer-assisted. For \textup{(ii)}, let $X$ be a weak competitor in a nonslab cell $c$. By Proposition~\ref{rs:target}\textup{(ii)}, we have $t_{ik}<.485$ for all pairs and $T_{.88}(X)\leq0$. For the $46$ cells, however, \textup{(i)} and Proposition~\ref{rs:margins} give $T_{.88}(X)=\frac{49}{50}H+\sum_{i<k}\varpi(t_{ik})+\sum_\nu\mu_\nu M_\nu>0$. For the other $30$ cells, Lemma~\ref{rs:pricing}\textup{(ii)} applies.
\end{proof}

\begin{proposition}\label{rs:slabs}
The following statements hold.
\begin{enumerate}
\item For $0\leq\xi\leq4.71$, we have $\psi_p>-.00152\,t^2$. For $y\geq.14$, we have $\psi_p>-k_0t^2$ for $.30\leq\xi\leq4.71$ and $\psi_p>k_1$ for $4.455\leq\xi\leq4.71$, where $(k_0,k_1)=(.004\,y,.033\,y)$ if $y\leq.30$ and $(k_0,k_1)=(.00152,.0122)$ otherwise. There exist explicit polynomials $a'$, $e'$, $c'$ of degree four in $y$ with $0<a'<1$ and $e'<0<c'$ such that
\begin{equation}\label{rs:slab1}
 \psi_p+a'h_0+e'\,(\xi^7-b_*)-c's_1+(1-a')\,\frac{.00466}{45}>0,\quad-.95\leq t\leq.57.
\end{equation}
Let $X$ be a labeled configuration in $\mathcal S_2$ with $t_{ij}\leq.485$ for all pairs, in which $(1,2)$ is the pair with the smallest inner product. Then $R_{12l}\geq\frac1{25000}$ for $l\geq3$, and $R_{ajl}\geq\frac1{40000}\det G_{ajl}$ for $a\leq2$ and $3\leq j<l$, where $G_{ajl}$ denotes the Gram matrix of $x_a,x_j,x_l$. Five window certificates of $\mathcal S_2$ with $\rho=1$ and $\delta=.00094$ cover $[.14,1.7]$.
\item For $y\geq.18$, no weak competitor lies in one of the cells $\mathcal S_0,\mathcal S_1,\mathcal S_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Statement \textup{(i)} is computer-assisted. For \textup{(ii)}, let $X$ be such a weak competitor. By \eqref{rs:o1}, we have $t_{ij}<.57$ and $\sum_{i<j}t_{ij}^2<7.964$, and all $t_{ij}$ are at least $-.95$ in $\mathcal S_1$ and at least $-.9$ in $\mathcal S_2$. In $\mathcal S_0$, \eqref{rs:normalized1} and \textup{(i)} give $H<.00152\cdot7.964<.0122$, which contradicts Proposition~\ref{rs:margins}. In $\mathcal S_1$, the sum of \eqref{rs:slab1} over the pairs is $H+\sum_{i<j}\psi_p(t_{ij})>(1-a')\,(H-.00466)-e'\Delta_7+c'C\geq0$, because $H>.00467$. In $\mathcal S_2$, a pair with $t_{kl}\geq.485$ would give $\sum_{i<j}\psi_p(t_{ij})>k_1-k_0\sum_{i<j}t_{ij}^2>0$, because $k_1>7.964\,k_0$. The last two conclusions contradict \eqref{rs:normalized1}. Hence, we are in $\mathcal S_2$ and $t_{ij}<.485$ for all pairs. For $a\in\{1,2\}$, the sum of the numbers $\det G_{ajl}$ over $3\leq j<l$ exceeds $12.4$, by \eqref{rs:pairsums3}, \eqref{rs:o1} and $t_{12}\leq-.86$. Hence, \textup{(i)} gives $\sum_{i<j<l}R_{ijl}>\frac8{25000}+\frac{2\cdot12.4}{40000}=.00094$, and Lemma~\ref{rs:pricing}\textup{(ii)} applies.
\end{proof}

In the cell of five disjoint edges, which has the smallest number $m_0$, also the terms with $1\leq k\leq3$ of \eqref{rs:identity1} are used.

\begin{proposition}\label{rs:matching}
For $y\geq.18$, no weak competitor lies in the cell of five disjoint edges.
\end{proposition}

\begin{proof}
The proof is computer-assisted. Let $X$ be a labeled configuration in this cell, and let $i'$ denote the label that is joined to $i$ by an edge. The certificate of the cell has one type of points and two types of pairs. For an edge $\{i,i'\}$ and a third label $j$, the function $R_{ii'j}$ is the same function $R_*(z,u,v)$ of $z=t_{ii'}$, $u=t_{ij}$ and $v=t_{i'j}$ for all $40$ such triples. By the Cauchy-Schwarz inequality for the terms of \eqref{rs:identity1} with $k\leq3$ and the vectors $Y_k(x_{i'}-zx_i)$, whose squared norms are $(1-z^2)^k$, there exist a number $\eta\in(0,1)$ and an explicit function $A(z,u,v)$ such that $\eta\sum_i\mathfrak S_i$ is at least the sum of $A$ over the $40$ triples. With an explicit function $q$ of one variable for which $T_{.88}(X)\geq\eta H+\sum_{i<j}q(t_{ij})$ holds whenever $M_3\geq0$ and $\Delta_7\geq0$, a scalar test in three variables shows that
$$
 \frac1{40}\eta\,m_0+\eta R_*(z,u,v)+A(z,u,v)+\frac18q(z)+\frac12\big(q(u)+q(v)\big)>0
$$
for $z\in[-.86,-.78]$ and $u,v\in[-.78,.485]$. Since an edge lies in eight of the $40$ triples and every other pair lies in two of them, summing this inequality over the triples and using \eqref{rs:identity1} gives $T_{.88}(X)>0$ for every labeled configuration $X$ in the cell with $t_{ij}<.485$ for all pairs, $M_3\geq0$ and $\Delta_7\geq0$. By Proposition~\ref{rs:target}\textup{(ii)}, a weak competitor in the cell satisfies these assumptions and $T_{.88}(X)\leq0$, which is a contradiction. In the repository \cite{CertR10}, the scalar test is contained in \path{LeanCode/RieszProof/}.
\end{proof}

\begin{proposition}\label{rs:middle}
Let $1.005\leq p\leq2.70$. Then every minimizer of $E_{2p}$ is congruent to $X^P$.
\end{proposition}

\begin{proof}
Suppose that $X$ is a minimizer that is not congruent to $X^P$. Then $X$ is a weak competitor, and by Lemma~\ref{rs:weak} and Proposition~\ref{rs:cores}, its points have a labeling that lies in an ordinary cell. This contradicts Proposition~\ref{rs:lower}\textup{(ii)} if $y\leq.18$, and Propositions~\ref{rs:ordinary}, \ref{rs:slabs} and~\ref{rs:matching} if $y\geq.18$.
\end{proof}

\subsection{The exponents \texorpdfstring{$s\geq5.4$}{s >= 5.4}}\label{rs:sec:outer}

For $p>1$, let $\Psi_p=K_p-\lambda\mathcal B$ and $\pi_p(\xi)=\frac52(41-6\xi)\,\Psi_p(\xi)$ on $[0,6)$. By the definition of $j$, the identity \eqref{rs:mixed1} reads
\begin{equation}\label{rs:outer1}
 G_p(X)=\lambda\Delta_7+hH-dC+\sum_{i<j}\pi_p(\xi_{ij})\,j(t_{ij}),
\end{equation}
and $\lambda\Delta_7\geq0$ by Proposition~\ref{rs:powers}. By \eqref{rs:interp}, the number $K_p'(0)$ is explicit in $p$, $2^p$ and $(\frac56)^p$. Since $K_p''\geq0$ by \eqref{rs:dd}, since $\mathcal B'<53$ on $[0,6)$ and since $\lambda>0$, the number $\varsigma_p=K_p'(0)-53\lambda$ satisfies
\begin{equation}\label{rs:outer2}
 \Psi_p(\xi)-\Psi_p(\eta)\geq\varsigma_p\,(\xi-\eta),\quad0\leq\eta\leq\xi<6.
\end{equation}

\begin{lemma}\label{rs:outersecant}
Let $X$ be a configuration with $C>0$, let $e=m/\sqrt C$, and let $a_i$, $\mu$ and $v_e$ be defined as in Proposition~\ref{rs:boost}. Let $b_{ij}=a_i+a_j$, $k(t)=\frac{115-90t}{54(1-t)}$ and $Y_e=\sum_{i<j}\frac{g(t_{ij})}{1-t_{ij}}b_{ij}$. Then all positive numbers $T_{ij}$ satisfy
\begin{equation}\label{rs:outer3}
 v_e=.36\,(12.5+\mu)\sqrt C+.36\,Y_e,\quad Y_e^2\leq\Big(\sum_{i<j}T_{ij}\,j(t_{ij})\Big)\Big(\sum_{i<j}\frac{k(t_{ij})\,b_{ij}^2}{T_{ij}}\Big).
\end{equation}
Moreover, we have $\sum_{i<j}b_{ij}^2=8\mu+C$ and $b_{ij}^2\leq\frac23\xi_{ij}$, and $k(t)<2$ for $t\leq-.65$ and $k(t)<2.75$ for $t\leq.57$.
\end{lemma}

\begin{proof}
We sum the identity of Lemma~\ref{rs:secant} with the weights $b_{ij}$ and use \eqref{rs:pairsums2}, \eqref{rs:pairsums3}, the identity $g^2/(1-t)^2=kj$, the Cauchy-Schwarz inequality, the bound $b_{ij}^2\leq\norm{x_i+x_j}^2$ and the fact that $k$ is increasing.
\end{proof}

\subsubsection{The exponents \texorpdfstring{$5.4\leq s\leq6.1$}{5.4 <= s <= 6.1}}

Let $(z_1,\ldots,z_4)=(.34,.42,.66,1.05)$, $z_0=0$ and $z_5=6$, and let $(T_1,\ldots,T_5)=(.03,.06,.12,.33,.70)$. Let $T(\xi)=T_i$ for $z_{i-1}\leq\xi<z_i$, let $T^\circ=T$ on $[.30,6)$ and $T^\circ=-.14$ on $[0,.30)$, and let $J_T=\sum_{i<j}T(\xi_{ij})\,j(t_{ij})$.

\begin{lemma}\label{rs:shellcomp}
Let $2.70\leq p\leq3.05$. Then $h>15$, $d<.62$, $\varsigma_p>.0035$ and $\Psi_p(2.5)>\frac15\cdot.4\cdot.70$, and we have $\Psi_p(\xi_0)>.4\,T_0/(41-6\xi_0)$ for the six pairs $(\xi_0,T_0)=(0,-.14)$, $(.30,.03)$, $(.34,.06)$, $(.42,.12)$, $(.66,.33)$ and $(1.05,.70)$. Moreover, the function $\sigma$ of Proposition~\ref{rs:lp} satisfies $\sigma(t)\geq.06$ for $.479\leq t\leq.57$.
\end{lemma}

\begin{proof}
The proof is computer-assisted. The inequalities are verified in exact arithmetic with Taylor polynomials for $2^p$ and $(\frac56)^p$ and with the bound \eqref{rs:Kseries}. In the repository \cite{CertR10}, the verification is contained in \path{LeanCode/RieszProof/}.
\end{proof}

\begin{proposition}\label{rs:shell}
Let $2.70\leq p\leq3.05$. Then there is no weak competitor at $p$.
\end{proposition}

\begin{proof}
Suppose that $X$ is a weak competitor at $p$. Then $X$ satisfies \eqref{rs:o1} and violates \eqref{rs:R}.

\textbf{Step 1.} We show that $\pi_p\geq T^\circ$ on $[0,6)$. The inequality $\pi_p(\xi)\geq T_0$ means that $\Psi_p(\xi)\geq.4\,T_0/(41-6\xi)$. For $T_0\leq.70$ and $\xi\leq2.5$, the derivative of the right-hand side is less than $.0025<\varsigma_p$, so that \eqref{rs:outer2} and Lemma~\ref{rs:shellcomp} give $\pi_p\geq T^\circ$ on $[0,2.5]$. For $\xi\geq2.5$, we have $\Psi_p(\xi)\geq\Psi_p(2.5)>.4\cdot.70/(41-6\xi)$.

\textbf{Step 2.} Let $N_i$ denote the number of the pairs with $\xi_{ij}<z_i$. Two pairs with $\xi<.34$ that share a point would give a pair with $t>.57$ by Lemma~\ref{ten:two}, which contradicts \eqref{rs:o1}. Hence, $N_1\leq5$. Three pairs with $t<-.86$ that share a point would give three pairs with $t>.479$ by Lemma~\ref{ten:two}, and then \eqref{rs:lp1} and the bound for $\sigma$ of Lemma~\ref{rs:shellcomp} would give \eqref{rs:R}. Hence, $N_2\leq10$. Since $\sum_{i<j}t_{ij}^2<7.964$ by \eqref{rs:pairsums1} and \eqref{rs:o1}, the numbers $N_3$ and $N_4$ are bounded as well.

\textbf{Step 3.} We show that
\begin{equation}\label{rs:shell1}
 0\geq G_p(X)\geq10\,H+J_T-.62\,C.
\end{equation}
By \eqref{rs:outer1}, Step 1 and $T-T^\circ=.17$ on $[0,.30)$, we have $G_p(X)\geq15\,H-.62\,C+J_T-.17\sum_{\xi_{ij}<.30}j(t_{ij})$. If a pair has $\xi_{ij}<.30$, i.e., $t_{ij}<-.9$, then $H>.00467$ by Proposition~\ref{rs:margins}, and the at most five such pairs contribute less than $5H$ to the last sum.

\textbf{Step 4.} We derive a contradiction. If $C=0$, then \eqref{rs:shell1} gives $H=J=0$, so that $X$ is congruent to $X^P$ by Corollary~\ref{ten:lower}, because $J(X^Q)>0$. Now let $C>0$. Since $1/T(\xi)=1/T_5+\sum_{i:\,\xi<z_i}(1/T_i-1/T_{i+1})$, Lemma~\ref{rs:outersecant} with $T_{ij}=T(\xi_{ij})$, \eqref{rs:o1} and the bounds of Step 2 give $Y_e^2\leq A\,J_T$, where $A$ is $\frac{2.75}{.70}(8\mu+1.07)$ plus a sum over the four numbers $z_i$ that is bounded by Step 2. With $v_e^2\leq99.6\,H$ from Proposition~\ref{rs:centroid}, the identity in \eqref{rs:outer3} and the Cauchy-Schwarz inequality give
$$
 (12.5+\mu)^2\,C\leq\Big(\frac{99.6}{10\cdot.36^2}+A\Big)\big(10\,H+J_T\big),
$$
and an evaluation shows that $(12.5+\mu)^2$ exceeds $.62$ times the first factor on the right-hand side for $\mu>1.66$. Hence, $.62\,C<10\,H+J_T$, which contradicts \eqref{rs:shell1}.
\end{proof}

\subsubsection{The exponents \texorpdfstring{$6.1\leq s\leq7.5$}{6.1 <= s <= 7.5}}

\begin{lemma}\label{rs:bridgecomp}
Let $3.05\leq p\leq\frac{15}4$. Then $A_p<.07$, $B_p<.18$, $h>9$, $0<d<.65$, $102.5\,\Psi_p(0)>.45$ and $\varsigma_p>.01$.
\end{lemma}

\begin{proof}
The proof is computer-assisted and proceeds as the proof of Lemma~\ref{rs:shellcomp}.
\end{proof}

\begin{proposition}\label{rs:bridge}
Let $3.05\leq p\leq\frac{15}4$. Then there is no weak competitor at $p$.
\end{proposition}

\begin{proof}
Let $X$ be a configuration with $G_p(X)\leq0$. By \eqref{rs:first1} and Lemma~\ref{rs:bridgecomp}, we have $H\leq A_pF+B_pC\leq.07\,F+.18\,C$. With Proposition~\ref{rs:lp}, an evaluation gives $C<1.26$, $H<.30$ and $t_{ij}<.57$ for all pairs, and $\mu<3.37$ by \eqref{rs:mu}. If $C>0$ and $e=m/\sqrt C$, then $\abs{B_e}\leq\frac{9\mu}{2\cdot.86}<18$, because $\varphi(t_{ij})<\frac1{.86}$ and $\abs{a_ia_j}\leq\frac12(a_i^2+a_j^2)$, so that $v_e^2\leq4\,(22.5+B_e)\,H\leq162\,H$ by Proposition~\ref{rs:boost}. Lemma~\ref{rs:outersecant} with $T_{ij}=1$ gives $.36\,(12.5+\mu)\sqrt C\leq(162\,H)^{1/2}+.36\,(2.75\,(8\mu+1.26)\,J)^{1/2}$, and as in the proof of Proposition~\ref{rs:centroid}, this gives $C\leq13\,H+.6\,J$ for $0\leq\mu\leq3.37$. By \eqref{rs:outer2} and Lemma~\ref{rs:bridgecomp}, we have $\Psi_p(\xi)\geq\frac{.45}{102.5}+.01\,\xi\geq\frac{.4\cdot.45}{41-6\xi}$, i.e., $\pi_p\geq.45$. Hence, \eqref{rs:outer1} gives
$$
 0\geq G_p(X)\geq9\,H+.45\,J-.65\,C\geq.55\,H+.06\,J.
$$
It follows that $H=J=0$, and $X$ is congruent to $X^P$ as in the proof of Proposition~\ref{rs:shell}.
\end{proof}

\subsubsection{The exponents \texorpdfstring{$s\geq7.5$}{s >= 7.5}}

For $p\geq\frac{15}4$, let $q_0(\xi)=(\frac56)^p+b\xi+c\xi^2$ denote the polynomial that interpolates $f_p$ at the points $0,1,1$, and for integers $k\geq3$ let $H_k(\xi)=\xi^k-(k-1)\,\xi^2+(k-2)\,\xi$.

\begin{lemma}\label{rs:tailinterp}
Let $p\geq\frac{15}4$. There exist an integer $k\geq7$ and numbers $D_0>0$ and $E_0\geq0$ such that the polynomial
$$
 l=q_0+D_0H_k+E_0H_{k+1}=l(0)+B_0\xi+C_0\xi^2+D_0\xi^k+E_0\xi^{k+1}
$$
satisfies $l\leq f_p$ on $[0,6)$, with equality exactly for $\xi\in\{0,1,\frac72\}$, and $C_0>0$ and $B_0+6C_0>0$.
\end{lemma}

\begin{proof}
Both $f_p-q_0$ and $H_k=\xi\,(\xi-1)^2\sum_{i=0}^{k-3}(k-2-i)\,\xi^i$ vanish at $0$ and vanish doubly at $1$. Let $V_0$ and $W_0$ denote the value and the derivative of $f_p-q_0$ at $\frac72$, and let $\rho_k=H_k'(\frac72)/H_k(\frac72)$. Then $V_0>0$ by \eqref{rs:dd2}, because $f_p'''>0$, and an evaluation gives $W_0>\rho_7V_0$ and $W_0>\frac{2p}5V_0$. Since $\frac27k<\rho_k<\frac27(k+1)$ for $k\geq7$, there exists $k\geq7$ with $\rho_k\leq W_0/V_0<\rho_{k+1}$, and the numbers $D_0$ and $E_0$ with $D_0H_k(\frac72)=\vartheta V_0$ and $E_0H_{k+1}(\frac72)=(1-\vartheta)V_0$ for a suitable $\vartheta\in(0,1]$ make the function $R=f_p-l$ vanish doubly at $\frac72$. On $(0,6)$, the function $R'''(\xi)/\xi^{k-3}$ is the difference of a strictly logarithmically convex function and an affine function, so that $R'''$ has at most two zeros there, whereas by Rolle's theorem, another zero of $R$ in $(0,6)$ or a zero of $R''$ at $1$ or at $\frac72$ would give three zeros. Hence, $R$ has no other zero, does not change its sign at $1$ and at $\frac72$, and is positive near $6$. Finally, the numbers $C_0=c-(k-1)D_0-kE_0$ and $B_0+6C_0=p-4+4\,(\frac56)^p-(5k-4)D_0-(5k+1)E_0$ are positive by $V_0<2^p$, by $W_0<\rho_{k+1}V_0$ and by an evaluation.
\end{proof}

\begin{proposition}\label{rs:tail}
Let $p\geq\frac{15}4$. Then every configuration $X$ satisfies $G_p(X)\geq0$, with equality if and only if $X$ is congruent to $X^P$.
\end{proposition}

\begin{proof}
Since $l=f_p$ at $1$ and at $\frac72$ and since $\Delta_1=\frac32C$ and $\Delta_2=9C+\frac92F$ by \eqref{rs:pairsums1}, we have
$$
 G_p(X)=\sum_{i<j}(f_p-l)(\xi_{ij})+\frac32(B_0+6C_0)\,C+\frac92C_0F+D_0\Delta_k+E_0\Delta_{k+1}.
$$
All terms are nonnegative by Lemma~\ref{rs:tailinterp} and Proposition~\ref{rs:powers}. If $G_p(X)=0$, then $C=F=0$, and every $t_{ij}$ is $-1$, $\alpha$ or $\beta$. The value $-1$ does not occur, because $\sum_{i<j}g(t_{ij})=\frac12F+\frac14C=0$ and $g(-1)>0$. Hence, $J=0$, and $H=0$ by Lemma~\ref{rs:secant} and \eqref{rs:pairsums1}, so that $X$ is congruent to $X^P$ as in the proof of Proposition~\ref{rs:shell}. Conversely, we have $G_p(X^P)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:riesz}\textup{(ii)}]
Let $s=2p>2$. By Propositions~\ref{rs:collar} and~\ref{rs:middle}, every minimizer of $E_s$ is congruent to $X^P$ if $p\leq2.70$, and since a minimizer exists by Lemma~\ref{pre:existence}, it follows that $E_s(X)\geq E_s(X^P)$ for every configuration $X$, with equality if and only if $X$ is congruent to $X^P$. For $p\geq2.70$, the same statement follows from Propositions~\ref{rs:shell}, \ref{rs:bridge} and~\ref{rs:tail} and from \eqref{rs:Gp}. If two points of $X\in(\Sthree)^{10}$ coincide, then $E_s(X)=+\infty$.
\end{proof}

\subsection{The exponents \texorpdfstring{$-2<s<2$}{-2 < s < 2}: the integral representation}\label{rs:sec:sub}

In Sections~\ref{rs:sec:sub} and~\ref{rs:sec:cases}, we write $s=2p$ with $-1<p<1$, and we use the variable $z=\frac12(1+t)$, so that $z_{ij}=\frac12(1+t_{ij})\in[0,1]$ and $\norm{x_i-x_j}^2=4(1-z_{ij})$ for $X\in(\Sthree)^{10}$. At the pairs of $X^Q$, the variable $z$ has the values
\begin{equation}\label{rs:qpm}
 q_-=\tfrac18(3-\sqrt5),\quad\tfrac12,\quad q_+=\tfrac18(3+\sqrt5)
\end{equation}
at $10$, $25$ and $10$ pairs, respectively. For a function $f$ on $[0,1]$ or on $[0,1)$, we write
$$
 \Delta f=\sum_{i<j}f(z_{ij})-10f(q_-)-25f(\tfrac12)-10f(q_+),
$$
and we denote by $\bar m_k$ the mean of $z^k$ over the $45$ pairs of $X^Q$. As a function of $z$, the harmonic potential is $\varphi=\frac1{4(1-z)}$, and for a configuration $X$ we have
\begin{equation}\label{rs:wz}
 \Delta\varphi=H,\quad\Delta(\varphi^2)=\sum_{i<j}\norm{x_i-x_j}^{-4}-\frac{49}4=4\,\big(E_4(X)-E_4(X^Q)\big).
\end{equation}
With the function $\psi_a(z)=\frac z{1-az}$ of Section~\ref{sec:sub}, we have $\Psi_a(X)-\Psi_a(X^Q)=\Delta\psi_a$ for $0<a<1$. The next statement is the identity \eqref{eq:integral} with the constant $B_s=2^{-s}/(2\,\Gamma(1+\frac s2)\,\Gamma(1-\frac s2))$.

\begin{proposition}\label{rs:integral}
Let $F_p(z)=\frac1p((1-z)^{-p}-1)$ for $p\neq0$ and $F_0(z)=-\log(1-z)$. Then, for $0\leq z<1$, and also for $z=1$ if $p<0$, we have
\begin{equation}\label{rs:beta}
 F_p(z)=\frac1{\Gamma(1+p)\,\Gamma(1-p)}\int_0^1a^p(1-a)^{-p}\,\psi_a(z)\,da.
\end{equation}
Let $X\in(\Sthree)^{10}$, and suppose that the points of $X$ are pairwise distinct if $p\geq0$. Then
\begin{equation}\label{rs:beta2}
 E_s(X)-E_s(X^Q)=\frac{4^{-p}}2\Delta F_p=\frac{4^{-p}}{2\,\Gamma(1+p)\,\Gamma(1-p)}\int_0^1a^p(1-a)^{-p}\,\Delta\psi_a\,da.
\end{equation}
In particular, $E_s(X)\geq E_s(X^Q)$ if $\Delta\psi_a\geq0$ for all $0<a<1$, and $E_s(X)>E_s(X^Q)$ if moreover $\Delta\psi_a>0$ for some $a$.
\end{proposition}

\begin{proof}
By Euler's integral representation of the hypergeometric function \cite[Theorem~2.2.1]{AAR99}, the integral in \eqref{rs:beta} is $\Gamma(1+p)\,\Gamma(1-p)$ times the series $\sum_{k\geq0}\frac{(p+1)_k}{(k+1)!}z^{k+1}$, where $(p+1)_k=(p+1)(p+2)\cdots(p+k)$, and the binomial series shows that the sum of this series is $F_p(z)$. For $p<0$ and $z=1$, both sides of \eqref{rs:beta} are continuous at $z=1$. The first identity in \eqref{rs:beta2} follows from \eqref{eq:riesz} and from $\norm{x_i-x_j}^{-s}=4^{-p}(1-z_{ij})^{-p}$, and the second identity follows by summing \eqref{rs:beta} over the pairs. The last statement holds because $\Delta\psi_a$ is continuous in $a$.
\end{proof}

By Proposition~\ref{rs:integral}, Theorem~\ref{thm:riesz}\textup{(i)} follows if we show that every $X\in(\Sthree)^{10}$ that is not congruent to $X^Q$ satisfies $\Delta\psi_a\geq0$ for all $0<a<1$ and $\Delta\psi_a>0$ for some $a$, or satisfies $E_s(X)>E_s(X^Q)$. The following lemma contains the part of Lemma~\ref{lem:powersums} that concerns $X^Q$. Let $T_k(z)=\frac1{k+1}L_k(2z-1)+\frac19$, where $L_k$ denotes the Chebyshev polynomial of the second kind as in Section~\ref{sec:lp}.

\begin{lemma}\label{rs:qmoments}
Every $X\in(\Sthree)^{10}$ satisfies $\sum_{i<j}T_k(z_{ij})\geq0$ for all $k\geq1$ and
\begin{equation}\label{rs:moments}
 \Delta z^k\geq0,\quad1\leq k\leq6,\qquad\Delta z=\frac14C,\quad\Delta z^2=\frac14C+\frac18F.
\end{equation}
\end{lemma}

\begin{proof}
The first claim follows from the positive definiteness of $L_k$ on $\Sthree$ and from $L_k(1)=k+1$. The claims for $k\in\{1,2\}$ follow from \eqref{rs:pairsums1}, because $C=F=0$ for $X^Q$. The claim for $k=3$ follows from the identity $z^3=\frac{19}{144}+\frac7{16}T_1+\frac9{32}T_2+\frac1{16}T_3$, because the sums of $T_1$, $T_2$ and $T_3$ over the pairs of $X^Q$ vanish. For $k\in\{4,5,6\}$, the proof is computer-assisted. It uses the three-point bound of \cite[Theorem~7]{CW} for the function $z^k$ with a certificate whose value is the sum of $z^k$ over the pairs of $X^Q$, whose matrices are positive semidefinite with rational entries and whose slack is nonnegative at the inner products of three unit vectors by an explicit identity. In the repository \cite{CertR10}, these certificates are contained in \path{LeanCode/Subharmonic/}.
\end{proof}

The polynomial $\mathcal D(z)=(z-\frac12)^2(z^2-\frac34z+\frac1{16})^2$ is nonnegative and vanishes at the three values \eqref{rs:qpm}, so that $\Delta(\mathcal Df)=\sum_{i<j}(\mathcal Df)(z_{ij})$ for every function $f$. Let $\mathcal C(a)=a^6\mathcal D(1/a)>0$ for $0<a\leq1$, and let $P_a(z)$ denote the quotient of the polynomial $z\,\mathcal C(a)-a^5\mathcal D(z)$ by $1-az$, so that
\begin{equation}\label{rs:M2}
 \mathcal C(a)\,\psi_a(z)=P_a(z)+\frac{a^5\mathcal D(z)}{1-az}.
\end{equation}

\begin{proposition}\label{rs:smalla}
Let $X\in(\Sthree)^{10}$ and $0<a\leq\frac{40}{61}$. Then $\Delta\psi_a\geq0$.
\end{proposition}

\begin{proof}
Let $\mu=0$ if $a\leq\frac25$, and $\mu=\frac25$ otherwise. By \eqref{rs:M2}, the function $\mathcal C(a)\,\psi_a$ is the sum of the function $a^4\mathcal D(z)\,(\frac a{1-az}-\mu)$, which is nonnegative on $[0,1]$ because $\mu<a$, and of the polynomial $P_a+\mu a^4\mathcal D$, whose coefficients of $z,\ldots,z^6$ are nonnegative. The claim follows by applying $\Delta$ and using \eqref{rs:moments}.
\end{proof}

The next statement contains the reduction to the inequality \eqref{eq:gate}, which by \eqref{rs:wz} reads $\frac{55}8H\geq\Delta(\varphi^2)$.

\begin{proposition}\label{rs:credit}
Let $X$ be a configuration with $z_{ij}\leq\frac34$ for all pairs.
\begin{enumerate}
\item We have $\Delta\psi_a\geq0$ for $0<a\leq\frac34$.
\item If $\frac{55}8H\geq\Delta(\varphi^2)$, then $\Delta\psi_a\geq0$ for all $0<a<1$.
\item If $\frac{55}8H>\Delta(\varphi^2)$, then $\Delta\psi_a>0$ for $\frac34\leq a<1$, and $E_s(X)>E_s(X^Q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We have $H\geq0$ by Corollary~\ref{ten:lower}. By Proposition~\ref{rs:smalla}, we may assume that $a>\frac{40}{61}$. Let $\gamma=\frac{25(61a-40)}{5376(1-a)}>0$ and $c_*=\frac{25}{64}(\frac{55}8-\frac{73}{21})$, and let $\rho=0$ if $a\leq\frac34$ and $\rho=\min\{1,\gamma/c_*\}>0$ if $a\geq\frac34$. Eliminating $z^4$ and $z^5$ in \eqref{rs:M2} by means of $\mathcal D$ and of \eqref{rs:M2} for the parameter $1$, we obtain on $[0,1)$ the identity
$$
 \frac{\mathcal C(a)}{a^3(1-a)}\psi_a=(\gamma-\rho c_*)\,\big(\varphi-\tfrac14\big)+\frac{25}{64}\rho\,\Big(\frac{55}8\big(\varphi-\tfrac14\big)-\big(\varphi^2-\tfrac1{16}\big)\Big)+\Lambda+\mathcal Df-(\mathcal Df)(0),
$$
where $\Lambda$ is a combination of $z,z^2,z^3,z^6$ with nonnegative coefficients and where $f$ is a function with $f\geq0$ on $[0,\frac34]$. Here, $\gamma-\rho c_*\geq0$. By \eqref{rs:moments} and \eqref{rs:wz}, the number $\Delta\psi_a$ is at least a positive multiple of $(\gamma-\rho c_*)\,H+\frac{25}{64}\rho\,(\frac{55}8H-\Delta(\varphi^2))$. For $\rho=0$, this gives \textup{(i)}, and for $\rho>0$, it gives \textup{(ii)} and \textup{(iii)}, where the last claim follows from Proposition~\ref{rs:integral}.
\end{proof}

\subsection{The exponents \texorpdfstring{$-2<s<2$}{-2 < s < 2}: the four cases}\label{rs:sec:cases}

In this section, we verify the assumptions of Proposition~\ref{rs:integral} or of Proposition~\ref{rs:credit} in four cases. The first case concerns the elements of $(\Sthree)^{10}$ that contain a pair with $z_{ij}\geq\frac34$, in particular those with coinciding points.

\begin{proposition}\label{rs:marked}
Let $X\in(\Sthree)^{10}$ with $z_{ij}\geq\frac34$ for some pair. Then $\Delta\psi_a>0$ for $\frac{13}{20}\leq a<1$ and $\Delta\psi_a\geq0$ for $0<a<1$.
\end{proposition}

\begin{proof}
For numbers $u$ and $w_0$, let $\gamma(x)=x^3-ux^2+(\frac32u^2-u)\,x-w_0$, $\Sigma(x)=(x+2u-1)\,\gamma(x)^2$ and $\varrho(x)=\Sigma(x)/(1-x)$. Then $\Sigma(1)-\Sigma(x)=(1-x)(c_0+c_1x+c_2x^2+c_3x^3+x^6)$ with numbers $c_0,\ldots,c_3$. Let $\alpha_0<\cdots<\alpha_7$ denote the numbers $.65,.79,.85,.89,.925,.95,.975,1$, and for $0\leq n\leq6$ let $u=.82-\frac n{100}$, $w_0=.009-\frac n{500}$ and $x_0=\frac34\alpha_n$. The following inequalities are computer-assisted: we have $\Sigma(1)>0$ and $c_1,c_2,c_3>0$, we have $\gamma(x_0)>0$, $\gamma'(x_0)>0$ and $3x_0>u$, and we have
\begin{equation}\label{rs:marked1}
 \varrho\big(\tfrac34a\big)>10\,\varrho(aq_-)+25\,\varrho\big(\tfrac12a\big)+10\,\varrho(aq_+),\quad\alpha_n\leq a\leq\alpha_{n+1}.
\end{equation}
In the repository \cite{CertR10}, their verification is contained in \path{LeanCode/Subharmonic/}.

Now let $\alpha_n\leq a\leq\alpha_{n+1}$ and $a<1$. For this $n$ and for $0\leq z\leq1$, the factorization of $\Sigma(1)-\Sigma(x)$ at $x=az$ gives
$$
 a\,\Sigma(1)\,\psi_a(z)=c_0-\Sigma(1)+c_1az+c_2a^2z^2+c_3a^3z^3+a^6z^6+\varrho(az).
$$
We apply $\Delta$. The powers of $z$ give nonnegative numbers by \eqref{rs:moments}. The function $\varrho$ is nonnegative on $[0,1)$, because $2u>1$, and increasing on $[x_0,1)$, because $\gamma(x_0+\delta)=\gamma(x_0)+\gamma'(x_0)\,\delta+(3x_0-u)\,\delta^2+\delta^3$. Since $x_0\leq\frac34a\leq az_{ij}<1$ for a pair with $z_{ij}\geq\frac34$, the sum of the numbers $\varrho(az_{kl})$ over the pairs of $X$ is at least $\varrho(\frac34a)$, which exceeds the sum over the pairs of $X^Q$ by \eqref{rs:marked1}. Hence, $\Delta\psi_a>0$. For $a<\frac{13}{20}<\frac{40}{61}$, the claim is Proposition~\ref{rs:smalla}.
\end{proof}

The second case concerns the configurations of slab type and of ordinary type.

\begin{proposition}\label{rs:subordinary}
Let $X$ be a configuration with $t_{ij}<\frac12$ for all pairs.
\begin{enumerate}
\item If $H\geq\frac9{20000}$, then $E_s(X)>E_s(X^Q)$.
\item If $X$ is of slab type or of ordinary type, then $H>\frac9{20000}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $b=\frac12(1+p)$, let $c_1=c_2=1$ and $c_{k+1}(b)=c_k(b)\frac{k-1+2b}{k+1}$ for $k\geq2$, so that $0<c_k(b)\leq1$ for $0\leq b\leq1$ and, by the binomial series, $F_p(z)=(1-b)\,z+b\sum_{k\geq1}c_k(b)\,z^k$ for $0\leq z<1$. Let $\varepsilon=3\,(\frac23)^{48}$. For $k\leq47$, the degree of $c_k$ is at most $45$. We write $c_k=\sum_{i=0}^{45}v_{ik}\beta_i$ with the Bernstein polynomials $\beta_i(b)=\binom{45}ib^i(1-b)^{45-i}$, and we let $\Lambda_i(z)=\sum_{k=1}^{47}v_{ik}\,(z^k-\bar m_k)-\varepsilon$.

The following statements are computer-assisted. For $0\leq i\leq45$, there exist rational numbers $u_{i0},\ldots,u_{i3},\eta_i\geq0$ and $d_i$ with $\frac9{20000}\eta_i+45\,d_i>0$ such that, for $0\leq z\leq\frac34$,
\begin{equation}\label{rs:modecert}
 \Lambda_i(z)-u_{i0}\,(z^6-\bar m_6)-\sum_{k=1}^3u_{ik}T_k(z)-\eta_i\,\big(\varphi(z)-\tfrac12\big)-d_i>0.
\end{equation}
Moreover, in the certificate of the cell $\mathcal S_2$ of Section~\ref{rs:sec:middle}, every labeled configuration with $t_{12}\in[-.9,-.86]$ and $t_{1l},t_{2l}\in[-.9,\frac12]$ satisfies $R_{12l}>\frac1{50000}$ for $3\leq l\leq10$. In the repository \cite{CertR10}, the verification is contained in \path{LeanCode/Subharmonic/}.

For \textup{(i)}, the terms with $k\geq48$ in the series of $F_p$ are nonnegative, and their sum is at most $b\varepsilon$ if $z\leq\frac23$, which holds at the pairs of $X^Q$. With $\sum_i\beta_i=1$, this gives $\Delta F_p\geq(1-b)\,\Delta z+b\sum_i\beta_i(b)\sum_{j<l}\Lambda_i(z_{jl})$, where $\Delta z\geq0$ and $\beta_i(b)\geq0$. The sum of $\varphi-\frac12$ over the pairs is $H$, so that the sum of \eqref{rs:modecert} over the pairs and Lemma~\ref{rs:qmoments} give $\sum_{j<l}\Lambda_i(z_{jl})>\eta_iH+45\,d_i\geq\frac9{20000}\eta_i+45\,d_i>0$. Now the claim follows from \eqref{rs:beta2}.

For \textup{(ii)}, Proposition~\ref{rs:margins} gives $H>.00045$ unless the smallest inner product of $X$ lies in $[-.9,-.86]$. In this case, we label the points such that $t_{12}$ is the smallest inner product. Then \eqref{rs:identity1} for the cell $\mathcal S_2$, the nonnegativity of the functions $R_{ijl}$ and the bound for $R_{12l}$ give $H\geq m_{\mathcal S_2}+\frac8{50000}>.000291+.00016>\frac9{20000}$.
\end{proof}

The third and the fourth case concern the classes $\cC_P$ and $\cC_Q$.

\begin{proposition}\label{rs:subP}
Every configuration $X\in\cC_P$ satisfies $\frac{55}8H-\Delta(\varphi^2)>0$.
\end{proposition}

\begin{proof}
Let $\varrho_0(t)=\frac1{100}g(t)^2-\frac1{45\cdot8200000}$. By \eqref{rs:coreP}, we have $\sum_{i<j}\varrho_0(t_{ij})\leq H$. The following inequality is computer-assisted: for $-.78\leq t\leq.57$, we have
\begin{equation}\label{rs:ppair}
\begin{split}
 4.10\,\big(\varphi-\tfrac12\big)+1.65\,\varrho_0(t)+\tfrac{49}{180}-\varphi^2-3.5774\,(z^6-\bar m_6)&\\
 -1.2128\,T_1(z)-.3386\,T_2(z)&\geq\tfrac1{2499}.
\end{split}
\end{equation}
In the repository \cite{CertR10}, its verification is contained in \path{LeanCode/Subharmonic/}. We add \eqref{rs:ppair} over the $45$ pairs. The sums of $\varphi-\frac12$, of $\varrho_0$ and of $\frac{49}{180}-\varphi^2$ are $H$, at most $H$, and $-\Delta(\varphi^2)$, and the sums of $z^6-\bar m_6$, $T_1$ and $T_2$ are nonnegative by Lemma~\ref{rs:qmoments}. Hence, $\frac{23}4H-\Delta(\varphi^2)\geq\frac{45}{2499}$, and the claim follows from $H\geq0$.
\end{proof}

\begin{proposition}\label{rs:subQ}
Let $X\in\cC_Q$ be a configuration with $t_{ij}<\frac12$ for all pairs whose smallest inner product exceeds $-.86$. Then $X$ is congruent to $X^Q$, or $\frac{55}8H-\Delta(\varphi^2)>0$.
\end{proposition}

\begin{proof}
We label the points of $X$ as in Lemma~\ref{ten:closeQ}, and we let $y_{ij}=\frac12(1+t_{ij}^Q)$, which is $q_-$ at the edges of $\Gamma(X)$, $q_+$ at the other pairs of the same cycle and $\frac12$ at the $25$ other pairs. Let $r^2=\norm{G(X)-G(X^Q)}_F^2=8\sum_{i<j}(z_{ij}-y_{ij})^2$ and $\delta=\frac3{25000000}$, and let $A(z,y)=\frac{256}{2000}(z-\frac34+y)^2$ for $y\neq\frac12$ and $A(z,\frac12)=\frac1{25}$. For rational numbers $\eta,h_1,h_2,h_3,h_6>0$, let $h(z)=h_1z+h_2z^2+h_3z^3+h_6z^6$ and $\mathcal G=(\frac{55}8-\eta)\,\varphi-\varphi^2-h$, and let $\mathcal T(z,y)=[y,y,z]\,\mathcal G$ denote the divided difference \eqref{rs:dd} for $0\leq y,z<1$.

The following statement is computer-assisted. There exist two choices of the numbers $\eta,h_1,h_2,h_3,h_6$, the first with $\eta=\frac{61}{20}$ and the second with $\eta=\frac{13}4$, such that $\mathcal G'$ vanishes at the three values \eqref{rs:qpm} and such that $\mathcal T(z,y)+\eta\,\mathcal L(z,y)>0$ for $y\in[.095,.096]$, for $y=\frac12$ and for $y\in[.654,.655]$, where $z$ ranges over the intervals $[.07,.11]$, $[.33,.75]$ and $[.6084,.75]$, respectively, and $\mathcal L=A(z,y)-8\delta\cdot29^2$ for the first choice, and where $z$ ranges over $[.082,.109]$, $[.487,.513]$ and $[.641,.668]$ and $\mathcal L=\frac{13}{1250}$ for the second choice. In the repository \cite{CertR10}, the verification is contained in \path{LeanCode/Subharmonic/}.

By the assumptions and by Lemma~\ref{ten:two} for the pairs of the same cycle that are not edges, the numbers $z_{ij}$ lie in the intervals of the first choice. Since $4t^2+2t-1=16\,(z-q_-)(z-q_+)$, Proposition~\ref{ten:penalty}\textup{(ii)} reads $\sum_{i<j}(z_{ij}-y_{ij})^2A(z_{ij},y_{ij})\leq H+\delta$. Here, $A\geq.032$, so that $\frac1{250}r^2\leq H+\delta$, and together with \eqref{rs:local} for $r^2\leq\frac1{22500}$, an evaluation gives $H\geq.0013\,r^2$. We take the first choice if $r\geq\frac1{29}$ and the second choice if $r<\frac1{29}$. In the second case, we have $\abs{z_{ij}-y_{ij}}\leq r/\sqrt8$, and $z_{ij}$ lies in the interval of the second choice. With $\mathcal L_{ij}=\mathcal L(z_{ij},y_{ij})$, we have $\sum_{i<j}(z_{ij}-y_{ij})^2\mathcal L_{ij}\leq H$ in both cases, by $29^2r^2\geq1$ and by $\frac{13}{1250}\cdot\frac18=.0013$, respectively. Now $\Delta h\geq0$ by \eqref{rs:moments}, and $\mathcal G(z)-\mathcal G(y)=(z-y)^2\mathcal T(z,y)$ at the three values $y$ of \eqref{rs:qpm} by \eqref{rs:dd2}. Hence, \eqref{rs:wz} gives
$$
 \frac{55}8H-\Delta(\varphi^2)=\Delta\mathcal G+\eta H+\Delta h\geq\sum_{i<j}(z_{ij}-y_{ij})^2\big(\mathcal T(z_{ij},y_{ij})+\eta\,\mathcal L_{ij}\big),
$$
which is positive unless $z_{ij}=y_{ij}$ for all pairs. In this case, $G(X)=G(X^Q)$, and $X$ is congruent to $X^Q$ by Lemma~\ref{pre:gram}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:riesz}\textup{(i)}]
Let $-2<s<2$, and let $X\in(\Sthree)^{10}$ be not congruent to $X^Q$. If $s\geq0$ and two points of $X$ coincide, then $E_s(X)=+\infty$. Otherwise, we distinguish four cases. If $t_{ij}\geq\frac12$ for some pair, then Propositions~\ref{rs:marked} and~\ref{rs:integral} give $E_s(X)>E_s(X^Q)$. Now let $t_{ij}<\frac12$ for all pairs, so that $X$ is a configuration with $t_{ij}<.57$ for all pairs. If $X$ is of slab type or of ordinary type, then Proposition~\ref{rs:subordinary} gives $E_s(X)>E_s(X^Q)$. If $X\in\cC_P$, or if $X\in\cC_Q$ and the smallest inner product of $X$ exceeds $-.86$, then Propositions~\ref{rs:subP} and~\ref{rs:subQ} give $\frac{55}8H>\Delta(\varphi^2)$, and Proposition~\ref{rs:credit}\textup{(iii)} gives $E_s(X)>E_s(X^Q)$. These cases cover all configurations. Finally, congruent configurations have the same energy, which proves Theorem~\ref{thm:riesz}\textup{(i)}.
\end{proof}

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\end{document}